\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[stretch=32,step=2]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=magenta,linkcolor=blue,citecolor=magenta,bookmarksnumbered]{hyperref}
\usepackage{enumitem}
\setlist[enumerate]{label=(\roman*),leftmargin=2.2em,topsep=4pt,itemsep=3pt}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pconv}{\xrightarrow[N\to\infty]{\Prob}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\M}{\mathcal M}
\newcommand{\G}{\mathcal G}

\usepackage{booktabs}
\numberwithin{theorem}{section}
\makeatletter
\renewcommand{\l@section}{\@tocline{1}{2.5pt}{1pc}{}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2.35pc}{5pc}{}}
\makeatother
\hypersetup{bookmarksdepth=2}
\hypersetup{pdfauthor={Matthew Rosenzweig},
 pdftitle={The Holtsmark--Brownian transition and second moments in the Vlasov--Poisson limit}}
\title[Fluctuations in the Vlasov--Poisson limit]{The Holtsmark--Brownian transition and\\ second moments in the Vlasov--Poisson limit}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense. I directed the work,
and OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and
DMS-2342349. This work was supported in part by a grant of access to
OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University,\newline
Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{\url{https://matthewrosenzweigwork-max.github.io/}}
\date{January 3, 2027}
\begin{document}
\makeatletter\check@mathfonts\makeatother
\begin{abstract}
We consider~$N$ particles in~$\R^3$ interacting through the repulsive Coulomb force~$x/|x|^3$ in the mean-field scaling, without cutoff. The initial phases are independent with common probability density~$f_0\in C_c^\infty(\R^6)$. On the time interval~$[0,T]$ of He and Lin, we determine the fluctuations of the particles about the Vlasov characteristics with the same initial data.

We denote by~$\Delta v_i$ the velocity of particle~$i$ minus that of its characteristic. For a deterministic window~$[s,s+h]\subset[0,T]$, we set
\begin{equation*}
 B_i(u)=\Delta v_i(s+hu)-\Delta v_i(s)\,,\qquad 0\le u\le1\,.
\end{equation*}
Suppose that~$h\to0$ and~$s\to s_0$. The phase of particle~$i$ at time~$s$ and a rescaling of~$B_i$ converge jointly in law, and their empirical distribution converges weakly in probability to the same law. If~$hN^{1/3}\to\lambda\in[0,\infty)$, then the limit of~$B_i/(hN^{-1/3})$ is, conditionally on the limiting phase, a compensated Poisson integral. For~$\lambda=0$, this integral is linear in time and the conditional law of its slope is the Holtsmark law. If~$hN^{1/3}\to\infty$, then the limit of~$B_i/\sqrt{h\log(Nh^3)/N}$ is Brownian motion conditionally on the same phase.

On~$[0,T]$, the position and velocity errors rescaled by~$\sqrt{N/\log N}$ converge in law to the solution of a linear stochastic equation along the characteristic. Conditionally on the initial phase, this solution is Gaussian with correlated velocity increments. The empirical law of the rescaled paths converges in probability in the Wasserstein distance~$W_p$ precisely for~$1\le p<2$.

A natural question is how well the limiting law predicts the error in the Vlasov approximation to the velocity increments. On every fixed window of positive length, it gives the correct leading term for the mean absolute error over the particles, but only \emph{half} the leading term for the mean square error. A vanishing fraction of the particles contributes the other half, uniformly on a logarithmic scale.

For a range of shrinking windows starting at zero, we obtain different asymptotic equivalents for the empirical mean square of~$B_i(1)$ and its expectation. On~$[0,N^{-1/2}]$, for instance, the empirical mean square is asymptotic in probability to half its expectation. The probability that it exceeds its expectation is asymptotic to~$2/\log N$. We characterize this event, up to a set of smaller probability, in terms of the impulse exchanged by a single pair of particles. To leading order, each of these two particles contributes one quarter of the expectation.
\end{abstract}

\maketitle
\clearpage
{\fontsize{9}{9.72}\selectfont\tableofcontents}
\clearpage

\section{Introduction}

Consider a system of~$N$ particles in three dimensions interacting through the repulsive Coulomb force in the mean-field scaling. We follow one particle and the Vlasov characteristic with the same initial position and velocity. We are interested in the difference between their velocity increments over an interval of length~$h$. More precisely, we ask on what scale this difference has a nontrivial limiting law and how this law depends on~$h$.

Suppose first that we start at time zero. If the force discrepancy remained constant, the velocity error would have equal increments over the two halves of the interval. For independent initial phases, we proved in~\cite[Theorem~1.2]{R} that the initial force discrepancy predicts the velocity error to leading order for~$h=o(N^{-1/3})$. But when~$hN^{1/3}$ tends to a positive constant, the two increments, divided by~$hN^{-1/3}$, are almost surely unequal in the limit. We left open the law of the fluctuations on intervals long compared with the time~$N^{-1/3}$ to travel one mean spacing at speed one~\cite[discussion following (1.32)]{R}.

In this paper, we determine the law of the fluctuations on the time interval of He and Lin~\cite{HL}. On shrinking intervals, we obtain a transition from a random linear function with Holtsmark slope through a family of Poisson integrals to Brownian motion, conditionally on the limiting phase at the start of the window. The Brownian limit holds whenever~$h\to0$ and~$hN^{1/3}\to\infty$, on the scale~$\sqrt{h\log(Nh^3)/N}$. On a fixed interval, the scale is~$\sqrt{(\log N)/N}$, and the limiting velocity fluctuation is Gaussian with correlated increments conditionally on the initial phase.

For any fixed number of particles, the rescaled errors in the velocity increments on a fixed time interval converge jointly in law to independent copies of the limiting increment. It is therefore natural to ask how accurately we could estimate the error for the system as a whole by replacing all~$N$ rescaled errors by~$N$ such independent copies.

We would obtain the correct leading term for the mean absolute error, but we would underestimate the mean square error by a factor of two. In a typical realization, a vanishing fraction of the particles contributes as much to the sum of the squared errors as all the others combined. We show that the empirical law of the rescaled paths converges in probability in the Wasserstein distance~$W_p$ precisely for~$1\le p<2$.

A related question is how many particles one must observe to estimate the mean square error. On a fixed interval of positive length, observing the first~$\lfloor\sqrt N\rfloor$ particles gives the same limiting law as observing all~$N$. Yet the mean square over this sample is asymptotic in probability to three quarters of the mean square over all~$N$ particles.

On shrinking intervals, a further distinction arises between averaging over the particles in one realization and averaging over the initial data. On~$[0,N^{-1/2}]$, for instance, the mean square over all~$N$ particles is asymptotic in probability to half its expectation. The probability that the mean square exceeds its expectation is asymptotic to~$2/\log N$. Up to a set of smaller probability, this occurs precisely when there is a unique pair of particles for which the magnitude of the mutual impulse exceeds an explicit threshold. Averaging over the initial data, we find that each of these two particles contributes one quarter of the expectation to leading order.

\subsection{The particle system and the observation windows}\label{s:problem}

We sample the initial phases independently with common probability density~$f_0\in C_c^\infty(\R^6)$. With~$K(x)=x/|x|^3$ for~$x\ne0$, the equations of motion are
\begin{equation}
 \dot X_i=V_i\,,\qquad \dot V_i=\frac1N\sum_{j\ne i}K(X_i-X_j)\,,\qquad 1\le i\le N\,.
\end{equation}
Let~$f_t$ solve the Vlasov--Poisson equation
\begin{equation}
 \partial_t f_t+v\cdot\nabla_x f_t+E_t\cdot\nabla_v f_t=0\,,\qquad
 E_t=K*\rho_t\,,\qquad \rho_t(x)=\int_{\R^3}f_t(x,w)\,\dd w\,,
\end{equation}
with initial datum~$f_0$. For each~$i$, we solve
\begin{equation}
 \dot Y_i=U_i\,,\qquad \dot U_i=E_t(Y_i)\,,\qquad
 (Y_i(0),U_i(0))=(X_i(0),V_i(0))\,,
\end{equation}
and set~$\Delta x_i=X_i-Y_i$ and~$\Delta v_i=V_i-U_i$. We denote by~$(Y,U)$ a characteristic whose initial phase has density~$f_0$.

Throughout, we fix~$0<T\le T_0(f_0)$, with~$T_0$ as in~\cite[formula~(C)]{HL}. He and Lin~\cite[Theorem~A(i)]{HL} prove that the particle system has a global collision-free solution almost surely and that, for every fixed~$0<\varepsilon<1/12$,
\begin{equation}
 \frac1N\sum_{i=1}^N\sup_{0\le t\le T}
       \big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)^2\le N^{-1+\varepsilon}
\end{equation}
with probability at least~$1-CN^{-c}$ for some~$c>0$. We recall the estimates we use in Lemma~\ref{le:input}. We also use the regularity and uniform compact support of~$f_t$ on~$[0,T]$ from~\cite[Proposition~4.4 and Lemma~4.5]{HL} and the bounds
\begin{equation}
 T\le1\,,\qquad T^2\sup_{0\le t\le T}\|\nabla E_t\|_\infty\le 1/64
\end{equation}
from~\cite[formula~(C) and proof of Proposition~4.6]{HL}.

We briefly indicate where we use the estimates of He and Lin~\cite{HL} on the particle trajectories. For Theorems~\ref{windows} and~\ref{paths}, we need only~\cite[Theorem~A(i)]{HL}. For Theorem~\ref{main}, we also use estimates from~\cite[Sections~1--4]{HL} on the interactions of several particles and the derivatives of the flow. In particular, in Lemma~\ref{lem:star-measure}, we adapt the proof of~\cite[Proposition~3.8]{HL} to a different restriction on the measurement times and obtain an absolute Jacobian of~$1+o(1)$. We use these additional estimates for Corollary~\ref{cor:wp} and for the fixed windows in Corollary~\ref{cor:sample}. For the shrinking initial windows in the latter corollary, as well as for Theorems~\ref{short},~\ref{sparse}, and~\ref{th:single}, we use none of the estimates of He and Lin on the particle trajectories.

Let~$[s,s+h]\subset[0,T]$ be a deterministic observation window, with~$s=s_N\to s_0$ and~$h=h_N>0$. For~$0\le u\le1$, put
\begin{align}
 B_i(u)&=\Delta v_i(s+hu)-\Delta v_i(s)\,,\notag\\
 C_i(u)&=\Delta x_i(s+hu)-\Delta x_i(s)-hu\Delta v_i(s)
       =h\int_0^u B_i(r)\,\dd r\,.
\end{align}
Thus, in~$C_i$, we subtract the displacement due to the velocity error already present at time~$s$. We equip spaces of continuous paths with the uniform norm.

We shall distinguish three scales,
\begin{equation}
 \ell=N^{-1/3}\,,\qquad b_0=N^{-1/2}\,,\qquad a_N=\sqrt{\frac{\log N}N}\,.
\end{equation}
Here, $\ell$ is the mean spacing and~$a_N$ the scale of the fluctuations on~$[0,T]$. For straight-line motion, the cylinder of radius~$r$ about a unit segment of the relative trajectory has volume~$\pi r^2$. Thus, the expected number of passages within distance~$r$ of a given particle on a fixed interval is of order~$Nr^2$ at relative speeds of order one (Section~\ref{s:method}). At~$r=b_0$, we have~$Nr^2=1$, whereas~$a_N/b_0=\sqrt{\log N}\to\infty$.

\subsection{From the Holtsmark law to Brownian motion}

Suppose that~$h\to0$. A particle at distance~$\ell$ exerts a force of size~$1/(N\ell^2)=\ell$. If it moves by~$o(\ell)$ relative to the observed particle, its contribution to~$B_i(u)$ is, to leading order, its force at time~$s$ times~$hu$. If~$h/\ell\to\lambda\in(0,\infty)$, we must follow its motion during the observation. In units of~$\ell$, a relative position~$z$ and a relative velocity~$v-w$ give the free path~$z+\lambda u(v-w)$ in the limit.

To describe the contributions of all the particles, sample~$(x,v)$ with density~$f_{s_0}$. Conditionally on this phase, let~$\widetilde\Pi_x$ be a compensated Poisson random measure on~$\R^6$ with intensity~$\dd z\,f_{s_0}(x,w)\,\dd w$. For~$0\le\lambda<\infty$, put
\begin{equation}
 V_\lambda(u)=\int_{\R^6}\left(\int_0^u K(z+\lambda r(v-w))\,\dd r\right)
       \widetilde\Pi_x(\dd z\,\dd w)\,.
\end{equation}
We justify the definition by approximation in the expected uniform norm in Section~\ref{s:bounded}. At~$\lambda=0$, $V_0(u)=uV_0(1)$ and, conditionally on~$(x,v)$, $V_0(1)$ has the isotropic Holtsmark law of index~$3/2$, with scale proportional to~$\rho_{s_0}(x)^{2/3}$ by~\eqref{eq:holtsmark-slope}.

When~$h/\ell\to\infty$, the limiting process is a Brownian motion conditionally on~$(x,v)$. Its covariance per unit time is given by
\begin{equation}\label{eq:matrix}
 \mathsf A_t(x,v)=2\pi\int_{\R^3}
 \left(I-\frac{(v-w)^{\otimes2}}{|v-w|^2}\right)
 \frac{f_t(x,w)}{|v-w|}\,\dd w
\end{equation}
at~$t=s_0$. The projection onto~$(v-w)^\perp$ occurs because the component of the force parallel to the relative velocity integrates to zero over a complete straight-line passage. We denote by~$W$ a standard Brownian motion in~$\R^3$ independent of the sampled phase.

\begin{theorem}[Fluctuations on shrinking windows]\label{windows}
For $h\to0$, the empirical distribution of the phase $(X_i(s),V_i(s))$
and $(B_i/h_*,C_i/(hh_*))$ converges weakly in probability on the product
of phase space and continuous path space to the law of
$(x,v,B,\int_0^\cdot B(r)\dd r)$, where $(x,v)$ has density $f_{s_0}$.
\begin{enumerate}
\item If $h/\ell\to\lambda\in[0,\infty)$, then $h_*=h\ell$ and $B=V_\lambda$.
\item If $h/\ell\to\infty$, then
\begin{equation}
 h_*=\sqrt{h\log(Nh^3)/N},\qquad B=\mathsf A_{s_0}(x,v)^{1/2}W
\end{equation}
with $W$ independent of $(x,v)$.
\end{enumerate}
For any fixed number of distinct labels, the corresponding phases at time~$s$ and rescaled paths converge jointly in law to independent copies of the limiting phase and paths.
\end{theorem}

For~$s=0$, the weak limit in part~(i) was obtained in~\cite[Theorem~1.2]{R}. Here, we also allow a positive starting time, when we can no longer assume independence of the particle phases. Part~(ii) holds however slowly~$h/\ell$ tends to infinity.

One may also ask whether we obtain the same Brownian motion by first passing to the Poisson integral and then letting~$\lambda\to\infty$. For~$h>\ell$, the ratio of the two normalizations is
\begin{equation}
 \frac{h\ell}{\sqrt{h\log(Nh^3)/N}}
 =\sqrt{\frac{h/\ell}{3\log(h/\ell)}}\,.
\end{equation}
For each~$(x,v)$ in the support of~$f_{s_0}$, the conditional law of~$V_\lambda$ is continuous in~$W_1$ for~$0\le\lambda<\infty$ and, by Corollary~\ref{match},
\begin{equation}
 \Law\left(\sqrt{\frac{\lambda}{3\log\lambda}}\,V_\lambda\right)
 \xrightarrow[\lambda\to\infty]{W_1}
 \Law\left(\mathsf A_{s_0}(x,v)^{1/2}W\right)\,.
\end{equation}
For~$s=0$, the empirical measures in both parts of Theorem~\ref{windows} converge in probability in~$W_1$. We also determine the maximum over the interval of the mean error (Corollary~\ref{cor:first}).

\subsection{Fluctuations on a fixed time interval}

On a fixed interval, integrating the force discrepancy along independent Vlasov characteristics gives only one term in the limiting velocity equation. Indeed, displacing the point of observation from~$Y_i(t)$ to~$X_i(t)$ changes the Vlasov field to first order by~$\nabla E_t(Y_i(t))\Delta x_i(t)$. Since~$\Delta x_i(t)=\int_0^t\Delta v_i(u)\,\dd u$, this change can contribute to the velocity error at leading order. We show in Section~\ref{s:restart} that it does, whereas the displacements of the sources average out at this scale. Below, $W$ is independent of~$(Y(0),U(0))$.

\begin{theorem}[Fluctuations on the full interval]\label{paths}
The joint empirical distribution of the initial phase and the pair
$(\Delta x_i,\Delta v_i)/a_N$ converges in probability in $W_1$, using the
uniform norm on paths on $[0,T]$, to the joint law of the initial phase
and the solution of
\begin{equation}\label{sde}
 \dd P=Q\dd t,\qquad
 \dd Q=\nabla E_t(Y(t))P\dd t+\mathsf A_t(Y(t),U(t))^{1/2}\dd W_t,\qquad
 P(0)=Q(0)=0\,.
\end{equation}
In particular, for the quantity in~\cite[(1.42)]{R},
\begin{equation}\label{tracking}
 \frac1{a_N}\sup_{0\le t\le T}\frac1N\sum_i
 (|\Delta x_i(t)|+|\Delta v_i(t)|)
 \pconv \sup_{0\le t\le T}\E[|P(t)|+|Q(t)|]\in(0,\infty)\,.
\end{equation}
For any fixed number of labels, the initial phases and rescaled paths converge jointly in law to independent copies of the limiting phase and path.
\end{theorem}

Conditionally on the initial phase, the characteristic~$(Y,U)$ is deterministic and~$(P,Q)$ is a centered Gaussian process. To see the effect of the drift in~\eqref{sde}, consider two successive increments. For~$f_0(x,v)>0$, we have by~\eqref{memory}
\begin{align}
 &\E\!\left[(Q(2t)-Q(t))\otimes Q(t)\mid (Y(0),U(0))=(x,v)\right]\notag\\
 &\qquad=t^3\nabla E_0(x)\mathsf A_0(x,v)+o(t^3)\qquad(t\downarrow0)\,.
\end{align}
In particular, the increments are correlated for small~$t$. Indeed, $\operatorname{div}E_0(x)=4\pi\rho_0(x)>0$, and~$\mathsf A_0(x,v)$ is positive definite by integration over a ball of velocities in~\eqref{eq:matrix}.

If~$h\to h_0>0$, Theorem~\ref{paths} and continuity give the limiting pair for~$(B_i,C_i)/a_N$,
\begin{equation}
 \left(Q(s_0+h_0u)-Q(s_0),\
 h_0\int_0^u\big(Q(s_0+h_0r)-Q(s_0)\big)\,\dd r\right)_{0\le u\le1}\,.
\end{equation}
Thus, Theorems~\ref{windows} and~\ref{paths} cover arbitrary deterministic windows in~$[0,T]$ by passage to subsequences. We can now obtain the Brownian law of Theorem~\ref{windows}(ii) in two ways. In Corollary~\ref{match}, we let~$\lambda\to\infty$ in the rescaled Poisson integral or let~$h\downarrow0$ in~$(Q(s+h\,\cdot)-Q(s))/\sqrt h$.

\subsection{The missing half of the empirical second moment}

For fixed~$0\le s<t\le T$, let~$h=t-s$, $B_i=B_i(1)$, and~$L=\log N$. Since the map~$q\mapsto |q(t)-q(s)|$ is~$2$-Lipschitz for the uniform norm, Theorem~\ref{paths} gives
\begin{equation}
 \frac1N\sum_{i=1}^N\frac{|B_i|}{a_N}\pconv \E[|Q(t)-Q(s)|]\,.
\end{equation}
Thus, the limiting law gives the correct leading term for the mean absolute error. We now examine what happens when we square the errors before averaging. We set
\begin{equation}
 Z_{N,i}=\frac{|B_i|^2}{a_N^2}\,,\qquad
 \M=\E[|Q(t)-Q(s)|^2]\,.
\end{equation}
For each fixed~$R>0$, Theorem~\ref{paths} again gives
\begin{equation}
 \frac1N\sum_i (Z_{N,i}\wedge R)
 \pconv \E[|Q(t)-Q(s)|^2\wedge R]\,.
\end{equation}
The right-hand side increases to~$\M$ as~$R\to\infty$. We show that removing the truncation \emph{before} passing to the limit in~$N$ doubles the answer.

\begin{theorem}[The factor of two and the distribution of the excess]\label{main}
For every fixed positive window,
\begin{equation}\label{twice}
 \frac1L\sum_i|B_i|^2\pconv 2\M,
 \qquad
 \liminf_{N\to\infty}\frac{N}{L}\E|B_1|^2\ge 2\M\,.
\end{equation}
For $0<r<1$ and every bounded continuous function $\varphi$ on $[0,\infty)$, we have
\begin{align}
 \frac1N\sum_i Z_{N,i}\ind_{\{Z_{N,i}\ge N^r\}}&\pconv (1-r)\M\,,\label{eq:logtail}\\
 \frac1N\sum_i Z_{N,i}\,\varphi\left(\frac{\log(1\vee Z_{N,i})}{L}\right)
 &\pconv \M\left(\varphi(0)+\int_0^1\varphi(r)\,\dd r\right)\,.\label{eq:logexcess}
\end{align}
Consequently, the squared normalized increments are not uniformly
integrable. Neither the tagged laws nor the empirical laws of $B_i/a_N$
converge in $W_2$ to the weak limit, with convergence in probability
understood for the empirical laws. In fact, writing
$\mu=\Law(Q(t)-Q(s))$, we have
\begin{equation}\label{wasser}
 W_2^2\left(\frac1N\sum_i\delta_{B_i/a_N},\mu\right)\pconv \M,
 \qquad
 \liminf_N W_2^2\big(\Law(B_1/a_N),\mu\big)\ge \M\,.
\end{equation}
\end{theorem}

The first limit in~\eqref{twice} also holds for deterministic endpoints converging to~$s,t$ with~$s<t$ (see the proof of~\eqref{equiv}). The lower bound on the expectation follows by exchangeability and truncation. The matching upper bound for the tagged expectation on a fixed window remains open (Section~\ref{s:open}).

\subsubsection*{The particles contributing to the excess}
For~$0<r<q<1$, subtract~\eqref{eq:logtail} at~$q$ from the same formula at~$r$. In view of~\eqref{twice}, we have
\begin{align}
 \frac1N\sum_i Z_{N,i}\ind_{\{N^r\le Z_{N,i}<N^q\}}&\pconv(q-r)\M\,,\notag\\
 \frac1N\#\{i:Z_{N,i}\ge N^r\}
 &\le N^{-r}\frac1N\sum_i Z_{N,i}\pconv0\,.
\end{align}
Thus, intervals of equal length in~$(0,1)$ for the variable~$(\log Z_{N,i})/L$ contribute equally to the excess. Letting~$r\downarrow0$ and~$q\uparrow1$ after~$N\to\infty$ accounts for all of it. The atom at zero in~\eqref{eq:logexcess} has mass~$\M$, the second moment recovered by fixed truncations. The corresponding assertions for the covariance matrices are proved in Section~\ref{s:corcov}.

\subsubsection*{The maximal error and convergence on path space}
Taking~$s=0$ and~$t=T$ in~\eqref{twice} and using~\eqref{eq:global-max}, we find
\begin{equation}
 \frac1L\sum_i|\Delta v_i(T)|^2
 \le\frac1L\sum_i\sup_{0\le u\le T}(|\Delta x_i(u)|+|\Delta v_i(u)|)^2
 =O_{\Prob}(1)\,,
\end{equation}
where the left-hand side converges in probability to~$2\E[|Q(T)|^2]>0$. Thus, the quantity estimated in~\cite[Theorem~A(i)]{HL} has order~$(\log N)/N$ in probability. We do not obtain a polynomial bound on the exceptional probability at this scale.

Let us return to the joint measures of Theorem~\ref{paths} on~$\R^6\times C([0,T],\R^6)$,
\begin{equation}
 \mu_N=\frac1N\sum_i\delta_{\left(X_i(0),V_i(0),\Delta x_i/a_N,\Delta v_i/a_N\right)}\,,
 \qquad \mu=\Law(Y(0),U(0),P,Q)\,.
\end{equation}
Equip this space with the distance~$d$ induced by the norm
\begin{equation}
 \|(z,x,v)\|=|z|+\sup_{0\le u\le T}(|x(u)|+|v(u)|)\,.
\end{equation}
The maximal estimate gives convergence in~$W_p$ for~$1<p<2$ by interpolation with~$W_1$. At~$p=2$, evaluation of the velocity at time~$T$ precludes convergence by~\eqref{wasser}. For~$p>2$, the distribution of the excess determines the rate of divergence on a logarithmic scale.

\begin{corollary}[The sharp Wasserstein range on path space]\label{cor:wp}
For every~$1\le p<2$, we have~$W_p(\mu_N,\mu)\pconv0$. At~$p=2$, the distances are bounded in probability and, for every~$\eta>0$,
\begin{equation}
 \Prob\!\left(W_2^2(\mu_N,\mu)\ge \E[|Q(T)|^2]-\eta\right)\longrightarrow1\,.
\end{equation}
For every~$2<p<\infty$,
\begin{equation}\label{eq:wp-plus}
 W_p(\mu_N,\mu)=O_{\Prob}\!\left(\frac{N^{1/2-1/p}}{\sqrt{\log N}}\right)
 \qquad\text{and}\qquad
 \frac{\log(1+W_p(\mu_N,\mu))}{\log N}\pconv\frac12-\frac1p\,.
\end{equation}
\end{corollary}

We do not know whether the factor~$(\log N)^{-1/2}$ in the upper bound~\eqref{eq:wp-plus} is optimal.

\subsection{The empirical second moment and its expectation}\label{s:initial-means}

We now start the observation at zero and let~$h\to0$. Thus, $B_i=B_i(1)=\Delta v_i(h)$. By exchangeability,
\begin{equation}
 \E\!\left[\frac1N\sum_i|B_i|^2\right]=\E[|B_1|^2]\,.
\end{equation}
When the empirical mean square has a deterministic equivalent in probability, it is natural to ask whether its expectation has the same equivalent. For~$h=N^{-\sigma+o(1)}$ with~$1/3<\sigma<2/3$, even the leading coefficients differ.

We set
\begin{equation}\label{eq:trace}
 \mathcal A_t\coloneqq \E[\tr\mathsf A_t(Y(t),U(t))]
 =4\pi\int_{\R^9}\frac{f_t(x,v)f_t(x,w)}{|v-w|}\,\dd x\,\dd v\,\dd w\,.
\end{equation}
The projection in~\eqref{eq:matrix} has trace two, and~$0<\mathcal A_t<\infty$ since~$f_t$ is a bounded, compactly supported probability density. In Theorem~\ref{windows}(ii), $\E[|B(1)|^2]=\mathcal A_{s_0}$.

\begin{theorem}[Empirical second moment and tagged lower bound for initial windows]\label{short}
Suppose $\log(1/h)/\log N\to\sigma$. Then
\begin{align}
 \frac1{hL}\sum_i |B_i|^2 &\pconv (2-3\sigma)\mathcal A_0
              &&\text{if }1/4<\sigma<2/3,\label{emp}\\
 \liminf_N \frac N{hL}\E|B_1|^2 &\ge 2(1-\sigma)\mathcal A_0
              &&\text{if }1/3\le\sigma<1\,.\label{annealed}
\end{align}
In particular, if $h=N^{-1/3+o(1)}$ and $hN^{1/3}\to\infty$,
then, for $h_*^2=h\log(Nh^3)/N$,
\begin{equation}\label{special}
 \frac1N\sum_i \frac{|B_i|^2}{h_*^2}
   \ \sim_{\Prob}\ \mathcal A_0\frac{\log N}{\log(Nh^3)},
 \qquad
 \liminf_N\frac{\log(Nh^3)}{\log N}\E\frac{|B_1|^2}{h_*^2}
       \ge \frac43\mathcal A_0\,.
\end{equation}
At $\sigma=2/3$, if $N^{2/3}h\to\infty$, then
\begin{equation}\label{endpointemp}
 \frac1N\sum_i|B_i|^2 \sim_{\Prob}
 \mathcal A_0\frac hN\log(N^2h^3)\,.
\end{equation}
Here, $\sim_{\Prob}$ means that the ratio tends to one in probability.
\end{theorem}

In~\eqref{special}, $\log(Nh^3)=o(\log N)$, so the empirical second moment diverges in the very units in which we have convergence to Brownian motion. For~$1/3<\sigma<1$, we can match the lower bound~\eqref{annealed}.

\begin{theorem}[Tagged second moment below the mean spacing]\label{sparse}
If $\log(1/h)/\log N\to\sigma$ with $1/3<\sigma<1$, then
\begin{equation}\label{tagresult}
 \E|B_1|^2\sim 2\mathcal A_0\,\frac hN\log(Nh)\,.
\end{equation}
\end{theorem}

\subsubsection*{Three ways to compute the mean square}
Let~$h=N^{-\sigma+o(1)}$, $1/4<\sigma<2/3$, and~$c_N=\sqrt{hL/N}$. The table gives all limits in units of~$\mathcal A_0$. For the first column, we let~$R\to\infty$ \emph{after} taking the limit in probability of
\begin{equation}
 \frac1N\sum_i\left(\frac{|B_i|^2}{c_N^2}\wedge R^2\right)\,.
\end{equation}
For the second column, we take the limit in probability without truncating. For the third, we take the expectation of the untruncated average before passing to the limit.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccc@{}}
\toprule
 & Fixed truncations & Empirical mean & Expectation\\
\midrule
$1/4<\sigma<1/3$ & $1-3\sigma$ & $2-3\sigma$ & $\liminf\ge 2-3\sigma$\\
$\sigma=1/3$     & $0$ & $1$ & $\liminf\ge 4/3$\\
$1/3<\sigma<2/3$ & $0$ & $2-3\sigma$ & $2(1-\sigma)$\\
\bottomrule
\end{tabular}
\end{center}
For~$\sigma\le1/3$, the first column follows from~\eqref{eq:window-fixed-cap} by letting~$R\to\infty$. For~$\sigma>1/3$, we apply Theorem~\ref{windows}(i) and use~$h_*^2/c_N^2=(h/\ell)/L\to0$. The first lower bound in the last column follows by truncating the empirical mean in the middle column. The other entries follow from~\eqref{emp}, \eqref{annealed}, and~\eqref{tagresult}.

In the last row, the expectation exceeds the empirical limit by~$\sigma$ in these units. For instance, take~$h=N^{-1/2}$. The law of~$B_i/c_N$ converges weakly to the point mass at zero. Yet
\begin{equation}\label{eq:half-example}
 \frac1N\sum_i\frac{|B_i|^2}{c_N^2}\pconv\frac12\mathcal A_0\,,\qquad
 \E\!\left[\frac{|B_1|^2}{c_N^2}\right]\longrightarrow\mathcal A_0\,,
\end{equation}
so the ratio of the empirical mean square to its expectation tends in probability to~$1/2$. On the smaller scale~$h\ell$, the limit has the Holtsmark law conditionally on the initial position.

To see how much of the expectation comes from exceptional initial data, put
\begin{equation}
 S_N=\frac1N\sum_i|B_i|^2\,,\qquad E_N=\{S_N>\E[S_N]\}\,.
\end{equation}
Since~$S_N/\E[S_N]\pconv1/2$, we have~$\Prob(E_N)\to0$. On~$E_N^c$, the ratio is at most one. Hence, by bounded convergence in probability,
\begin{equation}
 \frac{\E[S_N\ind_{E_N}]}{\E[S_N]}\label{eq:exception-expectation}
 =1-\E\!\left[\frac{S_N}{\E[S_N]}\ind_{E_N^c}\right]\longrightarrow\frac12\,.
\end{equation}
On a fixed window, the exceptional particles occur within a typical realization. Here, even after averaging over all the particles, exceptional realizations contribute at leading order.

More generally, take~$s=0$, $h=N^{-\sigma+o(1)}$, and~$1/3<\sigma<2/3$. Put~$L=\log N$ and~$c_N^2=hL/N$. For every bounded continuous function~$\varphi$ on~$[0,\infty)$,
\begin{equation}\label{eq:realization}
 \lim_{N\to\infty}\E\!\left[
 \frac{S_N}{c_N^2}\varphi\left(\frac{\log(1\vee(S_N/c_N^2))}{L}\right)\right]
 =\mathcal A_0\left((2-3\sigma)\varphi(0)+\int_0^\sigma\varphi(r)\,\dd r\right)\,.
\end{equation}
In~\eqref{eq:logexcess}, we grouped the particles in a single realization according to the size of their squared errors. In~\eqref{eq:realization}, we group the realizations according to the size of the empirical mean square. The mass of the atom at zero is precisely the limit in probability in~\eqref{emp}. The remaining mass~$\sigma\mathcal A_0$ is distributed uniformly on the logarithmic scale. In Section~\ref{sub:single}, we prove~\eqref{eq:realization} and its analogue when we observe only a subset of the particles.

\subsubsection*{The contribution of a single pair}
For~$h=N^{-1/2}$, we can identify the particles responsible for~\eqref{eq:exception-expectation}. Denote by~$F_N$ the event that there is exactly one unordered pair~$ij$ such that
\begin{equation}\label{eq:impulse-cutoff}
 \left|\frac1N\int_0^h K(X_i(t)-X_j(t))\,\dd t\right|
 >\frac12\sqrt{\mathcal A_0 h\log N}\,.
\end{equation}
The left-hand side is the magnitude of the impulse on particle~$i$ due to particle~$j$ alone.

\begin{theorem}[The contribution of a single pair]\label{th:single}
Let~$s=0$, $h=N^{-1/2}$, and~$E_N=\{S_N>\E[S_N]\}$. Then
\begin{align}
 \Prob(E_N)&\sim\frac2{\log N}\,,\qquad
 \Prob(E_N\triangle F_N)=o\big(1/\log N\big)\,,\label{eq:impulse-prob}\\
 \frac{\E[S_N\ind_{E_N\triangle F_N}]}{\E[S_N]}&\longrightarrow0\,.
\end{align}
On~$F_N$, write~$i<j$ for the two labels in~\eqref{eq:impulse-cutoff}. Then
\begin{equation}\label{eq:two-shares}
 \frac{\E[|B_i|^2\ind_{F_N}]}{N\E[S_N]}\longrightarrow\frac14\,,\qquad
 \frac{\E[|B_j|^2\ind_{F_N}]}{N\E[S_N]}\longrightarrow\frac14\,,
 \qquad
 \frac{\E[\ind_{F_N}\sum_{\ell\ne i,j}|B_\ell|^2]}{N\E[S_N]}\longrightarrow0\,,
\end{equation}
where the integrands are set equal to zero off~$F_N$.
\end{theorem}

Consequently, each of the two particles accounts for one quarter of the expectation to leading order. It is important here to estimate both the probability of~$E_N\triangle F_N$ and the contribution of this event to the expectation. For instance, the event that exactly one pair comes within distance~$N^{-3/4}/\log N$ during the window also accounts for half the expectation, even though its probability is of order~$(\log N)^{-2}$ (Proposition~\ref{prob}). We prove Theorem~\ref{th:single} in Section~\ref{sub:threshold}.

\subsubsection*{Growing truncations}
We can pass continuously from the first column to the second by letting the truncation grow with~$N$. By Corollary~\ref{cor:initial-caps}, for~$0<\delta\le1/2$,
\begin{equation}
 \frac1N\sum_i\left(\frac{|B_i|^2}{c_N^2}\wedge N^{2\delta}\right)
 \pconv (1-3\sigma+2\delta)_+\,\mathcal A_0\,.
\end{equation}
For arbitrary deterministic starts~$s\to s_0$, Theorem~\ref{th:second} gives the same formula with~$\mathcal A_{s_0}$ in place of~$\mathcal A_0$ for~$0<\sigma\le1/3$ and~$0<\delta<\sigma/4$.

\subsubsection*{The endpoints}
For the empirical second moment, the restriction~$\sigma>1/4$ comes from the comparison with independent characteristics. At~$\sigma=1/4$, \eqref{emp} still holds if~$Nh^4(\log N)^6\to0$, by~\eqref{eq:initial-full}. We do not know whether it holds for every sequence with~$\sigma=1/4$ or for~$0<\sigma<1/4$. At the other end, if~$N^{2/3}h\to a\in[0,\infty)$, the closest pairs give a nondegenerate random limit for~$\sum_i|B_i|^2/(h^2N^{2/3})$. For~$a=0$, this limit has a positive stable law of index~$3/4$ (Proposition~\ref{poisson}).

For the expectation, the matching upper bound at~$\sigma=1/3$ remains open. At~$\sigma=1$, \eqref{tagresult} still holds if~$Nh\to\infty$. When~$Nh\to c\in[0,\infty)$ and~$1\le\sigma<\infty$, the leading term is determined by the repulsive two-particle dynamics (Proposition~\ref{tiny}).

\subsubsection*{The effect of the sample size}
Suppose we estimate the mean square error on~$[s,s+h]$ by observing only~$k$ of the~$N$ particles. By exchangeability, we may take any~$k$ distinct labels chosen in advance. We set
\begin{equation}
 S_{N,k}=\frac1k\sum_{i=1}^k |B_i(1)|^2\,,\qquad S_N=S_{N,N}\,.
\end{equation}
For every~$k$, we have~$\E[S_{N,k}]=\E[S_N]$. We wish to determine how fast~$k$ must grow with~$N$ for~$S_{N,k}/S_N$ to tend to one in probability.

\begin{corollary}[The mean square error from a sample of particles]\label{cor:sample}
Let~$k=k_N\le N$ tend to infinity and suppose that~$\log k/\log N\to\alpha\in[0,1]$. Then
\begin{equation}
 \label{eq:sample-limits}\frac{S_{N,k}}{S_N}\pconv
 \begin{cases}
 \displaystyle\frac{1+\alpha}{2}
   &\text{on every fixed window of positive length}\,,\\[6pt]
 \displaystyle\frac{(1+\alpha-3\sigma)_+}{2-3\sigma}
   &\text{if }s=0\,,\quad h=N^{-\sigma+o(1)}\,,\quad 1/4<\sigma<2/3\,.
 \end{cases}
\end{equation}
Here, $x_+=\max\{x,0\}$ and we set the ratio equal to zero if~$S_N=0$.
\end{corollary}

In either case, a sample of size~$\lfloor N/\log N\rfloor$ suffices, even though the fraction observed tends to zero. More generally, for~$k\to\infty$,
\begin{equation}
 \frac{S_{N,k}}{S_N}\pconv1\qquad\Longleftrightarrow\qquad\frac{\log k}{\log N}\longrightarrow1\,.
\end{equation}
Indeed, if the quotient on the right fails to tend to one, then it tends to some~$\alpha<1$ along a subsequence. Along this subsequence, both limits in the corollary are strictly less than one.

For~$k=\lfloor\sqrt N\rfloor$, the ratio tends to~$3/4$ on a fixed window and to zero on~$[0,N^{-1/2}]$. More generally, on the latter window the limit is~$(2\alpha-1)_+$. The following table gives the limits in probability for several choices of~$k$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcccc@{}}
\toprule
Window & $k=\lfloor\log N\rfloor$ & $\lfloor N^{1/2}\rfloor$ & $\lfloor N^{3/4}\rfloor$ & $\lfloor N/\log N\rfloor$\\
\midrule
Fixed~$[s,t]$, $s<t$ & $1/2$ & $3/4$ & $7/8$ & $1$\\
$[0,N^{-1/2}]$ & $0$ & $0$ & $1/2$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

On any fixed window~$[s,t]$ of positive length, all four samples yield the same weak limit in probability. Indeed, for a bounded continuous function~$\varphi:\R^3\to\R$, set~$\xi_i=\varphi(B_i(1)/a_N)$. By exchangeability and the one- and two-particle limits in Theorem~\ref{paths}, for every~$k\to\infty$,
\begin{align}
 \E\!\left[\frac1k\sum_{i=1}^k\xi_i\right]&=\E[\xi_1]\longrightarrow \E[\varphi(Q(t)-Q(s))]\,,\notag\\
 \operatorname{Var}\!\left(\frac1k\sum_{i=1}^k\xi_i\right)
 &=\frac1k\operatorname{Var}(\xi_1)+\frac{k-1}{k}\operatorname{Cov}(\xi_1,\xi_2)
 \longrightarrow0\,.
\end{align}
For windows starting at zero, we can also determine how often the sample mean square exceeds its expectation. Suppose that~$h=N^{-\sigma+o(1)}$ with~$1/3<\sigma<1$, $1\le k\le N$, and~$\log k/\log N\to\alpha$. If~$kNh^3\log N\to\infty$, then, by Proposition~\ref{prop:threshold},
\begin{equation}\label{eq:sample-exceed-intro}
 \Prob(S_{N,k}>\E[S_{N,k}])\sim\frac1{(1+\sigma-\alpha)\log N}\,.
\end{equation}
The condition~$kNh^3\log N\to\infty$ is also necessary for~\eqref{eq:sample-exceed-intro}. For instance, take~$h=N^{-1/2}$. For both~$k=\lfloor\sqrt N\rfloor$ and~$k=\lfloor\sqrt N/\log N\rfloor$, we have~$\alpha=1/2$ and~$S_{N,k}/S_N\to0$ in probability. However, the probability in~\eqref{eq:sample-exceed-intro} is asymptotic to~$1/\log N$ in the first case and to a strictly smaller positive multiple of~$1/\log N$ in the second. In Proposition~\ref{prop:all-samples}, we give an equivalent for every sample size, including~$k=1$. At the end of Section~\ref{sub:threshold}, we also determine the limiting laws of the normalized excess conditionally on the sample mean square exceeding its expectation (see~\eqref{eq:sample-excess-law}).

We prove Corollary~\ref{cor:sample} at the end of Section~\ref{s:corcov} by relating the number of particles observed to the truncation of the squared errors.

\subsection{Relation to earlier work}

Holtsmark~\cite{Hol} obtained the law bearing his name in his study of the broadening of spectral lines. For a random distribution of moving stars, Chandrasekhar and von Neumann~\cite[p.~489]{CvN} studied the joint distribution of the gravitational force at a fixed point and its time derivative. For stars of equal mass, the unit of time in their estimate of the lifetime of a force fluctuation is proportional to the mean spacing divided by the root mean square speed. For the construction of generalized Holtsmark fields due to Poisson scatterers, see Nota, Simonella, and Vel\'azquez~\cite[Theorem~2.6]{NSV}. In Theorem~\ref{windows}, we integrate the force along the trajectory of a particle which itself acts on the other particles.

\subsubsection*{Fluctuations about Vlasov dynamics}
For regular interaction potentials, Braun and Hepp~\cite[Theorem~3.5, (3.10)--(3.12)]{BH} compared two characteristics starting from the same prescribed phase. One evolves in the field generated by the Vlasov solution with the given initial measure. For the other, one replaces this measure at time zero by an empirical sample. They proved a Gaussian limit for the finite-dimensional distributions of the difference multiplied by~$\sqrt N$. In Theorem~\ref{paths}, we start the trajectories at the sampled phases themselves. For the Coulomb interaction in three dimensions, the normalization is~$\sqrt{N/\log N}$.

The empirical measure of the differences in Theorem~\ref{paths} should be distinguished from the fluctuation of the empirical measure,
\begin{equation}
 \sqrt N\left(\frac1N\sum_i\delta_{(X_i(t),V_i(t))}-f_t\right)\,.
\end{equation}
For the three-dimensional repulsive Coulomb system with velocity diffusion, Wu and Zhang~\cite[Corollary~2.2]{WZ} prove a functional central limit theorem for this signed measure, with~$f_t$ then solving the Vlasov--Poisson--Fokker--Planck equation.

For deterministic dynamics on the torus, Duerinckx and Jabin~\cite[Theorem~1.1]{DJ} derive the linearized Vlasov equation for the evolution of the first marginal of a signed perturbation of Gibbs equilibrium. Their result includes the three-dimensional Coulomb interaction at sufficiently high temperature. Here, we study the deviations of individual trajectories from the corresponding Vlasov characteristics for independent initial data.

\subsubsection*{The Landau diffusion matrix}
The kernel in~\eqref{eq:matrix} is proportional to the diffusion kernel of the Coulomb Landau operator. For the approximation of long-range interactions by random force fields and the origin of the Coulomb logarithm, see Nota, Vel\'azquez, and Winter~\cite{NVW}. In a low-density limit for truncated power-law potentials, Le Bihan~\cite{LB} derives the linearized Landau equation for the covariance of equilibrium fluctuations in the Coulomb case. In dimension at least four, Bodineau and Le Bris~\cite[Theorem~1]{BL} obtain a diffusion associated with the linear Landau equation for the velocity of a tagged particle interacting with a free gas at equilibrium. In~\eqref{sde}, it is the rescaled deviation from a Vlasov characteristic that has a diffusion limit. We keep~$T$ fixed and make no assertion on kinetic time scales.

\subsection{The relevant scales and the method of proof}\label{s:method}

To explain why three different logarithms occur in the preceding results, we first give a heuristic calculation for particles moving on straight lines.

Consider a relative velocity~$a=v-w\ne0$ and an impact parameter~$p=re$ with~$r>0$ and~$e\in S^1\subset a^\perp$. By oddness, the impulse parallel to~$a$ vanishes. Putting~$y=u|a|/r$, we find
\begin{equation}
 \frac1N\int_\R K(p+ua)\,\dd u
 =\frac{e}{Nr|a|}\int_\R\frac{\dd y}{(1+y^2)^{3/2}}
 =\frac{2e}{Nr|a|}\,.
\end{equation}
For~$|a|$ of order one and~$r\ll h$, we use this impulse for a passage away from the endpoints of the window. The volume swept out by an area element~$r\,\dd r\,\dd e$ in~$a^\perp$ is~$h|a|r\,\dd r\,\dd e$. Freezing the density at~$(s,x)$ and multiplying the tensor square of the impulse by the expected number of sources gives, to leading order,
\begin{align}
 &\int_{\R^3}\int_{S^1\subset (v-w)^\perp}
 \frac{4e\otimes e}{N^2r^2|v-w|^2}\,
 N f_s(x,w)h|v-w|r\,\dd e\,\dd w\,\dd r\notag\\
 &\qquad=\frac{4\pi h}N\int_{\R^3}\frac{\Pi_{v-w}}{|v-w|}f_s(x,w)\,\dd w\,\frac{\dd r}r
 =\frac{2h}N\mathsf A_s(x,v)\,\frac{\dd r}r\,,
\end{align}
where~$\Pi_a=I-a^{\otimes2}/|a|^2$ and~$\int_{S^1\subset a^\perp}e\otimes e\,\dd e=\pi\Pi_a$. Thus, each dyadic interval of distances contributes the same amount in this calculation.

\subsubsection*{The lower limits of integration}
The expected number of passages at distances between~$r$ and~$2r$ is of order~$Nhr^2$ for one label and~$N^2hr^2$ for all labels. Equating each number to one gives two different lower radii. For the expectation of the mean square, we must also count passages unlikely to occur anywhere in the sample. At distance~$N^{-1}$, the impulse itself is of order one, and we can no longer neglect the change in the relative velocity.

Integrating~$2\,\dd r/r$ up to~$h$, when the corresponding lower radius is~$o(h)$, gives
\begin{align}
 \text{law of one label}\qquad
 &2\int_{(Nh)^{-1/2}}^h\frac{\dd r}r=\log(Nh^3)\,,\notag\\
 \text{empirical mean square}\qquad
 &2\int_{(N^2h)^{-1/2}}^h\frac{\dd r}r=\log(N^2h^3)\,,\notag\\
 \text{tagged expectation}\qquad
 &2\int_{N^{-1}}^h\frac{\dd r}r=2\log(Nh)\,.
\end{align}
We have~$(Nh)^{-1/2}=o(h)$ precisely when~$h/\ell\to\infty$. For fixed~$h$, the first two logarithms are equivalent to~$\log N$ and~$2\log N$, respectively. For~$h=N^{-\sigma+o(1)}$ with~$1/3<\sigma<2/3$, the last two, divided by~$\log N$, tend to~$2-3\sigma$ and~$2(1-\sigma)$. The calculation does not justify passing to the expectation on a fixed window.

\subsubsection*{From independent characteristics to the particles}
In Section~\ref{s:proxy}, we integrate the force discrepancy along independent Vlasov characteristics. Denoting the resulting impulse by~$M_i(t)$, we have
\begin{equation}
 \Delta v_i(t)=M_i(t)+\frac1N\sum_{j\ne i}\int_0^t
 \big(K(X_i-X_j)-K(Y_i-Y_j)\big)\,\dd u\,.
\end{equation}
Consider~$M_i(s+h)-M_i(s)$ when~$Nh^3\to\infty$. As in~\eqref{eq:trunc}, the contribution from distances below~$b=(Nh)^{-1/2}$ is bounded in expected absolute value by
\begin{equation}
 Ch\int_{|z|<b}\frac{\dd z}{|z|^2}
 =4\pi C h b=4\pi C\sqrt{h/N}=o\!\left(\sqrt{h\log(Nh^3)/N}\right)\,.
\end{equation}
For the remaining impulse, integration over \emph{time differences} between~$b$ and~$h$ gives the first logarithm in the covariance (Lemma~\ref{le:impulse-cov}). We then use independence given the initial phase of~$i$ to obtain the conditionally Gaussian limits of Proposition~\ref{pr:proxy}.

A displacement of order~$a_N$ exceeds~$b_0$, so we cannot linearize the second term at all distances. To prove Theorem~\ref{paths} in Section~\ref{s:restart}, we start characteristics from the actual particle phases on successively shorter intervals. Where we linearize, we integrate the matrix of force derivatives in time before applying it to the displacements (Lemma~\ref{op}). This allows us to use cancellation despite the dependence of each displacement on all the particles. The row sums give the drift in~\eqref{sde}. For the source displacements, we use the conditional centering of the comparison paths and the stability estimate in Section~\ref{s:close}.

We complete the proof of Theorem~\ref{windows} in Section~\ref{s:shrinkingpaths}. Suppose that~$h/\ell\to\lambda<\infty$. Conditionally on the initial phase of particle~$i$, the~$N-1$ random vectors
\begin{equation}
 \left(\frac{Y_i(s)-Y_j(s)}{\ell},U_j(s)\right)_{j\ne i}
\end{equation}
are independent with common density~$N^{-1} f_s(Y_i(s)-\ell z,w)$ in the variables~$(z,w)$. Thus, on bounded sets, the point process converges in law to a Poisson process of intensity~$f_{s_0}(Y_i(s_0),w)\,\dd z\,\dd w$. To pass to the compensated integral, we estimate the expected uniform norm of the contribution near the singularity. For the distant particles, we estimate the expected square of the uniform norm of their centered contribution (Lemma~\ref{le:window-poisson}).

\subsubsection*{Counting close encounters on a fixed window}
To recover the missing half of the second moment, we must count passages at distances between~$N^{-1}$ and~$b_0$ in the interacting system itself. A passage before~$s$ can contribute to the increment over~$[s,t]$. Indeed, if~$G(t,u)$ is the derivative of the characteristic velocity at~$t$ with respect to the velocity at~$u$, extended by zero for~$t<u$, an impulse at~$u$ acts on the increment through
\begin{equation}
 H(u)=G(t,u)-G(s,u)\,.
\end{equation}
For~$u<s$, the two terms need not cancel because the impulse displaces the particle before~$s$ (see~\eqref{fund}). Applying~$H(u)$ to the impulse in the preceding calculation replaces~$\mathsf A_u$ by~$H(u)\mathsf A_u H(u)^*$. Integrating the trace against the phase density and in time gives precisely~$\M$ by~\eqref{eq:response-moment}.

For the lower bound in Section~\ref{s:fixed}, we compare the count weighted by~$|p|^{-2}$ in~\eqref{Y} with a count at larger radii for which we have a law of large numbers. At a prescribed time before a passage, we fix both velocities and translate the relative position in the plane perpendicular to the relative velocity. Transporting the density back to time zero allows us to compare the weights of two annuli. The translation also changes earlier encounters. We truncate the cumulative count at the larger radii and subtract the cumulative count at the smaller radii. We control the effect of the translation on this difference and estimate how much the square of its positive part changes at each measurement. Summing these estimates requires no independence between measurement times (Section~\ref{sub:smaller}).

For the upper bound in Section~\ref{s:star}, we start with an increment of size at least~$a_N N^\theta$, $0<\theta<1/2$, and must account for the encounters that could have produced it. A change of variables for several pairs sharing a label allows us to measure each pair at its own time. Both bounds use estimates from the proof of~\cite[Proposition~4.1]{HL}, as detailed in Sections~\ref{s:input}, \ref{s:response}, and~\ref{s:star}.

In Section~\ref{s:core}, we show that the contribution below this threshold is at most~$\M$ as~$\theta\downarrow0$ after~$N\to\infty$. On a suitable set of labels, we compare the velocity errors in mean square with the solutions of~\eqref{eq:regular-flow}, driven by the independent impulses truncated at~$b_0$. The excluded labels contribute negligibly below the threshold. The maximal estimate used in Corollary~\ref{cor:wp} follows from the same comparison.

\subsubsection*{Short windows starting at zero}
In Section~\ref{s:shrinking} and Sections~\ref{sub:insert}--\ref{sub:twobody}, we use only one argument from Sections~\ref{s:fixed}--\ref{s:core}, namely the proof of Corollary~\ref{cor:sample} for shrinking initial windows. This proof, given at the end of Section~\ref{s:corcov}, uses no estimates for fixed windows. For~\eqref{emp}, Proposition~\ref{pr:initial-comparison} reduces the problem to Lemma~\ref{le:independent-caps} by comparing the impulses in empirical mean square over \emph{all} labels. We integrate the relative acceleration twice. At the time~$t$ of closest approach of the comparison paths, the factor~$t-u$ in the second integral is small precisely when the mutual force is largest.

This comparison holds in probability and fails in expectation. For every~$N\ge2$ and~$h>0$, the independent impulse has infinite second moment, whereas the true second moment is finite by conservation of energy (Proposition~\ref{fixed}). For~\eqref{annealed}, we prescribe a pair of initial phases leading to a close encounter. For the upper bound when~$1/3<\sigma<1$, we use repulsion to estimate the impulse of an isolated pair and control interference by a third particle separately. When~$Nh\to c\in[0,\infty)$ and~$1\le\sigma<\infty$, the mutual acceleration at separation~$(h^2/N)^{1/3}$ can change this separation by a comparable amount during the window. This gives the spatial scale of the two-particle limit in Section~\ref{sub:twobody}.

To prove Theorem~\ref{th:single}, we prescribe the distance of closest approach of one pair of free trajectories. We integrate over the initial data for which no other pair comes so close. The events corresponding to distinct pairs are disjoint, and summing their contributions gives the difference between the two limits in~\eqref{eq:half-example}. To compute the probability in~\eqref{eq:impulse-prob}, we compare~$\sqrt{S_N}/c_N$ with the square root of the sum of the squares of the normalized free impulses. We include only pairs initially within distance~$\Lambda h$ of one another. By~\eqref{eq:root-compare}, for every~$\eta>0$, the probability that the two square roots differ by more than~$\eta$ is at most~$(C/(\Lambda\eta^2)+o(1))/\log N$, where we first let~$N\to\infty$ and then~$\Lambda\to\infty$.

\subsection*{Statement on AI use}
The author used OpenAI's Astra-6.3 in ChatGPT and Codex to develop and check the mathematical arguments, search the literature, and draft and revise this paper. Claude Opus~5.6 and Gemini~4 Carbon were used for independent review of earlier drafts, including the proof of the asymptotic equivalent of the empirical second moment on fixed windows.

\section{The impulse along independent characteristics}\label{s:proxy}

We first integrate the force along the Vlasov characteristics with the same initial data as the particles. Subtracting the impulse due to the Vlasov field, we obtain
\begin{equation}
 M_i(t)=\frac1N\sum_{j\ne i}\int_0^t K(Y_i(r)-Y_j(r))\,\dd r
             -\int_0^t E_r(Y_i(r))\,\dd r\,.
\end{equation}
Given the initial phase of particle~$i$, the summands are independent. For any positive time, even a single summand has infinite second moment under the joint law of the two particles (see the proof of Proposition~\ref{fixed}). We shall estimate the expected absolute error made by omitting pairs at distance less than~$b$. For the remaining impulse, integration over time differences between~$b$ and the length of the observation window gives rise to the logarithm in Theorem~\ref{windows}(ii).

For~$I=[s,s+h]\subset[0,T]$, write~$\bar B_i(u)=M_i(s+hu)-M_i(s)$. In this section, when~$Nh^3>1$, we use the normalization
\begin{equation}\label{eq:proxy}
 L=\log(Nh^3)\,,\qquad h_*=\sqrt{\frac{hL}{N}}\,,\qquad
 \bar B_i^N(u)=\frac{\bar B_i(u)}{h_*}\,,\qquad 0\le u\le1\,.
\end{equation}

\begin{proposition}[Fluctuations of the independent impulse]\label{pr:proxy}
The following empirical measures converge in probability in~$W_1$, with the uniform norm on paths.
\begin{enumerate}
\item Suppose that~$s\to s_0$, $h\to0$ and~$Nh^3\to\infty$. Then
\begin{equation}
 \frac1N\sum_{i=1}^N
 \delta_{\left(Y_i(s),U_i(s),\bar B_i^N,\int_0^\cdot\bar B_i^N(r)\,\dd r\right)}
 \pconv \Law\left(x,v,B,\int_0^\cdot B(r)\,\dd r\right)\,,
\end{equation}
where~$(x,v)=(Y(s_0),U(s_0))$ and~$B=\mathsf A_{s_0}(x,v)^{1/2}W$.
\item On the whole interval~$[0,T]$, we have
\begin{align}
 \frac1N\sum_{i=1}^N\delta_{(Y_i(0),U_i(0),M_i/a_N)}
 &\pconv \Law(Y(0),U(0),M)\,,\notag\\
 M(t)&=\int_0^t\mathsf A_r(Y(r),U(r))^{1/2}\,\dd W_r\,.
\end{align}
\end{enumerate}
In both assertions, $W$ is independent of the initial phase. For any fixed number of distinct labels, the corresponding phases and paths converge jointly in law to independent copies of the indicated limit.
\end{proposition}

The conditional law of~$B$ in~(i) agrees with that in Theorem~\ref{windows}(ii). On the full interval, the process~$M$ in~(ii) gives only the stochastic integral in~\eqref{sde}. We shall obtain the drift in Section~\ref{s:restart}.

\subsection{Occupation times and the covariance of one impulse}\label{s:occupation}\label{s:covariance}

We prescribe the initial phase of particle~$i$ in~$\supp f_0$ and denote conditional probability and expectation by~$\Prob_i$ and~$\E_i$, respectively. For a second label~$j\ne i$, set
\begin{equation}
 p=Y_i-Y_j\,,\qquad w=U_i-U_j\,,\qquad
 \mathsf T_r(J)=\int_J\ind_{\{|p(t)|\le r\}}\,\dd t\,.
\end{equation}
We first estimate the time the two trajectories spend within distance~$r$ of one another. If they are this close at two different times, their relative speed at either time is bounded in terms of the time elapsed. This allows us to estimate the moments of~$\mathsf T_r(J)$ by integration against the density at a single time.

\begin{lemma}[Moments of the occupation time]\label{le:occ}
For every interval~$J\subset[0,T]$, $r>0$ and~$k=1,2,3$, we have
\begin{equation}\label{eq:occ}
 \E_i[\mathsf T_r(J)^k]\le C|J|r^{k+2}\,,
\end{equation}
where~$C$ depends only on the Vlasov solution and~$T$.
\end{lemma}

\begin{proof}
We set~$D=\sup_{0\le t\le T}\|\nabla E_t\|_\infty$, so that~$DT^2\le1/64$ by Section~\ref{s:problem}. Given~$t,t'\in[0,T]$, let~$d=|t'-t|$ and let~$J'$ be the interval with endpoints~$t,t'$. Since~$|p''|\le D|p|$, we have
\begin{align}
 \sup_{J'}|p|&\le |p(t)|+d|w(t)|+\frac{Dd^2}{2}\sup_{J'}|p|
 \le 2\big(|p(t)|+d|w(t)|\big)\,,\notag\\
 |p(t')-p(t)-(t'-t)w(t)|&\le Dd^2\big(|p(t)|+d|w(t)|\big)\,.
\end{align}
In particular, if~$|p(t)|,|p(t')|\le r$, then
\begin{equation}\label{eq:two-visits}
 d|w(t)|\le 2r+\frac1{64}\big(r+d|w(t)|\big)\,,\qquad
 d|w(t)|\le 3r\,.
\end{equation}
Thus, for each~$t\in J$ with~$|p(t)|\le r$, we have~$\mathsf T_r(J)\le 6r/|w(t)|$, with the right-hand side understood to be infinite when~$w(t)=0$. Since the phase of particle~$j$ has density~$f_t$ at time~$t$, it follows that
\begin{align}
 \E_i[\mathsf T_r(J)^k]
 &=\int_J\E_i\!\left[\ind_{\{|p(t)|\le r\}}\mathsf T_r(J)^{k-1}\right]\dd t\notag\\
 &\le (6r)^{k-1}\int_J\int_{|Y_i(t)-y|\le r}
 \int_{\R^3}\frac{f_t(y,v')}{|U_i(t)-v'|^{k-1}}\,\dd v'\dd y\dd t
 \le C|J|r^{k+2}\,.
\end{align}
In the last inequality, we used~$k-1<3$ and the uniform bounds on~$f_t$ and its support.
\end{proof}

For~$\gamma=2,3$ and~$0<r<1$, we set~$H_{\gamma,r}(J)=\int_J(|p(t)|\vee r)^{-\gamma}\,\dd t$. Let~$R\ge1$ be an upper bound for the diameters of the spatial supports. By decomposing into the ball of radius~$r$ and the annuli of radii~$2^m r$, we obtain from~\eqref{eq:occ}
\begin{align}
 \E_i[H_{\gamma,r}(J)^k]^{1/k}
 &\le C\sum_{m\ge0\,:\,2^m r\le R}(2^m r)^{-\gamma}
                \E_i[\mathsf T_{2^{m+1}r}(J)^k]^{1/k}\notag\\
 &\le C|J|^{1/k}\sum_{m\ge0\,:\,2^m r\le R}(2^m r)^{1+2/k-\gamma}\,.
\end{align}
For~$(\gamma,k)=(2,3),(3,2),(3,1)$, the exponents in the sum are~$-1/3,-1,0$, respectively. Thus,
\begin{equation}\label{eq:dyad}
 \E_i[H_{2,r}(J)^3]\le \frac{C|J|}{r}\,,\qquad
 \E_i[H_{3,r}(J)^2]\le \frac{C|J|}{r^2}\,,\qquad
 \E_i[H_{3,r}(J)]\le C|J|\log(e/r)\,.
\end{equation}

For~$b>0$, let~$K^{\ge b}(z)=K(z)\ind_{\{|z|\ge b\}}$, extended by zero at the origin. We denote the covariance of the forces exerted by particle~$j$ at two different times by
\begin{equation}
 \mathsf C_b(t,\tau)=\operatorname{Cov}_i\!\left(K^{\ge b}(p(t)),K^{\ge b}(p(t+\tau))\right)\,,
\end{equation}
where~$\operatorname{Cov}_i(F,G)=\E_i[(F-\E_i F)\otimes(G-\E_i G)]$. For fixed~$b>0$, this covariance is bounded at~$\tau=0$. To determine the coefficient of the logarithm in Proposition~\ref{pr:proxy}, we compute the limit of~$\tau\mathsf C_b(t,\tau)$ for~$b\ll\tau\ll1$.

\begin{lemma}[Covariance of the force at two times]\label{le:two-time}
For~$b>0$ and~$0\le t<t+\tau\le T$, we have
\begin{equation}\label{eq:bound}
 \E_i\!\left[|K^{\ge b}(p(t))|\,|K^{\ge b}(p(t+\tau))|\right]
 \le \frac{C}{b\vee\tau}\,,
\end{equation}
where~$C$ depends only on the Vlasov solution and~$T$. Moreover, as~$\tau\to0$ and~$b/\tau\to0$,
\begin{equation}\label{eq:asym}
 \sup_{0\le t\le T-\tau}\left|
 \tau\mathsf C_b(t,\tau)-\mathsf A_t(Y_i(t),U_i(t))\right|\longrightarrow0\,.
\end{equation}
\end{lemma}

\begin{proof}
At a single time, we have
\begin{align}
 \E_i[|K(p(t))|]&\le 1+\|\rho_t\|_\infty\int_{|z|\le1}|z|^{-2}\,\dd z\le C\,,\notag\\
 \E_i[|K^{\ge b}(p(t))|^2]&\le\|\rho_t\|_\infty\int_{|z|\ge b}|z|^{-4}\,\dd z
 \le C/b\,.
\end{align}
By the first bound and Tonelli's theorem, the untruncated force is almost surely integrable on~$[0,T]$. The second bound and the Cauchy--Schwarz inequality give~\eqref{eq:bound} for~$\tau\le b$. By the first bound, the product of the means contributes at most~$C\tau$ to~$\tau\mathsf C_b(t,\tau)$.

\emph{The change of variables at time~$t$.}
A particle at distance of order~$\tau$ from the tagged particle can move a comparable distance in time~$\tau$. Accordingly, we write
\begin{equation}
 Y_j(t)=Y_i(t)-\tau z\,,\qquad U_j(t)=v'\,,\qquad
 \Phi_\tau(z,v')=\frac{Y_i(t+\tau)-Y_j(t+\tau)}{\tau}\,.
\end{equation}
With~$D=\sup_t\|\nabla E_t\|_\infty$ as above, we claim that
\begin{align}
 |\Phi_\tau(z,v')-(z+U_i(t)-v')|
 &\le D\tau^2\big(|z|+|U_i(t)-v'|\big)\,,\notag\\
 \|\partial_{v'}\Phi_\tau(z,v')+I\|&\le D\tau^2\le 1/64\,.\label{eq:Q}
\end{align}
The first estimate follows from the proof of Lemma~\ref{le:occ}. For the second, the derivative~$J(r)=\partial_{v'}Y_j(t+r)$ satisfies
\begin{equation}
 J(r)=rI+\int_0^r(r-u)\nabla E_{t+u}(Y_j(t+u))J(u)\,\dd u\,.
\end{equation}
Consequently,
\begin{equation}
 \sup_{0\le r\le\tau}\|J(r)\|\le \tau+\frac{D\tau^2}{2}\sup_{0\le r\le\tau}\|J(r)\|
 \le 2\tau\,,\qquad
 \|J(\tau)-\tau I\|\le D\tau^3\,,
\end{equation}
as desired. Integrating the second bound of~\eqref{eq:Q} along a segment gives
\begin{equation}
 |\Phi_\tau(z,v')-\Phi_\tau(z,v'')|\ge (1-D\tau^2)|v'-v''|\,.
\end{equation}
In particular, the map in~$v'$ is injective and the absolute value of its Jacobian determinant is at least~$(1-D\tau^2)^3$. We record also that, for every nonnegative Borel function~$g$,
\begin{equation}\label{eq:positions-joint}
 \E_i[g(Y_j(t),Y_j(t+\tau))]
 \le \frac{C}{\tau^3}\int_{\R^3\times\R^3}g(y,y')\,\dd y\dd y'\,.
\end{equation}
Indeed, at fixed~$Y_j(t)=y$, the change of variables from~$v'$ to~$Y_j(t+\tau)$ has Jacobian determinant of absolute value at least~$\tau^3(1-D\tau^2)^3$, and~$f_t(y,v')$ is bounded.

\emph{The two singularities.}
By homogeneity of~$K$, we have
\begin{align}
 &\tau\E_i[K^{\ge b}(p(t))\otimes K^{\ge b}(p(t+\tau))]\notag\\
 &\quad=\int_{\R^6} K^{\ge b/\tau}(z)\otimes K^{\ge b/\tau}(\Phi_\tau(z,v'))
      f_t(Y_i(t)-\tau z,v')\,\dd z\dd v'\,.\label{eq:int}
\end{align}
The same identity holds for the product of the absolute values. Let us fix a bound~$V\ge1$ for the velocities in the support of the solution. By~\eqref{eq:Q}, for~$|v'|\le V$ and~$|z|\ge 8V$, we have~$|\Phi_\tau(z,v')|\ge |z|/2$. Thus, for~$R\ge8V$, the part of the last integral over~$|z|>R$ is bounded in absolute value by
\begin{equation}
 C\int_{|z|>R}|z|^{-4}\,\dd z\le C/R\,.
\end{equation}
For every~$z$, changing variables from~$v'$ to~$y=\Phi_\tau(z,v')$ gives
\begin{align}
 \int_{|v'|\le V}\frac{\ind_{\{|\Phi_\tau(z,v')|\le\delta\}}}{|\Phi_\tau(z,v')|^2}\,\dd v'
 &\le C\int_{|y|\le\delta}|y|^{-2}\,\dd y\le C\delta\,,\notag\\
 \int_{|v'|\le V}\frac{\dd v'}{|\Phi_\tau(z,v')|^2}
 &\le C+|B_V|\le C\,.
\end{align}
For the bound in the second line, we used the first line with~$\delta=1$ and bounded the integrand by one on the complement of~$\{|\Phi_\tau|\le1\}$. Integrating against~$|z|^{-2}$ over~$|z|\le8V$ proves the bound~$C/\tau$ in~\eqref{eq:bound}.

We now consider any sequence along which~$t\to s_0$, $\tau\to0$ and~$b/\tau\to0$. We write~$(x,v)=(Y_i(s_0),U_i(s_0))$. On~$|z|\le R$, the contributions from~$|z|\le\delta$ and~$|\Phi_\tau|\le\delta$ in~\eqref{eq:int} are at most~$C\delta$ and~$CR\delta$, respectively. On the remaining set, the integrand is bounded by~$\delta^{-4}\|f_0\|_\infty$ and the cutoffs at~$b/\tau$ are eventually inactive. By~\eqref{eq:Q}, $\Phi_\tau(z,v')\to z+v-v'$. The boundary~$|z+v-v'|=\delta$ is null by Fubini's theorem. Applying dominated convergence and then letting~$\delta\downarrow0$ and~$R\to\infty$, we obtain
\begin{equation}\label{eq:conv}
 \lim \tau\mathsf C_b(t,\tau)=
 \int_{\R^3} f_{s_0}(x,v')
 \left(\int_{\R^3}K(z)\otimes K(z+v-v')\,\dd z\right)\dd v'\,.
\end{equation}

\emph{Computation of the matrix.}
For~$a\ne0$, the two singularities of~$\mathsf C(a)=\int_{\R^3}K(z)\otimes K(z+a)\,\dd z$ are locally integrable and the integrand is~$O(|z|^{-4})$ at infinity. In spherical coordinates,
\begin{equation}
 \mathsf C(a)=\int_{\mathbb S^2}\omega\otimes
                   \left(\int_0^\infty K(a+r\omega)\,\dd r\right)\dd\omega\,.
\end{equation}
For~$\omega\ne-a/|a|$, we have the two identities
\begin{align}
 a\cdot K(a+r\omega)&=\frac{|a|^2+r\,a\cdot\omega}{|a+r\omega|^3}
                =\frac{\dd}{\dd r}\left(\frac r{|a+r\omega|}\right)\,,\notag\\
 \omega\cdot K(a+r\omega)&=-\frac{\dd}{\dd r}\left(\frac1{|a+r\omega|}\right)\,.
\end{align}
Integrating first in~$r$, we find
\begin{equation}
 \mathsf C(a)a=\int_{\mathbb S^2}\omega\,\dd\omega=0\,,\qquad
 \tr\mathsf C(a)=\int_{\mathbb S^2}\frac{\dd\omega}{|a|}=\frac{4\pi}{|a|}\,.
\end{equation}
Since~$\mathsf C(a)$ commutes with every orthogonal transformation fixing~$a$, its restriction to~$a^\perp$ is a scalar multiple of the identity. We conclude that
\begin{equation}\label{eq:coulomb-matrix}
 \mathsf C(a)=\frac{2\pi}{|a|}\left(I-\frac{a^{\otimes2}}{|a|^2}\right)\,.
\end{equation}
Substitution into~\eqref{eq:conv} gives~$\mathsf A_{s_0}(x,v)$ by~\eqref{eq:matrix}. This matrix is continuous in~$(s_0,x,v)$, as is seen by translating the velocity variable by~$v$. Since every sequence of times in~$[0,T]$ has a convergent subsequence, the convergence is uniform as asserted in~\eqref{eq:asym}.
\end{proof}

We now integrate the covariance in time. For an interval~$J\subset[0,T]$, set
\begin{equation}
 Z_{ij,b}(J)=\int_J K^{\ge b}(Y_i(t)-Y_j(t))\,\dd t\,,\qquad I_u=[s,s+hu]\,,\qquad 0\le u\le1\,.
\end{equation}
We keep~$b$ arbitrary since the proof of Theorem~\ref{th:second} uses a smaller truncation radius than the proof of Proposition~\ref{pr:proxy}.

\begin{lemma}[Covariance of one impulse]\label{le:impulse-cov}
Let~$I=[s,s+h]\subset[0,T]$ and~$\Lambda_b=2\log(h/b)$. As~$b/h\to0$, uniformly for~$u,u'\in[0,1]$,
\begin{equation}\label{eq:cov-integrated}
 \frac{\operatorname{Cov}_i(Z_{ij,b}(I_u),Z_{ij,b}(I_{u'}))}{h\Lambda_b}
 =\frac1h\int_{I_{u\wedge u'}}\mathsf A_t(Y_i(t),U_i(t))\,\dd t+o(1)\,.
\end{equation}
In particular, if also~$h\to0$ and~$s\to s_0$, then, with~$(x,v)=(Y_i(s_0),U_i(s_0))$,
\begin{equation}\label{eq:cov}
 \frac{\operatorname{Cov}_i(Z_{ij,b}(I_u),Z_{ij,b}(I_{u'}))}{h\Lambda_b}
 \longrightarrow (u\wedge u')\mathsf A_{s_0}(x,v)\,.
\end{equation}
For~$0<b\le h$ and every subinterval~$J\subset I$, we have
\begin{equation}\label{eq:abs2}
 \E_i\!\left[\left(\int_J |K^{\ge b}(p(t))|\,\dd t\right)^2\right]
 \le C|J|\big(1+\log(h/b)\big)\,,
\end{equation}
where~$C$ depends only on the Vlasov solution and~$T$.
\end{lemma}

\begin{proof}
By~\eqref{eq:bound}, the left-hand side of~\eqref{eq:abs2} is bounded by
\begin{equation}
 2C|J|\int_0^h\frac{\dd\tau}{b\vee\tau}=2C|J|\big(1+\log(h/b)\big)\,.
\end{equation}
To prove~\eqref{eq:cov-integrated}, we first integrate over the part of the time rectangle~$I_u\times I_{u'}$ where the first time precedes the second. Its contribution to the numerator is
\begin{equation}
 \int_0^h\int_{I_u\cap(I_{u'}-\tau)}\mathsf C_b(t,\tau)\,\dd t\dd\tau\,.
\end{equation}
For sufficiently small~$b/h$, we have~$b\Lambda_b<h/\Lambda_b$. By~\eqref{eq:bound} and the boundedness of the means, the contributions of the two end intervals in~$\tau$ are bounded in sum by
\begin{equation}
 Ch\left(\int_0^{b\Lambda_b}\frac{\dd\tau}{b\vee\tau}
          +\int_{h/\Lambda_b}^h\frac{\dd\tau}{\tau}\right)
 =Ch(1+2\log\Lambda_b)=o(h\Lambda_b)\,.
\end{equation}
In the remaining interval, $\tau\le T/\Lambda_b$ and~$b/\tau\le1/\Lambda_b$. Since~$I_u\cap(I_{u'}-\tau)$ differs from~$I_{u\wedge u'}$ by a set of length at most~$\tau$, we obtain from~\eqref{eq:asym}
\begin{align}
 &\int_{b\Lambda_b}^{h/\Lambda_b}\int_{I_u\cap(I_{u'}-\tau)}
             \mathsf C_b(t,\tau)\,\dd t\dd\tau\notag\\
 &\quad=\int_{b\Lambda_b}^{h/\Lambda_b}
 \left(\int_{I_{u\wedge u'}}\mathsf A_t(Y_i(t),U_i(t))\,\dd t
                         +O(\tau)+o(h)\right)\frac{\dd\tau}{\tau}\notag\\
 &\quad=\left(\frac{\Lambda_b}{2}-2\log\Lambda_b\right)
 \int_{I_{u\wedge u'}}\mathsf A_t(Y_i(t),U_i(t))\,\dd t+o(h\Lambda_b)\,.
\end{align}
The other part gives the transpose with~$u,u'$ exchanged. Since~$\mathsf A_t$ is symmetric, adding the two contributions proves~\eqref{eq:cov-integrated}. Finally,~\eqref{eq:cov} follows by continuity.
\end{proof}

\subsection{Finite-dimensional distributions and tightness}\label{s:sums}

We prove Proposition~\ref{pr:proxy}(i) first for one prescribed initial phase. We take
\begin{equation}
 b=(Nh)^{-1/2}\,,\qquad
 \frac bh=(Nh^3)^{-1/2}\longrightarrow0\,,\qquad
 \Lambda_b=2\log(h/b)=L\,.
\end{equation}
The choice of~$b$ has two consequences. The expected absolute impulse from distances less than~$b$ is small compared with~$h_*$. For the remaining distances, the sum of the third absolute moments of the normalized summands tends to zero. Neither estimate requires a lower bound on the rate at which~$Nh^3$ tends to infinity.

\emph{Truncation and centering.}
With~$Z_{ij,b}$ as in Lemma~\ref{le:impulse-cov}, set
\begin{equation}
 S_{i,b}(u)=\frac1{Nh_*}\sum_{j\ne i}
       \big(Z_{ij,b}(I_u)-\E_i[Z_{ij,b}(I_u)]\big)\,.
\end{equation}
Since~$\E_i[K(Y_i(t)-Y_j(t))]=E_t(Y_i(t))$, we have
\begin{align}
 \bar B_i^N(u)-S_{i,b}(u)
 &=\frac1{Nh_*}\sum_{j\ne i}\int_{I_u}
     \left(K^{<b}(Y_i-Y_j)-\E_i[K^{<b}(Y_i-Y_j)]\right)\dd t\notag\\
 &\quad-\frac1{Nh_*}\int_{I_u} E_t(Y_i(t))\,\dd t\,,
\end{align}
where~$K^{<b}=K-K^{\ge b}$. The last term accounts for the omission of particle~$i$. Taking the supremum in~$u$ before the expectation, we obtain
\begin{align}
 \E_i[\|\bar B_i^N-S_{i,b}\|_\infty]
 &\le \frac{2h}{h_*}\sup_{t\le T}\|\rho_t\|_\infty\int_{|z|<b}|z|^{-2}\,\dd z
       +\frac{Ch}{Nh_*}\notag\\
 &\le C\left(\frac1{\sqrt L}+\sqrt{\frac{h}{NL}}\right)\longrightarrow0\,.
 \label{eq:trunc}
\end{align}

\emph{Finite-dimensional distributions.}
The summands in~$S_{i,b}$ are conditionally independent. Since~$(Nh_*)^2=NhL$, Lemma~\ref{le:impulse-cov} yields
\begin{align}
 \operatorname{Cov}_i(S_{i,b}(u),S_{i,b}(u'))
 &=\frac{N-1}{N}\frac{\operatorname{Cov}_i(Z_{ij,b}(I_u),Z_{ij,b}(I_{u'}))}{hL}\notag\\
 &\longrightarrow (u\wedge u')\mathsf A_{s_0}(x,v)\,.
\end{align}
For~$u_1,\ldots,u_m\in[0,1]$ and~$\xi_1,\ldots,\xi_m\in\R^3$, we write
\begin{equation}
 \sum_{k=1}^m\xi_k\cdot S_{i,b}(u_k)=\sum_{j\ne i}D_j\,,\qquad
 D_j=\frac1{Nh_*}\sum_{k=1}^m\xi_k\cdot
     \big(Z_{ij,b}(I_{u_k})-\E_i[Z_{ij,b}(I_{u_k})]\big)\,.
\end{equation}
By~\eqref{eq:dyad} and Jensen's inequality,
\begin{equation}\label{eq:lyap}
 \sum_{j\ne i}\E_i[|D_j|^3]
 \le \frac{C_\xi N\E_i[H_{2,b}(I)^3]}{(NhL)^{3/2}}
 \le\frac{C_\xi Nh}{b(NhL)^{3/2}}=\frac{C_\xi}{L^{3/2}}\longrightarrow0\,.
\end{equation}
Here, $H_{2,b}$ is computed with any one of the sources. In particular, $\max_{j\ne i}\E_i[D_j^2]\to0$. Since the sum of the variances has a finite limit, we have
\begin{equation}
 \sum_{j\ne i}\E_i[D_j^2]^2\le \max_{j\ne i}\E_i[D_j^2]\sum_{j\ne i}\E_i[D_j^2]\longrightarrow0\,.
\end{equation}
By Taylor's formula and conditional independence,
\begin{align}
 \E_i\!\left[\exp\!\left(\mathrm i\sum_{j\ne i}D_j\right)\right]
 &=\prod_{j\ne i}\left(1-\frac12\E_i[D_j^2]+O(\E_i[|D_j|^3])\right)\notag\\
 &\longrightarrow\exp\!\left(-\frac12\sum_{k,l=1}^m
 (u_k\wedge u_l)\,\xi_k\cdot\mathsf A_{s_0}(x,v)\xi_l\right)\,.
\end{align}
This is the characteristic function of the claimed Brownian limit at the given times.

For tightness, we need to take the supremum in time after summing over the sources. Conditional independence holds over the sources, whereas the increments of the impulse of one source on disjoint intervals need not be independent. The following estimate uses the total variation of each path.

\begin{lemma}[Maximal estimates for sums of independent paths]\label{le:max-impulse}
Let~$F_1,\ldots,F_n$ be independent absolutely continuous random paths in~$\R^3$ on a compact interval~$J$, vanishing at its left endpoint. We set~$A_j=\int_J|F'_j(r)|\,\dd r$. If the moments on the respective right-hand sides are finite, then, for a numerical constant~$C$,
\begin{align}
 \E\!\left[\sup_{t\in J}\left|\sum_j(F_j(t)-\E[F_j(t)])\right|^2\right]
 &\le C\sum_j\E[A_j^2]\,,\label{eq:max-two}\\
 \E\!\left[\sup_{t\in J}\left|\sum_j(F_j(t)-\E[F_j(t)])\right|^3\right]
 &\le C\left(\left(\sum_j\E[A_j^2]\right)^{3/2}+\sum_j\E[A_j^3]\right)\,.
 \label{eq:max}
\end{align}
\end{lemma}

\begin{proof}
Let~$\epsilon_1,\ldots,\epsilon_n$ be independent uniform signs, independent of the paths. We first fix the paths and estimate their signed sum. If~$S=\sum_j A_j^2>0$, set
\begin{equation}
 \theta(t)=\frac1S\sum_j A_j\int_{\inf J}^t|F'_j(r)|\,\dd r\,.
\end{equation}
Then~$\theta$ increases continuously from zero to one, and for~$t\le t'$,
\begin{equation}
 \sum_j|F_j(t')-F_j(t)|^2
 \le\sum_j A_j\int_t^{t'}|F'_j(r)|\,\dd r=S(\theta(t')-\theta(t))\,.
\end{equation}
Thus, each~$F_j$ is a continuous function of~$\theta$ even if~$\theta$ is constant on some intervals. If~$S=0$, all paths vanish.

For deterministic vectors~$a_j$, expanding the fourth power gives
\begin{equation}
 \E_\epsilon\!\left[\left|\sum_j\epsilon_j a_j\right|^4\right]
 =\left(\sum_j|a_j|^2\right)^2+4\sum_{j<k}(a_j\cdot a_k)^2
 \le 3\left(\sum_j|a_j|^2\right)^2\,.
\end{equation}
Let~$D_k$ be the largest absolute increment of the signed sum over adjacent points of the mesh~$2^{-k}$ in~$\theta$. Bounding the fourth power of the maximum by the sum of the fourth powers, we find
\begin{equation}
 \E_\epsilon[D_k^4]^{1/4}\le (3\cdot 2^k S^2 2^{-2k})^{1/4}
 \le C\sqrt S\,2^{-k/4}\,.
\end{equation}
The binary expansion of a dyadic point gives a path from zero to that point using at most one increment of each size. By continuity and Minkowski's inequality,
\begin{equation}
 \E_\epsilon\!\left[\sup_{t\in J}\left|\sum_j\epsilon_j F_j(t)\right|^4\right]^{1/4}
 \le \sum_{k\ge0}\E_\epsilon[D_k^4]^{1/4}\le C\sqrt S\,.
\end{equation}

For~$q=2,3$, let~$\widetilde F_j$ be independent copies of the~$F_j$, independent of all the preceding variables. By Jensen's inequality and the symmetry of the independent differences,
\begin{align}
 \E\!\left[\left\|\sum_j(F_j-\E[F_j])\right\|_\infty^q\right]
 &\le \E\!\left[\left\|\sum_j(F_j-\widetilde F_j)\right\|_\infty^q\right]
 =\E\!\left[\left\|\sum_j\epsilon_j(F_j-\widetilde F_j)\right\|_\infty^q\right]\notag\\
 &\le 2^q\E\!\left[\left\|\sum_j\epsilon_j F_j\right\|_\infty^q\right]
 \le C\E[S^{q/2}]\,.
\end{align}
This proves~\eqref{eq:max-two}. For~$q=3$, the same symmetrization applied to the variables~$A_j^2$ gives
\begin{align}
 \E[|S-\E[S]|^{3/2}]
 &\le 2^{3/2}\E\!\left[\left|\sum_j\epsilon_j A_j^2\right|^{3/2}\right]\notag\\
 &\le 2^{3/2}\E\!\left[\left(\sum_j A_j^4\right)^{3/4}\right]
 \le 2^{3/2}\sum_j\E[A_j^3]\,.
\end{align}
In the second inequality, we took the second moment in the signs. Now~\eqref{eq:max} follows from~$\E[S^{3/2}]\le C((\E[S])^{3/2}+\E[|S-\E[S]|^{3/2}])$.
\end{proof}

\emph{Tightness and convergence in~$W_1$.}
We divide~$[0,1]$ into~$m$ equal intervals. On a corresponding interval~$J=[t_0,t_0+h/m]$ in physical time, we apply Lemma~\ref{le:max-impulse} conditionally on the initial phase of the tagged particle to
\begin{equation}
 F_j(t)=\frac{Z_{ij,b}([t_0,t])}{Nh_*}\,,\qquad
 A_j=\frac1{Nh_*}\int_J|K^{\ge b}(Y_i(r)-Y_j(r))|\,\dd r\,,\qquad j\ne i\,.
\end{equation}
By~\eqref{eq:abs2} and~\eqref{eq:dyad}, for~$L\ge1$,
\begin{align}
 \sum_{j\ne i}\E_i[A_j^2]
 &\le\frac{CN(h/m)(1+\log(h/b))}{NhL}\le\frac C m\,,\notag\\
 \sum_{j\ne i}\E_i[A_j^3]
 &\le\frac{CN(h/m)}{b(NhL)^{3/2}}\le\frac C{mL^{3/2}}\,.
\end{align}
Any two points at distance at most~$1/m$ belong to the same or adjacent intervals. Hence, by~\eqref{eq:max}, Markov's inequality and a union bound,
\begin{align}
 \Prob_i\left(\sup_{|u-u'|\le1/m}|S_{i,b}(u)-S_{i,b}(u')|>\eta\right)
 &\le \frac{Cm}{\eta^3}\left(m^{-3/2}+\frac{1}{mL^{3/2}}\right)\notag\\
 &=\frac C{\eta^3}\left(m^{-1/2}+L^{-3/2}\right)\,.\label{eq:impulse-modulus}
\end{align}
Letting first~$N\to\infty$ and then~$m\to\infty$ proves tightness since~$S_{i,b}(0)=0$. Taking~$m=1$ in the moment estimates and applying~\eqref{eq:max} gives
\begin{equation}\label{eq:impulse-maximal}
 \E_i[\|S_{i,b}\|_\infty^3]\le C(1+L^{-3/2})\,.
\end{equation}
In particular, the random variables~$\|S_{i,b}\|_\infty$ are uniformly integrable. By~\eqref{eq:trunc}, the difference between the two paths tends to zero in expected uniform norm, uniformly in the prescribed initial phase. Thus, $\|\bar B_i^N\|_\infty$ is uniformly integrable both conditionally and under the joint law. Together with convergence in law, this gives, for every such phase,
\begin{equation}\label{eq:one-tag-impulse}
 W_1\!\left(\Law(\bar B_i^N\mid Y_i(0),U_i(0)),
             \Law(\mathsf A_{s_0}(x,v)^{1/2}W)\right)\longrightarrow0\,.
\end{equation}
Here, $(x,v)$ is the phase at time~$s_0$ of the prescribed characteristic. The passage from weak convergence and uniform integrability to convergence in~$W_1$ also follows from the coupling argument at the end of Section~\ref{sub:severaltags}, applied to the conditional laws.

\subsection{Several tagged particles and the empirical law}\label{sub:severaltags}

Two tagged particles experience forces from the same sources. To determine their limiting joint law, we need to compare the covariance due to a common source with the covariance in~\eqref{eq:cov}.

\emph{The contribution of a common source.}
We prescribe the initial phases of particles~$1,\ldots,k$, where~$k$ is fixed, and write~$\E_{1,\ldots,k}$ for the resulting expectation. Almost surely, their positions at~$s_0$ are pairwise distinct since they are independent with density~$\rho_{s_0}$. For such a choice of phases and for all sufficiently large~$N$, their mutual distances throughout~$I$ are bounded below by some~$d>0$. For~$1\le i\le k$, we separate the~$k-1$ interactions with the other prescribed particles. Centering the sum over~$j>k$ accounts for only~$(N-k)/N$ of the integrated Vlasov field. For the remaining terms, we have
\begin{equation}
 \sup_{0\le u\le1}\left|\frac1{Nh_*}\int_{I_u}\!
 \left(\sum_{\substack{j\le k\\j\ne i}}K(Y_i(t)-Y_j(t))-kE_t(Y_i(t))\right)\dd t\right|
 \le\frac{Ck h}{Nh_*}\big(1+d^{-2}\big)=o(1)\,.
\end{equation}
We therefore restrict the centered sums~$S_{i,b}$ to~$j>k$. The remaining~$N-k$ sources are independent with the original law. In particular, their conditional means are unchanged, and the bounds in~\eqref{eq:trunc}, \eqref{eq:impulse-modulus} and~\eqref{eq:impulse-maximal} apply to the sums over these sources.

For~$1\le i<i'\le k$, $j>k$, and~$t,t'\in I$, we have
\begin{align}
 |Y_i(t)-Y_j(t)|+|Y_{i'}(t')-Y_j(t')|
 &\ge |Y_i(t)-Y_{i'}(t)|-|Y_{i'}(t')-Y_{i'}(t)|-|Y_j(t')-Y_j(t)|\notag\\
 &\ge d-2Vh\ge d/2\,,
\end{align}
where~$V$ bounds the speeds. Thus, at least one force has magnitude at most~$16/d^2$. By the first-moment bound in the proof of Lemma~\ref{le:two-time},
\begin{equation}\label{eq:common-source}
 \E_{1,\ldots,k}\!\left[|K^{\ge b}(Y_i(t)-Y_j(t))|\,
 |K^{\ge b}(Y_{i'}(t')-Y_j(t'))|\right]\le C_d\,.
\end{equation}
Consequently, the norm of the mixed covariance of the two normalized sums is at most
\begin{equation}
 \frac{N-k}{N^2h_*^2}\,C_d h^2\le C_d\frac hL\longrightarrow0\,.
\end{equation}
For the diagonal blocks, the factor~$(N-k)/N$ in place of~$(N-1)/N$ leaves the limit unchanged. For any linear combination of the evaluations of the~$k$ paths, the estimate~\eqref{eq:lyap} follows from the one for each path by~$|\sum_{i=1}^k a_i|^3\le k^2\sum_i|a_i|^3$. The characteristic function calculation of Section~\ref{s:sums} therefore gives a Gaussian limit with block diagonal covariance. Together with tightness of each path, this proves joint convergence to independent Brownian motions multiplied by the respective matrices~$\mathsf A_{s_0}(Y_i(s_0),U_i(s_0))^{1/2}$, conditionally on the prescribed phases.

Since the phases at~$s$ converge to those at~$s_0$, integrating bounded continuous test functions over the initial phases gives independent copies of the joint limiting phase and path. This also gives joint convergence with the integrated paths since
\begin{equation}
 \sup_{u\in[0,1]}\left|\int_0^u(g_1(r)-g_2(r))\,\dd r\right|
 \le\|g_1-g_2\|_\infty\,.
\end{equation}

\emph{Convergence of the empirical measure.}
We denote by~$\zeta_i$ the phase and the two paths in Proposition~\ref{pr:proxy}(i), by~$\nu_N$ their empirical measure, and by~$\nu$ the proposed limit. For a bounded continuous real-valued test function~$\varphi$, exchangeability and the one- and two-particle limits give
\begin{align}
 \E\!\left[\int\varphi\,\dd\nu_N\right]
 &=\E[\varphi(\zeta_1)]\longrightarrow\int\varphi\,\dd\nu\,,\notag\\
 \E\!\left[\left(\int\varphi\,\dd\nu_N\right)^2\right]
 &=\frac1N\E[\varphi(\zeta_1)^2]
 +\frac{N-1}{N}\E[\varphi(\zeta_1)\varphi(\zeta_2)]
 \longrightarrow\left(\int\varphi\,\dd\nu\right)^2\,.
\end{align}
The same calculation applies to the indicator of any~$\nu$-continuity set, since the boundary of its Cartesian square is~$\nu^{\otimes2}$-null. Moreover, with~$\|\zeta\|$ the sum of the norm of the phase and the two uniform norms,
\begin{equation}\label{eq:empirical-first-tail}
 \lim_{R\to\infty}\limsup_{N\to\infty}
 \E\!\left[\int_{\|\zeta\|>R}\|\zeta\|\,\dd\nu_N\right]
 =\lim_{R\to\infty}\limsup_{N\to\infty}
 \E\!\left[\|\zeta_1\|\ind_{\{\|\zeta_1\|>R\}}\right]=0\,,
\end{equation}
by the boundedness of the phases and the uniform integrability proved in Section~\ref{s:sums}.

To see directly that these estimates give convergence in~$W_1$, fix~$\varepsilon>0$. By separability, we can choose disjoint~$\nu$-continuity sets~$E_1,\ldots,E_m$ of diameter at most~$\varepsilon$ whose complement~$E_0$ has~$\nu$-measure at most~$\varepsilon$. Indeed, take balls centered at a countable dense set with radii in~$(\varepsilon/4,\varepsilon/2)$ and~$\nu$-null boundaries, retain a finite subcollection covering mass at least~$1-\varepsilon$, and subtract the preceding balls from each. For~$m_j=\min\{\nu_N(E_j),\nu(E_j)\}$, the measure
\begin{equation}
 \sum_{\substack{1\le j\le m\\m_j>0}} m_j
 \frac{\nu_N|_{E_j}}{\nu_N(E_j)}\otimes\frac{\nu|_{E_j}}{\nu(E_j)}
\end{equation}
couples the common mass within each~$E_j$, $j\ge1$, at total cost at most~$\varepsilon$. The mass left in each marginal is
\begin{equation}
 1-\sum_{j=1}^m m_j=\nu(E_0)+\sum_{j=1}^m(\nu(E_j)-\nu_N(E_j))_+\,.
\end{equation}
Coupling the remainders arbitrarily and using the triangle inequality through the origin, we find
\begin{align}
 W_1(\nu_N,\nu)
 &\le \varepsilon+2R\left(\varepsilon+\sum_{j=1}^m|\nu_N(E_j)-\nu(E_j)|\right)
       +\int_{\|\zeta\|>R}\|\zeta\|\,\dd(\nu_N+\nu)\,.
\end{align}
Taking expectations, we let~$N\to\infty$ and then~$\varepsilon\downarrow0$ at fixed~$R$. Finally, letting~$R\to\infty$ in~\eqref{eq:empirical-first-tail} and using the finite first moment of~$\nu$, we obtain~$\E[W_1(\nu_N,\nu)]\to0$. This proves Proposition~\ref{pr:proxy}(i).

\subsection{The impulse on the whole interval}\label{sub:whole}

On~$[0,T]$, the phase changes by an amount which need not tend to zero. Accordingly, we retain the integral in~\eqref{eq:cov-integrated}. We take~$b=b_0=N^{-1/2}$ and set
\begin{equation}
 S_i(t)=\frac1{Na_N}\sum_{j\ne i}
  \left(Z_{ij,b_0}([0,t])-\E_i[Z_{ij,b_0}([0,t])]\right)\,.
\end{equation}
By the calculation in~\eqref{eq:trunc},
\begin{equation}
 \E_i[\|M_i/a_N-S_i\|_\infty]
 \le\frac{CT}{a_N}\left(b_0+\frac1N\right)\le\frac C{\sqrt{\log N}}\,.
\end{equation}
Applying~\eqref{eq:cov-integrated} with~$h=T$, $s=0$ and rescaled times~$t/T,t'/T$, we obtain
\begin{align}
 \operatorname{Cov}_i(S_i(t),S_i(t'))
 &=\frac{N-1}{N}\frac{2\log(T/b_0)}{\log N}
 \left(\int_0^{t\wedge t'}\mathsf A_r(Y_i(r),U_i(r))\,\dd r+o(1)\right)\notag\\
 &\longrightarrow \int_0^{t\wedge t'}\mathsf A_r(Y_i(r),U_i(r))\,\dd r\,,
\end{align}
since~$2\log(T/b_0)=\log N+2\log T$. This is the conditional covariance of the stochastic integral in Proposition~\ref{pr:proxy}(ii).

On a subinterval of length~$T/m$, the variations~$A_j$ of the individual primitives divided by~$Na_N$ satisfy, by~\eqref{eq:abs2} and~\eqref{eq:dyad},
\begin{align}
 \sum_{j\ne i}\E_i[A_j^2]&\le \frac{CN(T/m)(1+\log(T/b_0))}{N\log N}\le C/m\,,\notag\\
 \sum_{j\ne i}\E_i[A_j^3]&\le \frac{CN(T/m)}{b_0(N\log N)^{3/2}}\le \frac{C}{m(\log N)^{3/2}}\,,
\end{align}
for~$N$ sufficiently large. The second inequality with~$m=1$ gives the bound in~\eqref{eq:lyap} for linear combinations of evaluations. By Lemma~\ref{le:max-impulse}, we also obtain~\eqref{eq:impulse-modulus} and~\eqref{eq:impulse-maximal} with mesh~$T/m$ and~$L$ replaced by~$\log N$. Thus, the conditional convergence in law and uniform integrability of the uniform norms follow as in Section~\ref{s:sums}.

It remains to control the mixed covariances. For fixed~$k\ge2$, the first~$k$ characteristics have positive minimum pairwise distance on~$[0,T]$ almost surely. Indeed, if two of them come within distance~$\delta$, their distance at some point of a time mesh of spacing~$\delta$ is at most~$(1+2V)\delta$. By independence at each fixed time and the density bound,
\begin{equation}
 \Prob\!\left(\min_{1\le i<i'\le k}\min_{t\le T}|Y_i(t)-Y_{i'}(t)|\le\delta\right)
 \le C k^2(1+T/\delta)\delta^3\underset{\delta\downarrow0}{\longrightarrow}0\,.
\end{equation}
For such a choice of phases, let~$d>0$ be the minimum separation of the first~$k$ characteristics. As in Section~\ref{sub:severaltags}, the direct interactions and the correction to the centering contribute at most~$C_{d,k}T/(Na_N)$. For~$|t-t'|\le d/(4V)$, we have~\eqref{eq:common-source}. For larger time differences, choose~$R$ bounding the diameter of the spatial supports. By~\eqref{eq:positions-joint}, the left-hand side of~\eqref{eq:common-source} is bounded by
\begin{equation}
 \frac{C}{|t-t'|^3}\left(\int_{|z|\le R}|z|^{-2}\,\dd z\right)^2
 \le C_d\,.
\end{equation}
The mixed covariances of the normalized sums therefore have norm at most~$C_d NT^2/(Na_N)^2=O_d(1/\log N)$. The joint characteristic function and empirical measure arguments of Section~\ref{sub:severaltags}, now with~$\zeta_i=(Y_i(0),U_i(0),M_i/a_N)$, complete the proof of Proposition~\ref{pr:proxy}.

\subsection{The tail of the independent impulse at fixed \texorpdfstring{$N$}{N}}\label{s:finite}

We now examine the error made by excluding small distances in~\eqref{eq:trunc}. As~$Nh^3\to\infty$, the expected uniform norm of this error tends to zero. Yet for every~$N,h$ with~$Nh^3>1$, the second moment of this norm is infinite. Indeed, the truncated path is bounded for fixed~$N,h$, whereas the untruncated terminal value has infinite second moment by the next proposition.

\begin{proposition}[Tail of the independent impulse]\label{fixed}
Let~$N\ge2$ and~$I=[s,s+h]\subset[0,T]$ with~$h>0$. Then
\begin{equation}
 \E[|B_i(1)|^2]<\infty\,,\qquad
 \Prob(|\bar B_i(1)|>u)\asymp u^{-2}\quad(u\to\infty)\,,\qquad
 \E[|\bar B_i(1)|^2]=\infty\,.
\end{equation}
More precisely, for~$L=\log(Nh^3)>0$ and~$h_*^2=hL/N$,
\begin{equation}
 \frac{c}{L}\le \liminf_{u\to\infty}u^2\Prob(|\bar B_i(1)|>h_*u)
 \le \limsup_{u\to\infty}u^2\Prob(|\bar B_i(1)|>h_*u)\le\frac C{L}\,,
\end{equation}
where~$c,C>0$ depend only on the Vlasov solution and~$T$.
\end{proposition}

The threshold in~$u$ for the tail of the sum may depend on~$N$ and~$h$. For a single pair, we shall need an estimate with an explicit dependence on~$h$.

\begin{proof}
For the interacting particles, the conserved energy is nonnegative. By exchangeability,
\begin{align}
 \frac12\E[|V_i(t)|^2]
 &\le\frac1N\E\!\left[\frac12\sum_j|V_j(0)|^2
               +\frac1N\sum_{j<k}\frac1{|X_j(0)-X_k(0)|}\right]\notag\\
 &=\frac12\int_{\R^6}|v|^2 f_0(x,v)\,\dd x\dd v
   +\frac{N-1}{2N}\int_{\R^6}\frac{\rho_0(x)\rho_0(y)}{|x-y|}\,\dd x\dd y\le C\,.
\end{align}
Since~$U_i$ is bounded, the assertion for~$B_i(1)$ follows.

\emph{The tail for one pair.}
For~$j\ne i$, set
\begin{equation}
 J_{ij}=\int_I K(Y_i(t)-Y_j(t))\,\dd t\,.
\end{equation}
We claim that there are constants~$a,c,C>0$, depending only on the solution and~$T$, such that~$\Prob(f_0(Y_i(0),U_i(0))\ge 2a)>0$ and, for~$u\ge C/h$,
\begin{equation}\label{eq:one-pair-tail}
 \frac{ch}{u^2}\ind_{\{f_0(Y_i(0),U_i(0))\ge 2a\}}
 \le \Prob_i(|J_{ij}|>u)\le\frac{Ch}{u^2}\,.
\end{equation}
For the upper bound, take~$r=1/u<1$. By spatial integration as in~\eqref{eq:trunc} and the third-moment estimate in~\eqref{eq:dyad},
\begin{align}
 \Prob_i(|J_{ij}|>u)
 &\le \frac2u\E_i[|J_{ij}-Z_{ij,r}(I)|]+\frac8{u^3}\E_i[|Z_{ij,r}(I)|^3]\notag\\
 &\le Ch\left(\frac r u+\frac1{ru^3}\right)=\frac{2Ch}{u^2}\,.
\end{align}

For the lower bound, choose~$a>0$ so that the event in~\eqref{eq:one-pair-tail} has positive probability and prescribe a tagged phase in this event. By transport, $f_t(Y_i(t),U_i(t))\ge2a$ for all~$t$. By the uniform bound on~$\nabla_{x,v}f_t$, there is~$v_0>0$ such that
\begin{equation}
 f_t(Y_i(t)-p,U_i(t)-w)\ge a
 \qquad\text{for } |p|\le v_0\,,\quad v_0\le |w|\le 2v_0\,.
\end{equation}
For~$w\ne0$, we choose a measurable unit vector~$e(w)\perp w$, for instance by projecting a coordinate vector least aligned with~$w$ onto~$w^\perp$ and normalizing, with ties broken by index. For~$t_0$ in the middle half of~$I$ and a radius~$r>0$ to be chosen below, we consider the event
\begin{equation}\label{eq:passage-event}
 v_0\le |w(t_0)|\le 2v_0\,,\qquad
 |p(t_0)-r e(w(t_0))|\le r/4\,.
\end{equation}
If~$5r/4\le v_0$, its conditional probability is at least
\begin{equation}
 a\int_{v_0\le |w|\le 2v_0}\int_{|p-re(w)|\le r/4}\dd p\dd w=cr^3\,.
\end{equation}

We estimate the component of the impulse in the direction~$e=e(w(t_0))$. For~$d=t-t_0$, the proof of Lemma~\ref{le:occ} gives on~\eqref{eq:passage-event}
\begin{equation}
 |p(t)-p(t_0)-dw(t_0)|\le Dd^2(5r/4+2v_0|d|)\,,
 \qquad D=\sup_t\|\nabla E_t\|_\infty\,.
\end{equation}
We choose~$A\ge\max(1,4/v_0)$ large enough that~$8/(v_0^2 A)<(2+2v_0)^{-3}$. For~$|d|\ge Ar$, it follows from~$DT^2\le1/64$ that
\begin{equation}
 |p(t)|\ge \frac{31}{32}v_0|d|-\frac{65}{64}\frac{5r}{4}
 \ge \frac{v_0}2|d|\,.
\end{equation}
In particular,
\begin{equation}
 \int_{I\cap\{|t-t_0|>Ar\}}|K(p(t))|\,\dd t
 \le 2\int_{Ar}^\infty\frac{4}{v_0^2 y^2}\,\dd y=\frac8{v_0^2Ar}\,.
\end{equation}
For~$|d|\le Ar$, the error in the linear approximation is at most~$DA^2r^3(5/4+2v_0 A)$. Taking~$r$ sufficiently small, we can bound this error by~$r/4$. Since~$e\cdot w(t_0)=0$, we obtain
\begin{equation}
 p(t)\cdot e\ge r/2\quad (|d|\le Ar)\,,\qquad
 |p(t)|\le (2+2v_0)r\quad (|d|\le r)\,.
\end{equation}
For~$r\le h/4$, the interval~$[t_0-r,t_0+r]$ lies in~$I$. Thus,
\begin{align}
 e\cdot J_{ij}
 &\ge \int_{t_0-r}^{t_0+r}\frac{p(t)\cdot e}{|p(t)|^3}\,\dd t
       -\int_{I\cap\{|t-t_0|>Ar\}}|K(p(t))|\,\dd t\notag\\
 &\ge \frac1r\left(\frac1{(2+2v_0)^3}-\frac8{v_0^2 A}\right)
 \eqqcolon \frac{c_0}{r}>0\,.
\end{align}
On a mesh of spacing~$2Ar$ in the middle half of~$I$, the events~\eqref{eq:passage-event} are disjoint. Indeed, one occurrence implies~$|p(t)|\ge v_0Ar>5r/4$ at every other mesh point. If we take~$r=c_0/(2u)$, then all the preceding conditions hold for~$u\ge C/h$ with~$C$ sufficiently large, since~$h\le T$. There are at least~$ch/r$ mesh points, whence
\begin{equation}
 \Prob_i(|J_{ij}|>u)\ge \frac{ch}{r}\,r^3\ge \frac{ch}{u^2}\,.
\end{equation}
This proves~\eqref{eq:one-pair-tail}.

\emph{The sum over the sources.}
Conditionally on the tagged phase, the~$n=N-1$ impulses in
\begin{equation}
 N\bar B_i(1)=\sum_{j\ne i}J_{ij}-N\int_I E_t(Y_i(t))\,\dd t
\end{equation}
are independent. The last term has norm at most~$CNh$, uniformly in the tagged phase. Suppose that~$z$ is large enough that~$CNh\le z/4$ and~$z/(4n)\ge C/h$. If~$|N\bar B_i(1)|>z$, then either one summand exceeds~$z/2$ in norm or two exceed~$z/(4n)$. Conversely, it suffices that one summand exceed~$2z$ and all others be at most~$z/(4n)$. The latter events are disjoint over the choice of the large summand. Applying~\eqref{eq:one-pair-tail} conditionally and integrating over the tagged phase, we find
\begin{align}
 \Prob(|N\bar B_i(1)|>z)
 &\le \frac{Cnh}{z^2}+ Cn^2\left(\frac{n^2h}{z^2}\right)^2\,,\notag\\
 \Prob(|N\bar B_i(1)|>z)
 &\ge \frac{cnh}{z^2}\left(1-\frac{Cn^3h}{z^2}\right)\,.
\end{align}
For fixed~$N,h$, this proves the asserted order of the tail, hence the divergence of the second moment by integration. Finally, for~$z=Nh_*u$, we have~$nh/z^2=(1-1/N)/(Lu^2)$, which gives the bounds on the lower and upper limits.
\end{proof}

By Proposition~\ref{fixed}, the law of a single independent impulse does not belong to~$\mathcal P_2$. Each empirical measure in Proposition~\ref{pr:proxy}, however, has finite support almost surely. The empirical second moment can converge in probability even when its expectation is infinite. We must show that sufficiently many large impulses occur in a typical realization.

\begin{corollary}\label{cor:independent-w2}
Neither of the empirical convergences in Proposition~\ref{pr:proxy} holds in probability in~$W_2$.
\end{corollary}

\begin{proof}
In both cases, $Nh^3\to\infty$, with~$s=0$ and~$h=T$ in the second. We look for impulses much larger than~$\sqrt{Nh\log N}$ but small enough to occur many times in the sample. Among the pairs giving rise to such impulses, we shall exclude those for which the other sources could cancel a substantial part of the impulse. To this end, let
\begin{equation}
 u_-=\sqrt{Nh}\,N^{1/8}\,,\qquad u_+=\sqrt{Nh}\,N^{1/4}\,,\qquad
 D_{ij}=\int_{u_-}^{u_+}2u\,\ind_{\{|J_{ij}|>u\}}\,\dd u\,.
\end{equation}
Since~$hu_-=N^{1/8}\sqrt{Nh^3}\to\infty$, we can apply~\eqref{eq:one-pair-tail} throughout the range of integration. Using~$\log(u_+/u_-)=(\log N)/8$ and~$0\le D_{ij}\le u_+^2$, we obtain
\begin{equation}
 \E[D_{ij}]\ge ch\log N\,,\qquad
 \E_i[D_{ij}]\le Ch\log N\,,\qquad
 \E[D_{ij}^2]\le Cu_+^2 h\log N\,.
\end{equation}
Since~$D_{ij}=D_{ji}$, the conditional bound holds with either phase prescribed. Disjoint pairs are independent. For two pairs with just one label in common, conditioning on its phase gives
\begin{equation}
 \E[D_{ij}D_{ik}]=\E\!\left[\E_i[D_{ij}]\E_i[D_{ik}]\right]\le Ch^2(\log N)^2\,.
\end{equation}
Consequently,
\begin{align}
 \operatorname{Var}\!\left(\frac{\sum_{i\ne j}D_{ij}}{N^2h\log N}\right)
 &\le C\frac{N^2u_+^2h\log N+N^3h^2(\log N)^2}{N^4h^2(\log N)^2}
 \le C\left(\frac1{\sqrt N\log N}+\frac1N\right)\longrightarrow0\,.
\end{align}
Thus, with probability tending to one, the sum over ordered pairs is at least~$cN^2h\log N$.

For a pair~$(i,j)$ with~$D_{ij}>0$, we discard its contribution if
\begin{equation}
 G_{ij}=\left\{\max_{k\ne i,j}|J_{ik}|>u_-\right\}
       \cup\left\{|N\bar B_i(1)-J_{ij}|>u_-/2\right\}
\end{equation}
occurs. Given the phase of~$i$, this event is independent of~$D_{ij}$, since subtracting~$J_{ij}$ removes every dependence on the phase of~$j$. By~\eqref{eq:trunc} and~\eqref{eq:impulse-maximal},
\begin{equation}
 \E_i[|N\bar B_i(1)-J_{ij}|]\le Nh_*\E_i[\|\bar B_i^N\|_\infty]+\E_i[|J_{ij}|]
 \le C\sqrt{NhL}+Ch\,.
\end{equation}
These estimates hold also for~$h=T$ with the choice~$b=(Nh)^{-1/2}$ of Section~\ref{s:sums}, since they require only~$L\ge1$. By~\eqref{eq:one-pair-tail} and Markov's inequality, uniformly in the phase of~$i$,
\begin{equation}
 \Prob_i(G_{ij})\le \frac{CNh}{u_-^2}+\frac{C(\sqrt{NhL}+h)}{u_-}
 \le C\left(N^{-1/4}+N^{-1/8}\sqrt{\log N}\right)=o(1)\,.
\end{equation}
It follows that
\begin{equation}
 \E\!\left[\sum_{i\ne j}D_{ij}\ind_{G_{ij}}\right]
 =\sum_{i\ne j}\E\!\left[\E_i[D_{ij}]\Prob_i(G_{ij})\right]=o(N^2h\log N)\,.
\end{equation}

For each~$i$, at most one positive term remains, since~$D_{ij}>0$ requires~$|J_{ij}|>u_-$. For this term, $|N\bar B_i(1)|\ge |J_{ij}|/2>u_-/2$ and~$D_{ij}\le |J_{ij}|^2$. Therefore, by Markov's inequality for the discarded sum, with probability tending to one,
\begin{align}
 \frac1N\sum_i|\bar B_i^N(1)|^2
       \ind_{\{|\bar B_i^N(1)|>u_-/(2Nh_*)\}}
 &\ge \frac{\sum_{i\ne j}D_{ij}\ind_{G_{ij}^c}}{4N^3 h_*^2}
 \ge c\frac{\log N}{L}\ge c\,.
\end{align}
Here, $u_-/(2Nh_*)=N^{1/8}/(2\sqrt L)\to\infty$. For the full interval, $M_i(T)/a_N=(h_*/a_N)\bar B_i^N(1)$ with~$h_*/a_N\to\sqrt T>0$, so the same conclusion holds with a different positive constant.

The laws of the two limiting impulses at the terminal time have finite second moments. For~$x,y\in\R^3$ and~$R>0$,
\begin{equation}
 |x|^2\ind_{\{|x|>2R\}}\le4|x-y|^2+4|y|^2\ind_{\{|y|>R\}}\,.
\end{equation}
We integrate this inequality against any coupling of the empirical and limiting laws of the impulse at the terminal time. Choosing~$R$ so that the integral of the last term is less than half the preceding lower bound, we see that, in both cases, the~$W_2$ distance between these laws is bounded away from zero with probability tending to one. Evaluation at the terminal time is~$1$-Lipschitz on the path space.
\end{proof}

\section{Comparison on fixed and slowly shrinking windows}\label{s:restart}

On a fixed interval, replacing all the particle trajectories by the Vlasov characteristics with the same initial data gives the wrong limiting equation. In fact, let $M_i$ be the impulse of Section~\ref{s:proxy}. Then
\begin{equation}\label{eq:exact-split}
 \Delta v_i(t)=M_i(t)+\frac1N\sum_{j\ne i}\int_0^t
 \big(K(X_i-X_j)-K(Y_i-Y_j)\big)\,\dd u\,.
\end{equation}
Proposition~\ref{pr:proxy} gives the limit of the first term after division by~$a_N$. In the second term, displacing the observation point changes the force to first order by $\nabla E_u(Y_i)\Delta x_i$. We have to show that the displacements of the other particles give a negligible contribution at this scale.

There are two difficulties with this calculation. First, an encounter at distance~$r$ with relative speed of order one changes the velocity by order~$1/(Nr)$. On a time interval of order one, a particle has order~$Nr^2$ potential partners at this distance. At~$r=b_0=N^{-1/2}$, even a displacement of order~$a_N$ is larger than~$r$. We therefore compare the particles to characteristics started from their \emph{actual} phases at the beginning of short intervals. Second, in the linear approximation at larger distances, the displacement of a source depends on all the particles. We shall estimate the time integral of the entire matrix of force derivatives before applying it to the displacements.

We prove Theorem~\ref{paths} and, in Section~\ref{sub:slow}, the Brownian limit of Theorem~\ref{windows}(ii) when $h\to0$ and $\log(1/h)=o(\log N)$. Only the latter argument requires a second subdivision, on $[s,s+h]$.

\subsection{The comparison estimate and the subdivision in time}\label{sub:norms}

We first specify the scale on which the trajectories are known to be close.

\begin{lemma}[Trajectory estimate of He and Lin, {\cite[Theorem A(i)]{HL}}]\label{le:input}
Under the assumptions of Section~\ref{s:problem}, the repulsive system
has a global collision-free solution almost surely. For every fixed
$0<\varepsilon<1/12$, there is a constant $C=C(f_0,T,\varepsilon)$
such that the symmetric event $\mathcal G$ defined by
\begin{equation}\label{eq:HL}
 \frac1N\sum_i\sup_{t\le T}
        (|\Delta x_i(t)|+|\Delta v_i(t)|)^2\le N^{-1+\varepsilon},
 \qquad \max_i\sup_{t\le T}|V_i(t)|\le C
\end{equation}
has probability tending to one.
\end{lemma}

We write
\begin{equation}
 Z_i=\sqrt N\,\Delta v_i,\qquad P_i^N=\sqrt N\,\Delta x_i=\int_0^\cdot Z_i(u)\,\dd u,\qquad
 D_i=\sup_{t\le T}\big(|P_i^N(t)|+|Z_i(t)|\big)\,.
\end{equation}
We take the supremum in time separately for each label. For $1\le q<\infty$, our conventions are
\begin{equation}
 \|z\|_q^q=\frac1N\sum_i|z_i|^q,\qquad
 \|z\|_{q,\infty}^q=\frac1N\sum_i\sup_{t\le T}|z_i(t)|^q\,.
\end{equation}
Thus, on~$\mathcal G$,
\begin{equation}\label{eq:coarse}
 \|D\|_2\le N^{\varepsilon/2},\qquad \max_i\|V_i\|_\infty\le C\,.
\end{equation}

\subsubsection*{Decomposition of the force}
The two distances at which we change the comparison will be $b_0N^{-c}$ and $b_0N^c$. Throughout this section, we fix
\begin{equation}
 c=10^{-3},\quad \varepsilon=10^{-12},\quad
 p=1+10^{-8},\quad \gamma=10^{-6},\quad
 \alpha=1-1/p,\quad\theta=2/p-1\,.
\end{equation}

There are two competing requirements on~$p$. The sum over radii of the operator bounds in Section~\ref{s:op} converges for $p>1$. On the other hand, passing from the first moment to the $p$th moment in Section~\ref{s:middle} costs a negative power of the length of a time interval. We take $p$ close enough to one to make this loss smaller than the gain from subdivision.

Let~$\chi$ be a smooth radial cutoff, nonincreasing in the radius, equal to one on the unit ball and to zero outside the ball of radius two. We set
\begin{equation}
 K_r(z)=K(z)(\chi(z/r)-\chi(2z/r)),\qquad r=b_0m,\quad m=2^k,\quad k\in\mathbb Z\,.
\end{equation}
Here, $K_r(0)=0$, so that~$K_r$ is smooth. We shall use this decomposition in place of the sharp truncation of Section~\ref{s:covariance}. Let~$D>0$ bound the relevant spatial diameters on the event~\eqref{eq:coarse}, including those of the supports and of the continuations of the Vlasov trajectories used below. We stop at
the first $r_{\max}=b_0 2^k\ge 2D$. Then $r_{\max}<4D$ and, for
$0<|z|\le D$, telescoping gives
\begin{equation}\label{eq:telescope}
 \sum_{r\le r_{\max}}K_r(z)=K(z)\chi(z/r_{\max})=K(z)\,.
\end{equation}
Each shell satisfies $|\nabla^j K_r|\le C_jr^{-2-j}$ with support in $r/2\le |z|\le 2r$.
Call the range $N^{-c}\le m\le N^c$ the middle range. Throughout, sums over $m$ are dyadic and stop at $r_{\max}$.
For a family of paths~$y$, we set
\begin{equation}
 F_{r,i}(y)(t)=\frac1{\sqrt N}\sum_{j\ne i} K_r(y_i(t)-y_j(t))\,.
\end{equation}

By Proposition~\ref{fixed}, we cannot bound the second moment of the full independent impulse. We remove only the shells $m<N^{-c}$ from its particle sum and put
\begin{equation}\label{eq:trunc-path}
 M_i^\circ(t)=b_0\sum_{m\ge N^{-c}}\int_0^t F_{r,i}(Y)\,\dd u
                  -\int_0^t E_u(Y_i)\,\dd u\,.
\end{equation}
At a fixed time, the expected absolute force of a single omitted shell, before the factor $1/N$, is at most $C\int_{|x|\le2r}|x|^{-2}\dd x\le Cr$. Consequently,
\begin{equation}\label{eq:omit-path}
 \frac1{a_N}\E\big[\|(M_i-M_i^\circ)_i\|_{1,\infty}\big]
 \le \frac{CT}{a_N}\sum_{m<N^{-c}}b_0m
 \le \frac{C N^{-c}}{\sqrt{\log N}}\,.
\end{equation}

\begin{proposition}[Comparison on the full interval]\label{pr:compare}
Let $(\widehat P_i,\widehat Q_i)$ solve
\begin{equation}\label{eq:compare-flow}
 \widehat P_i(t)=\int_0^t\widehat Q_i(u)\,\dd u,\qquad
 \widehat Q_i(t)=\frac{M_i^\circ(t)}{a_N}
       +\int_0^t\nabla E_u(Y_i(u))\widehat P_i(u)\,\dd u\,.
\end{equation}
Then
\begin{equation}\label{eq:compare-path}
 \left\|\frac{\Delta v}{a_N}-\widehat Q\right\|_{p,\infty}
 +\left\|\frac{\Delta x}{a_N}-\widehat P\right\|_{p,\infty}
 \pconv 0\,.
\end{equation}
\end{proposition}

We prove Proposition~\ref{pr:compare} in Section~\ref{s:close}. To see the distinction between the two displacements in~\eqref{eq:exact-split}, consider the linear term on one shell, in units of~$b_0$. It is
\begin{equation}
 \left(\frac1N\sum_{j\ne i}\nabla K_r(Y_i-Y_j)\right)P_i^N
 -\frac1N\sum_{j\ne i}\nabla K_r(Y_i-Y_j)P_j^N\,.
\end{equation}
For the first term, we need a law of large numbers for a row sum. For the second, we need cancellation in the action of the matrix. We shall first use the centering of the limiting displacement for~$\widehat P$ conditional on the initial phase, which follows from Proposition~\ref{pr:proxy}. Using it for the actual displacement at this stage would presuppose the conclusion.

\subsubsection*{Subdivision in time}
For a path $g$ on $J$, set $\omega_J g=\sup_{u,v\in J}|g(u)-g(v)|$. For a primitive vanishing at the left endpoint, its supremum in absolute value is between $\omega_J g/2$ and $\omega_J g$.

We subdivide~$[0,T]$ and, when needed, $[s,s+h]$ dyadically. For either root interval, let~$H$ denote its length and~$d$ the length of a cell at a given level. We stop each subdivision when~$N^{-.02}\le d<2N^{-.02}$. For quantities~$g_{Ji}$ indexed by cells of length~$d$, we write
\begin{equation}
 \|g\|_{q,d}^q=\frac dH\sum_{|J|=d}\frac1N\sum_i |g_{Ji}|^q\,.
\end{equation}
We suppress the dependence on the root interval in the notation. We shall bound
\begin{equation}\label{norm}
 A=1+\max_{H,d}d^{-\gamma}\|\omega_J Z\|_{p,d}\,.
\end{equation}
In particular, $\|D\|_p\le C A$. Only the oscillation of the
\emph{error} enters~\eqref{norm}.

For a cell $J$ starting at $u$, let $(Y_i^J,U_i^J)$ be the Vlasov
trajectory from $(X_i(u),V_i(u))$ at $u$. Throughout $J$,
\begin{align}
 \sqrt N\sup_J|X_i-Y_i^J|&\le C d(\omega_J Z_i+dD_i),\notag\\
 \sqrt N\sup_J|V_i-U_i^J|&\le C(\omega_J Z_i+dD_i)\,.\label{restart}
\end{align}

Indeed, by Lipschitz continuity of the Vlasov flow, the restarted characteristic differs from the original one by at most $Cb_0 D_i$. Since $V_i(u)=U_i^J(u)$, for $t\in J$,
\begin{align}
 \sqrt N(V_i-U_i^J)(t)
 &= Z_i(t)-Z_i(u)+\sqrt N\int_u^t\big(E_w(Y_i)-E_w(Y_i^J)\big)\,\dd w,\notag\\
 \sqrt N\,|V_i(t)-U_i^J(t)|
 &\le \omega_J Z_i+C dD_i\,.
\end{align}
Integration gives the position bound. Subtracting the two comparisons with the actual trajectory gives the same bounds, with a larger constant, for the difference of the characteristics restarted at the left endpoints of~$J$ and of either half of~$J$, respectively.

\begin{lemma}[Independent samples at the subdivision times]\label{sub:samples}
On an extension of the original probability space, we can choose a sample of law $f_u^{\otimes N}$ for each distinct left endpoint~$u$. At zero, we keep the original sample. With probability tending to one, at each positive endpoint at most $N^{.80}$ labels differ from the actual phases there.
\end{lemma}

\begin{proof}

We recall the likelihood comparison of~\cite[proof of Proposition 4.3,
Steps 1--2]{HL} for the event~\eqref{eq:HL}. At time $u$, let $z_i$ and
$z_i^0$ denote the actual phase and the phase of the original Vlasov
trajectory, respectively. On the image of $\mathcal G$ under the
Newtonian flow, the conditional joint density of the $z_i$ equals
$\Prob(\mathcal G)^{-1}\prod_i f_u(z_i^0)$ by volume preservation
and Vlasov transport. It vanishes off this image. We fix a bounded box in phase space
$\mathcal D$ containing both sets of phases and the supports of the
$f_u$, and put
\begin{equation}
 \eta=N^{(-1+\varepsilon)/2},\qquad
 R_u=\frac{f_u+\eta\ind_{\mathcal D}}{1+\eta|\mathcal D|},\qquad
 c_f^2=\tfrac12\sup_u\|\nabla^2 f_u\|_\infty\,.
\end{equation}
Minimizing the quadratic Taylor upper bound for the nonnegative
function $f_u$ gives $|\nabla f_u|^2\le 4c_f^2 f_u$. Hence, on this image,
\begin{align}
 f_u(z_i^0)&\le(\sqrt{f_u(z_i)}+c_f D_i/\sqrt N)^2
 \le (f_u(z_i)+\eta)(1+c_f^2 D_i^2/(N\eta)),\notag\\
 \frac{\dd\Law((z_i)_i\mid\mathcal G)}{\dd R_u^{\otimes N}}
 &\le 2\exp\!\left(N\eta|\mathcal D|
       +\frac{c_f^2}{N\eta}\sum_i D_i^2\right)
 \le 2\exp(CN\eta)
\end{align}
by~\eqref{eq:coarse}. Thus, the relative entropy with respect to this
product is at most $CN^{(1+\varepsilon)/2}$.
We now use Marton's coupling argument~\cite{Marton}, in the form of~\cite[(2.284)--(2.285)]{R}. We write~$\mu$ for the joint law of the phases at~$u$ given~$\mathcal G$, and~$g_i$ for the conditional density of~$z_i$ given~$z_1,\ldots,z_{i-1}$ under~$\mu$. Given both samples up to step~$i-1$, we set
\begin{equation}
 h_i=\min(g_i,f_u)\,,\qquad \delta_i=1-\int h_i=d_{\TV}(g_i,f_u)\,.
\end{equation}
Draw~$(z_i,\bar z_i)$ from the probability measure
\begin{equation}
 h_i(z)\,\dd z\,\delta_z(\dd\bar z)+
 \frac{(g_i-h_i)(z)(f_u-h_i)(\bar z)}{\delta_i}\,\dd z\,\dd\bar z\,,
\end{equation}
omitting the second term if~$\delta_i=0$. Both remainders have mass~$\delta_i$ and their product at the same point vanishes. Thus, the conditional probability of disagreement is~$\delta_i$. The first conditional density is~$g_i$ and the second is always~$f_u$, so the two samples have laws~$\mu$ and~$f_u^{\otimes N}$.

We denote relative entropy by~$H(\cdot\mid\cdot)$. Factoring the density of~$\mu$ into its successive conditional densities gives
\begin{equation}
 H(\mu\mid R_u^{\otimes N})
 =\sum_i\E_\mu\left[\log\frac{g_i(z_i)}{R_u(z_i)}\right]
 =\sum_i\E_\mu[H(g_i\mid R_u)]\,.
\end{equation}
By the triangle inequality, Pinsker's inequality and Cauchy--Schwarz,
\begin{align}
 \E\big[\#\{i:z_i\ne\bar z_i\}\mid\mathcal G\big]
 &=\sum_i\E_\mu[d_{\TV}(g_i,f_u)]\notag\\
 &\le Nd_{\TV}(R_u,f_u)+\sum_i\E_\mu\left[\sqrt{\tfrac12 H(g_i\mid R_u)}\right]\notag\\
 &\le\frac{N\eta|\mathcal D|}{1+\eta|\mathcal D|}
       +\sqrt{\frac N2H(\mu\mid R_u^{\otimes N})}
 \le CN^{3/4+\varepsilon/4}\,.
\end{align}
Here, the bound for~$d_{\TV}(R_u,f_u)$ is the weight of the uniform component in~$R_u$. To recall the entropy inequality, put~$A_i=\{g_i>R_u\}$, $s=\int_{A_i}g_i$ and~$t=\int_{A_i}R_u$. For~$0<t<1$, Jensen's inequality on~$A_i$ and its complement gives
\begin{equation}
 H(g_i\mid R_u)\ge s\log\frac st+(1-s)\log\frac{1-s}{1-t}
 \ge 2(s-t)^2=2d_{\TV}(g_i,R_u)^2\,,
\end{equation}
since the middle expression and its first derivative in~$s$ vanish at~$t$, and its second derivative is~$1/(s(1-s))\ge4$. The endpoint cases follow by continuity in~$s$ and absolute continuity of~$g_i$ with respect to~$R_u$.

At each distinct positive endpoint~$u$, we disintegrate the coupling with respect to the actual phases at~$u$. Given the original sample under~$\Prob(\,\cdot\mid\mathcal G)$, we draw independently from the resulting kernels. The marginal law of the comparison sample at~$u$ is~$f_u^{\otimes N}$.

On~$\mathcal G^c$, we draw the samples at positive times from the same product laws. We thus obtain the required unconditional marginals, including the original product law at zero. The probability of failure is bounded by
\begin{equation}
 \Prob(\mathcal G^c)+C N^{.02}\frac{N^{3/4+\varepsilon/4}}{N^{.80}}=o(1)
\end{equation}
by Markov's inequality and a union bound over the two subdivisions.
\end{proof}

We write~$(\bar Y_i^J,\bar U_i^J)$ for the characteristics issued from the comparison sample at the left endpoint~$u$ of~$J$. Transporting this sample back to time zero by the inverse Vlasov flow gives a sample of law~$f_0^{\otimes N}$. Hence, the conditional estimates of Section~\ref{s:proxy} apply on~$J$ with the same constants. The samples at different endpoints need not be independent. We bound the quantity of interest by a sum of nonnegative terms, each involving a single sample, and drop the indicator of successful matching before taking expectations.

\begin{lemma}[Removal of exceptional labels]\label{sub:trim}
With probability tending to one, we can retain a set of labels with omitted fraction at most~$N^{-0.0009}$, simultaneously for both subdivisions. On the retained labels, the following assertions hold.
\begin{enumerate}
\item On every cell, the characteristics restarted from the actual phases and those issued from the comparison sample give the same forces on the middle shells.
\item On the actual paths and on the original independent paths, the particle terms with $m<N^{-c}$ do not contribute.
\item On each subdivision, for every retained~$i$,
\begin{equation}\label{eq:fine-row}
 \sum_{J\ {\rm finest}}\sum_{N^{-c}\le m\le N^c}
 \int_J |F_{r,i}(X)-F_{r,i}(Y^J)|\,\dd u\le N^{-.002}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}

For a comparison sample on a cell of length~$d$, we estimate the number of paths coming within distance~$Cr$ of a given Vlasov characteristic. We claim that this number is at most
\begin{equation}\label{tube}
 C'\log N(1+N r^3+Ndr^2)\,.
\end{equation}
With probability tending to one, the bound holds simultaneously for all Vlasov characteristics issued from a fixed bounded box in phase space, both subdivisions, and all the dyadic radii used below down to~$C^{-1}b_0N^{-c}$. Indeed, we first fix the characteristic. By boundedness of the speeds, a visit implies a separation at most~$C'r$ at one of~$C(1+d/r)$ mesh points. If~$X$ is the number of visiting paths and~$\mu=\E X$, independence and the bound on the spatial density at each fixed time give
\begin{align}
 \mu&\le CN(1+d/r)r^3\,,\notag\\
 \Prob(X>3\mu+B\log N)&\le N^{-B}e^{-3\mu}\E[e^X]
 \le N^{-B}e^{(e-4)\mu}\le N^{-B}\,.
\end{align}
By Lipschitz continuity of the flow, a net of at most~$Cr^{-6}$ initial phases suffices after enlarging the radius by a constant factor. We can continue a characteristic starting inside the cell backwards to its left endpoint. Summing the probabilities over the cells, radii, and net points gives at most
\begin{equation}
 CN^{.02}\log N\,(b_0N^{-c})^{-6}N^{-B}
 =CN^{.02+6(1/2+c)-B}\log N=o(1)
\end{equation}
for~$B>4$. In particular, the choice of the characteristic may now depend on the sample.

In estimating the force on particle~$i$ due to particle~$j$, we shall refer to~$i$ as the \emph{observer} and to~$j$ as the \emph{source}. On each cell, we discard the changed labels and every unchanged observer coming within~$Cb_0N^c$ of a changed source along either~$Y^J$ or~$\bar Y^J$, where~$J$ is the cell under consideration. Both paths of the source are Vlasov characteristics, so the uniform bound~\eqref{tube} applies to each. With~$r=b_0N^c$, we have
\begin{equation}
 Nr^3=N^{-1/2+3c}\,,\qquad Ndr^2=dN^{2c}\,.
\end{equation}
There are at most~$CN^{.02}$ cells and at most~$N^{.80}$ changed labels per cell. Thus, by~\eqref{tube}, the total fraction discarded is at most
\begin{equation}
 \frac{CN^{.02}N^{.80}}N\log N\big(1+N^{-1/2+3c}+TN^{2c}\big)
 \le C'N^{.02+.80+2c-1}\log N\,.
\end{equation}
On the remaining rows, the forces on the middle shells agree along~$Y^J$ and~$\bar Y^J$, since the changed sources contribute to neither sum.

At the finest level, we discard all labels with~$D_j>N^{.014}$. For each such source, we also discard the particles that come within~$Cb_0N^c$ of~$X_j$ or~$Y_j^J$ at any time in a cell~$J$ of the finest subdivision. Since~$\omega_J Z_i\le2\sup_{t\le T}|Z_i(t)|\le2D_i$ and~$d<2N^{-.02}$, we obtain from~\eqref{restart}, for~$D_i\le N^{.014}$,
\begin{equation}
 \sup_J|X_i-Y_i^J|\le Cb_0d(2+d)D_i\le C'b_0N^{-.006}\,.
\end{equation}
To apply~\eqref{tube} to the trajectory~$X_j$, we divide~$J$ into~$\lceil dD_j/N^c\rceil$ equal intervals~$I$ and restart the Vlasov characteristic at each left endpoint. Then
\begin{equation}
 \sup_I|X_j-Y_j^I|\le Cb_0 |I|D_j\le Cb_0N^c\,.
\end{equation}

For each remaining particle, the restarted characteristic agrees with the comparison path. We apply~\eqref{tube} at radius $C b_0N^c$, where $Nr^3+Ndr^2=o(1)$ on the finest cells. By~\eqref{eq:coarse}, the fraction removed is at most
\begin{align}
 \frac{C\log N}N\sum_{D_j>N^{.014}}\left(N^{.02}+\frac{D_j}{N^c}\right)
 &\le C\log N\,N^\varepsilon(N^{.02-.028}+N^{-.014-c})\,.
\end{align}

Finally, we discard a row if another comparison path comes within~$Cb_0N^{-c}$ of it on any finest cell or in the original sample on~$[0,T]$. With~$r=b_0N^{-c}$, the expected fraction discarded is at most
\begin{equation}
 CN\left(r^3+Tr^2+\sum_{J\ {\rm finest}}(r^3+|J|r^2)\right)
 \le C\big(N^{-2c}+N^{.02-1/2-3c}\big)\,.
\end{equation}
By Markov's inequality, this fraction is at most~$N^{-.001}$ with probability tending to one. If a remaining observer~$i$ comes within~$2r$ of a source~$j$ on a finest cell~$J$, then~$D_j\le N^{.014}$ by the preceding exclusion. At the time of the visit,
\begin{equation}
 |Y_i^J-Y_j^J|\le |X_i-X_j|+Cb_0N^{-.006}\le 3r\,.
\end{equation}
The first exclusion rules this out for a changed source and the last one for a matched source. This proves the second assertion.

For a row still retained, let~$e_i$ be the sum over both subdivisions of the left-hand side of~\eqref{eq:fine-row}. We set~$e_i=0$ on the discarded rows and on failure of the preceding estimates. Since~$|(X_i-X_j)-(Y_i^J-Y_j^J)|\le Cb_0N^{-.006}$ for every contributing pair on~$J$, the mean value theorem gives
\begin{equation}
 e_i\le CN^{-.006}\sum_{J\ {\rm finest}}\sum_{N^{-c}\le m\le N^c}
 \int_J\frac1N\sum_{j\ne i}r^{-3}\ind_{\{|\bar Y_i^J-\bar Y_j^J|\le4r\}}\,\dd t\,.
\end{equation}
Here, $b_0/\sqrt N=1/N$ and changed sources are excluded. We can take the expectation of each summand on the right under its original product law. By boundedness of the spatial density,
\begin{align}
 \E\left[\frac1N\sum_i e_i\right]
 &\le CN^{-.006}\sum_{J\ {\rm finest}}|J|\sum_{N^{-c}\le m\le N^c}1
 \le C'N^{-.006}\log N\,,\notag\\
 \Prob\left(\frac1N\#\{i:e_i>N^{-.002}\}>N^{-.002}\right)
 &\le N^{.004}\E\left[\frac1N\sum_i e_i\right]\le CN^{-.002}\log N=o(1)\,.
\end{align}
Discarding these last rows proves~\eqref{eq:fine-row}. Including the exclusions on both subdivisions, the total omitted fraction is at most
\begin{equation}
 C\log N\left(N^{.02+.80+2c-1}+N^\varepsilon(N^{.02-.028}+N^{-.014-c})\right)
 +N^{-.001}+N^{-.002}\le N^{-.0009}
\end{equation}
for large~$N$, as desired.
\end{proof}

\subsection{The matrix of force derivatives integrated in time}\label{s:op}

We now estimate the signed matrix in the linear approximation. Its entries can be large at a given time, and the vector to which we apply it will depend on the configuration. After integrating in time, we shall use the cancellation~$\int\nabla K_r=0$. It suffices to treat one scalar entry of the derivative. For one of the samples of Lemma~\ref{sub:samples}, let
\begin{equation}
 H_{ij}(t)=\nabla K_r(Y_i-Y_j)\,\psi_{ij}(t),\qquad H_{ii}=0\,.
\end{equation}
If~$r\ge m^{-1/2}$, we set~$\psi_{ij}=1$. Otherwise, we set~$v=m^{-2/5}$ and
$\psi_{ij}=1-\chi((U_i-U_j)/v)$. Assume $m\ge(\log N)^{10}$.
Here, $Y,U$ refer to the independent paths in the sample under consideration.

\begin{lemma}[The integrated derivative and its row sums]\label{op}
Simultaneously for all samples, such shells, and subintervals $J$ of
their cells, with probability tending to one, the following estimates hold.
The absolute row and column sums, divided by $N$, of $\int_J H\,dt$
are bounded by $C(|J|+m^{-1})$, also with absolute values inside the
integral. This positive estimate holds with $|\nabla K_r|$ replaced by
$C r^{-3}\ind_{|Y_i-Y_j|\le C r}$ and the velocity threshold reduced
by any fixed factor. Let $B_r=r^{1/8}+m^{-1/4}$. Then
\begin{align}
 \left\|N^{-1}\int_J H(t)\dd t\right\|_{2\to2}&\le CB_r,\label{op2}\\
 \max_i\left|\frac1N\sum_j\int_J H_{ij}(t)\dd t
       -\int_J(\nabla K_r*\rho_t)(Y_i(t))\dd t\right|&\le C m^{-1/4}\,.
 \label{rowop}
\end{align}
In particular, for $1\le q\le2$ and a vector $g$ constant in time but otherwise arbitrary,
\begin{equation}\label{opmax}
 \left\|\sup_{I\subset J}
 \left|\frac1N\int_I H(t)g\dd t\right|\right\|_q
 \le C\min\big\{|J|+m^{-1}, B_r^{1-1/q}\big\}\|g\|_q\,.
\end{equation}
The supremum is over intervals and is inside the label norm.

All constants may be chosen independently of the cell and shell.
\end{lemma}

\begin{proof}
For a fixed pair, the positive integral before division by~$N$ is at
most $L_r=C r^{-3}$ in the first case and $L_r=C r^{-2}/v$ otherwise.
Indeed, two visits to the ball a time $\tau$ apart imply
$\tau |U_i-U_j|\le Cr$ at the earlier visit by~\eqref{eq:two-visits}. Consequently,
\begin{equation}
 \frac{L_r}N\le C
 \begin{cases}
  m^{-2}r^{-1}\le m^{-3/2},&r\ge m^{-1/2},\\
  m^{-2}v^{-1}=m^{-8/5},&r<m^{-1/2}\,.
 \end{cases}
\end{equation}
We fix the interval~$J$ and condition on the path of particle~$i$. For each of the other paths, we write~$A_j$ for the positive integral above and~$T_j$ for the integral of the corresponding signed entry. Boundedness of the spatial density gives
\begin{equation}
 \E_i[A_j]\le C|J|\,,\qquad
 \E_i[|T_j|^2]\le\E_i[A_j^2]\le L_r\E_i[A_j]\le CL_r\,.
\end{equation}
We apply~$e^x\le1+(e-1)x$ to~$A_j/L_r$. By conditional independence, for any~$B>0$,
\begin{align}
 \E_i\exp\left(\sum_{j\ne i} A_j/L_r\right)&\le\exp(CN|J|/L_r)\,,\notag\\
 \Prob_i\left(\frac1N\sum_{j\ne i}A_j>C|J|+\frac{BL_r\log N}N\right)&\le N^{-B}\,.
\end{align}
For the signed sum, Bernstein's inequality similarly gives
\begin{equation}
 \Prob_i\left(\left|\frac1N\sum_{j\ne i}(T_j-\E_i[T_j])\right|>
 C_B\left(\sqrt{\frac{L_r\log N}N}+\frac{L_r\log N}N\right)\right)\le 2N^{-B}\,.
\end{equation}
When the cutoff is used, the removed part of the mean at each time is bounded by
\begin{equation}
 Cr^{-3}\int_{|x-Y_i|\le 2r}\int_{|w-U_i|\le2v}f_t(x,w)\,\dd w\,\dd x
 \le Cv^3=Cm^{-6/5}\,.
\end{equation}
Omitting the diagonal changes the mean by at most~$C/N$. Since~$m\ge(\log N)^{10}$ and~$m\le C\sqrt N$, we have
\begin{equation}
 \frac{L_r\log N}N\le Cm^{-7/5}\,,\qquad
 \sqrt{\frac{L_r\log N}N}+\frac{L_r\log N}N+m^{-6/5}+\frac1N\le Cm^{-1/4}\,.
\end{equation}
We use a time mesh of spacing~$N^{-4}$ for both endpoints of~$J$. The error per averaged row is at most~$Cr^{-3}N^{-4}\le CN^{-5/2}$. Taking~$B$ sufficiently large and summing over mesh points, labels, samples, and shells proves the positive bounds and~\eqref{rowop}. Interchanging the two labels gives the column bound.

\subsubsection*{The continuum operator}
We work on the probability space of a single initial phase. For a function~$g$ of this phase, we denote by~$\mathcal B_tg$ the density of the image under~$Y(t)$ of the initial law weighted by~$g$. By duality,
\begin{align}
 \int_{\R^3}(\mathcal B_t g)(x)\phi(x)\,\dd x
 &=\E[g\,\phi(Y(t))]\,,\qquad \mathcal B_t^*\phi=\phi(Y(t))\,,\notag\\
 \|\mathcal B_t^*\phi\|_2^2
 &=\int_{\R^3}|\phi(x)|^2\rho_t(x)\,\dd x
 \le\|\rho_t\|_\infty\|\phi\|_2^2\,.
\end{align}
We write~$D_r$ for convolution with one entry of~$\nabla K_r$. By Young's inequality, $\|D_r\|_{2\to2}\le\|\nabla K_r\|_1\le C$.

Without the speed cutoff, the integrated kernel defines the operator $S=\int_J \mathcal B_t^* D_r\mathcal B_t\,\dd t$. In the product with its adjoint, two different times occur. More precisely,
\begin{align}
 SS^*&=\int_J\int_J \mathcal B_t^*(D_r\mathcal B_t\mathcal B_u^*)D_r^*\mathcal B_u\,\dd t\dd u,\notag\\
 \|S\|_{2\to2}^2&\le C\int_J\int_J\|D_r\mathcal B_t\mathcal B_u^*\|_{2\to2}\,\dd t\dd u\,.
\end{align}

The kernel of~$\mathcal B_t\mathcal B_u^*$ is the joint density~$q_{t,u}(x,y)$ of the two positions. To use cancellation in~$D_r$, we need its derivative in~$x$. For fixed~$y$ at time~$u$, we set~$\tau=|t-u|>0$ and~$\sigma=\operatorname{sgn}(t-u)$. We denote by~$\mathcal Y(a)$ the position at time~$u+\sigma a$ of the Vlasov characteristic with phase~$(y,w)$ at~$u$. For~$J_a=D_w\mathcal Y(a)$ and~$D_E=\sup_s\|\nabla E_s\|_\infty$, the argument for~\eqref{eq:Q} gives
\begin{equation}
 \|J_a\|\le2a\,,\qquad \|J_a-\sigma a I\|\le D_Ea^3\qquad(0\le a\le\tau)\,.
\end{equation}
Differentiating once more, we find, with the derivatives of the field evaluated at~$(u+\sigma b,\mathcal Y(b))$,
\begin{align}
 D_w^2\mathcal Y(a)&=\int_0^a(a-b)\big(\nabla E\,D_w^2\mathcal Y(b)+\nabla^2E[J_b,J_b]\big)\,\dd b\,,\notag\\
 \sup_{a\le\tau}\|D_w^2\mathcal Y(a)\|
 &\le \frac{D_E\tau^2}2\sup_{a\le\tau}\|D_w^2\mathcal Y(a)\|
       +4\|\nabla^2 E\|_\infty\int_0^\tau(\tau-b)b^2\,\dd b\notag\\
 &\le \frac1{128}\sup_{a\le\tau}\|D_w^2\mathcal Y(a)\|+\frac{\|\nabla^2 E\|_\infty}3\tau^4\,.
\end{align}
In particular, $\|D_wJ_\tau\|\le C\tau^4$ in either time order.

The map~$w\mapsto(\mathcal Y(\tau)-y)/(\sigma\tau)$ differs from the identity by a map of Lipschitz constant at most~$D_E\tau^2\le1/64$. By contraction, there is a unique~$w=w(x,y)$ with~$\mathcal Y(\tau)=x$. Changing variables from~$w$ to~$x$ gives
\begin{equation}
 q_{t,u}(x,y)=\frac{f_u(y,w(x,y))}{|\det J_\tau|}\,,\qquad
 D_xw=J_\tau^{-1}\,,\qquad \|J_\tau^{-1}\|\le C/\tau\,.
\end{equation}
Since~$\partial_{w_k}\log|\det J_\tau|=\tr(J_\tau^{-1}\partial_{w_k}J_\tau)$, we obtain
\begin{align}
 |\nabla_x q_{t,u}(x,y)|
 &\le C\tau^{-3}\|J_\tau^{-1}\|\left(\|\nabla_w f_u\|_\infty+
 \|f_u\|_\infty\|J_\tau^{-1}\|\,\|D_wJ_\tau\|\right)\notag\\
 &\le C\tau^{-4}(1+\tau^3)\le C'\tau^{-4}\,.
\end{align}
In the kernel of~$D_r\mathcal B_t\mathcal B_u^*$, we may now subtract the value of~$q_{t,u}$ at~$x$. Indeed,
\begin{align}
 \left|\int\partial_a K_r^b(z)\big(q_{t,u}(x-z,y)-q_{t,u}(x,y)\big)\,\dd z\right|
 &\le C\tau^{-4}\int |z|\,|\nabla K_r(z)|\,\dd z
 \le Cr\tau^{-4}\,.
\end{align}
The supports in $x,y$ are uniformly bounded. Schur's test and the separate operator bounds give
\begin{align}
 \|D_r\mathcal B_t\mathcal B_u^*\|_{2\to2}&\le C\min(1,r\tau^{-4}),\notag\\
 \|S\|_{2\to2}^2&\le C\left(r^{1/4}+r\int_{r^{1/4}}^\infty \tau^{-4}\,\dd\tau\right)
 \le Cr^{1/4}\,.
\end{align}
When~$r<m^{-1/2}$, the absolute row integral of the part removed by the velocity cutoff is bounded by
\begin{align}
 \int_J\int_{\R^6}
 |\nabla K_r(Y(t)-y)|\ind_{\{|U(t)-w|\le2v\}}f_t(y,w)\,\dd y\,\dd w\,\dd t
 &\le C|J|\,\|\nabla K_r\|_1v^3\le Cv^3\,.
\end{align}
The same bound holds for the column integral. Thus, by Schur's test, restoring the cutoff changes the operator norm by at most~$Cv^3=Cm^{-6/5}$.

\subsubsection*{Sampling the kernel}
We write~$k(z,w)$ for the integrated signed kernel on two phases and~$\mu$ for the law of one phase at the start of the cell. The absolute row and column integrals of~$k$ are at most~$C$, its supremum at most~$L_r$, and the norm of its integral operator on~$L^2(\mu)$ at most~$C(r^{1/8}+m^{-6/5})$. Consider two independent samples of at most~$N$ phases each. For every~$a>0$, we can choose~$C_a$ so that, with probability at least~$1-N^{-a}$ for all sufficiently large~$N$, the Euclidean operator norm of the rectangular matrix~$(k(z_i,w_j)/N)_{ij}$ is at most
\begin{equation}\label{sample}
 C_a\left(\|k\|_{2\to2}+\sqrt{L_r\log N/N}\right)+N^{-3}\,.
\end{equation}

We first reduce the estimate to finite dimension. By the variational equation,
\begin{equation}
 \|\nabla k\|_\infty\le C(r^{-4}+r^{-3}v^{-1})\le CN^2\,,
\end{equation}
omitting the second term without a velocity cutoff. Here, $r\ge N^{-1/2}$
and $v^{-1}\le C N^{1/5}$ when present. We partition the fixed box in phase space
into cubes of side $N^{-8}$, omit cubes of zero $\mu$-mass, and choose
one point of the support in each remaining cube. Let
$\widetilde k$ denote the kernel evaluated at the two representatives. The
functions $\ind_{D_a}/\sqrt{\mu(D_a)}$ indexed by these cubes $D_a$
form an orthonormal basis of the
space of step functions, of dimension at most $CN^{48}$. We have
\begin{align}
 \|\widetilde k-k\|_\infty&\le CN^{-6},&
 \|\widetilde k\|_{2\to2}&\le\|k\|_{2\to2}+CN^{-6},\notag\\
 \int|\widetilde k(z,w)|^2\dd\mu(w)
 &\le L_r\int|\widetilde k(z,w)|\dd\mu(w)\le C L_r\,.
\end{align}
The corresponding column bound follows in the same way.

For independent positive semidefinite matrices $0\le A_i\le L I$
in dimension~$D$, we set~$\mu_*=\|\sum_i\E A_i\|$. If $\mu_*=0$,
taking traces gives $A_i=0$ almost surely. Otherwise, for $t\ge\mu_*$,
the matrix Chernoff bound~\cite[Theorem~5.1.1, (5.1.6)]{Tropp} gives
\begin{align}
 \Prob\!\left(\left\|\sum_i A_i\right\|\ge t\right)
 &\le D e^{-\mu_*/L}\left(\frac{e\mu_*}t\right)^{t/L}\notag\\
 &\le D N^{-B},\qquad t=e^2\mu_*+BL\log N\,.
\end{align}
Indeed, $e\mu_*/t\le e^{-1}$ for this choice of~$t$. To prove~\eqref{sample}, we take~$B=a+50$ both here and in the scalar exponential bound. Since the dimensions and the number of representatives are at most~$CN^{48}$, the exceptional probabilities in the three estimates below sum to at most~$CN^{48}N^{-a-50}\le N^{-a}$ for large~$N$.

In the following sampling argument, both label spaces carry the
Euclidean inner product. This leaves the operator norm of the matrix
unchanged, since the same normalization applies on both sides.
We apply the preceding bound on the space of step functions to
$\widetilde k(z_i,\cdot)\otimes\widetilde k(z_i,\cdot)/N$ with
$L=CL_r/N$. For $A:g\mapsto
(N^{-1/2}\langle\widetilde k(z_i,\cdot),g\rangle)_i$, we obtain
\begin{equation}
 \|A^*A\|\le C(\|\widetilde k\|_{2\to2}^2+L_r\log N/N)\,,
\end{equation}
since the sum of the means has norm at most $\|\widetilde k\|_{2\to2}^2$.
By the positive exponential bound above and a union bound over the
representatives, $N^{-1}\sum_i|\widetilde k(z_i,w)|\le C$ uniformly
in $w$. Thus, conditionally on these rows, the independent columns
$u_j=(\widetilde k(z_i,w_j)/N)_i$ satisfy
\begin{equation}
 |u_j|^2\le CL_r/N,\qquad
 \left\|\sum_j\E[u_j\otimes u_j\mid (z_i)_i]\right\|
 \le \|AA^*\|=\|A^*A\|\,.
\end{equation}
A second application to $u_j\otimes u_j$ bounds the squared norm of the
rounded matrix. Taking square roots gives~\eqref{sample}, since undoing
the rounding changes the matrix norm by at most $CN^{-6}$ by the row
and column sums.

It remains to use the same sample for both indices. We partition the labels into two classes by tossing an independent fair coin for each label. Let~$A$ denote the square matrix with zero diagonal and~$P_1,P_2$ the projections onto the two classes. Each ordered pair of distinct indices belongs to the block selected by~$P_1$ and~$P_2$ with probability~$1/4$. Hence,
\begin{equation}
 A=4\E_{\rm split}[P_1AP_2\mid (z_i)_i]\,.
\end{equation}
For each fixed partition, the samples in the two classes are independent. With the constant~$C_{a+10}$ in~\eqref{sample}, the probability of failure is at most~$N^{-a-10}$. Averaging over the partitions and applying Markov's inequality, we obtain
\begin{equation}
 \Prob\!\left(\Prob_{\rm split}\!\left(\text{\eqref{sample} fails}\mid(z_i)_i\right)>N^{-10}\right)
 \le N^{10}N^{-a-10}=N^{-a}\,.
\end{equation}
On the partitions for which~\eqref{sample} fails, we use~$\|P_1AP_2\|\le L_r$. Thus, outside an event of probability at most~$N^{-a}$,
\begin{equation}
 \|A\|\le C\left(r^{1/8}+m^{-6/5}+\sqrt{L_r\log N/N}+N^{-3}+N^{-10}L_r\right)\le CB_r\,.
\end{equation}
Taking~$a$ sufficiently large and summing over the same time mesh, samples, and shells, we obtain~\eqref{op2}.

\subsubsection*{A different interval in each row}

Let $J=[u_0,u_1]$. For $B_r<1$, we partition $J$ by points $u_0=t_0<\cdots<t_n=u_1$ with $t_{\ell+1}-t_\ell\le B_r$ and $n\le C/B_r$. Squaring~\eqref{op2} and summing over the grid points, we obtain
\begin{align}
 \left\|\max_{\ell\le n}\left|\frac1N\int_{u_0}^{t_\ell} H(t)g\,\dd t\right|\right\|_2^2
 &\le\sum_{\ell=1}^n\left\|\frac1N\int_{u_0}^{t_\ell} H(t)g\,\dd t\right\|_2^2
 \le C n B_r^2\|g\|_2^2\,.
\end{align}
Between grid points, we take absolute values entrywise. By the positive row and column estimates,
\begin{align}
 \left\|\max_{\ell<n}\frac1N\int_{t_\ell}^{t_{\ell+1}} |H(t)|\,|g|\,\dd t\right\|_2^2
 &\le C n (B_r+m^{-1})^2\|g\|_2^2\le C B_r\|g\|_2^2\,.
\end{align}
Since every interval integral is the difference of two integrals starting at $u_0$, the maximal operator has $L^2$ norm at most $C\sqrt{B_r}$.
The $L^1$ bound of the maximal operator is $C$ by absolute column sums.

We may choose the interval and the sign separately in each row. Every resulting linear operator has the two bounds just proved. Interpolating with weight $2(1-1/q)$ on the $L^2$ estimate gives $(B_r^{1/2})^{2(1-1/q)}=B_r^{1-1/q}$. The positive bounds give $C(|J|+m^{-1})$ directly, which also suffices for $B_r\ge1$. This proves~\eqref{opmax}.
\end{proof}

We record how to apply this result to a displacement varying in time. Let $J=[u_0,u_1]$ and let $g$ be absolutely continuous. For $I\subset J$, Fubini's theorem gives
\begin{align}
 \int_I H(t)g(t)\,\dd t
 &=\left(\int_I H(t)\,\dd t\right)g(u_0)
 +\int_J\left(\int_{I\cap[u,u_1]}H(t)\,\dd t\right)\dot g(u)\,\dd u\,.
\end{align}
Taking the supremum on each row before the label norm and using Minkowski's inequality, we obtain
\begin{align}
 &\left\|\sup_{I\subset J}\left|\frac1N\int_I H(t)g(t)\,\dd t\right|\right\|_q\notag\\
 &\le C\min\{|J|+m^{-1}, B_r^{1-1/q}\}
 \left(\|g(u_0)\|_q+\int_J\|\dot g(u)\|_q\,\dd u\right)\,.\label{eq:time-coeff}
\end{align}
In particular, the estimate applies to a vector restricted to a random set of labels fixed throughout~$J$. The same identity applies to the diagonal matrix of row errors in~\eqref{rowop}, with factor $C m^{-1/4}$.

\subsection{The change in the impulse under subdivision}\label{s:middle}

We use the set $G$ constructed in the proof of Lemma~\ref{sub:trim}, or any further restriction of it. We set~$G=\varnothing$ if any of the simultaneous comparisons or matrix estimates fails. Let $J$ be a cell of length $d$ with children $J_1,J_2$. For $t\in J_\ell$, write $F_r^{\rm ch}(t)=F_r(Y^{J_\ell})(t)$ and put
\begin{equation}
 E_{Ji}(m)=\ind_{\{i\in G\}}\sup_{w\in J}
 \left|\int_{\inf J}^w\big(F_{r,i}^{\rm ch}-F_{r,i}(Y^J)\big)\,\dd t\right|\,.
\end{equation}
Let~$I$ be a cell of length~$d_0$ in the same subdivision and let~$d\le d_0$ be a parent mesh. For~$s,t\in I$ with~$s<t$ and~$i\in G$, we have
\begin{align}
 &\left|\sum_{\substack{J\subset I\\ |J|=d}}
 \int_{J\cap[s,t]}\big(F_{r,i}^{\rm ch}-F_{r,i}(Y^J)\big)(w)\,\dd w\right|
 \le 2\sum_{\substack{J\subset I\\ |J|=d}} E_{Ji}(m)\,.
\end{align}
Indeed, on each nonempty intersection, we subtract two values of the primitive starting at~$\inf J$. This is why we took the supremum separately on each~$J$. By Jensen's inequality for the~$d_0/d$ cells,
\begin{equation}\label{eq:mesh-cost}
 \left\|2\sum_{J\subset I,\ |J|=d}E_{Ji}(m)\right\|_{p,d_0}
 \le 2\frac{d_0}d\|E(m)\|_{p,d}\,.
\end{equation}
Thus, a bound of order $d$ leaves a contribution at every level. A gain of $d^\kappa$, however small, suffices since
\begin{equation}
 \sum_{j\ge0}2^j(2^{-j}d_0)^{1+\kappa}
 =\frac{d_0^{1+\kappa}}{1-2^{-\kappa}}\,.
\end{equation}

\begin{lemma}[Change of the impulse under bisection]\label{le:bisect}
Let $a=(p-1)/100$, $\theta_*=(1+p\theta)/2$ and $\kappa=10^{-9}$. For $(\log N)^{10}\le m\le N^c$ and any parent mesh~$d$,
\begin{align}
 \|E(m)\|_{1,d}&\le L''_{dm}m^{-a}A^p,\label{strongm}\\
 \|E(m)\|_{p,d}&\le C_{dm}d^{1+10^{-7}}m^{-10^{-19}}A^{\theta_*},
 \qquad \sup_{d,m}\E[L''_{dm}+C_{dm}]\le C\,.\label{eq:single-m}
\end{align}
For the entire middle range, simultaneously on both subdivisions,
\begin{equation}\label{mid}
 \sum_{N^{-c}\le m\le N^c}\|E(m)\|_{p,d}
 \le C_N(1+\log\log N)d^{1+\kappa}A^{\theta_*},
 \qquad C_N=O_{\Prob}(1)\,.
\end{equation}
\end{lemma}

The first estimate gains a power of $m$ at the expense of a power of~$A$ greater than one. In the second estimate, we need $\theta_*<1$ to bound $A$ itself. We shall use~\eqref{strongm} again in Section~\ref{sub:slow} and both estimates for one shell in Section~\ref{sub:intermediate}.

\begin{proof}
Let~$J'=J_2$ be the right half of~$J$. Since~$J_1$ and~$J$ have the same left endpoint, $Y^{J_1}=Y^J$ on~$J_1$. Consequently,
\begin{equation}
 E_{Ji}(m)=\ind_{\{i\in G\}}\sup_{w\in J'}
 \left|\int_{\inf J'}^w\big(F_{r,i}(Y^{J'})-F_{r,i}(Y^J)\big)\,\dd t\right|\,.
\end{equation}
We shall estimate the two impulses separately in the second moment. To gain a power of~$d$ in the first moment, we shall estimate their difference before summing over the sources.

We fix an independent comparison sample on a cell~$J$ of length~$d$ and denote its paths by~$Y$. Conditionally on the path of particle~$i$ in this sample, Lemma~\ref{le:occ} gives, for~$j\ne i$,
\begin{equation}
 \E_i\!\left[\left(\int_J|K_r(Y_i-Y_j)|\,\dd t\right)^2\right]
 \le Cr^{-4}\E_i[\mathsf T_{2r}(J)^2]\le Cd\,.
\end{equation}
By oddness, the contribution to the mean from one source satisfies
\begin{equation}
 \left|\int K_r(y)\big(\rho_t(x-y)-\rho_t(x)\big)\,\dd y\right|
 \le \|\nabla\rho_t\|_\infty\int |K_r(y)|\,|y|\,\dd y\le Cr^2\,.
\end{equation}
Applying~\eqref{eq:max-two} conditionally on this path and adding back the mean, we obtain
\begin{equation}\label{eq:cellsecond}
 \E_i\!\left[\sup_{w\in J}\left|\int_{\inf J}^w F_{r,i}(Y)\,\dd t\right|^2\right]
 \le C\left(\frac{N-1}{N}d+Nd^2r^4\right)\le Cd\,,
\end{equation}
since~$\sqrt N r^2\le N^{-.498}$. On~$G$, we may replace~$Y^J$ and~$Y^{J'}$ in~$E_{Ji}(m)$ by~$\bar Y^J$ and~$\bar Y^{J'}$, respectively. Thus,
\begin{equation}
 E_{Ji}(m)^2\le 2\sum_{I\in\{J,J'\}}\sup_{w\in J'}
 \left|\int_{\inf J'}^w F_{r,i}(\bar Y^I)\,\dd t\right|^2\,.
\end{equation}
Each sample restricted to~$J'$ has the law of independent characteristics there. Applying~\eqref{eq:cellsecond} on~$J'$ to each term, we obtain
\begin{equation}\label{two}
 \E[\|E(m)\|_{2,d}^2]\le C d\,.
\end{equation}

\subsubsection*{An estimate without cancellation}

We first bound the difference of the two impulses in terms of the relative speeds in the two samples. For~$I\in\{J,J'\}$, $i\ne j$ and dyadic~$v>0$, set
\begin{align}
 R^I_{ij}(v)&=\frac1{Nr^3}\int_{J'}
 \ind_{\{|\bar Y_i^I-\bar Y_j^I|\le4r\}}
 \ind_{\{v\le|\bar U_i^I-\bar U_j^I|<2v\}}\,\dd t\,,\notag\\
 \mathcal R_{Ji}(v)&=\sum_{I\in\{J,J'\}}\sum_{j\ne i}R^I_{ij}(v)\,.
\end{align}
In all sums over~$v$, we take dyadic~$v$ up to a fixed upper bound for the relative speeds. The times of zero relative speed form a null set almost surely, by Fubini's theorem and absolute continuity. For~$q=p/(p-1)$, we claim that
\begin{align}
 \E\|\mathcal R(v)\|_{1,d}&\le C d v^3,\notag\\
 (\E\|\mathcal R(v)\|_{q,d}^q)^{1/q}
 &\le C_q\left(dv^3+d^\alpha m^{-2/p}v^{-1+4\alpha}\right)\,.
 \label{speed}
\end{align}
We fix~$I$ and condition on the path of~$i$ in its comparison sample. By~\eqref{eq:two-visits}, any two times contributing to~$R^I_{ij}(v)$ are at most~$12r/v$ apart. Hence,
\begin{align}
 R^I_{ij}(v)&\le\frac{12r}{Nr^3v}=\frac{12}{m^2v}\,,\notag\\
 \sum_{j\ne i}\E_i[R^I_{ij}(v)]
 &\le\frac1{r^3}\int_{J'}\int_{|x-\bar Y_i^I(t)|\le4r}
 \int_{|w-\bar U_i^I(t)|<2v} f_t(x,w)\,\dd w\,\dd x\,\dd t\le Cdv^3\,.
\end{align}

For independent $0\le X_j\le L'$ and $\mu=\sum_j\E X_j$, we group the terms in the expansion of the $q$th power by their number of distinct indices. Since $X_j^l\le (L')^{l-1}X_j$,
\begin{equation}
 \E\!\left[\left(\sum_jX_j\right)^q\right]
 \le C_q\sum_{k=1}^q(L')^{q-k}\mu^k
 \le C'_q\big(\mu^q+(L')^{q-1}\mu\big)\,.
\end{equation}
Here, $q=100000001$ is an integer. Taking the~$q$th root of the second term, we obtain
\begin{equation}
 (m^{-2}v^{-1})^{1-1/q}(dv^3)^{1/q}
 = d^\alpha m^{-2/p}v^{-1+4\alpha}\,.
\end{equation}

Applying this calculation conditionally to the independent variables~$R^I_{ij}(v)$ and then averaging over~$i$ and~$J$ proves~\eqref{speed} for each sample. We sum the two bounds by Minkowski's inequality.

For~$t\in J'$, set~$\delta_i(t)=Y_i^{J'}(t)-Y_i^J(t)$ and~$e_{Ji}=C(\omega_J Z_i+dD_i)$. By~\eqref{restart} and~\eqref{norm}, for~$C$ sufficiently large,
\begin{align}
 \sqrt N\sup_{J'}|\delta_i|&\le d e_{Ji}\,,\qquad
 \sqrt N\sup_{J'}|\dot\delta_i|\le e_{Ji}\,,\notag\\
 \|e\|_{p,d}&\le C\big(\|\omega_J Z\|_{p,d}+d\|D\|_p\big)\le C'd^\gamma A\,.
\end{align}
By the size and derivative bounds for~$K_r$,
\begin{equation}
 |K_r(x)-K_r(y)|
 \le Cr^{-3}\big(\ind_{\{|x|\le4r\}}+\ind_{\{|y|\le4r\}}\big)
                 \min\{r,|x-y|\}\,.
\end{equation}
For~$i\in G$ and~$I\in\{J,J'\}$, the exclusion in the proof of Lemma~\ref{sub:trim} gives~$|Y_i^I-Y_j^I|>4r$ whenever~$j$ is not matched on~$I$. We can therefore use the comparison sample in each indicator, keeping the actual displacements in the minimum. It follows that
\begin{align}
 E_{Ji}(m)&\le\sum_v E_{v,Ji}\,,\notag\\
 E_{v,Ji}&\coloneqq C\sum_{I\in\{J,J'\}}\sum_{j\ne i}
 R^I_{ij}(v)\min\{m,d(e_{Ji}+e_{Jj})\}\,.
\end{align}
The first bound on the minimum gives~$\|E_v\|_{1,d}\le Cm\|\mathcal R(v)\|_{1,d}$. Using the second bound and the symmetry~$R^I_{ij}(v)=R^I_{ji}(v)$, we obtain
\begin{align}
 \|E_v\|_{1,d}
 &\le 2Cd\,\frac dH\sum_J\frac1N\sum_i e_{Ji}\mathcal R_{Ji}(v)
 \le C'd^{1+\gamma}A\|\mathcal R(v)\|_{q,d}\,.
\end{align}

There exist nonnegative random variables $L_{dm}$ with uniformly
bounded expectation such that
\begin{equation}\label{one}
 \|E(m)\|_{1,d}/d\le L_{dm}\left[d^{1+\gamma}A+
        d^{(\gamma+\alpha)\nu} A^\nu\right],\qquad \nu=p/(p+2)\,.
\end{equation}
Indeed, set
\begin{equation}
 L_v=\frac{\|\mathcal R(v)\|_{1,d}}{C d v^3}
    +\frac{\|\mathcal R(v)\|_{q,d}}{C_q(dv^3+d^\alpha m^{-2/p}v^{-1+4\alpha})}\,.
\end{equation}
By~\eqref{speed} and H\"older's inequality, $\sup_v\E L_v\le2$. Using~$\min(x,y+z)\le y+\min(x,z)$, we find
\begin{align}
 \frac{\|E_v\|_{1,d}}d
 &\le CL_v\left[d^{1+\gamma}Av^3+
 \min\{mv^3,d^{\gamma+\alpha}A m^{-2/p}v^{-1+4\alpha}\}\right]\notag\\
 &\le CL_v\left[d^{1+\gamma}Av^3+
 (d^{\gamma+\alpha}A)^\nu v^{3(1-\nu)+(-1+4\alpha)\nu}\right]\,.
\end{align}
In the last line, we used~$1-\nu-2\nu/p=0$. Since~$3(1-\nu)+(-1+4\alpha)\nu=3-4/(p+2)>0$, we may take in~\eqref{one}
\begin{equation}
 L_{dm}=C\sum_v L_v\big(v^3+v^{3-4/(p+2)}\big)\,,\qquad
 \E L_{dm}\le 2C\sum_v \big(v^3+v^{3-4/(p+2)}\big)\le C'\,.
\end{equation}

Interpolate on each realization before taking expectations. With
$U_{dm}=\|E(m)\|_{2,d}/\sqrt d$, we obtain from~\eqref{one}, since
$A\ge1$ and $d\le1$,
\begin{align}
 \frac{\|E(m)\|_{p,d}}d
 &\le\left(\frac{\|E(m)\|_{1,d}}d\right)^\theta
       \left(\frac{U_{dm}}{\sqrt d}\right)^{1-\theta}\notag\\
 &\le 2L_{dm}^{\theta}U_{dm}^{1-\theta}
      d^{\theta(\gamma+\alpha)\nu-\alpha} A^\theta\,.
\end{align}
Only the random coefficient needs to be averaged. By~\eqref{two},
\begin{equation}
 \E[L_{dm}^\theta U_{dm}^{1-\theta}]
 \le(\E L_{dm})^\theta(\E U_{dm}^2)^{(1-\theta)/2}\le C\,.
\end{equation}
Since $\theta(\gamma+\alpha)\nu-\alpha>2\cdot10^{-7}$, this yields
\begin{equation}\label{weakd}
 \|E(m)\|_{p,d}/d\le L'_{dm}\,d^{2\cdot10^{-7}} A^\theta,
 \qquad \sup_{d,m}\E L'_{dm}<\infty\,.
\end{equation}

\subsubsection*{Cancellation for large impact parameters}
To prove~\eqref{strongm}, we set~$\zeta=(p-1)/4$ and~$v=m^{-2/5}$. Since~$r\sqrt m\le N^{-1/2+3c/2}=o(1)$, the velocity cutoff of Lemma~\ref{op} applies. For each parent~$J$, let~$S=\{i:e_{Ji}\le m^{1-\zeta}\}$. Then
\begin{equation}
 \frac dH\sum_J\frac{\#S^c}{N}
 \le \frac{\|e\|_{p,d}^p}{m^{p(1-\zeta)}}
 \le \frac{CA^p}{m^{p(1-\zeta)}}\eqqcolon F\,.
\end{equation}
We first remove pairs for which the change in position can be comparable to the radius~$r$. We then use the cancellation in the linear term on the remaining pairs.

\emph{Large displacements and small relative speeds.}
For the sum over~$i\notin S$, the Cauchy--Schwarz inequality and~\eqref{two} give
\begin{equation}
 \frac dH\sum_J\frac1N\sum_{i\notin S} E_{Ji}(m)
 \le \sqrt F\,\|E(m)\|_{2,d}=\sqrt{dF}\,U_{dm}\,.
\end{equation}
For~$i\in G\cap S$ and~$j\notin S$, we estimate the two forces separately. For~$I\in\{J,J'\}$, we write~$(\bar Y,\bar U)=(\bar Y^I,\bar U^I)$. For each source~$j$, by the positive column bound of Lemma~\ref{op},
\begin{align}
 &\frac1{\sqrt N}\sum_{i\ne j}\int_I
 \big|K_r(\bar Y_i-\bar Y_j)\big|\ind_{\{|\bar U_i-\bar U_j|>4v\}}\,\dd t\notag\\
 &\qquad\le \frac{Cm}N\sum_{i\ne j}\int_I r^{-3}
 \ind_{\{|\bar Y_i-\bar Y_j|\le 2r,\ |\bar U_i-\bar U_j|>4v\}}\,\dd t
 \le Cm(d+m^{-1})\,.
\end{align}
Here, we used~$m/(Nr^3)=1/(\sqrt N r^2)$. Summing over~$j\notin S$ and averaging gives at most~$CmF$. For the slower pairs, we may include all labels. By boundedness of the phase density, on either sample,
\begin{align}
 \E\left[\frac1{N\sqrt N}\sum_{i\ne j}\int_I
 |K_r(\bar Y_i-\bar Y_j)|\ind_{\{|\bar U_i-\bar U_j|\le4v\}}\,\dd t\right]
 &\le C\sqrt N\,d r^{-2}r^3v^3\notag\\
 &=Cdm^{-1/5}\,.
\end{align}
In taking this expectation, we have removed the restrictions on the sample and the labels from a nonnegative sum.

\emph{Pairs with both indices in~$S$.}
Let~$M$ be the set of labels matched in the comparison on the parent interval~$J$. For~$i\in G\cap S$ and~$j\in S$ distinct from~$i$, we set~$y=Y_i^J-Y_j^J$ and~$\Delta=\delta_i-\delta_j$. By~\eqref{restart}, on~$J'$,
\begin{align}
 |\Delta|&\le \frac{Cd}{\sqrt N}(e_{Ji}+e_{Jj})\le Cdrm^{-\zeta}\,,\notag\\
 |\dot\Delta|&\le C b_0m^{1-\zeta}=o(v)\,.
\end{align}
Indeed, $b_0m^{1-\zeta}/v\le N^{-1/2+7c/5}$.

If~$j$ is changed on~$I\in\{J,J'\}$, then~$|Y_i^I-Y_j^I|>4r$ by the exclusion in Lemma~\ref{sub:trim}. Hence,
\begin{equation}
 \min\{|y|,|y+\Delta|\}
 \ge\max\{|y|,|y+\Delta|\}-|\Delta|>4r-o(r)>2r\,.
\end{equation}
Thus, $K_r(y)=K_r(y+\Delta)=0$. We may therefore sum over~$j\in S\cap M$, including the zero terms for sources matched on~$J$ but not on~$J'$. In this sum, we use~$y=\bar Y_i^J-\bar Y_j^J$ and keep~$\Delta=\delta_i-\delta_j$ unchanged.

With the cutoff~$\psi_{ij}$ of Lemma~\ref{op} on the parent interval, we have
\begin{equation}
 1-\psi_{ij}\ne0\quad\Longrightarrow\quad
 |\dot y|\le2v\,,\qquad |\dot y+\dot\Delta|\le2v+o(v)\le3v\,.
\end{equation}
Thus, the terms with~$1-\psi_{ij}$ are covered by the estimates for slow pairs. On the other terms, Taylor's formula gives
\begin{align}
 &\frac{\psi_{ij}}{\sqrt N}
 \big|K_r(y+\Delta)-K_r(y)-\nabla K_r(y)\Delta\big|\notag\\
 &\quad\le \frac{C\psi_{ij}}{\sqrt N r^4}\ind_{\{|y|\le4r\}}|\Delta|^2
 \le \frac{Cd^2m^{-\zeta}}{Nr^3}
 \psi_{ij}\ind_{\{|y|\le4r\}}(e_{Ji}+e_{Jj})\,.
\end{align}
By the positive row bound for the term with~$e_{Ji}$ and the positive column bound for that with~$e_{Jj}$, we have
\begin{align}
 &\frac1{N^2}\sum_{i\in G\cap S}\sum_{j\in S\cap M,\ j\ne i}
 \int_{J'}r^{-3}\psi_{ij}\ind_{\{|y|\le4r\}}(e_{Ji}+e_{Jj})\,\dd t\notag\\
 &\qquad\le C(d+m^{-1})\frac1N\sum_i e_{Ji}\,.
\end{align}
Hence, the averaged remainder is at most~$Cd^2m^{-\zeta}(d+m^{-1})\|e\|_{1,d}\le Cm^{-\zeta}A$.

\emph{The linear term.}
We evaluate~$H$ on the entire comparison sample on~$J$ and set~$g_j=\sqrt N\,\delta_j\ind_{\{j\in S\cap M\}}$. For~$i\in G\cap S$, we have
\begin{align}
 \frac1N\sum_{j\in S\cap M}H_{ij}\sqrt N(\delta_i-\delta_j)
 &=\left(\frac1N\sum_jH_{ij}\right)g_i-\frac1N(Hg)_i\notag\\
 &\quad-\left(\frac1N\sum_{j\notin S\cap M}H_{ij}\right)g_i\,.
\end{align}
In the last sum, $H_{ij}=0$ for~$j\notin M$ by the parent exclusion. Since~$\sup_{J'}|g_i|\le Cdm^{1-\zeta}\le Cm$, the positive column bound gives
\begin{align}
 \frac1N\sum_{i\in G\cap S}\int_{J'}\frac1N
 \sum_{j\notin S\cap M}|H_{ij}|\,|g_i|\,\dd t
 &\le \frac{Cm}N\sum_{j\notin S}\frac1N\sum_i\int_{J'}|H_{ij}|\,\dd t
 \le Cm\frac{\#S^c}N\,.
\end{align}
Averaging over~$J$, we obtain the bound~$CmF$.

The set~$S\cap M$ is fixed throughout~$J'$. By~\eqref{restart},
\begin{equation}
 \|g(\inf J')\|_p+\int_{J'}\|\dot g(t)\|_p\,\dd t\le Cd\|e_J\|_p\,.
\end{equation}
Thus, by~\eqref{eq:time-coeff} and~\eqref{rowop}, respectively,
\begin{align}
 \left\|\sup_{I\subset J'}\left|\frac1N\int_I H(t)g(t)\,\dd t\right|\right\|_p
 &\le CB_r^\alpha d\|e_J\|_p\,,\notag\\
 \left\|\sup_{I\subset J'}\left|\int_I
 \left(\frac1N\sum_jH_{ij}(t)\right)g_i(t)\,\dd t\right|\right\|_{p}
 &\le C(m^{-1/4}+r)d\|e_J\|_p\,.
\end{align}
For the second estimate, we used the time integration following~\eqref{eq:time-coeff} for the row error and
\begin{equation}
 \|\nabla K_r*\rho_t\|_\infty\le\|K_r\|_1\|\nabla\rho_t\|_\infty\le Cr
\end{equation}
for the mean. Since~$r\le N^{-.499}$ and~$m\le N^c$, we have~$B_r^\alpha\le Cm^{-\alpha/4}$. Using
\begin{equation}
 \frac dH\sum_J\|e_J\|_p\le\|e\|_{p,d}\le Cd^\gamma A\,,
\end{equation}
we obtain
\begin{align}
 \|E(m)\|_{1,d}
 &\le L''_{dm}\left(\sqrt{dF}+mF+dm^{-1/5}
       +m^{-\zeta}A+m^{-\alpha/4}A+(m^{-1/4}+r)A\right)\notag\\
 &\le C L''_{dm}m^{-a}A^p\,.
\end{align}
Here, $L''_{dm}\ge1$ has bounded expectation uniformly in~$d,m$. In fact, we may add to a constant the normalized row norm~$U_{dm}$ and the total average of the slow contributions divided by~$dm^{-1/5}$. In the last inequality, we used~$p(1-\zeta)-1>(p-1)/2$, $\min(\zeta,\alpha/4)>a$, $r\le N^{-.499}$ and~$m\le N^c$. This proves~\eqref{strongm}.

\subsubsection*{Summation in the radius and in time}
Interpolating~\eqref{strongm} with $\|E(m)\|_{2,d}=\sqrt d\,U_{dm}$ on each realization gives
\begin{equation}
 \frac{\|E(m)\|_{p,d}}d\le (L''_{dm})^\theta U_{dm}^{1-\theta}
       d^{-(1+\theta)/2}m^{-a\theta}A^{p\theta}\,.
\end{equation}
We take the geometric mean of this inequality and~\eqref{weakd}, with weight $\omega=10^{-8}$ on the former. Since
\begin{align}
 (1-\omega)2\cdot10^{-7}-\omega(1+\theta)/2&>10^{-7},\notag\\
 \omega a\theta&>10^{-19},\notag\\
 (1-\omega)\theta+\omega p\theta&\le p\theta=2-p<\theta_*<1\,,
\end{align}
we obtain~\eqref{eq:single-m}. H\"older's inequality bounds the expectation of the new coefficient by a constant.

For~$m<1$, the first bound on~$\|E_v\|_{1,d}$ and~\eqref{speed} give
\begin{equation}
 \E[\|E(m)\|_{1,d}]\le Cm\sum_v\E[\|\mathcal R(v)\|_{1,d}]
 \le C'dm\sum_v v^3\le C''dm\,.
\end{equation}
Interpolating first with the second moment and then with~\eqref{weakd}, we obtain
\begin{align}
 \frac{\|E(m)\|_{p,d}}d
 &\le\left[\left(\frac{\|E(m)\|_{1,d}}{dm}\right)^\theta U_{dm}^{1-\theta}
      m^\theta d^{-\alpha}\right]^\omega
      \left[L'_{dm}d^{2\cdot10^{-7}}A^\theta\right]^{1-\omega}\notag\\
 &\le C_{dm}m^{\omega\theta}d^{10^{-7}}A^{\theta_*}\,,\qquad
 \sup_d\sup_{m<1}\E C_{dm}\le C\,.
\end{align}
The two tails in~$m$ are now summable. On the~$O(1+\log\log N)$ shells~$1\le m<(\log N)^{10}$, we use~\eqref{weakd} alone. Thus, summing over the two subdivisions and all their parent meshes, we obtain
\begin{equation}
 \E\left[\sum_d\frac{\sum_m\|E(m)\|_{p,d}}
 {(1+\log\log N)d^{1+\kappa}A^{\theta_*}}\right]
 \le C\sum_d d^{10^{-7}-\kappa}\le C'\,.
\end{equation}
Markov's inequality proves~\eqref{mid}.
\end{proof}

\subsection{Displacements of the observer and of the sources}\label{s:large}

We turn to $m>N^c$. Here, the original characteristics suffice for the Taylor expansion, provided we first account for the sources that have moved a distance comparable to~$r$. A small fraction of such sources can affect many observers. This is why we count the observers visited by a given source.

We denote by~$H^r$ the matrix of Lemma~\ref{op} evaluated on the original independent paths and set
\begin{equation}\label{response}
 (\mathcal L_N g)_i(t)=\sum_{m>N^c}\int_0^t
 \left[(\nabla K_r*\rho_u)(Y_i(u))g_i(u)
       -\frac1N\sum_j H^r_{ij}(u)g_j(u)\right]\dd u\,.
\end{equation}
The first term measures the effect of moving the observer, the second that of moving the sources.

\begin{lemma}[Linear approximation at larger distances]\label{le:linear}
With probability tending to one, we can exclude at most~$N^{1-10^{-5}}$ additional labels so that, for every remaining particle~$i$, we have
\begin{equation}\label{lin}
 \sup_{t\le T}\left|\sum_{m>N^c}\int_0^t
 (F_{r,i}(X)-F_{r,i}(Y))\dd u
 -(\mathcal L_N P^N)_i(t)\right|\le N^{-10^{-5}}\,.
\end{equation}
\end{lemma}

\begin{proof}
For fixed~$m>N^c$, we first estimate the contribution of the sources with~$D_j>m^{.9}$, for which the displacement can be comparable to or larger than~$r$. We discard observers with~$D_i>m^{.9}$ and group the sources with~$D_j>m^{.9}$ according to~$L\le D_j<2L$ with~$L$ dyadic. By~\eqref{eq:coarse},
\begin{equation}
 \frac1N\#\{i:D_i>m^{.9}\}\le N^\varepsilon m^{-1.8}\,,\qquad
 \frac1N\#\{j:L\le D_j<2L\}\le N^\varepsilon L^{-2}\,.
\end{equation}

\subsubsection*{Visits to a Vlasov characteristic}
For each~$L$, we partition~$[0,T]$ into~$O(1+L/m)$ deterministic intervals~$I$ of length at most~$C/(1+L/m)$. On each such interval, we compare~$X_j$ with the Vlasov characteristic~$Y_j^I$ started from the phase of particle~$j$ at~$\inf I$. By~\eqref{restart}, for every remaining observer,
\begin{equation}
 \sup_I|X_j-Y_j^I|\le Cb_0|I|D_j\le Cr\,,\qquad
 \sup_I|X_i-Y_i|\le b_0m^{.9}\le r\,.
\end{equation}
Hence, for a fixed constant~$C_0$,
\begin{equation}
 |K_r(X_i-X_j)|+|K_r(Y_i-Y_j)|
 \le Cr^{-2}\big(\ind_{\{|Y_i-Y_j^I|\le C_0r\}}
                  +\ind_{\{|Y_i-Y_j|\le C_0r\}}\big)\,.
\end{equation}
We can thus estimate the time spent in either ball using only pairs of Vlasov characteristics.

If~$r\ge m^{-1/2}$, a ball of radius~$C_0r$ contains at most~$C'Nr^3$ independent positions at any time, with probability tending to one. Indeed, the exponential bound in the proof of~\eqref{tube} gives, at a fixed time and center,
\begin{equation}
 \Prob\left(\#\{i:|Y_i(t)-x|\le 2C_0r\}>C'Nr^3\right)
 \le e^{-Nr^3}\,,\qquad Nr^3=m^2r\ge m^{3/2}>N^{3c/2}\,.
\end{equation}
A space-time net of mesh comparable to~$r$ suffices by boundedness of the speeds. Thus, on the rows with~$D_i\le m^{.9}$, the contribution of the sources with~$D_j>m^{.9}$ is bounded by
\begin{align}
 &\frac1{N\sqrt N}\sum_{D_j>m^{.9}}\sum_{D_i\le m^{.9}}\int_0^T
 \big(|K_r(X_i-X_j)|+|K_r(Y_i-Y_j)|\big)\,\dd t\notag\\
 &\qquad\le C\frac{\#\{j:D_j>m^{.9}\}}N\frac{Nr^3}{\sqrt N r^2}
 \le C N^\varepsilon m^{-.8}\,.
\end{align}

Suppose now that~$r<m^{-1/2}$. For a given source~$j$, we count the pairs~$(i,I)$ for which~$Y_i$ comes within distance~$C_0r$ of~$Y_j^I$ or~$Y_j$ during~$I$. We count particle~$i$ once for each such interval. By~\eqref{tube}, the number of these pairs is at most
\begin{equation}\label{cover}
 C\log N\sum_I(1+Nr^3+N|I|r^2)
 \le C'\log N\big[m^2+(1+L/m)(1+m^2r)\big]\,.
\end{equation}
In applying~\eqref{tube} to the original sample, we may include all these deterministic intervals in the union bound. Indeed, $D_j\le N^{(1+\varepsilon)/2}$ by~\eqref{eq:coarse}, and the number of intervals at a given~$m$ is at most
\begin{equation}
 C\sum_{m^{.9}/2\le L\le N^{(1+\varepsilon)/2}}(1+L/m)
 \le C'\big(\log N+N^{(1+\varepsilon)/2}/m\big)\,.
\end{equation}
The same net suffices since the phases of both characteristics lie in a fixed bounded set.

We set~$v=m^{-2/5}$ and discard particle~$i$ if, on any such visit, its speed relative to the corresponding characteristic is at most~$4v$. The mesh of spacing~$r$ in time and the net in phase space increase the speed threshold by~$O(r)=o(v)$. For a characteristic~$(Y,U)$ starting at a fixed point of the net, the probability of such a visit by~$i$ on~$I$ is therefore bounded by
\begin{equation}
 C(1+|I|/r)\sup_{t\in I}\int_{|x-Y(t)|\le Cr}
 \int_{|w-U(t)|\le5v}f_t(x,w)\,\dd w\,\dd x
 \le C'(r^3+|I|r^2)v^3\,.
\end{equation}
Applying the exponential bound in the proof of~\eqref{tube} before choosing the two characteristics, we bound the count per source by
\begin{equation}
 C\log N\sum_I\big(1+N(r^3+|I|r^2)v^3\big)
 \le C'\log N\big[m^2v^3+(1+L/m)(1+m^2rv^3)\big]\,.
\end{equation}
Since~$m^2v^3=m^{.8}$ and~$m^2rv^3\le m^{.3}$, the fraction discarded is bounded by
\begin{align}
 &CN^\varepsilon\log N\sum_{L\gtrsim m^{.9}}
 \frac{m^2v^3+(1+L/m)(1+m^2rv^3)}{L^2}\notag\\
 &\qquad\le CN^\varepsilon\log N
 \big[m^{.8}m^{-1.8}+(1+m^{.3})(m^{-1.8}+m^{-1.9})\big]
 \le C'N^\varepsilon m^{-1}\log N\,.
\end{align}

For each remaining particle~$i$, two visits to the same characteristic in~$I$ at times~$t<t'$ satisfy, by~\eqref{eq:two-visits},
\begin{equation}
 4v(t'-t)\le (t'-t)|U_i(t)-U_j^I(t)|\le 3C_0r
\end{equation}
for the restarted characteristic, with the same bound for~$U_j$ in place of~$U_j^I$ on the original characteristic. Thus, on each interval, the set of visit times to either characteristic has length at most~$Cr/v$. Multiplying~\eqref{cover} by the resulting bound per visit,
\begin{equation}
 \frac C{\sqrt N r^2}\frac rv=\frac C{mv}=Cm^{-.6}\,,
\end{equation}
and summing over the sources with~$D_j>m^{.9}$, we bound the average over the rows of the absolute impulses by
\begin{align}
 &CN^\varepsilon m^{-.6}\log N\sum_{L\gtrsim m^{.9}}
 \frac{m^2+(1+L/m)(1+m^2r)}{L^2}\notag\\
 &\qquad\le CN^\varepsilon m^{-.6}\log N
 \big[m^2m^{-1.8}+(1+m^{1.5})(m^{-1.8}+m^{-1.9})\big]
 \le C'N^\varepsilon m^{-.4}\log N\,.
\end{align}

\subsubsection*{Taylor expansion}
Suppose~$D_i,D_j\le m^{.9}$. We write~$y=Y_i-Y_j$ and~$\Delta=b_0(P_i^N-P_j^N)$, so that
\begin{equation}
 X_i-X_j=y+\Delta\,,\qquad |\Delta|\le b_0(D_i+D_j)\le 2rm^{-.1}\,.
\end{equation}
When the velocity cutoff is used, the part with~$1-\psi_{ij}$ is supported on~$|y|\le4r$ and~$|U_i-U_j|\le2v$ whenever the force difference is nonzero. Dropping the displacement restrictions after this enlargement, we bound the expected row average of its absolute integral by
\begin{equation}
 \frac C{N\sqrt N r^2}\sum_{i\ne j}\int_0^T
 \Prob\big(|Y_i-Y_j|\le4r,\ |U_i-U_j|\le2v\big)\,\dd t
 \le C\sqrt N\,rv^3=Cm^{-.2}\,.
\end{equation}
As in the proof of Lemma~\ref{le:bisect}, Taylor's formula gives
\begin{align}
 &\left|\frac{\psi_{ij}}{\sqrt N}\big(K_r(y+\Delta)-K_r(y)\big)
       -\frac1N H^r_{ij}(P_i^N-P_j^N)\right|\notag\\
 &\qquad\le \frac{C\psi_{ij}}{\sqrt N r^4}
 \ind_{\{|y|\le4r\}}|\Delta|^2
 \le\frac{Cm^{-.1}}{Nr^3}\psi_{ij}\ind_{\{|y|\le4r\}}(D_i+D_j)\,.
\end{align}
By the positive row and column bounds of Lemma~\ref{op}, the average over the rows of the integrated remainder is at most~$Cm^{-.1}\|D\|_1\le Cm^{-.1}N^{\varepsilon/2}$.

We restore the missing columns in the linear term before estimating its row sum. By the positive column bound,
\begin{align}
 &\frac1{N^2}\sum_{D_i\le m^{.9}}\sum_{D_j>m^{.9}}
 \int_0^T |H^r_{ij}(P_i^N-P_j^N)|\,\dd t\notag\\
 &\qquad\le\frac CN\sum_{D_j>m^{.9}}(m^{.9}+D_j)
 \le \frac{2C}{Nm^{.9}}\sum_jD_j^2\le 2CN^\varepsilon m^{-.9}\,.
\end{align}
Since~$P_i^N(t)=\int_0^t Z_i(u)\,\dd u$, Fubini's theorem and~\eqref{rowop} give
\begin{align}
 &\sup_{w\le T}\left|\int_0^w\left(\frac1N\sum_jH^r_{ij}(t)
      -(\nabla K_r*\rho_t)(Y_i(t))\right)P_i^N(t)\,\dd t\right|\notag\\
 &\qquad\le\sup_{0\le u\le w\le T}\left|\int_u^w
 \left(\frac1N\sum_j H^r_{ij}(t)-(\nabla K_r*\rho_t)(Y_i(t))\right)\dd t\right|
 \int_0^T |Z_i(u)|\,\dd u
 \le Cm^{-1/4}D_i\,.
\end{align}
This leaves precisely the two terms in~\eqref{response}.

We sum the preceding estimates over the dyadic~$m>N^c$. The fraction already discarded is at most
\begin{equation}
 CN^\varepsilon\sum_{m>N^c}(m^{-1.8}+m^{-1}\log N)
 \le C'N^{\varepsilon-c}\log N\,.
\end{equation}
Combining the estimates for the sources with~$D_j>m^{.9}$, the Taylor remainder, and the replacement of the row sum, we bound the average error over the retained rows by
\begin{align}
 C\sum_{m>N^c}\big(N^\varepsilon m^{-.4}\log N+N^{\varepsilon/2}m^{-.1}\big)
 &\le C'\big(N^{\varepsilon-.4c}\log N+N^{\varepsilon/2-.1c}\big)
 =o(N^{-.00006})\,.
\end{align}
The remaining error from~$1-\psi_{ij}$ is bounded in expectation by~$C\sum_{m>N^c}m^{-.2}\le C'N^{-.2c}$, so it is also~$o_{\Prob}(N^{-.00006})$ by Markov's inequality. Thus, the fraction of additional rows we discard because their maximal error exceeds~$N^{-10^{-5}}$ is~$o_{\Prob}(N^{-.00005})$. This proves~\eqref{lin}.
\end{proof}

We shall use two consequences of the matrix estimate. The first controls the propagation of an error made at an earlier time. The second identifies the part of~\eqref{response} that survives in the limit.

\begin{lemma}[Bounds for the linear response]\label{le:volterra}
Let $q\in\{p,2\}$ and $g(t)=\int_0^t z(u)\,\dd u$, with $z$ continuous. On the event of Lemma~\ref{op},
\begin{equation}\label{vol}
 \|\sup_{w\le t}|\mathcal L_N g(w)|\|_q
 \le C\int_0^t\|z(u)\|_q\dd u\,.
\end{equation}
Moreover, for $J$ of length $d$,
\begin{equation}\label{locallin}
 \|\omega_J\mathcal L_N g\|_q
 \le C(d^{3/4}+N^{-c/2})\int_0^T\|z(u)\|_q\dd u\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$\alpha_q=1-1/q$. To estimate the diagonal terms, we use
$\|\nabla K_r*\rho_u\|_\infty\le\|K_r\|_1\|\nabla\rho_u\|_\infty\le Cr$.
For the other terms, apply~\eqref{eq:time-coeff} on $[0,t]$, with $g(0)=0$. Summing in $m>N^c$ gives~\eqref{vol}, since
\begin{equation}
 \sum_{m>N^c} B_r^{\alpha_q}
 \le C\sum_{m>N^c}(r^{\alpha_q/8}+m^{-\alpha_q/4})\le C_q\,.
\end{equation}
For the oscillation on~$J$, use $\|g(\inf J)\|_q\le\int_0^{\inf J}\|z(u)\|_q\,\dd u$ and
\begin{align}
 \sum_{m>N^c}\min\{d+m^{-1},B_r^{\alpha_q}\}
 &\le C\sum_{m>N^c}(d^{3/4}+m^{-3/4})(r^{\alpha_q/32}+m^{-\alpha_q/16})\notag\\
 &\le C_q(d^{3/4}+N^{-3c/4})\le C_q(d^{3/4}+N^{-c/2})\,.
\end{align}
The diagonal terms are therefore bounded by $Cd\int_0^T\|z(u)\|_q\,\dd u$. This proves~\eqref{locallin}. For $d\ge N^{-.02}$, its prefactor is at most $Cd^\gamma$.
\end{proof}

\begin{lemma}[The response to conditionally centered displacements]\label{le:center}\label{sub:eliminate}
Let $g(t)=\int_0^t z(u)\,\dd u$ and $\|z\|_{q,\infty}=O_{\Prob}(1)$, for $q=p$ or $q=2$. Assume that the empirical law of the initial phase and the path~$g$ converges in probability in~$W_1$, with the uniform norm on paths, to the law of $(\xi,g_*)$. If $\E[g_*(u)\mid \xi]=0$ for every~$u$, then
\begin{equation}\label{eq:center}
 \left\|\mathcal L_N g-\int_0^\cdot\nabla E_u(Y(u))g(u)\,\dd u\right\|_{q,\infty}
 =o_{\Prob}(1)\,.
\end{equation}
\end{lemma}

\begin{proof}
For the diagonal term, differentiate the convolution in~\eqref{eq:telescope}
by moving the derivative onto $\rho_u$. This is justified by
$\sum_{r\le r_{\max}}\|K_r\|_1\le C\sum_{r\le r_{\max}}r<\infty$,
and the identity holds in a neighborhood of the evaluation points.
Consequently, at these points,
\begin{equation}
 \left|\nabla E_u-\sum_{m>N^c}\nabla K_r*\rho_u\right|
 \le\|\nabla\rho_u\|_\infty\sum_{m\le N^c}\|K_r\|_1
 \le Cb_0N^c\,.
\end{equation}
This accounts for the distributional derivative at the origin.
Thus, the diagonal error in~\eqref{eq:center} is bounded by $Cb_0N^c\|z\|_{q,\infty}$.

Let~$0<\delta<1$. By~\eqref{eq:time-coeff}, the contribution of the sources at $r<\delta$ to the norm in~\eqref{eq:center} is bounded by
\begin{equation}
 C_q\left(\delta^{(1-1/q)/8}+N^{-c(1-1/q)/4}\right)
 \int_0^T\|z(u)\|_q\,\dd u\,.
\end{equation}
For $r\ge\delta$ and $N$ large, there is no velocity cutoff. Let $R\in[\delta,2\delta]$ be the first retained radius. On all relevant differences of positions, the sum of the kernels of derivatives is
\begin{equation}
 B_R(x)=\nabla\big(K(x)(1-\chi(2x/R))\big)\,.
\end{equation}
In particular, $B_R(0)=0$. We need to evaluate the sum of the source terms at the random centers~$Y_i(u)$. We denote by~$\mu_N$ and~$\mu$ the empirical law and the limiting law in the statement. For any coupling of~$(\xi,g)$ of law~$\mu_N$ and~$(\xi',g')$ of law~$\mu$, we set
\begin{equation}
 B=B_R(x-Y(u;\xi))\,,\qquad B'=B_R(x-Y(u;\xi'))\,,
\end{equation}
where~$Y(u;\xi)$ is the Vlasov position at time~$u$ issued from~$\xi$. For~$\delta\le R\le 2\delta$, the kernels~$B_R$ are uniformly bounded and Lipschitz. By Lipschitz continuity of the flow, for any~$K_0>0$,
\begin{align}
 |Bg(u)-B'g'(u)|
 &\le |B|\,|g(u)-g'(u)|+|B-B'|\,|g'(u)|\notag\\
 &\le C_\delta\big(\|g-g'\|_\infty+K_0|\xi-\xi'|\big)
   +2C_\delta\|g'\|_\infty\ind_{\{\|g'\|_\infty>K_0\}}\,.
\end{align}
The integral of~$B'g'(u)$ vanishes for every~$R,u,x$, since
\begin{equation}
 \E[B_R(x-Y(u;\xi))g_*(u)]
 =\E[B_R(x-Y(u;\xi))\E[g_*(u)\mid\xi]]=0
\end{equation}
under the limiting law. Integrating the preceding inequality and taking the infimum over couplings, we obtain
\begin{align}
 &\sup_{R,u,x}\left|\frac1N\sum_j B_R(x-Y_j(u))g_j(u)\right|\notag\\
 &\qquad\le C_\delta(1+K_0)W_1(\mu_N,\mu)
 +2C_\delta\int_{\|g\|_\infty>K_0}\|g\|_\infty\,\dd\mu(\xi,g)\,.
\end{align}
Letting first~$N\to\infty$ and then~$K_0\to\infty$ gives convergence to zero in probability. We may now set~$x=Y_i(u)$ on every row and integrate in~$u$. Letting~$\delta\downarrow0$ in the estimate for the smaller radii proves~\eqref{eq:center}.
\end{proof}

\subsection{The limiting equation and the dependence of increments}\label{s:close}

\begin{proof}[Proof of Proposition~\ref{pr:compare}]
Let $G$ now satisfy all the preceding exclusions, so that its complement
has fraction at most $N^{-5\cdot10^{-6}}$ with probability tending to
one. In all subsequent bounds, we can use this same random set.
For each cell~$I$ of length~$d$, we integrate the forces on the middle shells
along the characteristics~$Y^I$ restarted at~$\inf I$. More precisely, we set
\begin{equation}
 \mathcal M_I(t)\coloneqq\sum_{N^{-c}\le m\le N^c}\int_{\inf I}^t F_r(Y^I)(u)\,\dd u\,,\qquad t\in I\,.
\end{equation}
Then
\begin{equation}\label{midcell}
 \left\|\ind_G\omega_I\left(\sum_{\rm middle}\int F_r(X)
                         -\mathcal M_I\right)\right\|_{p,d}
 \le C_N(1+\log\log N)d^{1+\kappa} A^{\theta_*}+ C N^{-.002}\,.
\end{equation}
Indeed, by telescoping over the descendants of $I$, using~\eqref{eq:mesh-cost} and~\eqref{eq:fine-row}, we bound the left-hand side by
\begin{align}
 2\sum_{d'\le d}\frac d{d'}\sum_m\|E(m)\|_{p,d'}+C N^{-.002}
 &\le C_N(1+\log\log N)A^{\theta_*}d\sum_{d'\le d}(d')^\kappa+C N^{-.002}\,.
\end{align}
Here, $d'$ runs over parent meshes only, so the sum is empty on a finest cell. The inner sum runs over the middle shells, and we used~\eqref{mid}. When~$I=[0,T]$, $\mathcal M_I$ is the time integral of the sum of these forces along the original Vlasov characteristics.

\subsubsection*{Estimates for the time integrals along independent characteristics}
For $k$ consecutive middle shells in one independent comparison sample on a cell of length~$d$, we claim that the expected square of the maximal primitive in one row is bounded by $Cd(1+k)$. Indeed, suppose the union of the supports is contained in $R\le |x|\le R'$ with $R'/R\le 2^{k+2}$. For one source, the second moment of the absolute impulse is bounded by
\begin{equation}\label{eq:band}
 Cd\left(\int_0^R\frac{\dd\tau}R+
 \int_R^{R'}\frac{\dd\tau}{\tau}+
 \int_{R'}^\infty\frac{(R')^2}{\tau^3}\,\dd\tau\right)
 \le Cd(1+k)\,.
\end{equation}
The three bounds come, respectively, from the second moment at a fixed time, from~\eqref{eq:bound}, and from the bound~$C\tau^{-3}$ in~\eqref{eq:positions-joint} for the joint density of the two positions, since the spatial~$L^1$ norm of the kernel is~$O(R')$. We write~$K_{\rm sum}$ for the sum of the~$k$ shells. By oddness, as in the proof of~\eqref{eq:cellsecond},
\begin{equation}
 \sqrt N\,\|K_{\rm sum}*\rho_t\|_\infty\le C\sqrt N\sum_{m\le N^c}(b_0m)^2
 \le CN^{-1/2+2c}\,.
\end{equation}
The same bound holds for the scaled continuum force summed over all~$m\le N^c$. Applying~\eqref{eq:max-two} conditionally on the path of particle~$i$ in the comparison sample and adding the mean, we find
\begin{align}
 \E_i\!\left[\sup_{t\in I}
 \left|\frac1{\sqrt N}\sum_{j\ne i}\int_{\inf I}^t K_{\rm sum}(Y_i-Y_j)\,\dd u\right|^2\right]
 &\le C\frac{N-1}N d(1+k)+Cd^2N^{-1+4c}\notag\\
 &\le C'd(1+k)\,.
\end{align}
For the large shells, the number of scales is~$O(\log N)$. Since the sum over~$j\ne i$ has~$N-1$ terms, subtracting~$\sqrt N$ times the corresponding continuum force leaves a conditional mean of order at most~$d/\sqrt N$ after integration. Thus, the same calculation gives~$Cd\log N$.
For example, using the comparison sample on each cell, we obtain
\begin{align}
 \E\left[\max_{H,d}d^{-2\gamma}
           \|\ind_G\omega_I\mathcal M_I\|_{2,d}^2\right]
 &\le C\sum_{H,d}d^{-2\gamma}\frac dH\sum_{|I|=d}d\log N\notag\\
 &\le C(\log N)\sum_{H,d}d^{1-2\gamma}\le C'\log N\,.
\end{align}
The factor $d/H$ cancels the number of cells. The same estimate holds for the time integrals of the centered forces from the large shells along the original Vlasov characteristics. Since $p<2$, both mixed $p$-norms are bounded by $O_{\Prob}(\sqrt{\log N})d^\gamma$ simultaneously.

\subsubsection*{An a priori estimate for the oscillations}
On discarded rows, for either grid, we have
\begin{equation}
 d^{-\gamma}\|\ind_{G^c}\omega_I Z\|_{p,d}
 \le 2 N^{.02\gamma+\varepsilon/2}
 (N^{-5\cdot10^{-6}})^{1/p-1/2}=o(1)\,.
\end{equation}
Let~$I=[u,u+d]$ be a cell of either subdivision. On~$G$, the shells with~$m<N^{-c}$ give zero by Lemma~\ref{sub:trim}. Separating the middle and large shells in the equation for~$Z$ gives, for~$t\in I$,
\begin{align}
 Z(t)-Z(u)
 &=\mathcal M_I(t)+\int_u^t\left(\sum_{m>N^c} F_r(Y)(w)-\sqrt N\,E_w(Y(w))\right)\dd w\notag\\
 &\quad+(\mathcal L_NP^N)(t)-(\mathcal L_NP^N)(u)+R_I(t)\,.
\end{align}
Here, $R_I$ is the sum of the error in~\eqref{midcell}, taken from~$u$ to~$t$, and the increment over~$[u,t]$ of the error in~\eqref{lin}. In particular, $R_I(u)=0$ and
\begin{equation}
 \|\ind_G\omega_I R_I\|_{p,d}
 \le C_N(1+\log\log N)d^{1+\kappa}A^{\theta_*}+CN^{-.002}+2N^{-10^{-5}}\,.
\end{equation}

We first take~$I=[0,T]$ and put~$S(t)=\|\sup_{w\le t}|Z(w)|\|_p$. Since~$Z(0)=0$, the bound on the discarded rows applies also to their supremum. Using the primitive estimates on the full interval and~\eqref{vol} up to time~$t$, we obtain
\begin{align}
 S(t)&\le C_N\left(\sqrt{\log N}+(1+\log\log N)A^{\theta_*}\right)
       +C\int_0^t\|Z(w)\|_p\,\dd w\notag\\
 &\le C_N\left(\sqrt{\log N}+(1+\log\log N)A^{\theta_*}\right)
       +C\int_0^t S(w)\,\dd w\,.
\end{align}
Here and below, we allow~$C_N$ to change from one estimate to the next, with~$C_N=O_{\Prob}(1)$. Gronwall's inequality bounds~$S(T)$ by a fixed multiple of the first term.

Next, take oscillations on each cell. Applying~\eqref{locallin} with~$g=P^N$ and using~$\int_0^T\|Z(w)\|_p\,\dd w\le TS(T)$ yields
\begin{align}
 d^{-\gamma}\|\ind_G\omega_I Z\|_{p,d}
 &\le C_N\sqrt{\log N}+C_N(1+\log\log N)d^{1+\kappa-\gamma}A^{\theta_*}\notag\\
 &\quad+C\big(d^{3/4-\gamma}+N^{-c/2}d^{-\gamma}\big)S(T)\notag\\
 &\quad+Cd^{-\gamma}(N^{-.002}+N^{-10^{-5}})\,.
\end{align}
Since~$d\ge N^{-.02}$, we have~$N^{-c/2}d^{-\gamma}\le N^{-c/2+.02\gamma}=o(1)$. Adding the bound on~$G^c$ and taking the maximum in~\eqref{norm}, we conclude that
\begin{equation}
 A\le C_N\left(\sqrt{\log N}+(1+\log\log N)A^{\theta_*}\right)+CS(T)\,.
\end{equation}
The errors $N^{-10^{-5}}$ and $N^{-.002}$ tend to zero even after multiplication by $N^{.02\gamma}$. After the bound for $S(T)$ is inserted, either $A\le 2C_N\sqrt{\log N}$ or
\begin{equation}
 A^{1-\theta_*}\le 2C_N(1+\log\log N)\,.
\end{equation}
In the latter case, $A\le (2C_N(1+\log\log N))^{1/(1-\theta_*)}=o_{\Prob}(\sqrt{\log N})$ since $1-\theta_*$ is fixed and positive. Thus,
\begin{equation}\label{apriori}
 A=O_{\Prob}(\sqrt{\log N}),\qquad
 (1+\log\log N) A^{\theta_*}=o_{\Prob}(\sqrt{\log N})\,.
\end{equation}

\subsubsection*{Identification of the response}
To estimate the error on the discarded rows, we first bound the second moment of~$M^\circ$ over \emph{all} labels. Let~$r_*$ be the smallest radius in~\eqref{eq:trunc-path}. By~\eqref{eq:telescope}, for~$0<|z|\le D$,
\begin{equation}
 \sum_{r\ge r_*}K_r(z)=K(z)\big(1-\chi(2z/r_*)\big)\,,\qquad
 b_0N^{-c}\le r_*<2b_0N^{-c}\,.
\end{equation}
The absolute value of the sum is bounded by~$|K^{\ge r_*/2}(z)|$. Conditionally on the initial phase of~$i$, the primitives of the forces exerted by the different sources are independent. Applying~\eqref{eq:max-two} and then~\eqref{eq:abs2} on~$[0,T]$, we find, for~$N$ sufficiently large,
\begin{align}
 \E_i\!\left[\sup_{t\le T}|M_i^\circ(t)-\E_i[M_i^\circ(t)]|^2\right]
 &\le \frac C{N^2}\sum_{j\ne i}\E_i\!\left[
 \left(\int_0^T |K^{\ge r_*/2}(Y_i-Y_j)|\,\dd u\right)^2\right]\notag\\
 &\le \frac{CT}{N}\big(1+\log(2T/r_*)\big)\le C\frac{\log N}N\,.
\end{align}
Omitting the term with~$j=i$ introduces an error of at most~$C/N$. By oddness of the omitted kernel,
\begin{align}
 \sup_{t\le T}|\E_i[M_i^\circ(t)]|
 &\le \frac C{N}+C\sup_{u,x}\int_{|z|\le r_*}
  \frac{|\rho_u(x-z)-\rho_u(x)|}{|z|^2}\,\dd z\notag\\
 &\le C(N^{-1}+r_*^2)\,.
\end{align}
Thus, by Gronwall's inequality in~\eqref{eq:compare-flow} and averaging over~$i$,
\begin{equation}
 \E\!\left[\|\widehat Q\|_{2,\infty}^2\right]
 \le C\,\E\!\left[\|M^\circ/a_N\|_{2,\infty}^2\right]
 \le \frac C{a_N^2}\left(\frac{\log N}N+(N^{-1}+r_*^2)^2\right)\le C\,.
\end{equation}

On~$G$, the particle terms omitted from both systems vanish. Applying~\eqref{midcell} with~$I=[0,T]$ and using~\eqref{lin} and~\eqref{apriori}, we obtain
\begin{equation}\label{resid}
 \left\|\sup_{t\le T}\left|
 \frac{Z(t)-\mathcal L_N P^N(t)}{\sqrt{\log N}}
       -\frac{M^\circ(t)}{a_N}\right|\right\|_p=o_{\Prob}(1)\,.
\end{equation}
Indeed, on $G^c$, H\"older's inequality, \eqref{eq:coarse} and~\eqref{vol} with $q=2$ bound the norm of the error by
\begin{equation}
 \left(\frac{|G^c|}{N}\right)^{1/p-1/2}
 \left(\frac{C\|D\|_2}{\sqrt{\log N}}+\|M^\circ/a_N\|_{2,\infty}\right)=o_{\Prob}(1)\,.
\end{equation}

It remains to identify the limit of the comparison paths. By Proposition~\ref{pr:proxy}(ii) and~\eqref{eq:omit-path},
\begin{equation}
 \mu_N\coloneqq\frac1N\sum_{i=1}^N\delta_{(Y_i(0),U_i(0),M_i^\circ/a_N)}
 \pconv \mu\coloneqq\Law(Y(0),U(0),M)
 \qquad\text{in }W_1\,.
\end{equation}
Let~$\pi$ be any coupling of~$(\xi',f')$ of law~$\mu_N$ and~$(\xi,M)$ of law~$\mu$, where~$\xi=(Y(0),U(0))$. We denote by~$(P',Q')$ and~$(P,Q)$ the solutions of~\eqref{eq:compare-flow} for the initial phases~$\xi'$ and~$\xi$ and the continuous forcing terms~$f'$ and~$M$, respectively. By Gronwall's inequality, $\|P\|_\infty\le C\|M\|_\infty$. Since
\begin{equation}
 \sup_{u\le T}|\nabla E_u(Y(u;\xi))-\nabla E_u(Y(u;\xi'))|
 \le C\min(1,|\xi-\xi'|)\,,
\end{equation}
subtracting the equations and applying Gronwall's inequality once more gives
\begin{equation}
 \|P-P'\|_\infty+\|Q-Q'\|_\infty
 \le C\big(\|M-f'\|_\infty+\min(1,|\xi-\xi'|)\|M\|_\infty\big)\,.
\end{equation}
We denote by~$\nu_N$ and~$\nu$ the laws of~$(\xi',P',Q')$ and~$(\xi,P,Q)$, respectively. In particular,
\begin{equation}
 \nu_N=\frac1N\sum_{i=1}^N\delta_{(Y_i(0),U_i(0),\widehat P_i,\widehat Q_i)}\,.
\end{equation}
As in the proof of Lemma~\ref{le:center}, we split the integral according to whether~$\|M\|_\infty\le K_0$ or~$\|M\|_\infty>K_0$. For any~$K_0>0$, we obtain
\begin{align}
 W_1(\nu_N,\nu)
 &\le\int\big(|\xi-\xi'|+\|P-P'\|_\infty+\|Q-Q'\|_\infty\big)\,\dd\pi\notag\\
 &\le C(1+K_0)\int\big(|\xi-\xi'|+\|M-f'\|_\infty\big)\,\dd\pi
   +C\int_{\|M\|_\infty>K_0}\|M\|_\infty\,\dd\pi\,.
\end{align}
Taking the infimum over~$\pi$, we find
\begin{equation}
 W_1(\nu_N,\nu)\le C(1+K_0)W_1(\mu_N,\mu)
 +C\E\!\left[\|M\|_\infty\ind_{\{\|M\|_\infty>K_0\}}\right]\,.
\end{equation}
Since~$\E[\|M\|_\infty]<\infty$, letting first~$N\to\infty$ and then~$K_0\to\infty$ gives~$W_1(\nu_N,\nu)\pconv0$. We recall that
\begin{equation}
 P(t)=\int_0^t Q(u)\,\dd u\,,\qquad
 Q(t)=M(t)+\int_0^t\nabla E_u(Y(u))P(u)\,\dd u\,.
\end{equation}
Conditionally on the initial phase, the system is linear and the forcing term~$M$ is centered. In particular, $\E[P(t)\mid Y(0),U(0)]=0$.

We write $e=Z/\sqrt{\log N}-\widehat Q$ and let $R$ denote the difference inside the norm in~\eqref{resid}. Subtracting~\eqref{eq:compare-flow}, we find
\begin{align}
 e(t)&=R(t)+\left(\mathcal L_N\int_0^\cdot e(u)\,\dd u\right)(t)\notag\\
 &\quad+(\mathcal L_N\widehat P)(t)
          -\int_0^t\nabla E_u(Y(u))\widehat P(u)\,\dd u\,.
\end{align}
We apply Lemma~\ref{le:center} to $\widehat P$ and~\eqref{vol} to the integral of $e$. With $\eta_N=o_{\Prob}(1)$ independent of~$t$, we obtain
\begin{equation}
 \left\|\sup_{w\le t}|e(w)|\right\|_p
 \le \eta_N+C\int_0^t\left\|\sup_{w\le u}|e(w)|\right\|_p\,\dd u\,.
\end{equation}
By Gronwall's inequality, $\|e\|_{p,\infty}\le e^{CT}\eta_N$. Integration gives the position estimate in~\eqref{eq:compare-path}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{paths}]
The joint empirical convergence just proved for the comparison paths passes to the actual paths by~\eqref{eq:compare-path}, coupling corresponding labels.

For completeness, let $k$ be fixed. By exchangeability of the original dynamics, observing the first $k$ labels has the same law as sampling $k$ phase and path pairs from the empirical measure without replacement. Couple this sample with the sample drawn with replacement by using the same indices until the first repetition. The probability of a discrepancy is bounded by
\begin{equation}
 \Prob(\text{two of the sampled indices agree})\le\binom{k}{2}\frac1N\,.
\end{equation}
Conditionally on the observations, the latter sample has law equal to the $k$th tensor power of the empirical law. Since the empirical limit is deterministic, these tensor powers converge weakly in probability to the corresponding product law. Testing against bounded continuous functions and taking expectation proves the joint assertion. The auxiliary choices of retained labels need no symmetry.

Finally, we write~$\mu_N,\mu$ for the two measures in Theorem~\ref{paths}. For any coupling~$\pi$ of these measures, we have
\begin{align}
 &\sup_{t\le T}\left|\frac1{Na_N}\sum_i\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)
                   -\E[|P(t)|+|Q(t)|]\right|\notag\\
 &\qquad\le\int\sup_{t\le T}\big(|x(t)-x'(t)|+|v(t)-v'(t)|\big)\,
 \dd\pi(z,x,v,z',x',v')\,.
\end{align}
Taking the infimum gives the bound~$W_1(\mu_N,\mu)=o_{\Prob}(1)$, proving the convergence in~\eqref{tracking}. Positivity follows from the nonzero quadratic variation of~$Q$ for almost every tagged phase, since~$f_t(Y(t),U(t))=f_0(Y(0),U(0))>0$ and~\eqref{eq:matrix} is then positive definite by integration on a velocity ball.
\end{proof}

\subsubsection*{Dependence of increments on a fixed interval}

In fact, the velocity limit on $[0,T]$ has correlated increments even
after conditioning on the initial phase. We write $G(t)=\nabla E_t(Y(t))$
and $A(t)=\mathsf A_t(Y(t),U(t))$. All expectations in the next
calculation are conditional on this phase. Then
\begin{equation}\label{memory}
 \E[(Q(2t)-Q(t))\otimes Q(t)]=t^3G(0)A(0)+o(t^3)
 \qquad(t\downarrow0)\,.
\end{equation}
Indeed, write $M$ as in Proposition~\ref{pr:proxy}. By Gronwall's inequality and
Doob's inequality, for $t\le T/2$,
\begin{align}
 \left\|\sup_{u\le2t}|Q(u)|\right\|_{L^2}
 &\le C\left\|\sup_{u\le2t}|M(u)|\right\|_{L^2}\le C\sqrt t,\notag\\
 \left\|\sup_{u\le2t}|Q(u)-M(u)|\right\|_{L^2}
 &\le Ct^2\left\|\sup_{u\le2t}|Q(u)|\right\|_{L^2}\le Ct^{5/2}\,.
\end{align}
For~$t\le r\le 2t$, it follows, uniformly in~$r$, that
\begin{align}
 \E[P(r)\otimes Q(t)]
 &=\int_0^r\int_0^{u\wedge t} A(w)\dd w\dd u+O(t^4)\notag\\
 &=(rt-t^2/2)A(0)+o(t^2)\,.
\end{align}
The increment $M(2t)-M(t)$ is independent of $Q(t)$. Multiplying
the last display by $G(r)$ on the left and integrating from $t$ to $2t$
gives~\eqref{memory}. Almost surely, $A(0)$ is positive definite and
$\operatorname{tr}G(0)=4\pi\rho_0(Y(0))>0$, by the flux of $K$ through
spheres. Hence, the leading matrix is nonzero.

\subsection{Windows shrinking more slowly than every power}\label{sub:slow}

For~$h=N^{-o(1)}\to0$, we have~$\log(Nh^3)\sim\log N$. By~\eqref{locallin}, the contribution of the large radii to the linear response on~$[s,s+h]$ is
$O_{\Prob}((h^{3/4}+N^{-c/2})\sqrt{\log N})=o_{\Prob}(\sqrt{h\log N})$.
The right-hand side of~\eqref{midcell} for the subdivision of~$[s,s+h]$ is also
$o_{\Prob}(\sqrt{h\log N})$. It remains to compare the impulses from the middle shells
along the characteristics restarted at~$s$ with those along the original Vlasov characteristics
on~$[s,s+h]$.

We shall estimate the shells~$1\le m\le M_*$ and~$M_*<m\le N^c$ separately. On~$G$, we may evaluate these forces along the characteristics issued from the comparison sample at~$s$. In the first range, we sum over the shells before taking the norm. Applying~\eqref{eq:band} and~\eqref{eq:max-two} to the original and comparison samples separately and dropping the restriction to~$G$ from each nonnegative bound, we obtain an error of order~$O_{\Prob}(\sqrt{h(1+\log M_*)})$ after averaging over the rows. Thus, we require~$\log M_*=o(\log N)$. In the second range, we shall use the factor~$m^{-a}$ in~\eqref{strongm}. We choose
\begin{equation}
 M_*=(\log N)^{10/a}h^{-2/a}\,.
\end{equation}
Since~$h=N^{-o(1)}$, we have
\begin{equation}
 \log M_*=\frac{10}a\log\log N+\frac2a\log(1/h)=o(\log N)\,,\qquad
 \frac{M_*^{-a}}{\sqrt{h\log N}}=\frac{h^{3/2}}{(\log N)^{21/2}}\,.
\end{equation}
In particular, $M_*<N^c$ for all sufficiently large~$N$, and the error in the first range is~$o_{\Prob}(\sqrt{h\log N})$. For~$m<1$, integrating the absolute value gives the bound~$O_{\Prob}(h)$.

For~$M_*<m\le N^c$, we compare the original trajectories with those restarted at~$s$ on~$I=[s,s+h]$. We give the modification of~\eqref{strongm} since the initial position difference need not vanish. Recall that~$\zeta=(p-1)/4$. By stability of the Vlasov flow, we can choose~$C$ so that~$CD_i$ bounds the scaled position and velocity differences on~$I$. Let~$\xi_i=\ind_{\{CD_i\le m^{1-\zeta}\}}$ and
$g_i(t)=\xi_i\sqrt N(Y_i^I(t)-Y_i(t))$. Then
\begin{equation}
 g_i(s)=\xi_i\sqrt N\Delta x_i(s),\qquad
 \|g(s)\|_p+\int_I\|\dot g(t)\|_p\dd t\le C\|D\|_p\le CA\,.
\end{equation}
The indicator $\xi_i$ is fixed throughout $I$. By~\eqref{eq:time-coeff} on the original sample, the maximal off-diagonal term in the label $p$-norm is bounded by $CB_r^\alpha A\le C m^{-\alpha/4}A$.

The fraction of labels with~$\xi_i=0$ is at most~$F=CA^p m^{-p(1-\zeta)}$. For each retained row, we take the supremum in time of the absolute value of the remaining primitive. Averaging over the retained rows, with weight~$1/N$ per row, we obtain the bound
\begin{equation}
 L_m\left(\sqrt{hF}+mF+hm^{-1/5}
       +m^{-\zeta}A+(m^{-1/4}+r)A\right),\qquad
 L_m\ge1,\quad \sup_m\E L_m\le C\,.
\end{equation}
Indeed, we obtain the first term by applying~\eqref{eq:cellsecond} to each sample and using the Cauchy--Schwarz inequality on the rows with~$\xi_i=0$. For the second term, we use the column bound for the sources with~$\xi_j=0$, including the corresponding correction to the diagonal. With~$v=m^{-2/5}$, the expected contribution of the slow pairs is at most~$Chmv^3$. For~$\xi_i=1$, we obtain the last two terms by applying the positive row and column bounds to the Taylor remainder and~\eqref{rowop} to the diagonal term, respectively. If~$i$ is retained, $j$ is a changed source, and~$\xi_i=\xi_j=1$, then the pair~$ij$ contributes to neither of the two shell forces, by the exclusion in Lemma~\ref{sub:trim} and the~$O(rm^{-\zeta})$
displacement. Thus, the calculation for~\eqref{strongm} bounds the total for one shell by~$CL_m m^{-a}A^p$. We sum the random coefficients before using the bound on~$A$. Indeed,
\begin{equation}
 \E\left[\sum_{M_*<m\le N^c} L_m m^{-a}\right]
 \le C\sum_{m>M_*}m^{-a}\le C_aM_*^{-a}\,.
\end{equation}
By Markov's inequality and~\eqref{apriori}, the normalized error is
\begin{equation}
 O_{\Prob}\!\left(\frac{M_*^{-a}A^p}{\sqrt{h\log N}}\right)
 =O_{\Prob}\!\left(h^{3/2}(\log N)^{(p-21)/2}\right)=o_{\Prob}(1)\,.
\end{equation}
Finally, the contribution of~$G^c$ to the normalized first moment of the actual and truncated comparison paths is bounded by
\begin{equation}
 \frac{C}{\sqrt h}\left(\frac{|G^c|}N\right)^{1/2}
 \left(\frac{N^{\varepsilon/2}}{\sqrt{\log N}}+\|M^\circ/a_N\|_{2,\infty}\right)
 =o_{\Prob}(1)\,,
\end{equation}
since $h^{-1/2}=N^{o(1)}$. Restricting the time integral in~\eqref{eq:omit-path} to $[s,s+h]$ bounds the omitted tail in expectation by $C\sqrt h\,N^{-c}/\sqrt{\log N}$ after normalization. By~\eqref{eq:coarse}, the mean discrepancy of the phases at $s$ is at most $N^{-1/2+\varepsilon/2}$. Since $C_i/(hh_*)$ is the integral of $B_i/h_*$ from zero to the observation time on $[0,1]$, its error is no larger. This proves the comparison in first moment. Proposition~\ref{pr:proxy} gives Theorem~\ref{windows}(ii) in this regime.

\section{Fluctuations on shrinking windows}\label{s:shrinkingpaths}

We complete the proof of Theorem~\ref{windows}. Recall that, for $I=[s,s+h]$ and $I_u=[s,s+hu]$,
\begin{align}
 B_i(u)&=\Delta v_i(s+hu)-\Delta v_i(s)\,,&
 \bar B_i(u)&=M_i(s+hu)-M_i(s)\,.
\end{align}
Since the same integral of the Vlasov field occurs in both increments, we have
\begin{equation}\label{eq:window-difference}
 B_i(u)-\bar B_i(u)=\frac1N\sum_{j\ne i}\int_{I_u}
 \big(K(X_i(t)-X_j(t))-K(Y_i(t)-Y_j(t))\big)\,\dd t\,.
\end{equation}
If $h/\ell\to\infty$, Proposition~\ref{pr:proxy} gives the limiting law of $\bar B_i/h_*$. If $h/\ell\to\lambda\in[0,\infty)$, we shall first determine this law by rescaling the positions at time~$s$ by the mean spacing~$\ell$. In both cases, we have to estimate~\eqref{eq:window-difference} close to the singularity of~$K$.

\subsection{Comparison on polynomially shrinking windows and the Brownian regime}\label{s:polynomial}\label{s:completion}

Consider first the range
\begin{equation}\label{eq:prange}
 h\le N^{-\xi}\,,\qquad F_N\coloneqq 1+(Nh^3)^{-1}=N^{o(1)}\,,\qquad 0<\xi<1/3\,.
\end{equation}
We shall use the following estimate to prove Theorem~\ref{windows}(ii), to control first moments in Section~\ref{sub:first} and to treat growing truncations of the square in Section~\ref{s:second}. For the last application, it is important to allow $Nh^3$ to tend to zero more slowly than every negative power of~$N$.

\begin{lemma}\label{le:window-comparison}
Assume~\eqref{eq:prange} and fix $0<\varepsilon<\min(1/12,\xi/8)$. For arbitrary~$s$, we take~$\beta=0$. If $s=0$, we may also take $\beta=1$. Let $\tau=\beta/2+1/4$. There is a random set $J_N\subset\{1,\ldots,N\}$ such that
\begin{align}
 p_N\coloneqq 1-\frac{|J_N|}{N}
 & =O_{\Prob}\!\left(N^\varepsilon h^{2\tau}\log N\right)\,,\label{eq:discard}\\
 \sqrt{\frac Nh}\,\frac1N\sum_{i\in J_N}\|B_i-\bar B_i\|_\infty
 & =O_{\Prob}\!\left(N^{\varepsilon/2}h^\tau\right)\,.\label{eq:mean}
\end{align}
In particular, both quantities tend to zero in probability.
\end{lemma}

\begin{proof}
We use $D_i$ as in Section~\ref{sub:norms}. On the event~\eqref{eq:HL},
\begin{equation}\label{eq:input}
 D_i=\sqrt N\sup_{t\le T}\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)\,,\qquad
 \frac1N\sum_i D_i^2\le N^\varepsilon\,.
\end{equation}
Since $\Delta x_i(t)=\int_0^t\Delta v_i(r)\,\dd r$, we have for either choice of~$\beta$
\begin{equation}\label{eq:error}
 \sup_{t\in I}|\Delta x_i(t)|\le e_i\coloneqq\frac{h^\beta}{\sqrt N}D_i\,,\qquad
 \sum_i e_i^2\le N^\varepsilon h^{2\beta}\,.
\end{equation}

To choose the distance~$q$ below which we discard an observation, we balance two estimates. The fraction of labels with $e_i>q$ is at most $N^\varepsilon h^{2\beta}/(Nq^2)$. On the other hand, the expected fraction of characteristics passing within distance $q\le h$ of another characteristic during $I$ is at most $CNhq^2$, as we check below. Equating these bounds up to the factor $CN^\varepsilon$ gives
\begin{equation}\label{eq:window-radius}
 b=(Nh)^{-1/2}\,,\qquad q=bh^\tau\,,\qquad
 \frac{h^{2\beta}}{Nq^2}=Nhq^2=h^{2\tau}\,.
\end{equation}
By~\eqref{eq:prange}, $q/h=h^\tau/\sqrt{Nh^3}\le h^\tau\sqrt{F_N}=o(1)$ and $q^{-1}$ grows at most polynomially in~$N$.

\emph{Counting close approaches.}
Given the characteristic of~$j$, cover $I$ by at most $C(1+h/r)$ intervals of length at most~$r$. If two characteristics come within distance $8r$ of each other, their distance at the left endpoint of one of the intervals is at most $Cr$, by the uniform speed bound. Thus, for $r>0$,
\begin{equation}\label{eq:window-mesh}
 \Prob_j\!\left(\inf_{t\in I}|Y_i(t)-Y_j(t)|\le 8r\right)
 \le C(1+h/r) r^3\sup_{t\le T}\|\rho_t\|_\infty\,.
\end{equation}
For $r\le2h$, this is at most $Chr^2$. These events are conditionally independent over $i\ne j$. For a sum $S$ of independent indicators of total mean at most $\mu$, we have
\begin{equation}
 \Prob(S\ge 3\mu+A\log N)
 \le e^{-3\mu}N^{-A}\E[e^S]\le e^{(e-4)\mu}N^{-A}\le N^{-A}\,.
\end{equation}
Applying this bound at radii $2^m q\le 2h$, $m\ge0$, taking a union bound over $j,m$ and rounding the radius up gives, with probability tending to one, for all $j$ and $q\le r\le h$,
\begin{equation}\label{eq:tube}
 \#\Big\{i\ne j:\inf_{t\in I}|Y_i(t)-Y_j(t)|\le 8r\Big\}
 \le C(1+Nhr^2)\log N\,.
\end{equation}

We shall also need a count for balls whose centers may depend on all the particles. If $h\le C_0 a$, $0<a\le1$ and $a^{-1}$ grows at most polynomially, then, with probability tending to one,
\begin{equation}\label{eq:ball}
 \#\{i:|Y_i(t)-z|\le r\}\le C(1+Nr^3)\log N
 \qquad(t\in I,\ z\in\R^3,\ r\ge a)\,.
\end{equation}
Indeed, for $a\le r\le1$, we may replace $t$ by $s$, move $z$ to a point of $a\mathbb Z^3$ and round $r$ up to the next $2^m a$, enlarging the ball by a fixed factor. Since the support is uniformly bounded, this gives at most $Ca^{-3}(1+\log(1/a))$ balls. Each count at time~$s$ is binomial with mean at most $CNr^3$. The preceding exponential bound with $A$ sufficiently large proves~\eqref{eq:ball}, the case $r>1$ being immediate. For now, we take $a=h$, so that $1+Nr^3\le F_NNr^3$.

\emph{Choice of the observed labels.}
We discard $i$ if $e_i>q$ or if, for some $j\ne i$ and some $t\in I$, one of the following holds.
\begin{align}
 e_j\le h\,,&\qquad |Y_i(t)-Y_j(t)|\le8(q\vee e_j)\,,\qquad\text{or}\notag\\
 e_j>h\,,&\qquad \min\{|Y_i(t)-Y_j(t)|,|Y_i(t)-X_j(t)|\}\le4h\,.
\end{align}
Let $J_N$ be the remaining set. We keep \emph{every} source $j\ne i$ in~\eqref{eq:window-difference} for $i\in J_N$.

By~\eqref{eq:error} and~\eqref{eq:window-radius}, $N^{-1}\#\{i:e_i>q\}\le N^\varepsilon h^{2\tau}$. For sources with $e_j\le q$, we bound the fraction discarded by
\begin{equation}
 P_q\coloneqq\frac1N\sum_{i\ne j}\ind_{\{\inf_{t\in I}|Y_i(t)-Y_j(t)|\le 8q\}}\,,\qquad
 \E[P_q]\le CNhq^2=Ch^{2\tau}
\end{equation}
by~\eqref{eq:window-mesh}. For $q<e_j\le h$, we may substitute the random radius $e_j$ in~\eqref{eq:tube}. The resulting fraction is bounded by
\begin{align}
 \frac{C\log N}{N}\sum_{j:q<e_j\le h}(1+Nh e_j^2)
 &\le C\log N\left(\frac{\#\{j:e_j>q\}}N+h\sum_j e_j^2\right)\notag\\
 &\le CN^\varepsilon\log N\left(h^{2\tau}+h^{4\tau}\right)\,.
\end{align}
Finally, if $e_j>h$, the speed bounds on \emph{both} systems imply that $Y_i(s)$ must lie within $Ch$ of $Y_j(s)$ or $X_j(s)$ for $j$ to cause the exclusion of~$i$. By~\eqref{eq:ball}, the fraction so excluded is at most
\begin{equation}
 CF_N h^3\log N\,\#\{j:e_j>h\}
 \le CF_N h\log N\sum_j e_j^2\le CF_NN^\varepsilon h^{4\tau}\log N\,.
\end{equation}
Since $F_N h^{2\tau}=o(1)$, we obtain~\eqref{eq:discard} by Markov's inequality for~$P_q$.

\emph{The force error.}
For $i\in J_N$ and $e_j\le h$, we have, throughout~$I$,
\begin{align}
 |(X_i-X_j)-(Y_i-Y_j)|&\le e_i+e_j\le 2(q\vee e_j)\le\tfrac14|Y_i-Y_j|\,,\notag\\
 |K(X_i-X_j)-K(Y_i-Y_j)|&\le C(e_i+e_j)|Y_i-Y_j|^{-3}\,.
\end{align}
We set
\begin{equation}
 H_{ij}=\int_I(|Y_i(t)-Y_j(t)|\vee q)^{-3}\,\dd t\,,\qquad
 R_i=\frac1N\sum_{j\ne i}H_{ij}\,.
\end{equation}
By conditional independence and~\eqref{eq:dyad}, for any $j\ne i$,
\begin{align}
 \E_i[R_i^2]
 &=\frac{N-1}{N^2}\E_i[H_{ij}^2]
   +\frac{(N-1)(N-2)}{N^2}\E_i[H_{ij}]^2\notag\\
 &\le C\left(\frac h{Nq^2}+h^2\log^2(e/q)\right)\,.\label{eq:row}
\end{align}
Extending the positive sum to all pairs and using $H_{ij}=H_{ji}$, we bound the contribution of these sources to the left-hand side of~\eqref{eq:mean} by
\begin{align}
 \frac C{N^2}\sqrt{\frac Nh}\sum_{i\ne j}(e_i+e_j)H_{ij}
 &=\frac{2C}{N}\sqrt{\frac Nh}\sum_i e_iR_i\notag\\
 &\le C\sqrt{\frac Nh}\left(\frac1N\sum_i e_i^2\right)^{1/2}
                  \left(\frac1N\sum_i R_i^2\right)^{1/2}\notag\\
 &=O_{\Prob}\!\left(N^{\varepsilon/2}
      \left(\frac{h^\beta}{\sqrt N q}+h^{\beta+1/2}\log N\right)\right)\notag\\
 &=O_{\Prob}\!\left(N^{\varepsilon/2}h^\tau\right)\,.\label{eq:small}
\end{align}
Here, we used~\eqref{eq:error}, Markov's inequality with~\eqref{eq:row}, and $h^\beta/(\sqrt Nq)=h^\tau$.

For $e_j>h$, the segment between the relative positions may contain zero. We use
\begin{equation}\label{eq:window-secant}
 |K(z)-K(z')|\le C|z-z'|\big(|z|^{-3}+|z'|^{-3}\big)
 \qquad(z,z'\ne0)\,.
\end{equation}
Indeed, if $2|z-z'|\le |z|\wedge|z'|$, the derivative bound applies. Otherwise, the left-hand side is at most $2(|z|\wedge|z'|)^{-2}$, which gives the result as well.

For $i\in J_N$ and $e_j>h$, both relative distances exceed $2h$ and $e_i+e_j\le 2e_j$. If $d\ge h$ and $|X_i(t)-X_j(t)|\le2d$, then $|Y_i(t)-X_j(t)|\le 2d+q\le3d$. Applying~\eqref{eq:ball} at the two centers $X_j(t),Y_j(t)$ gives
\begin{align}
 &\frac1N\sum_{i\in J_N}
 \big(|X_i(t)-X_j(t)|^{-3}+|Y_i(t)-Y_j(t)|^{-3}\big)\notag\\
 &\qquad\le 2+\frac C N\sum_{m\ge0\,:\,2^m h\le1}
           \frac{F_N N(2^m h)^3\log N}{(2^m h)^3}
 \le CF_N\log^2 N\,.\label{eq:large}
\end{align}
Consequently, by~\eqref{eq:window-secant} and~\eqref{eq:error}, the remaining contribution to~\eqref{eq:mean} is bounded by
\begin{align}
 C\sqrt{\frac Nh}\,\frac hN\sum_{j:e_j>h}e_j F_N\log^2 N
 &\le C N^{\varepsilon/2}h^{2\tau}F_N\log^2 N
 =o\big(N^{\varepsilon/2}h^\tau\big)\,.
\end{align}
Together with~\eqref{eq:small}, this proves~\eqref{eq:mean}. Finally, $N^\varepsilon h^{2\tau}\log N\le N^{\varepsilon-\xi/2}\log N\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{windows}(ii)]
For either normalization $h_*$ in Theorem~\ref{windows}, write $B_i^N=B_i/h_*$ and $\bar B_i^N=\bar B_i/h_*$. Since
\begin{equation}
 \left\|\frac{C_i}{hh_*}-\int_0^\cdot\bar B_i^N(r)\,\dd r\right\|_\infty
 \le \|B_i^N-\bar B_i^N\|_\infty\,,
\end{equation}
for any test function $\varphi$ with $\|\varphi\|_\infty\le1$ and $\Lip(\varphi)\le1$, matching the labels in $J_N$ bounds the absolute difference of the two empirical integrals by
\begin{equation}\label{eq:window-coupling}
 2p_N+\frac1{N\sqrt N}\sum_i D_i
      +\frac2{Nh_*}\sum_{i\in J_N}\|B_i-\bar B_i\|_\infty\,.
\end{equation}
Here, we use the sum of the distances on the factors. This bound holds for any choice of $J_N$.

Suppose first that $h\le N^{-\xi}$ and $Nh^3\to\infty$. Taking $L=\log(Nh^3)$, $h_*=\sqrt{hL/N}$ and $J_N$ as in Lemma~\ref{le:window-comparison}, we bound~\eqref{eq:window-coupling} on~\eqref{eq:HL} by
\begin{equation}
 2p_N+N^{-1/2+\varepsilon/2}
 +\frac2{\sqrt L}\sqrt{\frac Nh}\,\frac1N\sum_{i\in J_N}\|B_i-\bar B_i\|_\infty
 \pconv 0\,.
\end{equation}
Proposition~\ref{pr:proxy}(i) now yields the empirical convergence. The assertion for finitely many labels follows by sampling without replacement, as in the proof of Theorem~\ref{paths}.

For general $h\to0$ with $Nh^3\to\infty$, every subsequence has a further subsequence for which
\begin{equation}
 \frac{\log(1/h)}{\log N}\longrightarrow\sigma\in[0,1/3]\,.
\end{equation}
If $\sigma=0$, Section~\ref{sub:slow} gives the conclusion. If $\sigma>0$, we apply the preceding argument with $\xi=\sigma/2$. The limit is the same in both cases.
\end{proof}

\subsection{The Poisson integral and the Holtsmark law}\label{s:bounded}

Suppose $h/\ell\to\lambda\in[0,\infty)$. On this scale, a source within distance $O(\ell)$ of the observed characteristic at time~$s$ may contribute an amount of order one to $\bar B_i/(h\ell)$. We first prove the following analogue of Proposition~\ref{pr:proxy}(i), using the Poisson representation of~\cite[(1.22)--(1.25)]{R} at the phase reached at time~$s_0$.

\begin{lemma}\label{le:window-poisson}
For every prescribed initial phase of $i$ in $\supp f_0$, put $(x,v)=(Y_i(s_0),U_i(s_0))$. Then
\begin{equation}\label{eq:one-tag-poisson}
 W_1\!\left(\Law\left(\left.\frac{\bar B_i}{h\ell}\,\right|Y_i(0),U_i(0)\right),
       \Law(V_\lambda)\right)\longrightarrow0
\end{equation}
on~$C([0,1],\R^3)$, where~$V_\lambda$ is evaluated at~$(x,v)$. The norms~$\|\bar B_i/(h\ell)\|_\infty$ are uniformly integrable, uniformly in the prescribed phase. Moreover, in probability in~$W_1$,
\begin{equation}
 \frac1N\sum_i\delta_{\left(Y_i(s),U_i(s),\frac{\bar B_i}{h\ell},
                   \int_0^\cdot\frac{\bar B_i(r)}{h\ell}\,\dd r\right)}
 \pconv\Law\left(x,v,V_\lambda,\int_0^\cdot V_\lambda(r)\,\dd r\right)\,,
\end{equation}
where now~$(x,v)$ has density~$f_{s_0}$.
\end{lemma}

\begin{proof}
We condition on the initial phase of particle~$i$. For a source~$j\ne i$ at time~$s$, we have, upon changing variables,
\begin{equation}
 z=\frac{Y_i(s)-Y_j(s)}\ell\,,\qquad w=U_j(s)\,,\qquad
 \Prob_i((z,w)\in\dd z\dd w)=\frac1N f_s(Y_i(s)-\ell z,w)\,\dd z\dd w\,.
\end{equation}
We write $p_{ij}(r)=(Y_i(s+hr)-Y_j(s+hr))/\ell$ and $G_{ij}(u)=\int_0^u K(p_{ij}(r))\,\dd r$. By homogeneity and $N\ell^3=1$,
\begin{align}
 \frac{\bar B_i(u)}{h\ell}
 &=\sum_{j\ne i}\left(G_{ij}(u)-\E_i[G_{ij}(u)]\right)
 -\frac1{N\ell}\int_0^u E_{s+hr}(Y_i(s+hr))\,\dd r\,.\label{eq:poisson-center}
\end{align}
Indeed, $\E_i[K(p_{ij}(r))]=\ell^2 E_{s+hr}(Y_i(s+hr))$. The last term of~\eqref{eq:poisson-center} is $O(\ell^2)$ in uniform norm. By the acceleration bound,
\begin{align}
 \sup_{0\le r\le1}|p_{ij}(r)-z-\lambda r(v-w)|
 &\le \frac{Ch^2}{\ell}+\frac h\ell|U_i(s)-v|
       +\left|\frac h\ell-\lambda\right||v-w|\longrightarrow0
\end{align}
uniformly for velocities in the support.

\emph{The limit with two truncations.}
Before centering, we restrict the initial marks to $|z|\le R$ and replace $K$ by $K_\eta(y)=y/(|y|\vee\eta)^3$, $0<\eta<1$. The corresponding paths converge uniformly in the marks on this set to
\begin{equation}
 (z,w)\longmapsto\left(u\longmapsto\int_0^u K_\eta(z+\lambda r(v-w))\,\dd r\right)\,.
\end{equation}
The number of sources retained is binomial with parameters $N-1$ and $m_N/N$, where
\begin{equation}
 m_N=\int_{|z|\le R} f_s(Y_i(s)-\ell z,w)\,\dd z\dd w
 \longrightarrow \int_{|z|\le R} f_{s_0}(x,w)\,\dd z\dd w\eqqcolon m\,.
\end{equation}
We denote this count by~$n_N$ and let~$n$ be a Poisson random variable with mean~$m$. We write~$G_N,G$ for the truncated paths as functions of the mark, and put
\begin{equation}
 \rho_N(z,w)=\ind_{\{|z|\le R\}}f_s(Y_i(s)-\ell z,w)\,,\qquad
 \rho(z,w)=\ind_{\{|z|\le R\}}f_{s_0}(x,w)\,.
\end{equation}
On the common bounded set of marks, we have
\begin{equation}
 \|\rho_N-\rho\|_1\longrightarrow0\,,\qquad
 \|G_N-G\|_\infty\longrightarrow0\,,\qquad
 \|G_N\|_\infty\vee\|G\|_\infty\le\eta^{-2}\,.
\end{equation}

Suppose first that~$m>0$. Given~$n_N=k$, the retained marks in label order are independent with density~$\rho_N/m_N$. Couple each to a mark of density~$\rho/m$ by matching the common part, independently for the~$k$ marks. For the sums~$\mathcal S_{N,k},\mathcal S_k$ of the corresponding paths, the probability of disagreement of each pair of marks is half the~$L^1$ distance of their densities. Consequently,
\begin{equation}
 \E_i[\|\mathcal S_{N,k}-\mathcal S_k\|_\infty]
 \le k\|G_N-G\|_\infty+k\eta^{-2}
 \left\|\frac{\rho_N}{m_N}-\frac{\rho}m\right\|_1\longrightarrow0\,.
\end{equation}
To average over the count, use
\begin{align}
 \Prob_i(n_N=k)&=\binom{N-1}k\left(\frac{m_N}N\right)^k
 \left(1-\frac{m_N}N\right)^{N-1-k}\longrightarrow e^{-m}\frac{m^k}{k!}\,,\notag\\
 \Prob_i(n_N>K_0)+\Prob(n>K_0)&\le\frac{m_N+m}{K_0}\,.
\end{align}
Testing against a bounded continuous function of the path, we first sum up to~$K_0$ and then let~$K_0\to\infty$. This proves convergence in law of the uncentered sums. For the means conditional on the initial phase of particle~$i$, we have
\begin{align}
 \left\|\frac{N-1}N\int G_N\rho_N-\int G\rho\right\|_\infty
 &\le m_N\|G_N-G\|_\infty+
 \eta^{-2}\left(\|\rho_N-\rho\|_1+\frac{m_N}N\right)\longrightarrow0\,.
\end{align}
If~$m=0$, the expected uniform norm of the centered sum is bounded by~$2\eta^{-2}m_N\to0$. In either case, we obtain the compensated Poisson integral with the two truncations. At fixed~$\eta,R$, the second moments of the uniform norms are bounded, since~$\E_i[n_N^2]\le m_N+m_N^2$.

\emph{Removal of the truncations.}
Let $G_{ij}^{\eta,R}$ denote the restricted path and $G_{ij}^{0,R}$ the path restricted only in $z$. Using the density at time $s+hr$ and then $N\ell^3=1$, we find
\begin{align}
 \sum_{j\ne i}\E_i[\|G_{ij}^{0,R}-G_{ij}^{\eta,R}\|_\infty]
 &\le N\int_0^1\E_i\!\left[|p_{ij}(r)|^{-2}\ind_{\{|p_{ij}(r)|<\eta\}}\right]\dd r\notag\\
 &\le C N\ell^3\int_{|y|<\eta}|y|^{-2}\,\dd y\le C\eta\,.\label{eq:poisson-inner}
\end{align}
Centering costs at most a factor of two. For $R$ greater than twice the uniform bound on $|p_{ij}(r)-z|$, we have $|p_{ij}(r)|\ge |z|/2$ on $|z|>R$. By Cauchy--Schwarz in time and conditional independence,
\begin{align}
 &\E_i\!\left[\left\|\sum_{j\ne i}
 \left(G_{ij}-G_{ij}^{0,R}-\E_i[G_{ij}-G_{ij}^{0,R}]\right)\right\|_\infty^2\right]\notag\\
 &\quad\le\int_0^1\sum_{j\ne i}
    \E_i\!\left[|K(p_{ij}(r))|^2\ind_{\{|p_{ij}(0)|>R\}}\right]\dd r\notag\\
 &\quad\le C\int_{|z|>R}|z|^{-4}\rho_s(Y_i(s)-\ell z)\,\dd z
 \le \frac CR\,.\label{eq:poisson-outer}
\end{align}
For the Poisson integral, write $V_\lambda^{\eta,R}$ for the same truncation. At each time~$r$, the translation $z\mapsto z+\lambda r(v-w)$ preserves Lebesgue measure. Integrating the absolute error for $|z+\lambda r(v-w)|<\eta$ as in~\eqref{eq:poisson-inner} and using the Poisson isometry on $R<|z|\le R'$ as in~\eqref{eq:poisson-outer} gives, for $0<\eta'\le\eta$ and $R'\ge R$,
\begin{align}
 \E\big[\|V_\lambda^{\eta,R}-V_\lambda^{\eta',R'}\|_\infty\big]
 &\le 2\rho_{s_0}(x)\int_{|y|<\eta}|y|^{-2}\,\dd y
 +\left(C\rho_{s_0}(x)\int_{|z|>R}|z|^{-4}\,\dd z\right)^{1/2}
 \notag\\
 &\le C(\eta+R^{-1/2})\,.
\end{align}
Here, $R$ is sufficiently large in terms of an upper bound for~$\lambda$ and the velocity support. This constructs $V_\lambda$ in $L^1$ with values in the space of continuous paths.

We write~$\bar B_i^{\eta,R}/(h\ell)$ for the right-hand side of~\eqref{eq:poisson-center} with the two truncations on the centered sum, keeping the last term unchanged. For fixed~$\eta,R$, convergence in law and the second moment bound give convergence in~$W_1$ to the law of~$V_\lambda^{\eta,R}$ by the argument in Section~\ref{sub:severaltags}. Thus, by~\eqref{eq:poisson-inner}--\eqref{eq:poisson-outer} and the estimate on the Poisson integral,
\begin{align}
 \E_i\!\left[\frac{\|\bar B_i-\bar B_i^{\eta,R}\|_\infty}{h\ell}\right]
 &\le C(\eta+R^{-1/2})\,,\notag\\
 \limsup_{N\to\infty} W_1\!\left(\Law\left(\left.\frac{\bar B_i}{h\ell}\,\right|Y_i(0),U_i(0)\right),
       \Law(V_\lambda)\right)
 &\le C'(\eta+R^{-1/2})\,.
\end{align}
This proves~\eqref{eq:one-tag-poisson}. Also, for~$A>0$,
\begin{align}
 \E_i\!\left[\frac{\|\bar B_i\|_\infty}{h\ell}\ind_{\{\|\bar B_i\|_\infty>2Ah\ell\}}\right]
 &\le 2\E_i\!\left[\frac{\|\bar B_i-\bar B_i^{\eta,R}\|_\infty}{h\ell}\right]
 +\frac2A\E_i\!\left[\frac{\|\bar B_i^{\eta,R}\|_\infty^2}{(h\ell)^2}\right]\notag\\
 &\le C(\eta+R^{-1/2})+\frac{C_{\eta,R}}A\,.
\end{align}
Letting first~$A\to\infty$ and then~$\eta\downarrow0$ and~$R\to\infty$, we obtain uniform integrability of the family~$\|\bar B_i/(h\ell)\|_\infty$ as~$N$ and the prescribed initial phase vary.

\emph{Two labels.}
We now condition on two initial phases for which the positions at $s_0$ are distinct, as is the case almost surely. For large $N$, the balls of radius $R\ell$ about the two positions at $s$ are disjoint. For the $N-2$ other sources, the joint generating function of the two counts is
\begin{equation}
 \left(1+\frac{m_{N,1}}N(t_1-1)+\frac{m_{N,2}}N(t_2-1)\right)^{N-2}
 \longrightarrow e^{m_1(t_1-1)}e^{m_2(t_2-1)}\,,
\end{equation}
where the subscripts distinguish the two tagged particles. Given the counts, the two families of marks are independent. For the two prescribed phases, we set~$d_0=|Y_1(s_0)-Y_2(s_0)|>0$. Since the separation stays above~$d_0/2$ on~$I$ for all sufficiently large~$N$, we have
\begin{equation}
 \|G_{12}\|_\infty+\|\E_1[G_{12}]\|_\infty
 \le\ell^2\left(\frac4{d_0^2}+\sup_t\|E_t\|_\infty\right)\longrightarrow0
\end{equation}
and likewise with the two labels interchanged. Applying the two truncation estimates to the other sources gives conditionally independent limits. Integrating bounded continuous functions against the product law of the two initial phases, we obtain independent copies in the limit by dominated convergence. The argument for two tagged particles in Section~\ref{sub:severaltags} gives weak empirical convergence in probability. Uniform integrability for one label gives convergence in~$W_1$ by the first-moment argument there, since integration of the velocity path is~$1$-Lipschitz.
\end{proof}

For $\lambda=0$, $V_0(u)=uV_0(1)$. The Poisson formula and~\cite[(1.30) and (2.80)--(2.84)]{R} give, at the prescribed phase,
\begin{align}
 \E[e^{i\xi\cdot V_0(1)}]
 &=\exp\!\left(\rho_{s_0}(x)\int_{\R^3}
       \big(e^{i\xi\cdot K(z)}-1-i\xi\cdot K(z)\big)\,\dd z\right)\notag\\
 &=\exp\!\left(-\tfrac4{15}(2\pi)^{3/2}\rho_{s_0}(x)|\xi|^{3/2}\right)\,.
 \label{eq:holtsmark-slope}
\end{align}

\begin{proof}[Proof of Theorem~\ref{windows}(i)]
For~$0<\varepsilon<1/12$ and~$0<\eta<1$, we set $r_0=\eta\ell$. We give a comparison valid for every $h\le C_0\ell$, however small. We work on the events~\eqref{eq:HL} and~\eqref{eq:ball} with $a=r_0$, which is permissible since $h\le(C_0/\eta)r_0$. Since $Nr_0^3=\eta^3$, the bound in~\eqref{eq:ball} is at most $C_\eta Nr^3\log N$ for $r\ge r_0$.

We first discard the labels in
\begin{equation}
 A_N=\{j:D_j/\sqrt N>N^{-5/12}\}\,,\qquad
 \frac{|A_N|}N\le N^{-1/6}\frac1N\sum_j D_j^2\le N^{-1/6+\varepsilon}\,.
\end{equation}
If $Y_i(t)$ comes within $4r_0$ of $X_j(t)$ for some $j\in A_N$ and $t\in I$, we discard~$i$ as well. By the speed bounds, $|Y_i(s)-X_j(s)|\le 4r_0+Ch\le C\ell$. Thus, these sources exclude a further fraction at most $C_\eta N^{-1/6+\varepsilon}\log N$, by~\eqref{eq:ball}. Finally, we discard $i$ if its characteristic comes within $4r_0$ of another characteristic during~$I$. By~\eqref{eq:window-mesh},
\begin{equation}
 \E\!\left[\frac1N\sum_{i\ne j}\ind_{\{\inf_{t\in I}|Y_i(t)-Y_j(t)|\le 4r_0\}}\right]
 \le CN(r_0^3+hr_0^2)\le C(\eta^3+\eta^2)\,.
\end{equation}
In particular, for the remaining set $J_N$ and $p_N=1-|J_N|/N$, $\limsup_N\E[p_N]\le C\eta^2$.

For $i\in J_N$ and $j\ne i$, both relative distances exceed $2r_0$ for large $N$, since $N^{-5/12}=o(r_0)$ and the sources in $A_N$ were treated separately. As in~\eqref{eq:large}, summing over annuli starting at $r_0$ gives, for every $j$ and $t\in I$,
\begin{equation}
 \frac1N\sum_{i\in J_N\setminus\{j\}}
 \big(|X_i(t)-X_j(t)|^{-3}+|Y_i(t)-Y_j(t)|^{-3}\big)
 \le C_\eta\log^2 N\,.
\end{equation}
By~\eqref{eq:window-difference} and~\eqref{eq:window-secant}, we obtain
\begin{align}
 \frac1{Nh\ell}\sum_{i\in J_N}\|B_i-\bar B_i\|_\infty
 &\le \frac{C_\eta\log^2 N}{\ell}\,\frac1N
       \sum_j\left(N^{-5/12}+\frac{D_j}{\sqrt N}\right)\notag\\
 &\le C_\eta\log^2 N\left(N^{-1/12}+N^{-1/6+\varepsilon/2}\right)\longrightarrow0\,.
\end{align}
Applying~\eqref{eq:window-coupling} with $h_*=h\ell$ and Markov's inequality for $p_N$, we let $N\to\infty$ and then $\eta\downarrow0$. Lemma~\ref{le:window-poisson} gives the empirical convergence. Sampling without replacement as in the proof of Theorem~\ref{paths} completes the proof.
\end{proof}

\subsection{Matching the limiting processes}\label{s:matching}

For a fixed phase $(x,v)$ at time $s_0$, write $V_\lambda$ for the
Poisson integral of Theorem~\ref{windows}(i), following~\cite[(1.25)]{R}.
In the following limits, $W_1$ is taken on $C([0,1],\R^3)$.
\begin{corollary}[Matching of the limiting processes]\label{match}
For each phase in the support of $f_{s_0}$, the conditional law of
$V_\lambda$ is continuous in $W_1$ for $0\le\lambda<\infty$, and
\begin{equation}\label{matching}
 \Law\left(\sqrt{\frac{\lambda}{3\log\lambda}}\, V_\lambda\right)
 \xrightarrow[\lambda\to\infty]{W_1}
 \Law\left(\mathsf A_{s_0}(x,v)^{1/2}W\right)\,.
\end{equation}
Given the initial phase whose characteristic passes through $(x,v)$ at
$s_0$, the conditional law of
$(Q(s+hu)-Q(s))_{0\le u\le1}/\sqrt h$ has the same limit as
$h\downarrow0$, $s\to s_0$, $[s,s+h]\subset[0,T]$.
\end{corollary}

\begin{proof}
We prescribe the initial phase by following the characteristic through $(x,v)$ backwards to time zero. For $\lambda,\lambda'$ in a compact interval, we use the same Poisson measure. Since $K_\eta$ is Lipschitz and the truncated intensity is finite, the estimates of Lemma~\ref{le:window-poisson} give, for large enough $R$,
\begin{align}
 \E[\|V_\lambda-V_{\lambda'}\|_\infty]
 &\le C(\eta+R^{-1/2})+\E[\|V_\lambda^{\eta,R}-V_{\lambda'}^{\eta,R}\|_\infty]\notag\\
 &\le C(\eta+R^{-1/2})
 +2\Lip(K_\eta)|\lambda-\lambda'|\int_{|z|\le R}|v-w|f_{s_0}(x,w)\,\dd z\dd w\,.
\end{align}
Letting first~$\lambda'\to\lambda$ and then~$\eta\downarrow0$ and~$R\to\infty$, we obtain the asserted continuity.

To prove~\eqref{matching}, we apply the two conditional limits for the \emph{same} impulse. For $\lambda>1$, put $h=\lambda\ell$ and $s=\min(s_0,T-h)$ for $N$ sufficiently large. Then
\begin{equation}
 Nh^3=\lambda^3\,,\qquad
 \frac{h\ell}{\sqrt{h\log(Nh^3)/N}}=\sqrt{\frac{\lambda}{3\log\lambda}}\,.
\end{equation}
Given any sequence $\lambda_j\to\infty$, choose $N_j$ strictly increasing such that $h_j=\lambda_j N_j^{-1/3}<1/j$ and, by~\eqref{eq:one-tag-poisson},
\begin{equation}
 W_1\!\left(
 \Law\left(\frac{\bar B_i}{\sqrt{h_j\log(N_j h_j^3)/N_j}}\right),
 \Law\left(\sqrt{\frac{\lambda_j}{3\log\lambda_j}}\,V_{\lambda_j}\right)\right)<\frac1j\,.
\end{equation}
All laws here are conditional on the prescribed phase. Since $N_jh_j^3\to\infty$, the first law tends in $W_1$ to the Brownian law in~\eqref{matching} by~\eqref{eq:one-tag-impulse}. The triangle inequality proves the claim.

Finally, we set $\Sigma(t)=\mathsf A_t(Y(t),U(t))^{1/2}$. This is a continuous deterministic function for our fixed characteristic. Writing $M(t)=\int_0^t\Sigma(r)\,\dd W_r$, we have by~\eqref{sde} and Gronwall's inequality
\begin{align}
 \sup_{r\le t}(|P(r)|+|Q(r)|)
 &\le \sup_{r\le t}|M(r)|+C\int_0^t(|P(r)|+|Q(r)|)\,\dd r\notag\\
 &\le e^{Ct}\sup_{r\le t}|M(r)|\,.
\end{align}
Consequently, by Doob's inequality and the isometry,
\begin{equation}
 \E[\|P\|_\infty^2]\le 4e^{2CT}\int_0^T\|\Sigma(t)\|_{\rm HS}^2\,\dd t<\infty\,.
\end{equation}
Couple the increment with the Brownian motion $W^h(u)=(W_{s+hu}-W_s)/\sqrt h$. Applying the same inequalities to the difference of the stochastic integrals gives
\begin{align}
 &\E\!\left[\left\|\frac{Q(s+h\cdot)-Q(s)}{\sqrt h}-\Sigma(s_0)W^h\right\|_\infty^2\right]\notag\\
 &\qquad\le Ch\,\E[\|P\|_\infty^2]
       +\frac8h\int_s^{s+h}\|\Sigma(t)-\Sigma(s_0)\|_{\rm HS}^2\,\dd t
       \longrightarrow0\,.
\end{align}
This proves the last assertion.
\end{proof}

\subsection{Convergence of first moments for windows starting at zero}\label{sub:first}

For the observable in~\cite[(1.42)]{R}, put
\begin{equation}
 D_N(h)=\sup_{0\le t\le h}\frac1N\sum_i
          (|\Delta v_i(t)|+|\Delta x_i(t)|)\,.
\end{equation}
For windows starting at zero, we have the following refinement of
Theorem~\ref{windows}.
\begin{corollary}[First moments for windows starting at zero]\label{cor:first}
For each deterministic $h\to0$ in either part of Theorem~\ref{windows}
with $s=0$, the joint empirical convergence holds in $W_1$ in probability, and
\begin{equation}\label{Dsmall}
 \frac{D_N(h)}{h_*}\pconv \sup_{0\le u\le1}\E[|B(u)|]\in(0,\infty)\,.
\end{equation}
In particular, if $h/\ell\to\infty$, this constant is
$\E[|\mathsf A_0(Y(0),U(0))^{1/2}W(1)|]$. For $h\to h_0>0$, the corresponding
formula is~\eqref{tracking} with the limiting supremum over $[0,h_0]$.
\end{corollary}

\begin{proof}
We first prove the assertion concerning $W_1$. Suppose that $h/\ell\to\lambda\in(0,\infty]$ and $h\le N^{-\xi}$ for some $0<\xi<1/3$. In the two regimes, we have, respectively,
\begin{equation}
 \frac{Nh_*^2}{h}=
 \begin{cases}
 h/\ell\to\lambda\,,&0<\lambda<\infty\,,\\
 \log(Nh^3)\to\infty\,,&\lambda=\infty\,.
 \end{cases}
\end{equation}
By Lemma~\ref{le:window-poisson} and Proposition~\ref{pr:proxy}(i), it suffices to prove that the cost of matching corresponding labels is~$o_{\Prob}(1)$. The initial phases coincide. Since
\begin{equation}
 \sup_{0\le u\le1}\left|\int_0^u(B_i^N(r)-\bar B_i^N(r))\,\dd r\right|
 \le \|B_i^N-\bar B_i^N\|_\infty\,,
\end{equation}
the total cost is at most~$2N^{-1}\sum_i\|B_i^N-\bar B_i^N\|_\infty$.

We take $\beta=1$ in Lemma~\ref{le:window-comparison}. By~\eqref{eq:mean},
\begin{equation}
 \frac1N\sum_{i\in J_N}\|B_i^N-\bar B_i^N\|_\infty
 \le C\sqrt{\frac Nh}\,\frac1N\sum_{i\in J_N}\|B_i-\bar B_i\|_\infty\pconv 0\,.
\end{equation}
For the discarded labels, we use the additional factor $h$ in the position estimate~\eqref{eq:error}. Indeed, by~\eqref{eq:discard},
\begin{equation}
 \frac{N^\varepsilon p_N}{h}
 =O_{\Prob}\!\left(N^{2\varepsilon}h^{1/2}\log N\right)=o_{\Prob}(1)\,,
\end{equation}
since $2\varepsilon<\xi/2$. As $B_i(u)=\Delta v_i(hu)$, Cauchy--Schwarz and~\eqref{eq:input} give
\begin{equation}\label{eq:exception}
 \frac1N\sum_{i\notin J_N}\|B_i^N\|_\infty
 \le \frac{\sqrt{p_N}}{\sqrt N h_*}\left(\frac1N\sum_i D_i^2\right)^{1/2}
 \le C\left(\frac{N^\varepsilon p_N}h\right)^{1/2}\pconv0\,.
\end{equation}
For every $M>0$,
\begin{equation}
 \frac1N\sum_{i\notin J_N}\|\bar B_i^N\|_\infty
 \le Mp_N+\frac1N\sum_i\|\bar B_i^N\|_\infty\ind_{\{\|\bar B_i^N\|_\infty>M\}}\,.
\end{equation}
The first term tends to zero in probability at fixed $M$. The expectation of the second tends to zero uniformly as $M\to\infty$, by Lemma~\ref{le:window-poisson} for finite $\lambda$ and~\eqref{eq:trunc}, \eqref{eq:impulse-maximal} for $\lambda=\infty$. Together with~\eqref{eq:exception}, this proves the comparison. For $\lambda=\infty$, the subsequence argument at the end of Section~\ref{s:completion} removes the restriction $h\le N^{-\xi}$, since Section~\ref{sub:slow} estimates the mean uniform error.

If $h/\ell\to0$, we use~\cite[Theorem~1.2(i), (1.20) and (1.28)]{R} with zero diffusivity. Smooth compactly supported data satisfy~\cite[(1.11)]{R} and the weighted Sobolev hypothesis following it. The cited result gives convergence in expected $W_1$ for the path marginal, with precisely the factors $h\ell$ and $h^2\ell$. In particular,
\begin{equation}
 \frac1N\sum_i\left(\frac{\|B_i\|_\infty}{h\ell}
                  +\frac{\|C_i\|_\infty}{h^2\ell}\right)
 \pconv \E\!\left[\|V_0\|_\infty+\left\|\int_0^\cdot V_0(r)\,\dd r\right\|_\infty\right]\,.
\end{equation}
Indeed, the sum of the two uniform norms is Lipschitz for the norm used there. The initial phases are bounded. Thus, the joint weak convergence of Theorem~\ref{windows}(i) and convergence of the first moment yield joint convergence in $W_1$, by passing on every subsequence to a further subsequence on which both convergences hold almost surely.

Let $\nu_N,\nu$ be the empirical and limiting laws in Theorem~\ref{windows}. Since $g\mapsto|g(u)|$ is~$1$-Lipschitz in the uniform norm for every $u$, we have
\begin{align}
 \left|\frac{D_N(h)}{h_*}-\sup_{u\le1}\E[|B(u)|]\right|
 &\le\sup_{u\le1}\left|\frac1N\sum_i|B_i^N(u)|-\E[|B(u)|]\right|
    +\frac1{Nh_*}\sum_i\|C_i\|_\infty\notag\\
 &\le W_1(\nu_N,\nu)+\frac hN\sum_i\|B_i^N\|_\infty\pconv0\,.
\end{align}
For finite $\lambda$, changing variables in the Poisson integral gives $V_\lambda(u)=uV_{u\lambda}(1)$ under the same coupling. Thus, by Corollary~\ref{match} and~\eqref{eq:holtsmark-slope}, conditionally on almost every phase,
\begin{equation}
 \lim_{u\downarrow0}\frac1u\E[|V_\lambda(u)|\mid x,v]
 =\E[|V_0(1)|\mid x,v]>0\,.
\end{equation}
Fatou's lemma gives positivity in~\eqref{Dsmall}. In the Brownian case, $\E[|B(u)|]=\sqrt u\,\E[|B(1)|]$ and $\mathsf A_0(x,v)$ is positive definite almost surely. Finally, for $h\to h_0>0$, the same uniform Lipschitz estimate applied to Theorem~\ref{paths} and continuity of the limiting mean give
\begin{equation}
 \frac{D_N(h)}{a_N}\pconv\sup_{0\le t\le h_0}\E[|P(t)|+|Q(t)|]\,.\qedhere
\end{equation}
\end{proof}

\subsection{Growing truncations on polynomially shrinking windows}\label{s:second}

We now determine how much of the empirical second moment we can recover from the limiting law in Theorem~\ref{windows}. Suppose
\begin{equation}\label{eq:window-exponent}
 \frac{\log(1/h)}{\log N}\longrightarrow\sigma\in(0,1/3]\,,\qquad
 c_N=\sqrt{\frac{h\log N}{N}}\,.
\end{equation}
For each fixed $R>0$, Theorem~\ref{windows} gives
\begin{equation}\label{eq:window-fixed-cap}
 \frac1N\sum_i\left(\frac{|B_i(1)|^2}{c_N^2}\wedge R^2\right)
 \pconv \E\!\left[\big((1-3\sigma)|\mathsf A_{s_0}(x,v)^{1/2}W(1)|^2\big)\wedge R^2\right]\,.
\end{equation}
Indeed, along any subsequence on which $h/\ell$ has a limit in $[0,\infty]$,
\begin{equation}
 \frac{h_*^2}{c_N^2}=
 \begin{cases}
 \log(Nh^3)/\log N\to1-3\sigma\,,& h/\ell\to\infty\,,\\
 (h/\ell)/\log N\to0\,,& h/\ell\to\lambda<\infty\,.
 \end{cases}
\end{equation}
In the second case, necessarily $\sigma=1/3$. Applying the continuous mapping theorem to the joint empirical law in Theorem~\ref{windows} and the deterministic factor $h_*/c_N$, we thus obtain the same limit on every such subsequence. In particular, at $\sigma=1/3$, the empirical law of $B_i(1)/c_N$ converges weakly in probability to the point mass at zero, even when $h/\ell$ has no limit. This proves~\eqref{eq:window-fixed-cap}. Letting $R\to\infty$ after $N\to\infty$ gives $(1-3\sigma)\mathcal A_{s_0}$ by~\eqref{eq:trace}. Taking $R=N^\delta$ instead, we obtain an additional $2\delta\mathcal A_{s_0}$ for the following range of~$\delta$.

\begin{theorem}[Growing truncations on polynomially shrinking windows]\label{th:second}
Let $s=s_N\to s_0$ and $[s,s+h]\subset[0,T]$ be deterministic and assume~\eqref{eq:window-exponent}.
For arbitrary starting times, we take~$\beta=0$. If~$s=0$ for every~$N$, we may
also take $\beta=1$.
\begin{enumerate}
\item For every fixed $0<\delta<\sigma(\beta/2+1/4)$,
\begin{equation}\label{eq:caplimit}
 \frac1N\sum_{i=1}^N
  \min\!\left\{\frac{|B_i(1)|^2}{c_N^2},N^{2\delta}\right\}
 \pconv (1-3\sigma+2\delta)\mathcal A_{s_0}\,.
\end{equation}
Consequently, for each $\eta>0$,
\begin{equation}\label{eq:lowerbound}
 \Prob\!\left(\frac1N\sum_{i=1}^N\frac{|B_i(1)|^2}{c_N^2}
 \ge \big[1-(5/2-\beta)\sigma\big]\mathcal A_{s_0}-\eta\right)
 \longrightarrow 1\,.
\end{equation}
\item Suppose in addition that $h/\ell\to\infty$ and put
$h_*=\sqrt{h\log(Nh^3)/N}$. Then the empirical laws in
Theorem~\ref{windows}(ii) do not converge in probability in $W_2$
to the stated limit. For $0<\sigma<1/3$,
\begin{equation}\label{eq:squaregap}
 \liminf_{N\to\infty}\E\!\left[\frac{|B_1(1)|^2}{h_*^2}\right]
 \ge\left(1+\frac{(\beta+1/2)\sigma}{1-3\sigma}\right)
              \mathcal A_{s_0}>\mathcal A_{s_0}\,.
\end{equation}
For $\sigma=1/3$,
\begin{equation}\label{eq:divergence}
 \frac1N\sum_{i=1}^N\frac{|B_i(1)|^2}{h_*^2}\pconv+\infty,
 \qquad \E\!\left[\frac{|B_1(1)|^2}{h_*^2}\right]\longrightarrow+\infty\,.
\end{equation}
\end{enumerate}
\end{theorem}

We isolate the calculation for independent characteristics. For $z\in\R^3$ and $y\in(\R^3)^N$, put
\begin{equation}
 \phi_R(z)=|z|^2\wedge R^2\,,\qquad
 \mathcal T_R(y)=\frac1N\sum_i\phi_R(y_i)\,.
\end{equation}
Since $z\mapsto |z|\wedge R$ is~$1$-Lipschitz, we have, by factoring the difference of squares and by the reverse triangle inequality, respectively,
\begin{align}
 |\phi_R(z)-\phi_R(z')|&\le 2R|z-z'|\,,\notag\\
 \left|\sqrt{\mathcal T_R(y)}-\sqrt{\mathcal T_R(y')}\right|
 &\le\left(\frac1N\sum_i|y_i-y_i'|^2\right)^{1/2}\,.
 \label{twolip}
\end{align}

The following lemma also identifies the full empirical second moment of the independent impulses. We allow the logarithm in the normalization to vary in order to include windows for which $N^2h^3$ tends to infinity arbitrarily slowly.

\begin{lemma}\label{le:independent-caps}
Suppose $s\to s_0$, $h\to0$, $R=R_N\to\infty$ and $R\le\sqrt N$. Let~$L=L_N\to\infty$ and set $d_N=\sqrt{hL/N}$. If
\begin{equation}
 \frac{\log(Nh^3R^2)}L\longrightarrow\theta\in(0,\infty)\,,
\end{equation}
then
\begin{equation}\label{eq:window-independent-cap}
 \mathcal T_R\big((\bar B_i(1)/d_N)_i\big)
 \xrightarrow[N\to\infty]{L^1}\theta\mathcal A_{s_0}\,.
\end{equation}
Moreover, for any $s\to s_0$ and $h\to0$ such that $N^2h^3\to\infty$,
\begin{equation}\label{eq:window-independent-full}
 \frac1{h\log(N^2h^3)}\sum_i|\bar B_i(1)|^2\pconv \mathcal A_{s_0}\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Choice of the distance cutoff.}
Recall that, in the Brownian regime, we omitted the force at distances below $b=(Nh)^{-1/2}$ in~\eqref{eq:trunc}. To compensate for the factor~$2R$ in the first inequality of~\eqref{twolip}, we decrease this radius to~$r=b/R$. The logarithm in the covariance becomes
\begin{equation}\label{eq:window-log}
 \Lambda_r=2\log(h/r)=\log(Nh^3R^2)\,,\qquad
 \frac{\Lambda_r}{L}\longrightarrow\theta>0\,.
\end{equation}
In particular, $r/h\to0$ even if $Nh^3\to0$. With the notation of Lemma~\ref{le:impulse-cov}, put
\begin{equation}
 A_{ij}=\frac{Z_{ij,r}(I)-\E_i[Z_{ij,r}(I)]}{Nd_N}\,,\qquad
 S_i=\sum_{j\ne i} A_{ij}\,.
\end{equation}
As in~\eqref{eq:trunc}, there are $N-1$ sources, so centering leaves the term $-(Nd_N)^{-1}\int_I E_t(Y_i(t))\,\dd t$. Consequently,
\begin{align}
 \E_i\!\left[\left|\frac{\bar B_i(1)}{d_N}-S_i\right|\right]
 &\le \frac{Ch}{Nd_N}+\frac{2h}{d_N}\sup_{t\le T}\|\rho_t\|_\infty
              \int_{|z|<r}|z|^{-2}\,\dd z\notag\\
 &\le C\left(\frac h{Nd_N}+\frac{hr}{d_N}\right)\,.
\end{align}
By~\eqref{twolip} and $Rr=b$,
\begin{align}
 \E\!\left[\left|\mathcal T_R\big((\bar B_i(1)/d_N)_i\big)
                      -\mathcal T_R(S)\right|\right]
 &\le C\left(R\sqrt{\frac h{NL}}+\frac1{\sqrt{L}}\right)
 \longrightarrow0\,.\label{eq:window-inner-cap}
\end{align}
Here, we used $R\le\sqrt N$.

For $(x,v)=(Y_i(s_0),U_i(s_0))$, conditional independence, $Nd_N^2=hL$ and~\eqref{eq:cov} give
\begin{align}
 \E_i[|S_i|^2]
 &=\frac{N-1}{N^2d_N^2}\tr\operatorname{Cov}_i(Z_{ij,r}(I),Z_{ij,r}(I))\notag\\
 &=\left(1-\frac1N\right)\frac{\Lambda_r}{L}
       \big(\tr\mathsf A_{s_0}(x,v)+o(1)\big)\notag\\
 &\longrightarrow\theta\tr\mathsf A_{s_0}(x,v)\,.\label{eq:window-covariance}
\end{align}
By~\eqref{eq:abs2} and~\eqref{eq:window-log}, the second moments on the left are bounded uniformly in the prescribed phase.

\emph{The error in truncating the square.}
Let $H_{ij}=\int_I |K^{\ge r}(Y_i(t)-Y_j(t))|\,\dd t$. With either initial phase fixed, spatial integration,~\eqref{eq:abs2} and~\eqref{eq:dyad} give, for $a\in\{i,j\}$,
\begin{equation}
 \E_a[H_{ij}]\le Ch\,,\qquad
 \E_a[H_{ij}^2]\le Ch(1+\log(h/r))\le ChL\,,\qquad
 \E_a[H_{ij}^3]\le Ch/r\,.
\end{equation}
Since $|\E_i[Z_{ij,r}(I)]|\le Ch$ uniformly, we obtain for either choice of $a$
\begin{equation}\label{eq:pair-cap-bounds}
 \E_a[|A_{ij}|]\le\frac{Ch}{Nd_N}\,,\qquad
 \E_a[|A_{ij}|^2]\le\frac CN\,,\qquad
 \E_a[|A_{ij}|^3]\le\frac{CR}{NL^{3/2}}\,.
\end{equation}
Applying~\eqref{eq:max} conditionally on the phase of $i$ to the independent primitives with variations $H_{ij}/(Nd_N)$, we find
\begin{align}
 \E_i[|S_i|^3]
 &\le C\left[\left(\frac{NhL}{(Nd_N)^2}\right)^{3/2}
                +\frac{Nh}{r(Nd_N)^3}\right]
 = C\left(1+\frac R{L^{3/2}}\right)\,.
\end{align}
As $0\le |z|^2-\phi_R(z)\le |z|^3/R$, it follows that
\begin{align}
 0&\le \E\!\left[\frac1N\sum_i |S_i|^2-\mathcal T_R(S)\right]
 \le\frac C R+\frac C{L^{3/2}}\longrightarrow0\,,\label{eq:window-remove-cap}\\
 0&\le \frac1N\sum_{i\ne j}\E\big[|A_{ij}|^2-\phi_R(A_{ij})\big]
 \le \frac C{L^{3/2}}\longrightarrow0\,.\label{eq:window-pair-cap}
\end{align}
The second estimate allows us to truncate the individual squared impulses without estimating their fourth moments.

\emph{Concentration of the empirical second moment.}
Expanding the square gives
\begin{equation}\label{eq:window-expand}
 \frac1N\sum_i|S_i|^2
 =\frac1N\sum_{i\ne j}|A_{ij}|^2
 +\frac1N\sum_{i,j,k\ {\rm distinct}}A_{ij}\cdot A_{ik}\,.
\end{equation}
By conditional centering, the second sum has mean zero. By~\eqref{eq:window-covariance}, exchangeability and dominated convergence, the mean of the first tends to $\theta\mathcal A_{s_0}$.

By~\eqref{eq:window-pair-cap}, we may replace $|A_{ij}|^2$ by $\phi_R(A_{ij})$ in the first sum with an error tending to zero in $L^1$. Terms corresponding to disjoint pairs are independent. If the pairs share just one label, then, conditionally on the initial phase of the common particle, the terms are independent with conditional means at most $C/N$ by~\eqref{eq:pair-cap-bounds}. For pairs with both labels in common, Cauchy--Schwarz reduces the estimate to that of a single second moment. At $R=\sqrt N$, we need the third moment bound in~\eqref{eq:pair-cap-bounds},
\begin{equation}
 \E[\phi_R(A_{ij})^2]\le R\,\E[|A_{ij}|^3]\le \frac{CR^2}{NL^{3/2}}\,.
\end{equation}
Consequently,
\begin{equation}
 \operatorname{Var}\!\left(\frac1N\sum_{i\ne j}\phi_R(A_{ij})\right)
 \le\frac C{N^2}\left(N^3\frac1{N^2}+N^2\frac{R^2}{NL^{3/2}}\right)
 \le C\left(\frac1N+\frac{R^2}{NL^{3/2}}\right)\longrightarrow0\,.
\end{equation}

For the second sum in~\eqref{eq:window-expand}, the expectation of a product of two summands vanishes whenever a source label occurs in only one of the two triples. Indeed, we may first integrate in the phase of that source. For a nonzero contribution, at least two labels must be common to both triples. If all three labels are common, use Cauchy--Schwarz and
\begin{equation}
 \E_i[(A_{ij}\cdot A_{ik})^2]
 \le \E_i[|A_{ij}|^2]\E_i[|A_{ik}|^2]\le C/N^2\,.
\end{equation}
If exactly two labels are common, a nonzero contribution requires that they be the sources $j,k$ of both triples. Given their phases, the two summands are independent with the same conditional mean. Denoting conditional expectation given these phases by $\E_{j,k}$, we obtain by Cauchy--Schwarz and~\eqref{eq:pair-cap-bounds}
\begin{align}
 \E\!\left[\E_{j,k}[A_{ij}\cdot A_{ik}]^2\right]
 &\le \E\!\left[\E_{j,k}[|A_{ij}|]\,\E_{j,k}[|A_{ij}|\,|A_{ik}|^2]\right]\notag\\
 &\le \frac{Ch}{Nd_N}\E\!\left[\E_i[|A_{ij}|]\,\E_i[|A_{ik}|^2]\right]
 \le \frac C N\left(\frac h{Nd_N}\right)^2\,.
\end{align}
In the second line, we first used $\E_{j,k}[|A_{ij}|]=\E_j[|A_{ij}|]$ and then conditioned on the initial phase of particle~$i$. Counting the choices of three or four distinct labels gives
\begin{align}
 \E\!\left[\left(\frac1N\sum_{i,j,k\ {\rm distinct}}A_{ij}\cdot A_{ik}\right)^2\right]
 &\le\frac C{N^2}\left(\frac{N^3}{N^2}+\frac{N^4}N\left(\frac h{Nd_N}\right)^2\right)\notag\\
 &=C\left(\frac1N+\frac h{L}\right)\longrightarrow0\,.\label{eq:window-variance}
\end{align}
Thus, by~\eqref{eq:window-variance} and the diagonal estimate,~\eqref{eq:window-expand} converges in $L^1$ to $\theta\mathcal A_{s_0}$. Equations~\eqref{eq:window-remove-cap} and~\eqref{eq:window-inner-cap} now give~\eqref{eq:window-independent-cap}.

\emph{The full empirical square.}
We take $R=\sqrt N$ and $L=\log(N^2h^3)\to\infty$, so that $\theta=1$. We claim that the truncation changes no summand with probability tending to one. Indeed, by the union bound and the first and third moment estimates above,
\begin{align}
 \Prob\!\left(\max_i|\bar B_i(1)|>Rd_N\right)
 &\le\frac2R\sum_i\E\!\left[\left|\frac{\bar B_i(1)}{d_N}-S_i\right|\right]
     +\frac8{R^3}\sum_i\E[|S_i|^3]\notag\\
 &\le\frac{CN}R\left(\sqrt{\frac h{NL}}+\frac1{R\sqrt L}\right)
         +\frac{CN}{R^3}\left(1+\frac R{L^{3/2}}\right)\notag\\
 &\le C\left(\sqrt{\frac hL}+\frac1{\sqrt L}
                   +\frac1{\sqrt N}+\frac1{L^{3/2}}\right)\longrightarrow0\,.
\end{align}
Since $Nd_N^2=h\log(N^2h^3)$,~\eqref{eq:window-independent-cap} proves~\eqref{eq:window-independent-full}. Convergence in $L^1$ is impossible by Proposition~\ref{fixed}, since $\E[|\bar B_i(1)|^2]=\infty$ for every $N\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:second}]
We take $\tau=\beta/2+1/4$, $0<\delta<\sigma\tau$ and $R=N^\delta$. Since $\delta<3\sigma/4\le1/4$, we may apply Lemma~\ref{le:independent-caps} with $L=\log N$ and $d_N=c_N$. Indeed,
\begin{equation}
 \frac{\log(Nh^3R^2)}{\log N}
 =1-3\frac{\log(1/h)}{\log N}+2\delta\longrightarrow1-3\sigma+2\delta>0\,.
\end{equation}

\emph{Comparison with independent characteristics.}
The radius $q$ in~\eqref{eq:window-radius} and the radius $r$ in~\eqref{eq:window-log} satisfy
\begin{equation}
 \frac qr=Rh^\tau=N^{-\eta+o(1)}\,,\qquad \eta=\sigma\tau-\delta>0\,.
\end{equation}
We choose $\xi=\sigma/2$ and $0<\varepsilon<\min(\eta,\xi/8,1/12)$. Then~\eqref{eq:prange} holds since $(Nh^3)^{-1}=N^{3\sigma-1+o(1)}$. By the first inequality in~\eqref{twolip} on $J_N$, the bound $\phi_R\le R^2$ on its complement and Lemma~\ref{le:window-comparison},
\begin{align}
 &\left|\mathcal T_R\big((B_i(1)/c_N)_i\big)
      -\mathcal T_R\big((\bar B_i(1)/c_N)_i\big)\right|\notag\\
 &\qquad\le R^2p_N+\frac{2R}{Nc_N}\sum_{i\in J_N}|B_i(1)-\bar B_i(1)|\notag\\
 &\qquad=O_{\Prob}\!\left(N^\varepsilon (Rh^\tau)^2\log N
                   +\frac{N^{\varepsilon/2}Rh^\tau}{\sqrt{\log N}}\right)\notag\\
 &\qquad=O_{\Prob}\!\left(N^{-2\eta+\varepsilon+o(1)}
                       +N^{-\eta+\varepsilon/2+o(1)}\right)=o_{\Prob}(1)\,.\label{eq:window-transfer}
\end{align}
Combining~\eqref{eq:window-transfer} with~\eqref{eq:window-independent-cap} proves~\eqref{eq:caplimit}. The restriction on $\delta$ enters in~\eqref{eq:window-transfer}, which uses only Lemma~\ref{le:window-comparison} and is independent of the argument by subdivision in time. For arbitrary starting times, we do not know whether this restriction on $\delta$ is optimal.

\emph{The untruncated second moment.}
As $\delta\uparrow\sigma\tau$,
\begin{equation}
 1-3\sigma+2\delta\longrightarrow 1-3\sigma+(\beta+1/2)\sigma
 =1-(5/2-\beta)\sigma\,.
\end{equation}
Given $\eta>0$, choose $\delta<\sigma\tau$ so that $2(\sigma\tau-\delta)\mathcal A_{s_0}<\eta$. Since the full square dominates the truncated square,~\eqref{eq:caplimit} for this fixed $\delta$ gives~\eqref{eq:lowerbound}. By exchangeability and nonnegativity,
\begin{align}
 \liminf_N\E\!\left[\frac{|B_1(1)|^2}{c_N^2}\right]
 &=\liminf_N\E\!\left[\frac1N\sum_i\frac{|B_i(1)|^2}{c_N^2}\right]\notag\\
 &\ge [1-(5/2-\beta)\sigma]\mathcal A_{s_0}\,,
\end{align}
by restricting the expectation to the event in~\eqref{eq:lowerbound} and then letting $\eta\downarrow0$.

Suppose $h/\ell\to\infty$. Then
\begin{equation}
 \frac{c_N^2}{h_*^2}=\frac{\log N}{\log(Nh^3)}
 \longrightarrow
 \begin{cases}
  (1-3\sigma)^{-1}\,,&0<\sigma<1/3\,,\\
  +\infty\,,&\sigma=1/3\,.
 \end{cases}
\end{equation}
In the first case, we obtain~\eqref{eq:squaregap} since
\begin{equation}
 \frac{1-(5/2-\beta)\sigma}{1-3\sigma}
 =1+\frac{(\beta+1/2)\sigma}{1-3\sigma}>1\,.
\end{equation}
In the second case, the coefficient in~\eqref{eq:lowerbound} is $1/6$ for $\beta=0$ and $1/2$ for $\beta=1$. This proves both assertions of~\eqref{eq:divergence}.

Let $\nu_N$ and $\nu$ be the empirical and limiting laws in Theorem~\ref{windows}(ii). Evaluating the velocity at time one and using the reverse triangle inequality in $L^2$ for any coupling gives
\begin{equation}
 W_2(\nu_N,\nu)\ge
 \left|\left(\frac1N\sum_i\frac{|B_i(1)|^2}{h_*^2}\right)^{1/2}
             -\sqrt{\mathcal A_{s_0}}\right|\,.
\end{equation}
By~\eqref{eq:lowerbound} and the preceding ratios, the right-hand side exceeds a fixed positive constant with probability tending to one.
\end{proof}

To illustrate the difference between the second moments, take $s=0$ and $h=\ell\log N$. The terminal velocity increment divided by $h_*$ converges in law to a Gaussian mixture of finite second moment, yet its own second moment diverges. In fact, $\log(Nh^3)=3\log\log N$, so the coefficient $1/2$ just obtained gives
\begin{equation}\label{eq:logexample}
 \liminf_N\frac{\log\log N}{\log N}\E\!\left[\frac{|B_1(1)|^2}{h_*^2}\right]
 \ge\frac{\mathcal A_0}{6}\,.
\end{equation}
For the same window,~\eqref{special} of Theorem~\ref{short} gives
\begin{align}
 \frac{\log\log N}{\log N}\,\frac1N\sum_i\frac{|B_i(1)|^2}{h_*^2}
 &\pconv \frac{\mathcal A_0}{3}\,,&
 \liminf_N\frac{\log\log N}{\log N}\,
       \E\!\left[\frac{|B_1(1)|^2}{h_*^2}\right]
 &\ge \frac{4\mathcal A_0}{9}\,.
\end{align}
The lower bound on the expectation thus improves~\eqref{eq:logexample} and exceeds the empirical limit. To obtain these sharper conclusions, one must account for contributions beyond the range $\delta<1/4$ of~\eqref{eq:caplimit}. For this example, Corollary~\ref{cor:initial-caps} gives the empirical limit $2\delta\mathcal A_0$ in the normalization of~\eqref{eq:caplimit} for every $0<\delta\le1/2$. On fixed positive windows, Theorem~\ref{main} determines the empirical limit. The precise equivalent for the tagged expectation remains open both on fixed windows and at $\sigma=1/3$.

\begin{remark}\label{rem:window-larger-caps}
To transfer the limits in Lemma~\ref{le:independent-caps} in probability, it suffices to compare the increments in mean square. For $d_N^2=hL/N$,~\eqref{twolip} gives
\begin{equation}
 \sup_{R>0}\left|
 \sqrt{\mathcal T_R\big((B_i(1)/d_N)_i\big)}
 -\sqrt{\mathcal T_R\big((\bar B_i(1)/d_N)_i\big)}\right|
 \le\left(\frac1{hL}\sum_i|B_i(1)-\bar B_i(1)|^2\right)^{1/2}\,.
\end{equation}
Letting~$R\to\infty$ at fixed~$N$ gives the same bound for the difference of the two root mean squares. If the right-hand side tends to zero in probability and the independent mean square is tight, then the sum of the two roots is tight. Multiplying by this sum gives convergence of the difference of the squares to zero in probability. For a varying truncation level~$R_N$, the same argument only requires tightness of the truncated independent mean square. In particular, under~\eqref{eq:window-exponent}, if the right-hand side tends to zero in probability for~$L=\log N$, then~\eqref{eq:caplimit} extends to every fixed~$0<\delta\le1/2$.
\end{remark}

\begin{remark}
In Theorem~\ref{windows}(i), both limits in~\eqref{eq:divergence} hold with $h_*=h\ell$. If $h/\ell\to\lambda\in(0,\infty)$, then $\sigma=1/3$ and
\begin{equation}
 \frac{c_N^2}{(h\ell)^2}=\frac{\log N}{h/\ell}\longrightarrow\infty\,,
\end{equation}
so~\eqref{eq:lowerbound} applies. If $h/\ell\to0$, the conditional Holtsmark slope has infinite second moment for almost every phase. Indeed, since $\rho_{s_0}(x)>0$ almost surely,~\eqref{eq:holtsmark-slope} gives
\begin{equation}
 \frac{1-\Re\E[e^{i\xi\cdot V_0(1)}\mid x,v]}{|\xi|^2}
 \longrightarrow\infty\quad (\xi\to0)\,,
\end{equation}
whereas $1-\cos t\le t^2/2$ bounds this quotient by $\E[|V_0(1)|^2\mid x,v]/2$. For fixed $M>0$, Theorem~\ref{windows}(i) yields
\begin{equation}
 \frac1N\sum_i\left(\frac{|B_i(1)|^2}{(h\ell)^2}\wedge M\right)
 \pconv \E[|V_0(1)|^2\wedge M]\,.
\end{equation}
Letting $M\to\infty$ proves divergence in probability of the full empirical second moment, hence divergence of its expectation by nonnegativity. The latter is the tagged second moment by exchangeability.
\end{remark}

\section{Close encounters and the lower bound on fixed windows}\label{s:fixed}

Throughout Sections~\ref{s:fixed}--\ref{s:core}, we fix~$0\le s<t\le T$ and use the notation
\begin{equation}
 B_i=\Delta v_i(t)-\Delta v_i(s)\,,\qquad
 a_N=\sqrt{L/N}\,,\qquad L=\log N\,,\qquad b=N^{-1/2}\,.
\end{equation}
By Theorem~\ref{paths}, for every fixed $M>0$,
\begin{equation}
 \frac1N\sum_i\left(\frac{|B_i|^2}{a_N^2}\wedge M\right)
 \pconv \E\!\left[|Q(t)-Q(s)|^2\wedge M\right]\,.
\end{equation}
The right-hand side tends to $\M$ as $M\to\infty$. We shall see that $o(N)$ particles contribute an additional $\M$ to the untruncated sum as we exhaust the range of impact parameters between $N^{-1}$ and $b$.

To see which encounters to count, consider the effect on the velocity increment of an impulse at time $u$. Let $G(q,u,x,v)$ be the derivative with respect to $v$ of the velocity at time $q$ along the Vlasov characteristic through $(x,v)$ at $u$. Suppressing $(x,v)$, we have
\begin{equation}\label{fund}
 G(q,u)=I+\int_u^q\nabla E_z(Y(z))\int_u^zG(y,u)\,\dd y\,\dd z
 \qquad(q\ge u)\,.
\end{equation}
We set $G(q,u)=0$ for $q<u$ and put
\begin{equation}
 H(u,x,v)=G(t,u,x,v)-G(s,u,x,v)\,.
\end{equation}
An impulse before~$s$ affects both endpoint velocities. Applying variation of constants in~\eqref{sde} and the It\^o isometry conditionally on the initial phase, then averaging over this phase, we obtain
\begin{align}
 Q(t)-Q(s)
 &=\int_0^TH(u,Y(u),U(u))\mathsf A_u(Y(u),U(u))^{1/2}\,\dd W_u\,,\notag\\
 \M&=\int_0^T\int_{\R^6} f_u(x,v)
 \tr\!\left(H(u,x,v)\mathsf A_u(x,v)H(u,x,v)^*\right)
 \,\dd x\,\dd v\,\dd u\,.\label{eq:response-moment}
\end{align}
Here, $\mathsf A_u$ is given by~\eqref{eq:matrix}. The integral is finite by boundedness and compact support. It is positive since $G(t,u)\to I$ uniformly as $u\uparrow t$ and $\int f_u\tr\mathsf A_u>0$.

At relative speed $|a|$ bounded away from zero, a passage with impact parameter $p\perp a$ gives, to leading order, the impulse $2p/(N|p|^2|a|)$. Thus, to compute a sum of squares, we need a count weighted by $|p|^{-2}$. Polar coordinates in the plane $a^\perp$ then give the measure $\dd r/r$, where $r=|p|$. The difficulty is to count passages at distances much smaller than the error in the approximation of the particle trajectories by Vlasov characteristics.

We first count at a radius slightly below $b$, by restarting the characteristics as in Section~\ref{s:restart}. To reach smaller radii, we translate one particle in $a^\perp$ just before the passage. We show that this changes neither the density nor the preceding counts appreciably. This allows us to compare the two counts without assuming independence at successive times. In Section~\ref{s:conclusion}, we apply the result to the empirical second moment. Sections~\ref{s:star} and~\ref{s:core} give the matching upper bound in probability.

\subsection{The response to one passage}\label{s:input}

For fixed~$0<\alpha<\beta<1/2$, we count passages with impact parameter of magnitude between $r_-=bN^{-\beta}$ and $r_+=bN^{-\alpha}$. We choose
\begin{equation}\label{parameters}
 0<\kappa<\nu/10\,,\qquad
 0<\nu<\min\{10^{-3},\alpha/10,(1/2-\beta)/10\}\,.
\end{equation}
We shall compare this count with one at radius $R=bN^{-\kappa}$, using observations separated by time $D=bN^\nu$. In particular,
\begin{equation}
 N^{-1}\ll r_-\ll r_+\ll R\ll b\ll D\,.
\end{equation}

For $u=kD$ with $D\le u\le T-3D$ and an ordered pair $i\ne j$, put
\begin{align}
 x&=X_j(u)\,,\qquad v=V_i(u)\,,\qquad w=V_j(u)\,,\qquad z=X_i(u)-x\,,\notag\\
 l&=-\frac{z\cdot(v-w)}{D|v-w|^2}\,,\qquad
 p=z+lD(v-w)\,,\qquad e=p/|p|\,,\qquad \tau=u+lD\,.\label{projection}
\end{align}
The line $z+(q-u)(v-w)$ is closest to the origin at $q=\tau$, where its value is $p$. We require $1<l<2$ so that we measure the velocities before the passage. We assign zero weight if $v=w$ or $p=0$.

Let $C_0$ bound all speeds on the event of Lemma~\ref{input} below, including those of the characteristics. To exclude a third particle during the passage, we fix $K_0>100(1+C_0)$ and a Lipschitz function $\chi_{\rm ex}:[0,\infty)\to[0,1]$ equal to zero on $[0,K_0]$ and one on $[2K_0,\infty)$. We set
\begin{equation}
 I_{ij}(u)=\chi_{\rm ex}\!\left(\frac1D\min_{m\ne i,j}|X_m(u)-X_j(u)|\right)\,,
\end{equation}
with $I_{ij}=1$ if there is no third particle. Centering the exclusion at $X_j(u)$ allows us to vary $p$ by moving only $X_i(u)$.

Let $\psi\ge0$ be bounded and Lipschitz in $(u,x,v,w,l,e)$, supported where, for some $v_*,\varepsilon>0$,
\begin{equation}
 |v-w|\ge v_*\,,\qquad 1+\varepsilon\le l\le2-\varepsilon\,,\qquad
 \dist(u,\{0,s,t,T\})\ge\varepsilon\,.
\end{equation}
We define
\begin{align}
 Y_k&=\frac1{N^2 L}\sum_{i\ne j} I_{ij}(u)
       \frac{\psi(u,x,v,w,l,e)}{|p|^2}\ind_{\{r_-<|p|<r_+\}}\,,\label{Y}\\
 J(\psi)&=\int f_u(x,v)f_u(x,w)|v-w|
       \int_1^2\int_{S^1\subset(v-w)^\perp}\psi(u,x,v,w,l,e)\,\dd e\,\dd l
       \,\dd x\,\dd v\,\dd w\,\dd u\,.\label{J}
\end{align}
Here, $\dd e$ is arc length of total mass $2\pi$, and the outer integral is over $[0,T]\times\R^9$.

\begin{theorem}[Count of close encounters]\label{count}
For each residue class $\mathcal K$ of $k$ modulo three,
\begin{equation}\label{limit}
 \sum_{k\in\mathcal K}Y_k\pconv\frac{\beta-\alpha}{3}J(\psi)\,.
\end{equation}
Either endpoint of the radial interval may be included. If we replace the indicator in~\eqref{Y} by $\omega(\log(b/|p|)/L)$, for a nonnegative Lipschitz function $\omega$ supported in $[\alpha,\beta]$, the conclusion holds with $\int_\alpha^\beta\omega(c)\,\dd c$ in place of $\beta-\alpha$.
\end{theorem}

Within a residue class, the interval $[u,u+3D]$ used to estimate a passage ends by the next measurement time. We shall use this separation in Section~\ref{s:response} and prove Theorem~\ref{count} in Section~\ref{sub:smaller}.

\emph{Estimates from the particle dynamics.}
We recall the weights of He and Lin~\cite[(1.7), (1.11)]{HL}. For an unordered edge $e=\{i,j\}$, abbreviate
\begin{equation}
 r=r_{ij}=|X_i-X_j|\,,\qquad
 q=\min\{1,r+|V_i-V_j|+(Nr)^{-1/2}\}\,.
\end{equation}
We divide $[0,T]$ into $m=\lceil L\rceil$ intervals $J_l$ of length
$\ell_{\rm HL}=T/m$. We use the subscript to distinguish this length
from the mean spacing $\ell$ in Section~\ref{s:problem}. For a
constant $A_0$ fixed in the proof of~\cite[Proposition~4.1]{HL}, put
\begin{align}
 w_{e,l}&=\frac1{A_0L}\left(
 \frac{\ind_{\{l=1\}}}{Nr(0)^2q(0)^2}
 +\frac1{N\ell_{\rm HL}}\int_{J_l}\frac{\dd u}{r^2}
 +\frac1N\int_{J_l}\frac{(1+|\log q|)^2}{r^3q}\dd u\right),\notag\\
 W_e&=W_{ij}=\sum_{l=1}^m w_{e,l}\,.
\end{align}
The size of $W_e$ controls both the minimum separation of the pair and the integral of its absolute force. We shall also need sums of products of these weights over pairs sharing a label.

A \emph{stamping} of a graph assigns a block index~$l_e$ to each edge~$e$. The distinguished edges are those for which
$q(0)\le N^{-1/3+\nu_1}$, with $\nu_1$ as
in~\cite[Section~2.10]{HL}. The rank of a connected graph $F$ is
\begin{equation}
 g(F)=|E(F)|-|V(F)|+1+\#\{\text{distinguished edges of }F\}\,.
\end{equation}
For $k=|E(F)|$, we use the penalized weights and sums of~\cite[(2.45), (2.56)--(2.63)]{HL},
\begin{equation}
 P(F)=\exp\!\left(-\frac{k^2}{c_{\rm HL}^2 L}-\frac{Lu(F)^2}{B^2}\right)
       \mathfrak b(F)\prod_{e\in E(F)}w_{e,l_e}\,,\qquad
 Z_j=\sum_{g(F)=j}P(F)\,.
\end{equation}
The sum runs over connected stamped graphs. Here, $c_{\rm HL},B$ are the constants $c,B$ of~\cite[(2.60)]{HL}. The factor $\mathfrak b(F)$ accounts for cycles, and $u(F)$ is computed after two rounds of deletion of vertices of degree at most one. We recall the formulas in Section~\ref{s:response}. For a star, including a single edge, $\mathfrak b(F)=1$ and $u(F)=0$, so
\begin{equation}\label{eq:starproduct}
 \sum_{\text{stampings}}P(F)=e^{-k^2/(c_{\rm HL}^2L)}\prod_{e\in E(F)} W_e\,.
\end{equation}

We choose $\lambda>0$ sufficiently small, in particular $\lambda<\kappa/1000$. We distinguish this exponent from the parameter $\lambda_{\rm HL}$ denoted by $\lambda$ in~\cite{HL}.

\begin{lemma}[Bounds on trajectories and encounter weights]\label{input}
For every sufficiently small fixed~$\lambda>0$ and every fixed~$0<\lambda_0<\lambda/10$, we can choose the parameters in the proof of~\cite[Proposition~4.1, Steps~1--3]{HL} so that the following assertions hold on an event of probability tending to one. On this event, the initial restrictions of~\cite[Section~3.11]{HL} hold, none of the stopping conditions in~\cite{HL} is met up to time~$T$, and the rank bounds~$Z_j\le N^{t_j}$ of~\cite[(2.63)]{HL} hold at~$T$. Moreover, counting each unordered edge once, we have
\begin{align}
 &\max_i\sup_q|V_i(q)|\le C_0,\qquad
 \sum_i\sup_q(|X_i-Y_i|+|V_i-U_i|)^2\le N^{\lambda_0},\label{err}\\
 &\sum_e W_e+\sum_{e\sim f}W_e W_f\le N^{1+\lambda_0},\label{graph}\\
 &\sup_q r_{ij}(q)^{-2}\le CNLW_{ij},\qquad
 \int_0^T\frac{\dd q}{Nr_{ij}(q)^2}\le C\sqrt{LW_{ij}/N}\,.\label{imp}
\end{align}
In~\eqref{graph}, $e\sim f$ means distinct edges sharing a vertex.
For each label $i$, after removing its neighbors with
$W_{ij}>N^\lambda$, we have
\begin{equation}\label{weak}
 \sup_{a\le d}\left|\int_a^d\!
 \left(\frac1N\sum_{j\ne i:\,W_{ij}\le N^\lambda} K(X_i-X_j)
                 -E_q(X_i)\right)\dd q\right|\le bN^\lambda\,.
\end{equation}
There are at most a fixed number of removed neighbors per label. For each $v_*>0$ and $C<\infty$, uniformly in $i\ne j$,
\begin{equation}\label{eq:pair-time}
 \big|\{u\in[0,T]:r_{ij}(u)\le CD,\ |V_i(u)-V_j(u)|\ge v_*\}\big|
 \le C_{v_*,C}D\,.
\end{equation}
\end{lemma}

\begin{proof}
We first fix~$\zeta_{\rm HL}=10\lambda_{\rm HL}$ as in Step~1(2) of the proof of~\cite[Proposition~4.1]{HL}, and require~$\lambda<\zeta_{\rm HL}/10$. Given~$\lambda_0$, choose the trajectory exponent~$\varepsilon$ and the excess~$\delta_{\rm HL}$ in~$t_0=1+\delta_{\rm HL}$ so that
\begin{equation}
 0<\varepsilon<\lambda_0/100\,,\qquad
 0<\delta_{\rm HL}<\varepsilon/100\,,\qquad
 0<4\gamma<\varepsilon\,,
\end{equation}
where~$\gamma$ is the fine exponent in Step~1(4). We detail the intervening choices for the change of variables in Section~\ref{sub:stars}.

We work on the complement of the exceptional sets in Step~2, including those for the initial conditions. By Steps~2--3, this event has probability tending to one and none of the stopping conditions is met up to~$T$. On this event, the local and cycle hypotheses of~\cite[Section~3.1]{HL} hold, as do the rank bounds, the conclusions of~\cite[Proposition~1.5]{HL} and~\eqref{err}. For a star with one or two edges, the rank is at most two. Thus, by~\eqref{eq:starproduct},
\begin{equation}
 \sum_e W_e+\sum_{e\sim f}W_eW_f
 \le 2e^{4/(c_{\rm HL}^2L)}\sum_{j=0}^2 Z_j
 \le C N^{1+\delta_{\rm HL}}\le N^{1+\lambda_0}
\end{equation}
for large $N$. The two estimates in~\eqref{imp} are~\cite[(1.12)]{HL}.

For~\eqref{weak}, we first omit all neighbors of weight greater than $N^{\gamma/2}$. By~\cite[Proposition~1.5, (1.25) and proof of Proposition~4.1, Step~3]{HL}, their number per label is bounded, and the primitive from zero of the remaining force minus the field has norm at most $bN^{2\gamma}$. Taking differences and restoring the neighbors of weight at most~$N^\lambda$, we obtain from~\eqref{imp} the bound
\begin{equation}
 2bN^{2\gamma}+Cb\sqrt{L}\,N^{\lambda/2}\le bN^\lambda\,.
\end{equation}
Finally, by~\cite[Proposition~1.5]{HL}, every pair of particles belongs to a common test group. On the set in~\eqref{eq:pair-time}, $q\ge1\wedge v_*$. Summing~\cite[(1.10)]{HL} over the finitely many dyadic intervals $Q/2<q\le Q$ meeting this range gives the bound $C'\sum_{Q\ge1\wedge v_*}D/Q\le C_{v_*,C}D$.
\end{proof}

\emph{The impulse and its subsequent effect.}
In what follows, the event of Lemma~\ref{input} includes the stopping and rank conditions. It may depend on the fixed exponents. When several choices are needed, we intersect finitely many such events. All errors in the deterministic estimates are uniform on the corresponding events.
Call an edge $ij$ isolated in weight if all its other incident
edges at either endpoint have weight at most $N^\lambda$.
We allow fixed enlargements of the ranges of $|p|$,
$|v-w|$ and $l$, provided the speed stays bounded below,
$1/2<l<5/2$, and $|p|$ is between $r_-/4$ and $4R$.
For such enlargements, we require third particles to be at least
$K_0D/2$ from $X_j(u)$. We refer to the resulting conditions
as the enlarged conditions.

\begin{lemma}[Impulse and subsequent displacement due to one passage]\label{pass}
Suppose~\eqref{projection} satisfies these enlarged restrictions.
On the interval $[u,u+3D]$, put $P=X_i-X_j$, $a=v-w$ and $r=|p|$.
Then
\begin{equation}\label{straight}
 |P(q)-p-(q-\tau)a|\le o(1)(r+|q-\tau|),\qquad
 W_{ij}\ge c/(NLr^2)\,.
\end{equation}
If $ij$ is isolated in weight, we have $|P(q)|\ge c(r+|q-\tau|)$ on $[0,T]$,
\begin{equation}\label{eq:one-phase}
 \max_{m=i,j}\sup_{[0,T]}(|X_m-Y_m|+|V_m-U_m|)\le C/(Nr)\,,
\end{equation}
and
\begin{equation}\label{kick}
 B_i=\frac{2}{Nr|a|}H(u,x,v)e+o((Nr)^{-1})
\end{equation}
uniformly when $u$ stays a fixed positive distance from $0,s,t,T$.
For an ordered pair isolated in weight, at most one measurement satisfies the enlarged conditions with $l$ in a given compact subinterval of $(1,2)$.
\end{lemma}

\begin{proof}
\emph{Approximation during the passage.}
For $u\le q\le u+3D$, we have $|P(q)|\le CD$ by~\eqref{projection} and the speed bound. Each third particle stays at distance at least $D$ from both endpoints. Thus, each omitted third neighbor in~\eqref{weak} contributes at most $3/(ND)$ to the absolute impulse. If the mutual force was included in~\eqref{weak}, we can separate it with an error of at most $Cb\sqrt L\,N^{\lambda/2}$ by~\eqref{imp}. Hence, on this interval,
\begin{align}
 P''(q)&=E_q(X_i(q))-E_q(X_j(q))+\frac2N K(P(q))+\mathcal R(q)\,,\notag\\
 \sup_{J\subset[u,u+3D]}\left|\int_J\mathcal R(q)\,\dd q\right|
 &\le C\big(bN^\lambda+(ND)^{-1}+b\sqrt L\,N^{\lambda/2}\big)
 \le C'bN^\lambda\,.\label{eq:local-relative}
\end{align}
The supremum is over subintervals. Since $p\perp a$ and $|a|$ is bounded below,
\begin{equation}
 |p+(q-\tau)a|=(r^2+|a|^2(q-\tau)^2)^{1/2}\ge c_*(r+|q-\tau|)\,.
\end{equation}
On the incoming part, continue while the deviation from the line is at most half this lower bound. Using the exact position and velocity at $u$ and integrating~\eqref{eq:local-relative} twice, we obtain, for~$u\le q\le\tau$,
\begin{align}
 |P(q)-p-(q-\tau)a|
 &\le CDbN^\lambda+CD^3+\frac CN\int_u^q\frac{q-z}{(r+\tau-z)^2}\,\dd z\notag\\
 &\le C\left(DbN^\lambda+D^3+\frac1N\log(1+3D/r)\right)\notag\\
 &\le C\left(N^{-1+\nu+\lambda}+N^{-3/2+3\nu}+L/N\right)=o(r_-)
\end{align}
by~\eqref{parameters}. Here, retaining the factor $q-z$ gives a logarithm even at closest approach. This closes the estimate up to $\tau$. For $\tau\le q\le u+3D$, under the same continuation hypothesis,
\begin{align}
 |P'(q)-a|&\le C\left(bN^\lambda+D^2+\frac1N\int_0^{3D}\frac{\dd z}{(r+z)^2}\right)\notag\\
 &\le C\left(bN^\lambda+D^2+\frac1{Nr}\right)=o(1)\,,\notag\\
 |P(q)-p-(q-\tau)a|&\le o(r_-)+o(1)(q-\tau)\,.
\end{align}
The velocity bound holds also on the incoming part. Thus, the approximation persists up to $u+3D$. At $\tau$, we have $|P(\tau)|=(1+o(1))r$. Thus, by~\eqref{imp},
\begin{equation}
 W_{ij}\ge\frac{c}{NLr^2}\ge \frac{c'N^{2\kappa}}L>N^\lambda\,.
\end{equation}

\emph{Separation outside the passage.}
Suppose now that $ij$ is isolated in weight. By~\eqref{weak}, the relative equation~\eqref{eq:local-relative} holds on $[0,T]$, with the same bound on the primitive. The only properties of the local approximation we need for the continuation are, for every fixed $M$,
\begin{equation}\label{eq:passage-local}
 P(\tau+y)=p+ya+o(r)\,,\qquad P'(\tau+y)=a+o(1)
 \qquad (|y|\le Mr)\,.
\end{equation}
Indeed, $R=o(D)$, so this interval lies in the one just considered.

We take~$M$ large compared with the reciprocal of the lower bound on the relative speed. Starting at~$\tau\pm Mr$, we continue in the corresponding direction as long as $|P(q)|\ge |a||q-\tau|/2$. By~\eqref{eq:passage-local}, this holds strictly at the starting points. For $d=|q-\tau|\ge Mr$, write $S_d$ for the maximum of $|P|$ between $\tau$ and $q$. The absolute mutual impulse between those times is bounded by
\begin{equation}
 \frac CN\left(\int_0^{Mr}\frac{\dd y}{(r+y)^2}+
 \int_{Mr}^\infty\frac{\dd y}{|a|^2y^2}\right)\le \frac{C'}{Nr}=o(1)\,.
\end{equation}
Since $T^2\sup_z\|\nabla E_z\|_\infty\le1/64$, integration of~\eqref{eq:local-relative} from $\tau$ gives
\begin{align}
 S_d&\le 2r+(|a|+o(1))d+\tfrac1{128}S_d\,,\notag\\
 |P(q)|&\ge |a|d-2r-o(1)d-\tfrac1{128}S_d>|a|d/2\,.
\end{align}
This proves the claimed global separation. In particular,
\begin{equation}\label{eq:passage-tail}
 \int_{|q-\tau|>Mr}\frac{\dd q}{N|P(q)|^2}\le\frac C{MNr}\,.
\end{equation}

If two measurements of this ordered pair at $kD<k'D$ have $l,l'\in[1+\varepsilon,2-\varepsilon]$, their predicted times satisfy
\begin{equation}
 \tau'-\tau=(k'-k+l'-l)D\ge 2\varepsilon D\,.
\end{equation}
The global separation for the first measurement and~\eqref{straight} for the second then give
\begin{equation}
 2c\varepsilon D\le |P(\tau')|\le (1+o(1))|p'|\le 8R=o(D)\,,
\end{equation}
a contradiction. This argument includes adjacent times in different residue classes.

\emph{Response of the two particles.}
For $m=i,j$, the primitive of the acceleration minus $E_q(X_m)$ is bounded by $bN^\lambda+C/(Nr)$ by~\eqref{weak} and the global separation. Thus, writing $D_m(q)=|\Delta x_m(q)|+|\Delta v_m(q)|$ for this paragraph, we have
\begin{equation}
 D_m(q)\le bN^\lambda+\frac C{Nr}+C\int_0^qD_m(y)\,\dd y\,.
\end{equation}
Since $NrbN^\lambda\le4N^{\lambda-\kappa}=o(1)$, Gronwall's inequality gives~\eqref{eq:one-phase}.

Linearization about $Y_i$ gives
\begin{align}
 \Delta v_i'(q)
 &=\nabla E_q(Y_i(q))\Delta x_i(q)+\frac1N K(P(q))+\mathcal R_i(q)
       +O((Nr)^{-2})\,,\notag\\
 \sup_{0\le q\le T}\left|\int_0^q\mathcal R_i(z)\,\dd z\right|&\le bN^\lambda
\end{align}
by~\eqref{weak}. Along the characteristic of $i$, the function $H_i(q)=H(q,Y_i(q),U_i(q))$ has bounded variation, since it is smooth with bounded derivative on either side of $s,t$. By variation of constants and integration by parts against the primitive of $\mathcal R_i$,
\begin{align}
 \left|B_i-\frac1N\int_0^T H_i(q)K(P(q))\,\dd q\right|
 &\le C(Nr)^{-2}+C(\|H_i\|_\infty+\operatorname{Var}H_i)bN^\lambda
 =o((Nr)^{-1})\,.
\end{align}
For $u$ away from $0,s,t,T$ and $|q-\tau|\le Mr$,~\eqref{eq:one-phase} and $|z|\le CD$ give
\begin{equation}
 |H_i(q)-H(u,x,v)|\le C_M(D+(Nr)^{-1})=o(1)\,.
\end{equation}
Consequently, setting $q=\tau+ry$ and using~\eqref{eq:passage-local} and~\eqref{eq:passage-tail}, we obtain
\begin{align}
 NrB_i
 &=H(u,x,v)\int_{-M}^M\frac{e+ya}{(1+|a|^2y^2)^{3/2}}\,\dd y+O(M^{-1})+o(1)\notag\\
 &=\frac{2M H(u,x,v)e}{\sqrt{1+M^2|a|^2}}+O(M^{-1})+o(1)\,.
\end{align}
Letting first $N\to\infty$ and then $M\to\infty$ proves~\eqref{kick}.
\end{proof}

Even without isolation in weight, a pair satisfies the enlarged conditions at only a bounded number of times. Indeed, for fixed small $c>0$, on $[u,u+cD]$ its separation is at most $CD$ and its speed at least half the prescribed lower bound, by the velocity estimate in the proof. The intervals are disjoint, and~\eqref{eq:pair-time} bounds their total length by $CD$. Thus, summing over measurements satisfying the enlarged conditions, we have
\begin{align}
 \sum\frac1{N^2|p|^2}
 &\le\frac{CL}N\sum_e W_e\le CLN^{\lambda_0}\,,\notag\\
 \sum_{\text{not isolated in weight}}\frac1{N^2|p|^2}
 &\le\frac{CL}{N^{1+\lambda}}\sum_{e\sim f}W_eW_f
 \le CLN^{\lambda_0-\lambda}\,.\label{total}
\end{align}
We used~\eqref{straight} and~\eqref{graph}, observing that in the second sum some adjacent edge $f$ satisfies $W_f>N^\lambda$.

\subsection{The count at a larger radius}\label{s:short}

We first replace the weight in the impact plane by a probability density supported on an annulus of radius comparable to $R$. The original Vlasov trajectories need not approximate the positions to within $o(R)$. By restarting them on the finest subdivision of Section~\ref{s:restart}, we obtain this accuracy for most labels.

Let~$\varphi$ be a nonnegative, radial Lipschitz function on the plane, supported in~$1<|p|<2$ and of integral one. We write
$\varphi_R(p)=R^{-2}\varphi(p/R)$. For a nonnegative bounded
Lipschitz $g=g(u,x,v,w,l)$ with the same support restrictions as
$\psi$, put
\begin{equation}
 C_k(g)=\frac1{N^2}\sum_{i\ne j}I_{ij}(u)\varphi_R(p)g(u,x,v,w,l)\,.
\end{equation}
The corresponding integral is
\begin{equation}
 C(g)=\int f_u(x,v)f_u(x,w)|v-w|
             \int_1^2 g(u,x,v,w,l)\dd l\,\dd x\dd v\dd w\dd u\,.
\end{equation}
\begin{lemma}[The count at the larger radius]\label{coarse}
In each residue class, $\sum_k C_k(g)\pconv C(g)/3$, also when the sum and the integral are restricted to any fixed subinterval of $[0,T]$. Moreover, the sum on any
one interval of length $N^{-.02}$ is $O_{\Prob}(N^{-\lambda/2})$,
uniformly over the intervals. The same uniform upper bound holds
for the enlarged conditions with bounded weights in place of $g$ and
$R^{-2}\ind_{\{R/4<|p|<4R\}}$ in place of $\varphi_R$.
\end{lemma}

\begin{proof}
Let~$J$ range over the cells of the finest subdivision of~$[0,T]$ in Section~\ref{sub:norms}, of length~$N^{-.02}\le d<2N^{-.02}$. We assign a measurement at a common endpoint to the cell on its right. At the left endpoint of each cell, Lemma~\ref{sub:samples} gives a sample of independent phases with the Vlasov density at that time. With probability tending to one, at most~$N^{.80}$ labels have been changed in each cell. We evolve these samples by the Vlasov flow on their respective cells. Only the independence of the phases within each sample is needed.

\emph{The independent count.}
For $u=kD\in J$, let $\bar C_k$ be the count computed on these characteristics with $I_{ij}$ replaced by one. At fixed $x,v,w$, the substitution
\begin{equation}
 z=p-lD(v-w)\,,\qquad \dd z=D|v-w|\,\dd^2p\,\dd l
\end{equation}
gives
\begin{align}
 \E[\bar C_k]
 &=\left(1-\frac1N\right)D\int f_u(x+z,v)f_u(x,w)|v-w|\varphi_R(p)g
     \,\dd^2p\,\dd l\,\dd x\,\dd v\,\dd w\notag\\
 &=\left(1-\frac1N\right)D\int f_u(x,v)f_u(x,w)|v-w|g
     \,\dd l\,\dd x\,\dd v\,\dd w+O(D^2)
\end{align}
since $|z|\le CD$ and $\int\varphi_R=1$. The sum of these expectations over one class is a Riemann sum with step $3D$ and tends to $C(g)/3$.

We write $A_{ij}$ for the sum of $\varphi_R(p)g$ over the times of the class in $J$ for the ordered pair $ij$ in this sample. Since a contributing pair has separation at most $CD$ and relative speed at least $v_*$, any two such times in $J$ are within $C D$ of one another by~\eqref{eq:two-visits}. There are at most $C$ of them. Conditioning on either trajectory and making the same substitution for the other gives
\begin{equation}
 0\le A_{ij}\le CR^{-2}\,,\qquad
 \max\{\E_i[A_{ij}],\E_j[A_{ij}]\}\le C(1+d/D)D\le Cd\,.
\end{equation}
Terms with disjoint labels are independent. If only one label is common, conditioning on it bounds the expectation of the product by $Cd^2$. If both labels are common, we use the supremum bound for one factor and the expectation bound for the other to obtain $Cd/R^2$. Consequently,
\begin{align}
 \operatorname{Var}\!\left(\sum_{k\in\mathcal K:\,kD\in J}\bar C_k\right)
 &\le\frac C{N^4}\left(N^2\frac d{R^2}+N^3d^2\right),\notag\\
 \Prob\!\left(\max_J\left|\sum_{k\in\mathcal K:\,kD\in J}
               (\bar C_k-\E[\bar C_k])\right|>\epsilon d\right)
 &\le\frac C{\epsilon^2}\left(\frac1{N^2R^2d^2}+\frac1{Nd}\right)=o(1)\,.
\end{align}
Thus, the error on every cell is $o_{\Prob}(d)$ uniformly, and the sum of the counts is $O_{\Prob}(d)$ per cell. This also proves convergence on any fixed subinterval, since the two boundary cells contribute $O_{\Prob}(d)$. The same upper bounds hold with bounded weights on fixed enlargements of the supports and with the normalized annulus indicator of the statement. By conditioning on the pair at each time, the expected total weight for which a third independent particle lies within $CD$ of the second is at most
\begin{equation}
 CND^3\sum_k D\le C'ND^3=O(N^{-1/2+3\nu})\,.
\end{equation}

\emph{Removal of exceptional endpoints.}
As in Section~\ref{sub:norms}, let $D_i=b^{-1}\sup_{[0,T]}(|\Delta x_i|+|\Delta v_i|)$. On $J$, exclude the changed labels and those with $D_i>N^{.014}$. By~\eqref{err}, their set $A_J$ satisfies
\begin{equation}
 \# A_J\le N^{.80}+N^{-.028}\sum_i D_i^2
 \le N^{.80}+N^{1+\lambda_0-.028}\,.
\end{equation}
In the independent sample, at most $CL$ partners approach any one Vlasov trajectory from a fixed phase box within $CD$ on $J$. Indeed,~\eqref{tube} applies since
\begin{equation}
 N(D^3+dD^2)=O(N^{-1/2+3\nu}+N^{-.02+2\nu})=o(1)\,.
\end{equation}
The estimate holds simultaneously for every such trajectory, so the excluded labels may depend on the full sample. By bounded multiplicity, their total contribution is at most
\begin{equation}\label{eq:coarse-excluded}
 \frac{CL}{N^2R^2}\sum_J\# A_J
 \le CLN^{-1+2\kappa+.02}(N^{.80}+N^{1+\lambda_0-.028})=O(N^{-.006})\,.
\end{equation}

We estimate the actual weight of pairs having an endpoint in $A_J$. Among these pairs, those not isolated in weight contribute at most $CLN^{\lambda_0-\lambda}$ by~\eqref{total}. On every other contributing pair,~\eqref{eq:one-phase} gives
\begin{equation}
 D_i+D_j\le Cb^{-1}/(NR)=CN^\kappa<N^{.014}\,.
\end{equation}
Thus, only a changed label can be excluded. It can have at most one such partner since $W_{ij}>N^\lambda$, and the multiplicity is bounded. The total weight lost here is at most $CN^{-1+2\kappa+.02+.80}$.

\emph{Comparison for the remaining endpoints.}
We now compare all pairs with both labels outside $A_J$, irrespective of isolation in weight. For $i\notin A_J$, the comparison characteristic starts from the actual phase at the left endpoint. By~\eqref{restart}, its velocity and position errors on $J$ are bounded, respectively, by
\begin{equation}
 CbN^{.014}\,,\qquad CbdN^{.014}\le C'bN^{-.006}\,.
\end{equation}
We use bars to distinguish the corresponding variables in~\eqref{projection}. When either pair weight is nonzero before the exclusion of third particles, both relative speeds are bounded below and $|z|+|\bar z|\le CD$. It follows that
\begin{align}
 |p-\bar p|&\le C(bN^{-.006}+DbN^{.014})\le C'bN^{-.006}=o(R)\,,\notag\\
 |l-\bar l|&\le C(bN^{-.006}/D+bN^{.014})=o(1)\,.
\end{align}
Since~$\varphi$ is radial, we may compare the two weights even when the impact planes differ. Writing~$\bar g$ for~$g$ evaluated on the comparison paths, we have on the enlarged support
\begin{align}
 R^2|\varphi_R(p)g-\varphi_R(\bar p)\bar g|
 &\le C\left(\frac{|p-\bar p|}R+|g-\bar g|\right)\notag\\
 &\le C'\left(N^{-.006+\kappa}+bN^{.014}+|l-\bar l|\right)=o(1)\,.
\end{align}
If either weight is nonzero, then~$R/2<|\bar p|<3R$ for large~$N$. Hence, after division by~$N^2$ and summation, the error is at most~$o(1)$ times the independent count with weight~$R^{-2}$ on the enlarged support. This is~$o_{\Prob}(1)$ by the preceding bound. For the uniform upper bound in the statement, we only need the inclusion in a fixed enlargement of the annulus.

It remains to estimate the weight lost to~$1-I_{ij}$. If the third label is outside~$A_J$, the independent triple estimate applies with an enlarged constant. For~$m\in A_J$, we partition~$J$ into~$\lceil 1+CdbD_m/D\rceil$ equal intervals~$I$ and restart at each left endpoint. By~\eqref{restart}, for~$C$ sufficiently large,
\begin{equation}
 \sup_I|X_m-Y_m^I|\le Cb |I|D_m\le D\,.
\end{equation}
Continuing each restarted characteristic to the whole cell, we may apply~\eqref{tube}. Thus, the number of particles affected in the comparison samples, counting a label once per cell, is at most
\begin{align}
 CL\sum_J\sum_{m\in A_J}(1+dbD_m/D)
 &\le C'L\left(\sum_J\#A_J+N^{-\nu}\sum_{D_m>N^{.014}}D_m\right)\notag\\
 &\le C'L\left(N^{.82}+N^{1+\lambda_0-.008}+N^{1+\lambda_0-.014-\nu}\right)\,.
\end{align}
Here, $dbN^{.014}/D=o(1)$ and~$\sum_{D_m>N^{.014}}D_m\le N^{-.014}\sum_m D_m^2$. Each such particle has at most~$CL$ possible partners in the independent sample, with bounded multiplicity. Hence, the lost weight is at most
\begin{equation}
 \frac{CL^2}{N^2R^2}\left(N^{.82}+N^{1+\lambda_0-.008}
 +N^{1+\lambda_0-.014-\nu}\right)=O(N^{-.006})\,.
\end{equation}

This proves the limit. Any interval of length $N^{-.02}$ meets at most three cells. Using just the upper bounds for the actual count on these cells, we obtain, uniformly over the intervals,
\begin{equation}
 O_{\Prob}(d)+O(N^{-.006})+O(LN^{\lambda_0-\lambda})
 =O_{\Prob}(N^{-\lambda/2})\,.\qedhere
\end{equation}
\end{proof}

For $\alpha<\beta<10^{-4}$, this already gives Theorem~\ref{count} without differentiating the particle flow. Indeed, for the Lipschitz cutoff of that theorem, the pair weight before normalization by $N^2$ is
\begin{equation}
 \frac{\psi}{L|p|^2}\omega\left(\frac{\log(b/|p|)}L\right)\,.
\end{equation}
We denote this weight by~$F$ and its value on the comparison paths by~$\bar F$. It has plane integral bounded uniformly in~$N$ and supremum~$O(r_-^{-2})$. The variance bound and~\eqref{eq:coarse-excluded} remain valid with~$r_-$ in place of~$R$, since~$\beta<10^{-4}$. In~\eqref{eq:one-phase}, we now obtain~$D_i+D_j\le CN^\beta$. For the remaining labels, if either weight is nonzero, then
\begin{equation}
 |p-\bar p|\le CbN^{-.006}=o(r_-)\,,\qquad r_-/2<|\bar p|<2r_+\,.
\end{equation}
On this set,
\begin{align}
 \big||p|^{-2}-|\bar p|^{-2}\big|&\le C|p-\bar p|\,|\bar p|^{-3}\,,\notag\\
 \left|\log\frac{|p|}{|\bar p|}\right|+
 \left|\frac p{|p|}-\frac{\bar p}{|\bar p|}\right|
 &\le C\frac{|p-\bar p|}{|\bar p|}\le C'N^{-.006+\beta}\,.
\end{align}
By Lipschitz continuity of~$\psi$ and~$\omega$ and the preceding bounds on the other arguments, we obtain, with the enlarged speed and time restrictions,
\begin{align}
 |F-\bar F|&\le CN^{-.006+\beta}
 \frac{\ind_{\{r_-/2<|\bar p|<2r_+\}}}{L|\bar p|^2}\,,\notag\\
 \int_{r_-/2<|\bar p|<2r_+}\frac{\dd^2\bar p}{L|\bar p|^2}
 &=\frac{2\pi}L\log\frac{4r_+}{r_-}
 =2\pi\left(\beta-\alpha+\frac{\log4}L\right)\,.
\end{align}
The same first moment calculation therefore bounds the normalized sum of the errors by~$O_{\Prob}(N^{-.006+\beta})$. The angular integral is continuous in the velocities by a local rotation of the plane, since the relative speed is bounded below. For the radial integral,
\begin{equation}
 \int_{r_-}^{r_+}\omega\left(\frac{\log(b/r)}L\right)\frac{\dd r}{Lr}
 =\int_\alpha^\beta\omega(c)\,\dd c\,.
\end{equation}
This gives the limit for Lipschitz cutoffs. Approximation from above and below on slightly enlarged and reduced exponent intervals gives~\eqref{limit}. To reach every~$\beta<1/2$, we next change the impact parameter in the particle system itself.

\subsection{Changing an impact parameter and controlling earlier counts}\label{s:response}

At time $u$, translate $X_i(u)$ in $(v-w)^\perp$, keeping all other coordinates fixed. By~\eqref{projection}, the impact parameter undergoes the same translation, while $x,v,w,l$ and $I_{ij}(u)$ are unchanged. To determine how the translation affects the density at time~$u$ and the counts before~$u$, we follow the translated configuration backwards. We impose the bounds of Lemma~\ref{input} only on the original histories.

\emph{The derivative of the flow.}
Let $k_{ij}(q)=C_1/(N r_{ij}(q)^3)$, with $C_1$ large enough to
dominate the Lipschitz bound for the pair force when its argument
moves by at most half its length. For each edge $e=ij$, omit $k_{ij}$ from this family. For a label $a=i$ or $j$, let $S_a^e$
be one plus the sum over all walks starting at $a$ of the integrals
\begin{equation}\label{walk}
 \int_{T>q_1>\cdots>q_m>0}
 \prod_{h=1}^m k_{e_h}(q_h)
 \prod_{h=1}^{m-1}(q_h-q_{h+1})\dd q_1\cdots\dd q_m,\qquad m\ge1\,.
\end{equation}
At each step, choose an incident edge other than $e$ and either stay at the present vertex or move to the other endpoint. In the expansion of the position equation backwards in time, the factors $q_h-q_{h+1}$ arise from integrating a velocity change to obtain a displacement. With no such factor after the last step,~\eqref{walk} also bounds the corresponding contribution to the velocity. At fixed $N$, boundedness of the kernels and the simplex volume give absolute convergence.

\begin{lemma}[A weighted estimate for derivatives of the flow]\label{walklemma}
On the events of Lemma~\ref{input}, with the parameters chosen as in the proof,
\begin{equation}\label{weightedwalk}
 \sum_{e=ij\ {\rm isolated\ in\ weight}} W_e(S_i^e+S_j^e)
 \le N^{1+\lambda_0}\,.
\end{equation}
\end{lemma}

\begin{proof}
We use the estimate of He and Lin for~\eqref{walk} with a prescribed set of distinct edges. To account for $W_e$, we shall adjoin the deleted edge to this set. The isolation assumption enters only in this last step.

\emph{Estimate for a fixed support.}
In this proof, we write $c=c_{\rm HL}$ and denote the rank cutoffs $G,R$ of~\cite[(2.62)]{HL} by $G_*,R_*$. Let $F$ be the support of a walk, $n=|E(F)|$ and $j=g(F)$. We recall the two factors in~\cite[(2.56), (2.58)]{HL}. We delete all vertices of degree at most one and repeat the operation on the resulting graph. Let~$d_v$ be the degree of~$v$ in the resulting graph~$F^{(2)}$. For $d_v=2$, let $f_v,f_v'$ be its incident edges. Then
\begin{equation}
 u(F)=\sum_{v\in F^{(2)}}(d_v-2)_+
       +\frac1m\sum_{v:\,d_v=2}|l_{f_v}-l_{f_v'}|\,,\qquad
 -\log\mathfrak b(F)=\int_{N^{\zeta_{\rm HL}}}^{\infty} r_x(F)\,\frac{\dd x}x\,,
\end{equation}
where $r_x(F)$ is the cycle rank of the subgraph with $W_f>x$ and $m=\lceil L\rceil$ is the number of time blocks.

We apply~\cite[Section~3.1]{HL} to two identical copies of the original history. The local and cycle restrictions and the rank bounds~\cite[(2.63)]{HL} hold by Lemma~\ref{input}. We denote the kernel of~\cite[Lemma~1.3]{HL} on these copies by~$k_f^{\rm HL}$. For~$f=ad$,
\begin{equation}
 k_f^{\rm HL}(q)=\frac{2C}{Nr_{ad}(q)^3}\,,\qquad
 k_f(q)\le C_3 k_f^{\rm HL}(q)\,,\qquad C_3=\max\{1,C_1/(2C)\}\,,
\end{equation}
where~$C_3$ is fixed before~$A_0$. We set
\begin{equation}
 m_f=\min_{\tau\in[0,T]}\int_0^T|q-\tau|k_f^{\rm HL}(q)\,\dd q\,,\qquad
 \sigma_*=\nu_1/5000\,.
\end{equation}
Call~$f$ regular if~$m_f\le N^{-\sigma_*}$. By~\cite[Lemma~2.9 and Section~3.1]{HL}, the other edges form a matching and~$\sup_f m_f$ is bounded independently of~$A_0$.

We stop the walk at the first step at which at least one of the following three conditions holds.
\begin{equation}
 n=n_*=\lceil cL\rceil\,,\qquad
 \#\{\text{regular edges used at least twice}\}=M_*=\lceil40/\sigma_*\rceil\,,
 \quad\text{or}\quad j\ge G_*\,.
\end{equation}
At the stopping step, $j\le G_*+1<R_*$, since adding one edge raises the rank by at most two.

We set $j_n=(n-1-R_*)_+$, $L_n=(T/j_n)^{j_n}$, with $L_n=1$ for $j_n=0$. By~\cite[Lemmas~3.1--3.2, (3.3)]{HL}, for a given support $F$ up to and including the stopping step, the sum of~\eqref{walk} over walks with at least $m_1$ repeated regular edges is bounded by
\begin{equation}\label{HLwalk}
 CL^{C'}(C_2 A_0 L)^n L_n N^{-m_1\sigma_*}
 \mathfrak b(F)\sum_{\text{stamps}:\,u(F)\le C_*'}\prod_{f\in E(F)} w_{f,l_f}\,.
\end{equation}
Indeed, up to this step~$n\le n_*\le200cL$, the cycle rank is at most~$j<R_*$, and at most~$M_*$ regular edges are repeated. The two factors under the square root in their (3.3) agree. We fix~$C_*'$ before~$B,c,A_0$.

We check the effect of the multiplier~$C_3$ in the block estimate~\cite[(1.13)]{HL} and in the sum over repetitions. For each~$f$, we keep the occurrence nearest a minimizer in the definition of~$m_f$. The integrals for these~$n$ occurrences introduce a factor of at most~$C_3^n$. For the remaining occurrences, we set
\begin{equation}
 z_f=\begin{cases}
 N^{\sigma_*}&\text{if }f\text{ is regular}\,,\\
 1&\text{otherwise}\,.
 \end{cases}
 \qquad
 \sup_f z_fm_f\le\max\{1,\sup_f m_f\}\le C
\end{equation}
by~\cite[Section~3.1]{HL}. If~$h_f$ occurrences of~$f$ remain, then
\begin{equation}
 \prod_{f\in E(F)} z_f^{-h_f}
 = N^{-\sigma_*\sum_{f\ {\rm regular}} h_f}\le N^{-m_1\sigma_*}\,.
\end{equation}
Let~$\tau_f$ be the chosen minimizer. Each extra occurrence at time~$q$ contributes a factor~$2|q-\tau_f|$ by~\cite[(3.2)]{HL}, and there are at most two choices of endpoint. Thus,
\begin{equation}
 2\int_0^T 2|q-\tau_f|z_f k_f(q)\,\dd q\le4C_3z_fm_f\,.
\end{equation}
Ordering the~$h_f$ extra times on~$f$ divides the corresponding power by~$h_f!$. Summing over all multiplicities, we bound the contribution of the extra occurrences by
\begin{align}
 N^{-m_1\sigma_*}\prod_{f\in E(F)}\sum_{h\ge0}\frac{(4C_3 z_fm_f)^h}{h!}
 &=N^{-m_1\sigma_*}\exp\!\left(4C_3\sum_f z_fm_f\right)
 \le N^{-m_1\sigma_*} C_4^n\,.
\end{align}
We absorb~$(C_3C_4)^n$ into~$C_2^n$ in~\eqref{HLwalk}. Thus, for sufficiently large~$N$ depending on~$A_0$, we can take~$C_2$ independent of~$A_0$. The prefactor~$C$ and the exponent~$C'$ may depend on~$A_0$.

\emph{Walks reaching a stopping condition.}
Let $0<\epsilon'<\lambda_0/100$. As in~\cite[proof of Proposition~3.3, (3.6)--(3.8)]{HL}, take $B$ sufficiently large, then $c$ sufficiently small, and finally $A_0$ sufficiently small. In particular, require $(C_*'+176)^2/B^2<\epsilon'$. For $n\le n_*$, summing the stamped factor in~\eqref{HLwalk} over supports of rank $j$ gives
\begin{equation}
 \sum_{F:\,|E(F)|=n,\ g(F)=j}\mathfrak b(F)
  \sum_{\text{stamps}:\,u(F)\le C_*'}\prod_{f\in E(F)}w_{f,l_f}
 \le e^{n^2/(c^2 L)+L(C_*')^2/B^2}Z_j\le e^{2n/c}N^{\epsilon'+t_j}\,.
\end{equation}
To see the dependence on $A_0$, put $x=C_2 A_0 L e^{43/c}$. Since $L_n\le T^{j_n}/j_n!$,
\begin{align}
 \sum_{n=1}^{n_*}x^n L_n
 &\le \sum_{n=1}^{R_*+1}x^n+x^{R_*+1}\sum_{h\ge1}\frac{(Tx)^h}{h!}
 \le (R_*+1)(1+x)^{R_*+1}e^{Tx}\le N^{\epsilon'}
\end{align}
provided $TC_2 A_0 e^{43/c}<\epsilon'/2$ and $N$ is sufficiently large. Thus,
\begin{equation}
 \sum_{n\le n_*}(C_2 A_0 L)^n e^{2n/c} L_n\le N^{\epsilon'}\,,\qquad
 (C_2 A_0 L)^{n_*} e^{2n_*/c} L_{n_*}
 \le N^{\epsilon'}e^{-41n_*/c}\le N^{-40}\,.
\end{equation}
The other two stopping conditions give $N^{-M_*\sigma_*}\le N^{-40}$ or $N^{t_j}\le N^{-30}$ for $j\ge G_*$. Since $t_j\le1+\delta_{\rm HL}$, the total weight of walks stopped at the first such step, summed over all starting points, is bounded by
\begin{equation}
 CL^{C'}N^{2\epsilon'}\big(N^{1+\delta_{\rm HL}-40}+N^{-30}\big)\le N^{-15}\,.
\end{equation}
Let $S$ be the maximum over starting points of the unrestricted sum, including the empty walk and allowing all edges. For the continuation of a stopped walk, bound the intervening time difference by one and enlarge the interval of integration to $[0,T]$. Positivity gives
\begin{equation}
 S\le1+CL^{C'}N^{1+\delta_{\rm HL}+2\epsilon'}+N^{-15}S\,,\qquad S\le N^2\,.
\end{equation}
Thus, the contribution to~\eqref{weightedwalk} of walks reaching a stop is at most $2N^{-15}S\sum_e W_e=o(1)$ by~\eqref{graph}.

\emph{Adjoining the omitted edge.}
For every remaining nonempty walk in~$S_i^e+S_j^e$, the support~$F$ omits~$e=ij$ and meets at least one endpoint. Thus, $F\cup\{e\}$ is connected. Since~$e$ is isolated in weight and~$\lambda<\zeta_{\rm HL}$, we have, for~$x>N^{\zeta_{\rm HL}}$,
\begin{equation}
 \{f\in E(F):f\sim e,\ W_f>x\}=\varnothing\,,\qquad
 r_x(F\cup\{e\})=r_x(F)\,.
\end{equation}
Indeed, in the subgraph of edges of weight above~$x$, the added edge is either absent or a component by itself. Consequently,
\begin{align}
 \mathfrak b(F\cup\{e\})&=\mathfrak b(F)\,,\qquad
 g(F\cup\{e\})\le g(F)+2\le G_*+1<R_*\,,\notag\\
 u(F\cup\{e\})&\le u(F)+176\le C_*'+176\,.
\end{align}
The last line follows from~\cite[Lemma~2.12 and the last line of its proof]{HL} since the two graphs have at most two common vertices.

Multiplication by $W_e$ sums over the stamps of the new edge. For a given stamped union, there are at most $2(n+1)$ choices for this edge and the starting point. Hence, for $n<n_*$, the sum over edges $e$ isolated in weight and supports $F$ of the stamped factor in~\eqref{HLwalk} times $W_e$ is at most
\begin{align}
 &2(n+1)\exp\!\left(\frac{(n+1)^2}{c^2 L}
             +\frac{L(C_*'+176)^2}{B^2}\right)\sum_{j\le G_*+1}Z_j\notag\\
 &\qquad\le C(n+1)e^{2(n+1)/c}N^{1+\delta_{\rm HL}+\epsilon'}\,.
\end{align}
The empty walks contribute~$2\sum_{e\ {\rm isolated\ in\ weight}} W_e\le CN^{1+\delta_{\rm HL}}$ by the proof of~\eqref{graph}. Including the walks that reach a stop, we conclude that
\begin{align}
 &\sum_{e=ij\ {\rm isolated\ in\ weight}}W_e(S_i^e+S_j^e)\notag\\
 &\qquad\le o(1)+CN^{1+\delta_{\rm HL}}
 +CL^{C'+1}N^{1+\delta_{\rm HL}+\epsilon'}
       \sum_{1\le n<n_*}(C_2 A_0L)^n e^{2n/c}L_n\notag\\
 &\qquad\le C'L^{C'+1}N^{1+\delta_{\rm HL}+2\epsilon'}\le N^{1+\lambda_0}\,,
\end{align}
since~$\delta_{\rm HL}+2\epsilon'<\lambda_0$. This proves~\eqref{weightedwalk}.
\end{proof}

We call a measurement \emph{admissible} if it satisfies the enlarged conditions of Lemma~\ref{pass}, the pair is isolated in weight, and $S_i^{ij}+S_j^{ij}\le N^\lambda$. We discard the measurements that satisfy the enlarged conditions but fail one of the last two conditions. By bounded multiplicity and~\eqref{straight}, we have
\begin{align}
 \sum_{\rm discarded}\frac1{N^2|p|^2}
 &\le CLN^{\lambda_0-\lambda}
 +\frac{CL}{N^{1+\lambda}}\sum_{e=ij\ {\rm isolated\ in\ weight}}W_e(S_i^e+S_j^e)
 \le C'L N^{\lambda_0-\lambda}\,.\label{reject}
\end{align}
We used~\eqref{total} for the first condition and~\eqref{weightedwalk} for the second.

\emph{The density at the time of measurement.}
Let $\Phi_u$ be the Hamiltonian flow from time zero to $u$ and $Z=(Z_m)_m$ the initial phases. At an admissible measurement, translate $X_i(u)$ by a vector $h$ of norm at most $4R$, keeping the other coordinates fixed. We denote the changes along the backward flow by $\delta X_m,\delta V_m$ and the resulting changes at time zero by $\delta Z_m$.

\begin{lemma}[Effect of a translation at the measurement time]\label{shift}
Uniformly on these measurements and translations,
\begin{align}
 &\sum_m\sup_{q\le u}(|\delta X_m(q)|+|\delta V_m(q)|)
 +\sum_{a<d}\int_0^u k_{ad}(q)(|\delta X_a(q)|+
                   |\delta X_d(q)|)\dd q \le C R N^\lambda ,
 \label{change}\\
 &\frac{\prod_m f_0(Z_m+\delta Z_m)}{\prod_m f_0(Z_m)}
       =1+o(1)\,.\label{ratio}
\end{align}
For the second assertion, further restrict the original sample to
$\min_m f_0(Z_m)\ge N^{-1-\lambda}$, an event of probability tending to one.
\end{lemma}

\begin{proof}
Since $\tau-u\ge D/2$, the global separation in Lemma~\ref{pass} gives
\begin{equation}\label{eq:direct-translation}
 \int_0^u k_{ij}(q)\,\dd q
 \le\frac CN\int_0^u\frac{\dd q}{(\tau-q)^3}
 \le\frac{C}{ND^2}=CN^{-2\nu}\,.
\end{equation}
We continue backwards from $u$ while every relative position changes by at most half its original length. This holds initially, since all distances from $X_i(u)$ are at least $cD$. On the interval of continuation $[q_0,u]$, the mean value theorem gives
\begin{align}
 |\delta V_a(q)|&\le\sum_{d\ne a}\int_q^u k_{ad}(y)
             (|\delta X_a(y)|+|\delta X_d(y)|)\,\dd y\,,\notag\\
 |\delta X_a(q)|&\le |h|\ind_{\{a=i\}}+\sum_{d\ne a}\int_q^u(y-q) k_{ad}(y)
             (|\delta X_a(y)|+|\delta X_d(y)|)\,\dd y\,.
\end{align}
We denote the left-hand side of~\eqref{change} on~$[q_0,u]$ by~$A$ and set~$x_a(q)=|\delta X_a(q)|$. By~\eqref{eq:direct-translation}, the contribution of~$e=ij$ to the second sum in~$A$ satisfies
\begin{equation}
 B\coloneqq\int_{q_0}^u k_{ij}(y)(x_i(y)+x_j(y))\,\dd y\le CN^{-2\nu}A\,.
\end{equation}
For the coordinate vectors~$\mathbf e_a$ in~$\R^N$, set~$h_{ad}=\mathbf e_a+\mathbf e_d$. Since~$T\le1$, we have, componentwise,
\begin{align}
 x(q)&\le b'+(\mathcal Vx)(q)\,,\qquad b'=|h|\mathbf e_i+B h_{ij}\,,\notag\\
 (\mathcal Vx)(q)&=\int_q^u(y-q)K^e(y)x(y)\,\dd y\,,\qquad
 K^e(y)=\sum_{\substack{a<d\\ad\ne e}}k_{ad}(y)h_{ad}h_{ad}^{\mathsf T}\,.
\end{align}
By positivity, for~$n\ge1$,
\begin{equation}
 x\le\sum_{m=0}^{n-1}\mathcal V^m b'+\mathcal V^n x\,,\qquad
 \|\mathcal V^n x\|_\infty\le\|x\|_\infty
 \frac{(u-q_0)^{2n}}{(2n)!}\left(\sup_y\|K^e(y)\|_{\infty\to\infty}\right)^n\,.
\end{equation}
Indeed, $\int_q^u(y-q)(u-y)^{2m}\,\dd y=(u-q)^{2m+2}/((2m+1)(2m+2))$. Thus, at fixed~$N$, the remainder tends to zero.

For~$a=i,j$ and~$m\ge1$, we have
\begin{align}
 &\int_{q_0}^u\mathbf1^{\mathsf T}K^e(q)(\mathcal V^{m-1}\mathbf e_a)(q)\,\dd q\notag\\
 &\qquad=\int_{u>q_1>\cdots>q_m>q_0}
 \mathbf1^{\mathsf T}K^e(q_m)\cdots K^e(q_1)\mathbf e_a
 \prod_{\ell=1}^{m-1}(q_\ell-q_{\ell+1})\,\dd q_1\cdots\dd q_m\,.
\end{align}
Since~$K^e(q)\mathbf e_a=\sum_{d\ne a,\,ad\ne e}k_{ad}(q)(\mathbf e_a+\mathbf e_d)$, the two terms at each step are precisely the two choices in~\eqref{walk}. Enlarging the simplex to~$T>q_1>\cdots>q_m>0$ and summing over~$m$ gives
\begin{align}
 2\sum_{\substack{a<d\\ad\ne e}}\int_{q_0}^u k_{ad}(q)(x_a(q)+x_d(q))\,\dd q
 &=\int_{q_0}^u\mathbf1^{\mathsf T}K^e(q)x(q)\,\dd q
 \le\sum_{a=i,j} b'_a(S_a^e-1)\,.
\end{align}
In summing the velocity bounds, we count each edge twice. Integrating in time to recover the positions introduces a factor of at most~$T$. Consequently,
\begin{align}
 A&\le |h|+\big(2(1+T)+1\big)
 \left(B+\tfrac12\sum_{a=i,j}b'_a(S_a^e-1)\right)\notag\\
 &\le CRN^\lambda+CN^{\lambda-2\nu}A\,.
\end{align}
Since~$\lambda<2\nu$, we obtain~$A\le C'RN^\lambda$.

Suppose that the relative displacement first reaches half the separation at~$q_0$, for the pair~$ad$. Let~$r=r_{ad}(q_0)$, so~$r/2\le A=o(D)$. We claim that~$u-q_0\ge c'r$. Indeed, if~$i\in\{a,d\}$, then
\begin{equation}
 2C_0(u-q_0)\ge r_{ad}(u)-r\ge cD-r\ge cD/2\,.
\end{equation}
Otherwise, the relative displacement vanishes at~$u$, whence
\begin{equation}
 \frac r2=|\delta X_a(q_0)-\delta X_d(q_0)|
 \le \int_{q_0}^u(|\delta V_a|+|\delta V_d|)\,\dd q\le A(u-q_0)\,.
\end{equation}
Thus, for a sufficiently small fixed~$c>0$ and~$q_0\le q\le q_0+cr$,
\begin{equation}
 r_{ad}(q)\le r+2C_0cr\le 2r\,,\qquad
 |\delta X_a(q)-\delta X_d(q)|\ge r/2-Acr\ge r/4\,.
\end{equation}
It follows that
\begin{align}
 C'RN^\lambda
 &\ge A\ge\int_{q_0}^{q_0+cr}k_{ad}(q)|\delta X_a(q)-\delta X_d(q)|\,\dd q
 \ge\frac{c'}{Nr}\ge\frac{c''}{NRN^\lambda}\,,
\end{align}
contradicting $NR^2N^{2\lambda}=N^{-2\kappa+2\lambda}\to0$. This proves~\eqref{change}. The translated phases give a global backward solution by conservation of the repulsive energy.

Finally, the union bound gives
\begin{equation}
 \Prob\!\left(\min_m f_0(Z_m)<N^{-1-\lambda}\right)
 \le N\int_{\{f_0<N^{-1-\lambda}\}} f_0
 \le N^{-\lambda}|\supp f_0|\,.
\end{equation}
Applying the Taylor estimate in the proof of Lemma~\ref{sub:samples} at time zero, first at~$z$ and then at~$z'$, gives
\begin{equation}
 \big|\sqrt{f_0(z')}-\sqrt{f_0(z)}\big|\le c_f|z'-z|\,.
\end{equation}
On the complementary event, it follows from~\eqref{change} that
\begin{equation}
 \sum_m\left|\frac{\sqrt{f_0(Z_m+\delta Z_m)}}{\sqrt{f_0(Z_m)}}-1\right|
 \le C N^{(1+\lambda)/2}RN^\lambda=CN^{3\lambda/2-\kappa}=o(1)\,.
\end{equation}
Taking products proves~\eqref{ratio}. By Liouville's theorem, the density at $u$ is
\begin{equation}\label{eq:flow-density}
 \rho^{(N)}_u(z)=\prod_m f_0((\Phi_u^{-1}z)_m)\,.
\end{equation}
Thus,~\eqref{ratio} compares the densities at the two configurations at time $u$.
\end{proof}

\emph{Earlier measurements.}
We replace the indicator in~\eqref{Y} by $\omega(\log(b/|p|)/L)$ for a nonnegative Lipschitz function $\omega$
supported in~$[\alpha,\beta]$. We retain the notation~$Y_k$ for this count and set
\begin{equation}\label{g}
 g(u,x,v,w,l)=\int_{\alpha}^{\beta}\omega(c)\dd c
                       \int_{S^1\subset(v-w)^\perp}\psi(u,x,v,w,l,e)\dd e,
 \qquad C_k=C_k(g)\,.
\end{equation}
The angular average is Lipschitz. Indeed, since $|v-w|\ge v_*$
on the support, the planes for nearby directions are related by a
rotation of size $O(|\delta v|+|\delta w|)$. We always sum within one residue class.
We denote quantities evaluated after the shift in Lemma~\ref{shift}
by primes. The next estimate is needed even for terms which vanish before the translation and become positive afterwards.

\begin{lemma}[Stability of earlier counts]\label{history}
For an admissible measurement at $u=kD$, uniformly under the shifts,
\begin{equation}
 \sum_{m<k}\big(|Y_m'-Y_m|+|C_m'-C_m|\big)=o(1)\,.
\end{equation}
Also, $|Y_k'-Y_k|+|C_k'-C_k|=o(1)$.
\end{lemma}

\begin{proof}
We write $A_*=CRN^\lambda$ for the bound in~\eqref{change}. A bound of order $A_*$ on the displacement need not be small compared with $r_-$. We use the integral term in~\eqref{change} to improve it at an earlier passage.

Let~$u'=mD$ belong to the same residue class, with~$m<k$. For a pair~$ad$ contributing to either count at~$u'$ in either sample, we use subscripts $0,1$ for the original and translated projections. Since $A_*=o(D)$, the original separation is $O(D)$, the relative speed is bounded below, $1/2<l_0<5/2$ and third particles satisfy the enlarged exclusion. From~\eqref{projection},
\begin{equation}
 |p_1-p_0|\le CA_*\,,\qquad r\coloneqq |p_0|\vee r_-\le CA_*\,.
\end{equation}
For the second bound, at least one of $|p_0|,|p_1|$ is at most $2R$. Let $\tau_0=u'+l_0D$.

We first check that $r_{ad}(q)\le Cr$ for $|q-\tau_0|\le r$. We give the argument since $|p_0|$ may vanish or exceed $4R$. The separation at $u'$ is $O(D)$ and the third particles are excluded, so~\eqref{eq:local-relative} holds on this cell. For~$u'\le q\le\tau_0-r$, the orthogonality in~\eqref{projection} gives
\begin{align}
 \big|p_0+(q-\tau_0)(V_a(u')-V_d(u'))\big|^2
 &= |p_0|^2+(\tau_0-q)^2|V_a(u')-V_d(u')|^2\notag\\
 &\ge c^2(\tau_0-q)^2\,.
\end{align}
As long as the difference between the actual and straight relative positions has norm at most~$c(\tau_0-q)/2$, integrating~\eqref{eq:local-relative} twice bounds the norm of this difference by
\begin{align}
 C\left(DbN^\lambda+D^3+\frac1N\int_{u'}^q\frac{q-z}{(\tau_0-z)^2}\,\dd z\right)
 &\le C\left(DbN^\lambda+D^3+\frac1N\log(3D/r)\right)=o(r_-)\,.
\end{align}
Since~$\tau_0-q\ge r\ge r_-$, the estimate holds up to~$\tau_0-r$ by continuity. Thus, $r_{ad}(\tau_0-r)\le Cr$, and the speed bound proves the claim. The interval~$J=[\tau_0-r,\tau_0+r]$ lies in~$[u',u]$, since~$1/2<l_0<5/2$, $r=o(D)$ and~$u'+3D\le u$. By~\eqref{change},
\begin{align}
 |\delta X_a(u')|+|\delta X_d(u')|
 &\le \frac1{2r}\int_J(|\delta X_a|+|\delta X_d|)\,\dd q+3DA_*\notag\\
 &\le CNr^2\int_J k_{ad}(q)(|\delta X_a|+|\delta X_d|)\,\dd q+3DA_*\notag\\
 &\le C(Nr^2+D)A_*\,.
\end{align}
We write~$p_s=P_s z_s$ in~\eqref{projection}, where~$z_s$ is the separation at~$u'$ and~$P_s$ is the orthogonal projection onto the plane perpendicular to the relative velocity, for~$s=0,1$. Since the relative speeds are bounded below,
\begin{align}
 |p_1-p_0|
 &\le |z_1-z_0|+\|P_1-P_0\||z_0|
 \le C(Nr^2+D)A_*+CA_*D\,.
\end{align}
Dividing by~$r$ and using~$r_-\le r\le CA_*$, we obtain
\begin{align}
 \frac{|p_1-p_0|}{r}
 &\le C\left(NrA_*+\frac{DA_*}{r_-}\right)
 \le C\left(NA_*^2+\frac{DA_*}{r_-}\right)\notag\\
 &\le C\left(N^{-2\kappa+2\lambda}+N^{-1/2+\nu-\kappa+\lambda+\beta}\right)
 \le C N^{-\kappa}\,.\label{pchange}
\end{align}
Since $\max\{|p_0|,|p_1|\}\ge r_-$, we have $|p_0|\ge r_-/2$, $|p_1|\asymp|p_0|$, and~$|p_0|\le4R$. By~\eqref{pchange},
\begin{align}
 \left|\frac{p_1}{|p_1|}-\frac{p_0}{|p_0|}\right|
 +\left|\log\frac{|p_1|}{|p_0|}\right|
 +\left|\frac{|p_0|^2}{|p_1|^2}-1\right|
 &\le C\frac{|p_1-p_0|}{|p_0|}\le C'N^{-\kappa}\,.
\end{align}
If either annular weight is nonzero, $|p_0|\asymp R$. By radiality,
\begin{equation}
 |\varphi_R(p_1)-\varphi_R(p_0)|\le CR^{-3}|p_1-p_0|
 \le C'N^{-\kappa}|p_0|^{-2}\,.
\end{equation}
The other arguments, including the normalized minimum distance in~$I_{ad}$, change by at most~$CA_*/D=O(N^{-\kappa})$. Thus, by Lipschitz continuity and~\eqref{total},
\begin{equation}
 \sum_{m<k}(|Y_m'-Y_m|+|C_m'-C_m|)
 \le CN^{-\kappa}\sum_{\text{enlarged conditions}}\frac1{N^2|p_0|^2}
 \le CLN^{\lambda_0-\kappa}=o(1)\,.
\end{equation}

At time $u$, only $X_i$ moves. For pairs not containing $i$, only the exclusion can change, by $O(R/D)$. Among pairs containing $i$, only $ij$ and $ji$ can contribute, by the separation from third particles in the enlarged conditions for $ij$. Each such term is bounded by $C/(N^2r_-^2)$ in either sample. Hence,
\begin{equation}
 |Y_k'-Y_k|+|C_k'-C_k|
 \le C(R/D)LN^{\lambda_0}+CN^{-1+2\beta}=o(1)\,.\qedhere
\end{equation}
\end{proof}

\subsection{A law of large numbers at smaller radii}\label{sub:smaller}

\begin{proof}[Proof of Theorem~\ref{count}]
We fix one class $\mathcal K$ and use the Lipschitz cutoff $\omega$ in Theorem~\ref{count}. In the notation of~\eqref{g}, Lemma~\ref{coarse} gives
\begin{equation}
 \sum_{k\in\mathcal K}C_k\pconv C_*\coloneqq\frac{C(g)}3
 =\frac{J(\psi)}3\int_\alpha^\beta\omega(c)\,\dd c\,.
\end{equation}
To prove the lower bound, we estimate how far the partial sums of the $Y_k$ fall below those of the $C_k$. A comparison in the reverse direction will give the upper bound in expectation on an event of probability tending to one.

\emph{Comparison on each impact plane.}
With~$k,i,j$ fixed, we vary~$p$ while holding all the other coordinates at~$u=kD$, including~$l$, fixed. Let~$y(p)$ and~$c(p)$ be the corresponding summands of~$Y_k$ and~$C_k$, respectively, with their normalizations. We may assume that~$v\ne w$, since otherwise both vanish. As~$I_{ij}$ is independent of~$p$, integration in polar coordinates gives
\begin{align}
 \int y(p)\,\dd^2p
 &=\frac{I_{ij}}{N^2}\int_{r_-}^{r_+}\omega\!\left(\frac{\log(b/r)}L\right)
             \frac{\dd r}{Lr}\int_{S^1\subset(v-w)^\perp}\psi\,\dd e\notag\\
 &=\frac{I_{ij}}{N^2}g=\int c(p)\,\dd^2p\,.\label{equal}
\end{align}
The Jacobian $D|v-w|$ is constant on this plane. We may choose the orthonormal frame on the plane measurably in $v-w$.

Let $(w_1,w_2)$ be either $(c,y)$ or $(y,c)$, and let $A$ be any measurable restriction of the original good histories to which Lemmas~\ref{shift} and~\ref{history} apply for this measurement. Suppose that nonnegative measurable functions $F_1,F_2$ of the configuration at $u$ satisfy
\begin{equation}
 F_2(p')\ge F_1(p)
 \qquad\text{if }p\in A,\quad w_1(p)w_2(p')>0\,.
\end{equation}
With the other coordinates fixed, we write~$\rho(p)$ for~\eqref{eq:flow-density} and~$m_0$ for the common mass in~\eqref{equal}. On the product of the supports, we have~$|p-p'|\le4R$. Thus, if~$m_0>0$, we obtain from~\eqref{ratio}
\begin{align}
 \int \rho(p')w_2(p')F_2(p')\,\dd^2p'
 &\ge \frac1{m_0}\iint\ind_A(p) w_1(p)w_2(p')\rho(p')F_2(p')\,\dd^2p\,\dd^2p'\notag\\
 &\ge(1-o(1))\int\ind_A(p)\rho(p)w_1(p)F_1(p)\,\dd^2p\,.
\end{align}
If $m_0=0$, both integrals vanish. Integrating the remaining coordinates yields
\begin{equation}\label{compare}
 \E[w_2 F_2]\ge(1-o(1))\E[\ind_A w_1 F_1]\,.
\end{equation}
The error is uniform. In particular, no restriction to good histories occurs on the left.

\emph{Lower bound.}
All sums over measurement times below are in $\mathcal K$. By Lemma~\ref{coarse}, we can intersect the good events for the original trajectories, including $\{\min_m f_0(Z_m)\ge N^{-1-\lambda}\}$ from Lemma~\ref{shift}, with events on which
\begin{equation}
 \max_k C_k\le N^{-\lambda/3}\,,\qquad
 \left|\sum_k C_k-C_*\right|\le o(1)
\end{equation}
for a deterministic error tending to zero. We denote the resulting event by $\G_N$, so $\Prob(\G_N)\to1$. On $\G_N$, we also have $\sum_kY_k\le C N^{\lambda_0}$ by~\eqref{total}. For either count, the sum of all inadmissible terms is $o(1)$ by~\eqref{reject}.

For~$0<\eta<1$, let~$M=C_*+\eta$. Just before step~$k$, we consider the difference
\begin{equation}
 S_k=\left(M\wedge\sum_{m<k} C_m\right)-\sum_{m<k}Y_m\,.
\end{equation}
Let $h_k=(M\wedge\sum_{m\le k}C_m)-(M\wedge\sum_{m<k}C_m)$. The truncation ensures that $S_k\le M$ and $\sum_k h_k\le M$ on \emph{every} history. On $\G_N$, $h_k=C_k$ for large $N$.

We add $h_k$ and then subtract $Y_k$. Integrating the derivative of $x\mapsto x_+^2$ on each of the two intervals gives
\begin{align}
 (S_k+h_k-Y_k)_+^2-(S_k)_+^2
 &=2\int_0^{h_k}(S_k+x)_+\,\dd x
   -2\int_0^{Y_k}(S_k+h_k-x)_+\,\dd x\notag\\
 &\le 2h_k(S_k+h_k)_+
       -2Y_k(S_k-\eta)_+\ind_{\{Y_k\le\eta\}}\,.\label{eq:count-difference}
\end{align}
The first term sums to at most $2M^2$, so its expectation on $\G_N^c$ is $o(1)$. To estimate the second term from below, apply~\eqref{compare} from $c$ to $y$ with
\begin{equation}
 F_1=(S_k-2\eta)_+\,,\qquad F_2=(S_k-\eta)_+\ind_{\{Y_k\le\eta\}}\,.
\end{equation}
On the right of~\eqref{compare}, restrict to $\G_N$, admissibility of the pair and $Y_k\le\eta/2$. Indeed, by Lemma~\ref{history}, $|S'_k-S_k|+|Y'_k-Y_k|=o(1)$ uniformly, so $F_2(p')\ge F_1(p)$ for large $N$.
For fixed $\eta$, the loss in the sum of the $C_k$ from the last restriction satisfies, on $\G_N$,
\begin{equation}
 \sum_{k:\,Y_k>\eta/2} C_k
 \le \frac2\eta\max_k C_k\sum_kY_k
 \le \frac C\eta N^{\lambda_0-\lambda/3}=o(1)\,.
\end{equation}
Thus, summing~\eqref{compare} over the pairs and the times, using $F_1\le M$ and~\eqref{reject}, we get
\begin{equation}
 \sum_k\E[Y_k(S_k-\eta)_+\ind_{\{Y_k\le\eta\}}]
 \ge \E\!\left[\ind_{\G_N}\sum_k C_k(S_k-2\eta)_+\right]-o(1)\,.
\end{equation}
Since $S_k$ begins at zero and changes by $h_k-Y_k$ at step $k$,~\eqref{eq:count-difference} telescopes. We conclude that
\begin{align}
 \E\!\left[\left(\left(M\wedge\sum_k C_k\right)-\sum_kY_k\right)_+^2\right]
 &\le 2\E\!\left[\ind_{\G_N}\sum_k C_k
       \big((S_k+C_k)_+-(S_k-2\eta)_+\big)\right]+o(1)\notag\\
 &\le 2M(N^{-\lambda/3}+2\eta)+o(1)\,.
\end{align}
For every fixed $\eta$, the truncated sum of the $C_k$ tends to $C_*$ in probability. Hence, by Chebyshev's inequality, for every $\varepsilon>0$,
\begin{align}
 \limsup_{N\to\infty}\Prob\!\left(\sum_kY_k<C_*-\varepsilon\right)
 &\le\limsup_{N\to\infty}\Prob\!\left(\left(M\wedge\sum_k C_k\right)-\sum_kY_k
                    >\varepsilon/2\right)\notag\\
 &\le\frac{16(C_*+\eta)\eta}{\varepsilon^2}\,.
\end{align}
Letting $\eta\downarrow0$ proves the lower bound.

\emph{Upper bound.}
Reverse the comparison, now from $y$ to $c$. For $F_1=1$, take
\begin{equation}
 F_2=\ind_{\{\sum_{m\le k}C_m\le C_*+\eta\}}\,.
\end{equation}
For each admissible term on $\G_N$, this indicator equals one after translation by Lemma~\ref{history}, including its assertion at the current time. On an arbitrary history, the indicator selects an initial segment of the times whose $C_k$ sum to at most $C_*+\eta$. Consequently,~\eqref{reject} and~\eqref{compare} give
\begin{align}
 (1-o(1))\E\!\left[\ind_{\G_N}\sum_kY_k\right]
 &\le \E\!\left[\sum_k C_k\ind_{\{\sum_{m\le k}C_m\le C_*+\eta\}}\right]+o(1)\notag\\
 &\le C_*+\eta+o(1)\,.
\end{align}
By the lower bound, $(C_*-\ind_{\G_N}\sum_kY_k)_+\to0$ in probability and hence in $L^1$ by boundedness. Since $|x|=x+2(-x)_+$, letting $\eta\downarrow0$ gives
\begin{equation}
 \limsup_{N\to\infty}\E\!\left[\left|\ind_{\G_N}\sum_kY_k-C_*\right|\right]\le0\,.
\end{equation}
This proves the desired convergence in probability for Lipschitz cutoffs. For the interval indicator, with either choice at each endpoint, approximate from above and below by Lipschitz cutoffs on slightly enlarged and reduced intervals of exponents. The inequalities in~\eqref{parameters} are strict, so we can use the same $D$ and $R$ throughout. The integrals of the two cutoffs tend to $\beta-\alpha$, proving~\eqref{limit}.
\end{proof}

\subsection{The lower bound for the empirical second moment}\label{s:conclusion}

We apply Theorem~\ref{count} to the square of the impulse in~\eqref{kick}. We must check that the sum over measurements counts each particle at most once and that the same particles contribute negligibly to every fixed truncation.

Let $0\le\psi(u,x,v,w,l)\le1$ be a Lipschitz cutoff with the support restrictions of~\eqref{Y}, and put $\psi_{kij}=I_{ij}(u)\psi(u,x,v,w,l)$. In the next sum, take all three residue classes, both orientations and only pairs isolated in weight with $r_-<|p|<r_+$ and $1<l<2$. We have
\begin{equation}\label{band}
 \frac1L\sum_{k,i\ne j}^{\rm isolated}\psi_{kij}|B_i|^2
 \pconv (\beta-\alpha) J\!\left(\frac{4\psi\,|H(u,x,v)e|^2}{|v-w|^2}\right)\,.
\end{equation}
Indeed, on the support of the weight,~\eqref{kick} gives the uniform estimate
\begin{equation}
 \left||B_i|^2-\frac{4|H(u,x,v)e|^2}{N^2|p|^2|v-w|^2}\right|
 \le\frac{o(1)}{N^2|p|^2}\,.
\end{equation}
The sum of the errors with weights $\psi_{kij}/L$ is $o_{\Prob}(1)$ by Theorem~\ref{count} applied to the cutoff alone. For the leading term, the error from removing the isolation restriction is $O(N^{\lambda_0-\lambda})$ by~\eqref{total}. We can take the cutoff compactly supported in $(x,v,w)$, since the phases range over a fixed compact set on the event of Lemma~\ref{input}. The test function in~\eqref{band} is then Lipschitz, since $u$ is bounded away from the jumps of $H$ and $|v-w|$ is bounded below. Summing~\eqref{limit} over the classes proves~\eqref{band}.

For each particle~$i$, let~$w_i$ be the sum of the weights $\psi_{kij}$ in~\eqref{band}. Each selected pair has $W_{ij}\ge cN^{2\alpha}/L>N^\lambda$ by~\eqref{straight}, so isolation excludes distinct partners. Lemma~\ref{pass} excludes two measurement times for the same partner, since $l$ stays in a fixed compact subinterval of $(1,2)$. Reversing the orientation of the pair interchanges~$i$ and~$j$. Hence, on our events,
\begin{equation}\label{eq:band-size}
 0\le w_i\le1\,,\qquad
 \#\{i:w_i>0\}\le CLN^{-2\alpha}\sum_e W_e
 \le CLN^{1+\lambda_0-2\alpha}=o(N)\,.
\end{equation}
For fixed $M>0$, it follows that
\begin{align}
 \frac1L\sum_i |B_i|^2
 &\ge \frac1N\sum_i(1-w_i)\left(\frac{|B_i|^2}{a_N^2}\wedge M\right)
      +\frac1L\sum_i w_i|B_i|^2\notag\\
 &\ge \frac1N\sum_i\left(\frac{|B_i|^2}{a_N^2}\wedge M\right)
      +\frac1L\sum_i w_i|B_i|^2-\frac MN\#\{i:w_i>0\}\,.\label{add}
\end{align}

For $a\ne0$, let $\Pi_a=I-a^{\otimes2}/|a|^2$ be the orthogonal projection onto $a^\perp$. By rotation invariance on the circle and taking the trace,
\begin{equation}
 \int_{S^1\subset a^\perp} e\otimes e\,\dd e=\pi\Pi_a\,.
\end{equation}
Let the cutoffs $\psi$ increase to one off the zero relative velocity set and the time and $l$ endpoints. By~\eqref{eq:matrix} and~\eqref{eq:response-moment},
\begin{align}
 \lim_{\psi\uparrow1} J\!\left(\frac{4\psi|He|^2}{|v-w|^2}\right)
 &=4\pi\int f_u(x,v)f_u(x,w)\frac{\tr(H\Pi_{v-w}H^*)}{|v-w|}
        \,\dd x\,\dd v\,\dd w\,\dd u\notag\\
 &=2\M\,.\label{eq:band-integral}
\end{align}
The singularity is locally integrable, so dominated convergence applies. First, let $N\to\infty$ in~\eqref{add}, using Theorem~\ref{paths} for the first sum and~\eqref{band} for the second. Then, let $M\to\infty$ and remove the cutoffs. For every $\varepsilon>0$, we obtain
\begin{equation}
 \Prob\!\left(\frac1L\sum_i|B_i|^2<\M+2(\beta-\alpha)\M-\varepsilon\right)\longrightarrow0\,.
\end{equation}
Taking $\alpha\downarrow0$ and $\beta\uparrow1/2$ gives the lower bound $2\M$ in probability. By exchangeability, for $0<\varepsilon<2\M$,
\begin{equation}
 \frac NL\E[|B_1|^2]=\E\!\left[\frac1L\sum_i|B_i|^2\right]
 \ge(2\M-\varepsilon)\Prob\!\left(\frac1L\sum_i|B_i|^2\ge2\M-\varepsilon\right)\,.
\end{equation}
This proves the second assertion of~\eqref{twice}. Finiteness at fixed $N$ follows from Proposition~\ref{fixed}. The lower bound already rules out $W_2$ convergence by the reverse triangle inequality in $L^2$ under any coupling. To prove the first assertion of~\eqref{twice} and determine the distance in~\eqref{wasser}, we turn to the upper bound.

\section{The contribution of large velocity increments}\label{s:star}

The count in Section~\ref{s:fixed} gives a lower bound because we can select the encounters in advance. For the upper bound, we start with a particle having a large velocity increment and must account for every way in which this can happen. We first treat increments larger than the fluctuation scale by a fixed power of $N$.

\begin{theorem}[Second moment above a polynomial threshold]\label{polytail}
For $0<\theta<1/2$,
\begin{equation}\label{fulltail}
 \frac1L\sum_i |B_i|^2\ind_{\{|B_i|\ge a_N N^\theta\}}
 \pconv (1-2\theta)\M\,.
\end{equation}
\end{theorem}

For an isolated passage as in Lemma~\ref{pass}, an impact parameter of length~$bN^{-\alpha}$ gives an increment of order at most~$bN^\alpha$ by~\eqref{kick}. Thus, we expect to recover the part of the radial integral in~\eqref{equal} corresponding to exponents between~$\theta$ and~$1/2$. For~$\theta<\alpha<\beta<1/2$, the factor~$\beta-\alpha$ in~\eqref{band} comes from integrating over the subinterval~$(\alpha,\beta)$, and~\eqref{eq:band-integral} gives the coefficient~$2\M$ after removal of the cutoffs. For the upper bound, we need to exclude small relative velocities and unusually small separations without losing a constant in the leading term.

We use two changes of variables. For the exclusions, it suffices to bound the density of two phases at a common time by a constant. To compute the leading term, we need a Jacobian tending to one. We prove this second estimate also for several encounters with a common particle, since we will use it in Section~\ref{sub:reg} at different times for different pairs. We prove Theorem~\ref{polytail} in Section~\ref{s:tail}. Its conclusion concerns only the increments $B_i$, so the auxiliary graph parameters used in its proof may be chosen independently of those in Section~\ref{s:core}.

\subsection{A change of variables for encounters involving a common particle}\label{sub:stars}

A star consists of a center $i$ and distinct leaves $j$ joined to $i$. We keep the notation $W_e$, $P(F)$ and $g(F)$ of Section~\ref{s:input}. We shall need the change of variables only for stars satisfying the extension bounds of He and Lin. We first estimate the total weight of the other stars.

\emph{Choice of graph parameters.}
Let~$K_*,G_*,R_*$ denote the rank cutoffs in~\cite[(2.62)]{HL}.
We use $\epsilon_*,\alpha_*,\delta_*,\sigma_*$ for the graph parameters
$\epsilon,\alpha,\delta,\sigma_0$, respectively. In particular,
$\delta_*$ is the rank-zero excess denoted by $\delta_{\rm HL}$ in Section~\ref{s:input}. We require
\begin{equation}\label{extra}
 0<\delta_*<\epsilon_*/100,\qquad
 0<100\epsilon_*<\min(\alpha_*,\sigma_*),\qquad
 2\alpha_*<\min_{1\le j\le R_*}(t_{j-1}-t_j)\,.
\end{equation}
We explain the order of these choices, since in Section~\ref{s:core} we will decrease the rank-zero excess after fixing~$\epsilon_*$. In the notation of~\cite[(2.62)]{HL}, we have
\begin{equation}
 t_{j-1}-t_j=
 \begin{cases}
 (1+\delta_*+1/20)/K_*,&1\le j\le K_*,\\
 10^{-6}\log(j/(j-1)),&K_*<j\le R_*\,.
 \end{cases}
\end{equation}
In particular, taking~$j=R_*$ in~\eqref{extra}, we obtain the necessary restriction
\begin{equation}
 200\epsilon_*<2\alpha_*<10^{-6}\log\frac{R_*}{R_*-1}
 \le\frac{10^{-6}}{R_*-1}\,.
\end{equation}
By~\cite[Section~3.10, before (3.37)]{HL}, the rank cutoffs are independent of~$\delta_*$. Thus, the differences~$t_{j-1}-t_j$, $1\le j\le R_*$, are bounded below by a positive constant independent of~$\delta_*$.
We first fix the coarse exponents and the graph parameters through the choice
of $a$ in~\cite[Proposition~4.1, Step~1(1)--(2)]{HL}.
We can require $\alpha_*<1/R_*$ to be smaller than half the
preceding lower bound, subject also to~\cite[(3.37), (3.43)]{HL}.
The scale lists in~\cite[(3.11)]{HL} and the upper bounds for
$\epsilon_*$ in~\cite[(3.43)]{HL} can then be fixed uniformly for
all sufficiently small~$\delta_*$. We choose $\epsilon_*$ subject to
these bounds and~\eqref{extra}, with any further positive upper
bound prescribed in advance.

For clarity, He and Lin use~$\delta_*$ for a second exponent, which we denote here by~$\delta_{\rm HL}^{+}$. Given~$\lambda_0$ as in Lemma~\ref{input}, choose the trajectory exponent~$0<\varepsilon<\lambda_0/100$ sufficiently small and take
\begin{equation}
 0<\delta_{\rm HL}^{+}<\frac{\min(a,\varepsilon)}{100}\,,\qquad
 0<\delta_*<\min\{\delta_{\rm HL}^{+},\epsilon_*/100\}\,.
\end{equation}
This is the choice of their $\delta_*,\delta$, respectively,
in~\cite[Proposition~4.1, Step~1(2)]{HL}. The uniformity just
explained allows the same $\alpha_*$, lists and $\epsilon_*$ in
Steps~1(2)--(4) for all these choices. In particular, we choose $\sigma_*=\nu_1/5000$ with the first list, and then $\tau_*,\eta_0$ of~\cite[(3.43)]{HL} before fixing $\epsilon_*$. We take the fine exponent $\gamma$ sufficiently small, with $4\gamma<\varepsilon$ and their $\beta=\gamma/2$. The remaining constants, including $B,c_{\rm HL},A_0$, and the lower bound on $N$ may depend on this choice.

Let~$k$ be fixed independently of~$N$. For a stamped star $F$ with at most $k$ edges and $P(F)>0$, let
\begin{equation}
 \mathcal E_l(F)=
 \sum_{\substack{F'\supseteq F,\ g(F')=g(F)+l\\
                  |E(F')|\le300c_{\rm HL}L}}
 \frac{P(F')}{P(F)}\,,
\end{equation}
where the extensions are connected and keep the stamps on $F$. Following~\cite[(2.66), Proposition~2.15(a)]{HL}, we call a star \emph{retained} if it has no distinguished edge and admits a stamping of positive weight such that
\begin{equation}
 \mathcal E_l(F)\le N^{\epsilon_*-\alpha_*l}\quad(0\le l\le R_*)\,,
 \qquad \mathcal E_l(F)\le N^{-20}\quad(t_l\le-60,\ 0\le l\le R_*)\,.
\end{equation}
Indeed, the cycle rank and $u(F)$ vanish for a star, and the size restriction $d(F)\le100$ there holds for large $N$ since $d(F)=|E(F)|/(c_{\rm HL}L)$.

\begin{lemma}\label{lem:removed-stars}
On the event of Lemma~\ref{input}, for all sufficiently large $N$,
\begin{equation}\label{badstar}
 \sum_{\substack{1\le |E(F)|\le k\\F\ {\rm star,\ not\ retained}}}
          \prod_{e\in E(F)}W_e\le N^{1-\epsilon_*/2}\,.
\end{equation}
\end{lemma}

\begin{proof}
By~\cite[Proposition~2.8(c)]{HL} with $\nu=\nu_1$, the distinguished edges form a matching. A star containing one of them therefore has rank one. By~\eqref{eq:starproduct} and the rank bounds in Lemma~\ref{input}, these stars contribute at most
\begin{equation}
 C_ke^{k^2/(c_{\rm HL}^2 L)} Z_1
 \le C_ke^{k^2/(c_{\rm HL}^2 L)}N^{1+\delta_*-2\alpha_*}\,.
\end{equation}
For a fixed $l$, sum over stamped stars of rank zero with at most $k$ edges. Interchanging the sums over stars and extensions, we obtain
\begin{align}
 \sum_{\mathcal E_l(F)>N^{\epsilon_*-\alpha_*l}}P(F)
 &\le N^{-\epsilon_*+\alpha_*l}\sum_F P(F)\mathcal E_l(F)\notag\\
 &\le N^{-\epsilon_*+\alpha_*l}\sum_{g(F')=l} P(F')\,
   \#\{F\subseteq F':F'\text{ extends }F\}\notag\\
 &\le C_k(1+300c_{\rm HL}L)^k N^{-\epsilon_*+\alpha_*l+t_l}\notag\\
 &\le C_k(1+300c_{\rm HL}L)^k N^{1+\delta_*-\epsilon_*}\,.
\end{align}
Here, the edge choices determine the stamps, and the last inequality follows from~\eqref{extra}. For $t_l\le-60$, replacing the threshold by $N^{-20}$ gives the exponent $20+t_l\le-40$. For a star that is not retained, these estimates account for every positive stamping. We sum over $l$ and apply~\eqref{eq:starproduct} again. Since $\delta_*<\epsilon_*/100$, this proves~\eqref{badstar}.
\end{proof}

\begin{lemma}[Measurements at prescribed times]\label{lem:star-measure}
We fix the initial phases outside a star with center $i$, vertex set $\mathcal V$ and at most $k$ edges. In this subsection, we write $Z_a(q)=(X_a(q),V_a(q))$. For arbitrary fixed times $u_0,u_j\in[0,T]$, $j\in\mathcal V\setminus\{i\}$, we consider
\begin{equation}\label{starmap}
 (Z_a(0))_{a\in\mathcal V}\longmapsto
 \left(Z_i(u_0),\ (Z_j(u_j)-Z_i(u_j))_{j\in\mathcal V\setminus\{i\}}\right)\,.
\end{equation}
On the event of Lemma~\ref{input}, impose the further restrictions that the star is retained and that
\begin{equation}\label{firstmom}
 \int_0^T\frac{|q-u_j|}{N r_{ij}(q)^3}\,\dd q\le N^{-d_*}
 \qquad(j\in\mathcal V\setminus\{i\})\,,
 \qquad d_*>20\epsilon_*\,.
\end{equation}
Then~\eqref{starmap} is injective with absolute Jacobian $1+o(1)$, uniformly in the times and the exterior initial phases.
\end{lemma}

\begin{proof}
We adapt the proof of~\cite[Proposition~3.8]{HL}. The point is that the first moment in~\eqref{firstmom} allows us to prescribe the times without the time restrictions in that proposition.

\emph{Comparison of two trajectories.}
Let $z_a$ denote the position difference in two histories with the same measurements, or a position variation at one history with zero variation of the measurements. By~\cite[Lemma~1.3, (3.17)]{HL},
\begin{equation}
 z_a''=\sum_{d\ne a} A_{ad}(z_a-z_d)\,,\qquad
 \|A_{ad}\|\le k_{ad}
 =\frac C{N r_{ad}\widetilde r_{ad}}\left(\frac1{r_{ad}}+\frac1{\widetilde r_{ad}}\right)\,,
\end{equation}
where the tilde refers to the second history. In the variational equation, we take identical copies. Since the star is retained in each history, it satisfies~\cite[Proposition~2.15(a)]{HL} in both. The stamps for which the proposition applies may differ between the two histories, as allowed in the paragraph preceding~\cite[Proposition~3.3]{HL}. The cycle restriction is vacuous.

No distinguished edge meets~$\mathcal V$. Indeed, since the star is retained, none of its edges is distinguished. Hence, a distinguished edge~$f$ meeting~$\mathcal V$ would have to lie outside the star. By~\cite[(2.34), (2.68)--(2.69)]{HL}, we would have
\begin{equation}
 N^{1/3-5\nu_1}\le W_f\,,\qquad
 \begin{cases}
 W_f\le N^{2\epsilon_*}&\text{if }|f\cap\mathcal V|=1\,,\\
 \min(W_f,N^{\zeta_{\rm HL}})\le N^{2\epsilon_*-\alpha_*}&\text{if }f\subset\mathcal V\,.
 \end{cases}
\end{equation}
Both cases are impossible, since~$2\epsilon_*<1/3-5\nu_1$ and~$2\epsilon_*-\alpha_*<0<\zeta_{\rm HL}$. The distinguished edges therefore agree in the two histories, since the exterior initial phases agree.

Allowing for a forcing term~$F_a$, we write the equations on the star in the form
\begin{align}
 z_a''&=\sum_{d\notin\mathcal V} A_{ad}z_a+(\mathcal B z)_a+F_a\,,\notag\\
 (\mathcal B z)_a&=-\sum_{d\notin\mathcal V}A_{ad}z_d+
     \sum_{d\in\mathcal V\setminus\{a\}}A_{ad}(z_a-z_d)\,.\label{eq:star-forcing}
\end{align}
We retain the exterior equations with zero initial data. We first omit~$\mathcal B z$ and let~$\mathcal T_a(q,s)$ be the phase transfer from~$s$ to~$q$ in the homogeneous equation for~$a\in\mathcal V$. By~\cite[(3.9), Proposition~3.4]{HL} applied to a single vertex, and since the coefficient matrix of the first-order system for the phase has trace zero,
\begin{equation}
 \sup_{q,s\in[0,T]}\|\mathcal T_a(q,s)\|\le N^{6\epsilon_*}\,,\qquad
 \det\mathcal T_a(q,s)=1\,.
\end{equation}
Ordering the center first, we obtain a block lower triangular map from the initial phases to the measurements, with determinant
\begin{equation}
 \det\mathcal T_i(u_0,0)\prod_{j\in\mathcal V\setminus\{i\}}\det\mathcal T_j(u_j,0)=1\,.
\end{equation}

For the inhomogeneous equation, we have
\begin{equation}
 \binom{z_a(q)}{z'_a(q)}
 =\mathcal T_a(q,s)\binom{z_a(s)}{z'_a(s)}
 +\int_s^q\mathcal T_a(q,y)\binom{0}{F_a(y)}\,\dd y\,.
\end{equation}
Suppose that the measurements vanish. Taking~$s=u_0$ at the center and~$s=u_j$ at the leaf~$j$, we have
\begin{equation}
 (z_i,z_i')(u_0)=0\,,\qquad (z_j,z_j')(u_j)=(z_i,z_i')(u_j)\,.
\end{equation}
Consequently, with~$J=\sum_{a\in\mathcal V}\int_0^T|F_a(q)|\,\dd q$,
\begin{align}
 \sup_q(|z_i(q)|+|z_i'(q)|)&\le CN^{6\epsilon_*}J\,,\notag\\
 Y\coloneqq\max_{a\in\mathcal V}\sup_q(|z_a(q)|+|z_a'(q)|)
 &\le CN^{6\epsilon_*}\big(J+\|z_i\|_\infty+\|z_i'\|_\infty\big)\notag\\
 &\le C_kN^{12\epsilon_*}J\,.
\end{align}

We claim that for zero measurements there exists a common nonnegative function $h$, depending only on the two histories and the times, such that
\begin{align}
 \sum_{a\in\mathcal V}|(\mathcal B z)_a(q)|&\le Yh(q)\,,\notag\\
 \int_0^T h(q)\,\dd q&\le C_k\left(N^{-\min(\alpha_*,\sigma_*)/2}
         +L N^{2\epsilon_*-\alpha_*}+N^{-d_*}\right)\eqqcolon\eta_N\,.\label{eq:feedback}
\end{align}
For the first sum in~\eqref{eq:star-forcing}, set $X_a^\circ=1$ on the star and solve
\begin{equation}
 X_d^\circ(q)=\int_0^q(q-y)\sum_{m\ne d}k_{dm}(y)(X_d^\circ(y)+X_m^\circ(y))\,\dd y
 \qquad(d\notin\mathcal V)\,.
\end{equation}
By~\cite[Proposition~3.3, (3.4)--(3.5)]{HL},
\begin{equation}
 |z_d|\le Y X_d^\circ\,,\qquad
 \int_0^T\sum_{a\in\mathcal V,\ d\notin\mathcal V} k_{ad}X_d^\circ
 \le N^{-\min(\alpha_*,\sigma_*)/2}\,.
\end{equation}
For two leaves~$a,d$, we use~$|z_a-z_d|\le2Y$. By~\cite[(2.69)]{HL}, both weights are at most~$N^{2\epsilon_*-\alpha_*}<1$, since the cutoff~$N^{\zeta_{\rm HL}}$ exceeds one. Setting~$e=\{a,d\}$ and~$w_{e,0}=\widetilde w_{e,0}=0$, we obtain from~\cite[(1.13)]{HL} and Cauchy--Schwarz
\begin{align}
 \int_0^T k_{ad}(q)\,\dd q
 &\le CA_0 L\sum_{l=1}^m
 \sqrt{(w_{e,l-1}+w_{e,l})(\widetilde w_{e,l-1}+\widetilde w_{e,l})}\notag\\
 &\le 2CA_0L\sqrt{W_e\widetilde W_e}
 \le 2CA_0L N^{2\epsilon_*-\alpha_*}\,.
\end{align}
Finally, on a star edge, $z_i(u_j)=z_j(u_j)$ and $k_{ij}\le C(r_{ij}^{-3}+\widetilde r_{ij}^{-3})/N$, so
\begin{equation}
 |z_i(q)-z_j(q)|\le2Y|q-u_j|\,,\qquad
 \int_0^T|q-u_j| k_{ij}(q)\,\dd q\le CN^{-d_*}
\end{equation}
by~\eqref{firstmom} in both copies. Thus, in~\eqref{eq:feedback}, we may take
\begin{align}
 h(q)={}&\sum_{\substack{a\in\mathcal V\\d\notin\mathcal V}} k_{ad}(q)X_d^\circ(q)
 +2\sum_{\substack{a,d\in\mathcal V\setminus\{i\}\\a\ne d}}k_{ad}(q)
 +4\sum_{j\in\mathcal V\setminus\{i\}}|q-u_j|k_{ij}(q)\,.
\end{align}
The middle sum is over ordered pairs of leaves. In the last sum, each edge contributes at both endpoints. Integrating the three sums gives the second inequality in~\eqref{eq:feedback}.

We now replace~$F$ by~$F+\rho\mathcal B z$ in the variation of constants formula, where~$0\le\rho\le1$. By~\eqref{eq:feedback},
\begin{align}
 Y&\le C_kN^{12\epsilon_*}\left(J+\rho\int_0^T\sum_{a\in\mathcal V}|(\mathcal Bz)_a(q)|\,\dd q\right)
 \le C_kN^{12\epsilon_*}(J+\eta_NY)\,,\notag\\
 N^{12\epsilon_*}\eta_N
 &\le C_k\big(N^{-38\epsilon_*}+L N^{-86\epsilon_*}+N^{-8\epsilon_*}\big)=o(1)
\end{align}
by~\eqref{extra} and~\eqref{firstmom}. Absorbing~$C_kN^{12\epsilon_*}\eta_NY$ on the left gives
\begin{equation}
 Y\le 2C_kN^{12\epsilon_*}J\qquad(0\le\rho\le1)\,.
\end{equation}
Taking~$J=0$ and~$\rho=1$ proves injectivity of~\eqref{starmap}. For identical copies, we obtain invertibility of the square linear measurement map for every~$\rho$. The estimate also holds for velocity impulses away from the measurement times. In the integral formula, we simply replace~$F_a(y)\,\dd y$ by a vector measure and take~$J$ to be the sum of the total variations.

\emph{The Jacobian.}
For the variational equation, we take the two histories to be identical. With zero forcing, let~$D_\rho$ and~$Y_\rho(q)$ map the initial phases on the star to the measurements and to all positions at~$q$, respectively. Let~$R_\rho(q)$ map a velocity impulse on the star at~$q$ to the measurements, with zero initial data. We exclude the endpoints and measurement times from the impulse times.

For fixed initial data, differentiating~\eqref{eq:star-forcing} with~$\rho\mathcal B$ in place of~$\mathcal B$ gives, on the star,
\begin{equation}
 (\partial_\rho z_a)''=\sum_{d\notin\mathcal V}A_{ad}\partial_\rho z_a
       +\rho(\mathcal B\partial_\rho z)_a+(\mathcal Bz)_a\,.
\end{equation}
The initial data for~$\partial_\rho z$ vanish, and the exterior equations are unchanged. Thus,
\begin{equation}
 \partial_\rho D_\rho=\int_0^T R_\rho(q)\mathcal B(q)Y_\rho(q)\,\dd q\,.
\end{equation}
To cancel the measurements of an impulse, we apply~$-D_\rho^{-1}R_\rho(q)$ to it and add the resulting initial variation. Since the impulse leaves the positions at~$q$ unchanged, the map from the impulse to the adjusted positions at that time is
\begin{equation}
 Z_\rho(q,q)=-Y_\rho(q)D_\rho^{-1}R_\rho(q)\,.
\end{equation}
For an impulse~$\mathbf e_\ell$ in any one velocity coordinate of the particles in the star, all the measurements of the adjusted response vanish and~$J=1$. By~\eqref{eq:feedback}, for almost every~$q$,
\begin{align}
 \left|\tr\!\left(\mathcal B(q)Z_\rho(q,q)\right)\right|
 &\le\sum_{\ell=1}^{3|\mathcal V|}\sum_{a\in\mathcal V}
       |(\mathcal B(q)Z_\rho(q,q)\mathbf e_\ell)_a|
 \le C_k N^{12\epsilon_*}h(q)\,.
\end{align}
Here, it is essential that the same~$h$ works for every impulse time. By Jacobi's formula and cyclicity of the trace, as in~\cite[(3.19)--(3.21)]{HL},
\begin{align}
 \partial_\rho\log|\det D_\rho|
 &=\tr(D_\rho^{-1}\partial_\rho D_\rho)\notag\\
 &=\int_0^T\tr\!\left(\mathcal B(q)Y_\rho(q)D_\rho^{-1}R_\rho(q)\right)\,\dd q\notag\\
 &=-\int_0^T\tr\!\left(\mathcal B(q)Z_\rho(q,q)\right)\,\dd q\,.
\end{align}
Since~$\det D_0=1$, we conclude that
\begin{equation}
 \big|\log|\det D_1|\big|\le C_k N^{12\epsilon_*}\int_0^T h(q)\,\dd q
 \le C_k N^{12\epsilon_*}\eta_N=o(1)\,.\qedhere
\end{equation}
\end{proof}

Without~\eqref{firstmom}, we can still bound the density at times carrying most of the weight of one edge. Let $\omega_e$ be the measure of mass $W_e$ in~\cite[Section~2.3]{HL}. The first term of $W_e$ is distributed uniformly over the interval $[-\min(\bar T,r(0)/q(0)),0]$, where $\bar T$ is the negative-time horizon in that definition. We write $\mathcal S_e$ for the interval between the $1/10$ and $9/10$ quantiles of $\omega_e$, so that $\omega_e(\mathcal S_e)=4W_e/5$.

\begin{lemma}[Density for one pair]\label{lem:pair-density}
Fix an edge~$e=\{i,j\}$, a time~$u\in(0,T]$, and the initial phases of the particles other than~$i,j$. Restrict the initial product law of the pair to the event of Lemma~\ref{input} with the additional restrictions that~$e$ is retained, $W_e\ge N^{-1/10}$, and~$u\in\mathcal S_e$. The image of this restricted measure under~$(Z_i(0),Z_j(0))\mapsto (Z_i(u),Z_j(u))$ has density at most~$4\|f_0\|_\infty^2$.
\end{lemma}

\begin{proof}
We first verify that~$u$ is admissible in the sense of~\cite[Section~3.4]{HL}. There is only one edge, so the sum of successive time differences on any path is zero and there is no cycle. If~$e$ is isolated in the sense of~\cite[Section~2.3]{HL}, take~$Q=q_e^0=q(0)$, following the convention just before their Proposition~2.8. With~$\tau_e$ the first minimizer of~$r$ on~$[0,T]$, we have in their notation
\begin{equation}
 h_e=\frac{r(\tau_e)}Q\,,\qquad \theta_e=\frac1{Nr(\tau_e)Q^2}\,.
\end{equation}
Since~$W_e\ge N^{-1/10}$, it follows from~\cite[Lemma~2.16, (2.71)]{HL} that
\begin{equation}
 u\in\mathcal S_e\subset[\tau_e-Ch_e,\tau_e+Ch_e]
 \quad\Longrightarrow\quad
 |u-\tau_e|\le\min(C_{11},N^{d_2})h_e
\end{equation}
for~$C_{11}\ge C$ and~$N$ sufficiently large, since~$d_2>0$. This verifies even the stronger time restriction.

If~$e$ is nonisolated of type~(a)(iii) in their Proposition~2.8 and~$D_e^*>N^{-a/2}$, with~$D_e^*$ as in~\cite[(2.15)]{HL}, their Lemma~2.16 gives an interval~$I$ of radius~$\Delta_0$ such that
\begin{equation}
 u\in\mathcal S_e\subset I\,,\qquad \omega_e(I^c)\le N^{-1/1000}\,.
\end{equation}
This is the required window. There is no further restriction on~$u$ for the other nonisolated edges.

Since~$e$ is not distinguished, in the notation of~\cite[Section~2.10]{HL},
\begin{equation}
 q_e^0=q(0)>N^{-1/3+\nu_1}>N^{-1/3+\nu_2}\,.
\end{equation}
Thus, we may use the first scale list, with no paired block. We take~$i$ as root, orient the edge from~$i$ to~$j$, and measure both phases at~$u$. The only remaining choice is the restricted matching of~\cite[Section~3.5]{HL}. Within the set of histories in the statement, we set
\begin{equation}
 E_1=\{e\text{ is isolated and }\theta_e\ge N^{-\nu_1/1000}\}\,,\qquad
 E_0=E_1^c\,.
\end{equation}
The matching is~$\{e\}$ on~$E_1$ and empty on~$E_0$. Hence, by~\cite[Proposition~3.8]{HL}, the map to the root phase and the relative phase is injective on each set, with absolute Jacobian at least~$1/2$. The choice of stamps may vary within each set, so we need not sum over stamps. We write
\begin{equation}
 \Psi(z_i,z_j)=\big(Z_i(u),Z_j(u)-Z_i(u)\big)\,,\qquad
 \Phi(z_i,z_j)=\big(Z_i(u),Z_j(u)\big)
\end{equation}
for the two maps of the initial phases. On each~$E_\ell$, we have
\begin{equation}
 D\Phi=\begin{pmatrix} I&0\\ I&I\end{pmatrix}D\Psi\,,\qquad
 |\det D\Phi|=|\det D\Psi|\ge\tfrac12\,.
\end{equation}
On each set, cover the domain by countably many open sets of local inversion and partition it accordingly, as in~\cite[Proposition~3.11]{HL}. By injectivity, the images of the pieces are disjoint within each set. Thus, the density~$\rho$ of the image satisfies, almost everywhere,
\begin{align}
 \rho(z)
 &=\sum_{\ell=0}^1\sum_{\substack{(z_i,z_j)\in E_\ell\\\Phi(z_i,z_j)=z}}
       \frac{f_0(z_i)f_0(z_j)}{|\det D\Phi(z_i,z_j)|}\notag\\
 &\le 2\|f_0\|_\infty^2\sum_{\ell=0}^1\ind_{\Phi(E_\ell)}(z)
 \le 4\|f_0\|_\infty^2\,.
\end{align}
We use the restricted measures throughout, without dividing by their masses.
\end{proof}

\subsection{The weight of the excluded encounters}\label{sub:weights}

We estimate the sum of the weights of the pairs that can produce a velocity increment above the threshold in~\eqref{fulltail}. To keep track of the constants as the graph parameters vary, we use $\overline W_e=A_0W_e$. With $r,q$ as in Section~\ref{s:input} and $I=\int_0^T(Nr^2)^{-1}\,\dd u$, we have
\begin{equation}\label{barw}
 \overline W_e=\frac1{NLr(0)^2q(0)^2}+\frac{I}{L\ell_{\rm HL}}
 +\frac1{NL}\int_0^T\frac{(1+|\log q|)^2}{r^3q}\dd u,
 \qquad \ell_{\rm HL}=T/\lceil L\rceil\,.
\end{equation}
Through the end of Section~\ref{s:core}, we intersect our events with one preliminary event from~\cite[Proposition~4.1]{HL}, chosen before varying the small exponents. On this event,~\cite[(1.26)]{HL} gives fixed bounds for positions, speeds, $I$ and $(Nr)^{-1}$. We also use~\cite[(1.10), (1.12)]{HL} on this event. In particular,
\begin{equation}\label{eq:bar-impulse}
 I^2\le C L\overline W_e/N\,,\qquad
 \sup_{[0,T]}r^{-2}\le CNL\overline W_e\,.
\end{equation}
The constants here are fixed since~\eqref{barw} is independent of the choice of graph parameters.

We fix~$0<\theta<1/2$, $c_\theta>0$, and
\begin{equation}
 0<\eta<\tfrac14\min\{\theta,1/2-\theta\}\,,\qquad 0<\delta<1/10\,.
\end{equation}
For $P=X_i-X_j$ and $a=V_i-V_j$, we call an edge \emph{eligible} if, for some~$u\in[0,T]$, we have
\begin{align}
 N^{-1+\eta}&\le r(u)\le bN^{-\theta+\eta}\,,\qquad
                  \dist(u,\{0,s,t,T\})\ge\delta\,,\notag\\
 |a(u)|&\ge\delta\,,\qquad |\Pi_{a(u)}P(u)|\ge\delta r(u)\,.\label{eligible}
\end{align}
In particular, the impact parameter of the line through $P(u)$ with velocity $a(u)$ is comparable to $r(u)$, with constants depending only on $\delta$.

\begin{lemma}\label{lem:exclusions}
Let $\Omega_N$ be the intersection of the preliminary event above and the event of Lemma~\ref{input} with the parameter choices of Lemma~\ref{lem:removed-stars}, possibly subject to further restrictions of probability tending to one. Then
\begin{align}
 \limsup_{N\to\infty}\frac1N
 \E\!\left[\ind_{\Omega_N}\sum_{\overline W_e\ge c_\theta N^{2\theta}}\overline W_e\right]
 &\le C\,,\label{eq:restricted-weight}\\
 \limsup_{N\to\infty}\frac1N
 \E\!\left[\ind_{\Omega_N}\sum_{\substack{\overline W_e\ge c_\theta N^{2\theta}\\ e\ {\rm ineligible}}}\overline W_e\right]
 &\le C\big(\eta+\delta+\delta^2(1+|\log\delta|)^2\big)\,.\label{inelig}
\end{align}
The constant is independent of $\eta,\delta$ and the small graph exponents. In particular,
\begin{equation}\label{tightw}
 \sum_{\overline W_e\ge c_\theta N^{2\theta}}\overline W_e=O_{\Prob}(N)\,.
\end{equation}
\end{lemma}

\begin{proof}
On $\Omega_N$, all edges that are not retained contribute at most $A_0 N^{1-\epsilon_*/2}=o(N)$ by~\eqref{badstar}. For a retained edge above the threshold, $W_e\ge N^{-1/10}$ for large $N$. Since $I/(L\ell_{\rm HL})\le C_T\le \overline W_e/6$ and $\omega_e(\mathcal S_e)=4W_e/5$, we have
\begin{align}
 \frac{\overline W_e}{3}
 &\le A_0\omega_e(\mathcal S_e)-\frac{I}{L\ell_{\rm HL}}\notag\\
 &\le \frac{1}{NLr(0)^2q(0)^2}
  +\frac1{NL}\int_{\mathcal S_e\cap(0,T]}
       \frac{(1+|\log q|)^2}{r^3q}\,\dd u\,.\label{eq:central-weight}
\end{align}
The density of the initial phase difference is bounded and compactly supported. Since $q(0)\ge |V_i(0)-V_j(0)|\wedge1$, we have, even without any restriction,
\begin{equation}
 \E\!\left[\sum_{i<j}\frac{1}{NLr_{ij}(0)^2q_{ij}(0)^2}\right]
 \le \frac{CN}{L}\int_{|z|\le C}\frac{\dd z}{|z|^2}
       \int_{|a|\le C}\frac{\dd a}{(|a|\wedge1)^2}
 \le \frac{C'N}{L}\,.
\end{equation}
Here, $q_{ij}$ denotes $q$ for the pair $ij$.

For the last integral in~\eqref{eq:central-weight}, fix $u$ and apply Lemma~\ref{lem:pair-density}, retaining the restriction $u\in\mathcal S_e$. Integrate first in the phase of particle $j$, which ranges over a fixed bounded set, and then in $P=rn$, $n\in S^2$, and $a$. The exterior product density integrates to one. Since $r\ge c/N$ and $q\ge |a|\wedge1$, summing over the pairs and dividing by $N$ bounds the expectation of this contribution by
\begin{equation}\label{intw}
 \frac C L\int_0^T\dd u\int_{c/N}^{C}\frac{\dd r}{r}
 \int_{S^2}\dd n\int_{|a|\le C}
 \frac{(1+|\log(|a|\wedge1)|)^2}{|a|\wedge1}\,\dd a\le C'\,.
\end{equation}
This proves~\eqref{eq:restricted-weight}, and~\eqref{tightw} follows by Markov's inequality and $\Prob(\Omega_N^c)\to0$.

If an edge is ineligible, at least one condition in~\eqref{eligible} fails at every time. The upper restriction on $r$ requires a separate argument, since the part of~\eqref{intw} above $bN^{-\theta+\eta}$ need not be small. Let $r_0=bN^{-\theta+\eta}$. As in the proof of~\eqref{eq:pair-time}, summing~\cite[(1.10)]{HL} over $Q\ge\delta$ gives
\begin{equation}
 |\{u:r(u)\le 2^{j+1}r_0,\ |a(u)|\ge\delta\}|
 \le C_\delta 2^j r_0\,.
\end{equation}
Thus, for each retained edge above the threshold,
\begin{align}
 \frac1{NL}\int_{\{r>r_0,\ |a|\ge\delta\}}\frac{(1+|\log q|)^2}{r^3q}\,\dd u
 &\le\frac{C_\delta}{NL}\sum_{j\ge0}(2^j r_0)^{-2}\notag\\
 &\le\frac{C'_\delta}{L}N^{2\theta-2\eta}
 \le\frac{\overline W_e}{6}
\end{align}
for all sufficiently large $N$. We absorb this quantity in the left-hand side of~\eqref{eq:central-weight}.

For the remaining exclusions, it suffices to restrict the variables in~\eqref{intw}. The time intervals have total length at most $8\delta$. The other three estimates are
\begin{align}
 \frac1L\int_{c/N}^{N^{-1+\eta}}\frac{\dd r}r&=\eta+O(L^{-1})\,,\notag\\
 \int_{S^2}\ind_{\{|\Pi_a n|<\delta\}}\,\dd n
 &=4\pi(1-\sqrt{1-\delta^2})\le4\pi\delta^2\qquad(a\ne0)\,,\notag\\
 \int_{|a|<\delta}\frac{(1+|\log |a|\,|)^2}{|a|}\,\dd a
 &=4\pi\int_0^\delta y(1+|\log y|)^2\,\dd y
 \le C\delta^2(1+|\log\delta|)^2\,.
\end{align}
Together with the estimates of the initial terms and the edges that are not retained, this proves~\eqref{inelig}.
\end{proof}

\subsection{The second moment above a polynomial threshold}\label{s:tail}

\begin{proof}[Proof of Theorem~\ref{polytail}]
We write
\begin{equation}
 T_N=\frac1L\sum_{|B_i|\ge a_N N^\theta}|B_i|^2,\qquad
 \M_\theta=(1-2\theta)\M\,.
\end{equation}
The lower bound follows by counting encounters. For the upper bound, we use Lemma~\ref{lem:exclusions} to reduce to pairs isolated in weight at times satisfying~\eqref{eligible}. We shall integrate over a time interval about closest approach, so that we can apply Lemma~\ref{lem:star-measure} at each fixed time.

\emph{Lower bound.}
For fixed~$\theta<\alpha<\beta<1/2$, we use the weights~$w_i$ of~\eqref{eq:band-size}. Since~$0\le w_i\le1$, we have
\begin{align}
 T_N&\ge \frac1L\sum_i w_i|B_i|^2
           -\frac{a_N^2N^{2\theta}}L\#\{i:w_i>0\}\notag\\
    &\ge \frac1L\sum_i w_i|B_i|^2-CLN^{\lambda_0-2(\alpha-\theta)}
\end{align}
on the event of Section~\ref{s:conclusion}. We choose $\lambda_0<\alpha-\theta$. By~\eqref{band} and~\eqref{eq:band-integral}, removing the cutoffs after taking $N\to\infty$ gives the lower bound $2(\beta-\alpha)\M$ in probability. Letting $\alpha\downarrow\theta$ and $\beta\uparrow1/2$, we get
\begin{equation}\label{eq:tail-lower}
 \lim_{N\to\infty}\Prob(T_N<\M_\theta-\varepsilon)=0
 \qquad(\varepsilon>0)\,.
\end{equation}

\emph{Selection of a pair for the upper bound.}
We first fix the parameters needed to bound $B_i$ in terms of $\overline W_e$. In Lemma~\ref{input}, take $\lambda<\theta/10$ sufficiently small and $\lambda_0<\lambda/10$. We use the resulting weights $W_e^{(1)}$ for isolation in weight and for~\eqref{weak}. Since the two trajectories start from the same phase,~\eqref{weak} and Gronwall's inequality give
\begin{equation}
 \sup_z(|X_i-Y_i|+|V_i-U_i|)(z)
 \le C bN^\lambda+C\sum_{j:\,W_{ij}^{(1)}>N^\lambda} I_{ij}^{\rm abs},
 \qquad I_{ij}^{\rm abs}=\int_0^T\frac{\dd z}{N r_{ij}(z)^2}\,.
\end{equation}
There are at most a fixed number of terms. Thus, by~\eqref{eq:bar-impulse},
\begin{equation}
 |B_i|\le C_\theta b\left(N^\lambda+\sqrt L\,
                   \max_{j\ne i}\overline W_{ij}^{1/2}\right)\,.
\end{equation}
For $|B_i|\ge a_N N^\theta$, choose an incident edge~$e$ maximizing~$\overline W_e$, breaking ties by label. Since $\lambda<\theta$, we obtain
\begin{equation}\label{eq:max-edge}
 \overline W_e\ge c_\theta N^{2\theta}\,,\qquad
 \frac{|B_i|^2}{L}\le \frac{C_\theta}{N}\overline W_e\,.
\end{equation}
In particular, $W_e^{(1)}>N^\lambda$ for large~$N$. If there is another edge~$f$ incident to either endpoint with $W_f^{(1)}>N^\lambda$, we discard particle~$i$. Counting both orientations and using~\eqref{graph}, we bound the contribution of the discarded particles to~\eqref{fulltail} by
\begin{equation}
 \frac{C_\theta A_0^{(1)}}{N^{1+\lambda}}
       \sum_{e\sim f}W_e^{(1)}W_f^{(1)}
 \le C'_\theta N^{\lambda_0-\lambda}=o(1)\,.
\end{equation}

With~$\eta,\delta$ as in Section~\ref{sub:weights}, we now choose the graph parameters in~\eqref{extra} with $\epsilon_*<\eta/100$. We use this second choice of parameters to determine which stars to retain and to perform the changes of variables. Let~$\Omega_N$ be the intersection of the two events and the preliminary event following~\eqref{barw}. Then~$\Prob(\Omega_N)\to1$. Since the trajectories and $\ell_{\rm HL}$ are unchanged,
\begin{equation}
 A_0^{(1)}W_e^{(1)}=\overline W_e=A_0^{(2)}W_e^{(2)}\,.
\end{equation}
Thus, the constant $C_\theta$ in~\eqref{eq:max-edge} is independent of $\eta,\delta$.

On~$\Omega_N$, let~$\mathcal I_N$ consist of the remaining labels whose selected edge is retained and eligible. We set $\mathcal I_N=\varnothing$ on $\Omega_N^c$. By~\eqref{badstar}, the contribution of the edges that are not retained is at most $C_\theta A_0^{(2)}N^{-\epsilon_*/2}$. Since each edge is selected by at most two labels, we conclude from~\eqref{eq:max-edge} and~\eqref{inelig} that
\begin{equation}\label{eq:tail-removed}
 \limsup_{N\to\infty}\E\!\left[\ind_{\Omega_N}T_N-
           \frac1L\sum_{i\in\mathcal I_N}|B_i|^2\right]
 \le C_\theta\big(\eta+\delta+\delta^2(1+|\log\delta|)^2\big)\,.
\end{equation}

\emph{The passage of the selected pair.}
For $i\in\mathcal I_N$ with selected partner $j$, we take the first $u$ in~\eqref{eligible}. This choice is measurable since the conditions are closed and the trajectories continuous. We set
\begin{align}
 P&=X_i-X_j\,,\qquad a=P'(u)\,,\qquad
 \tau=u-\frac{P(u)\cdot a}{|a|^2}\,,\notag\\
 p&=\Pi_a P(u)\,,\qquad d=|p|\,,\qquad e=p/d\,,\qquad
 H_z=H(z,X_i(z),V_i(z))\,.
\end{align}
In particular,
\begin{align}
 \delta N^{-1+\eta}\le d&\le bN^{-\theta+\eta}\,,\qquad |u-\tau|\le d/\delta^2\,,\notag\\
 \frac1{Nd}&\le\delta^{-1}N^{-\eta}\,,\qquad Nd\,bN^\lambda\le N^{\eta+\lambda-\theta}=o(1)\,.
\end{align}

The only term omitted in~\eqref{weak} at either endpoint is the mutual force. Thus,~\eqref{eq:local-relative} holds on $[0,T]$. Here, the observation time $u$ can be on either side of $\tau$. For fixed $M>1$, work on $|z-\tau|\le (M+\delta^{-2})d$, starting at $u$ and integrating in both directions. On this interval, $|P|=O_{\delta,M}(d)$ by the speed bound. As long as $|P|\ge d/2$, we obtain
\begin{align}
 |P'(z)-a|&\le C_{\delta,M}\left(bN^\lambda+d^2+\frac1{Nd}\right)=o(1)\,,\notag\\
 |P(z)-p-(z-\tau)a|&\le |z-u|\sup_y |P'(y)-a|=o(d)\,,
\end{align}
where the supremum is between $z$ and $u$. Since $|p+(z-\tau)a|\ge d$, the estimates hold on the entire interval by continuity. This proves~\eqref{eq:passage-local} with $r=d$. The continuation and variation of constants in the proof of Lemma~\ref{pass} now give
\begin{align}
 |P(z)|&\ge c_\delta(d+|z-\tau|)\qquad(0\le z\le T)\,,\notag\\
 P(z)&=p+(z-\tau)a+o(d)\,,\qquad P'(z)=a+o(1)\qquad(|z-\tau|\le Md)\,,\notag\\
 B_i&=\frac{2H_u e}{Nd|a|}+o((Nd)^{-1})\,.\label{central}
\end{align}
Indeed, the two small quantities needed there are $(Nd)^{-1}$ and $Nd\,bN^\lambda$. Both phases are within $O_\delta((Nd)^{-1})$ of their Vlasov phases on $[0,T]$. All errors are uniform at fixed $\delta,\eta,M$.

\emph{Integration over the passage.}
We replace the square of the impulse by a time integral in the instantaneous phases. For $|z-\tau|\le Md/|a|$, let
\begin{equation}
 e_z=\frac{\Pi_{P'(z)}P(z)}{|\Pi_{P'(z)}P(z)|}\,,\qquad
 c_M=\frac M{\sqrt{1+M^2}}\,.
\end{equation}
By~\eqref{central} with $M$ enlarged by a factor $1/\delta$, $\Pi_{P'(z)}P(z)=p+o(d)$, so $e_z=e+o(1)$. Also, $H_z=H_u+o(1)$ since the interval stays away from the jumps of $H$. With $y=|a|(z-\tau)/d$, we find
\begin{align}
 &\int_{|z-\tau|\le Md/|a|}\frac{2|H_z e_z|^2}{N^2|P'(z)|\,|P(z)|^3}\,\dd z\notag\\
 &\qquad=\frac{2|H_u e|^2}{N^2|a|^2 d^2}
             \int_{-M}^{M}\frac{\dd y}{(1+y^2)^{3/2}}+o((Nd)^{-2})\notag\\
 &\qquad=\frac{4c_M |H_u e|^2}{N^2|a|^2d^2}
                  +o((Nd)^{-2})=c_M|B_i|^2+o((Nd)^{-2})\,.\label{eq:avg-passage}
\end{align}
We keep the error additive since $H_u e$ need not be bounded away from zero. At $z=\tau$, $|P(\tau)|=(1+o(1))d$. Thus, by~\eqref{eq:bar-impulse},~\eqref{eq:max-edge} and~\eqref{eq:restricted-weight},
\begin{equation}
 \E\!\left[\frac1L\sum_{i\in\mathcal I_N}\frac1{(Nd)^2}\right]
 \le\frac C N\E\!\left[\ind_{\Omega_N}
       \sum_{\overline W_{ij}\ge c_\theta N^{2\theta}}\overline W_{ij}\right]\le C'\,,
\end{equation}
where $d$ in the sum belongs to the pair selected by $i$. Hence, the sum of the errors divided by $L$ tends to zero in $L^1$.

\emph{Change of variables at a fixed time.}
For fixed~$z$ and an ordered pair~$ij$, we restrict ourselves to the histories for which $i\in\mathcal I_N$, $j$ is its selected partner and $|z-\tau|\le Md/|a|$. By~\eqref{central},
\begin{align}
 \int_0^T\frac{|y-z|}{N r_{ij}(y)^3}\,\dd y
 &\le\frac{C_{\delta,M}}N\int_0^T\frac{\dd y}{(d+|y-\tau|)^2}\notag\\
 &\le\frac{C'_{\delta,M}}{Nd}\le C''_{\delta,M}N^{-\eta}\le N^{-\eta/2}
\end{align}
for large $N$. Thus,~\eqref{firstmom} holds with $d_*=\eta/2>20\epsilon_*$. We apply Lemma~\ref{lem:star-measure} with $u_0=u_j=z$ and fixed exterior initial phases. The change of variables to the two absolute phases has Jacobian determinant one. On the entire restricted set, regardless of the choice of $u$, the map is injective with inverse Jacobian $1+o(1)$.

By transport, for $m=i,j$,
\begin{equation}
 f_0(X_m(0),V_m(0))=f_z(Y_m(z),U_m(z))
                   =f_z(X_m(z),V_m(z))+o(1)\,.
\end{equation}
As in Lemma~\ref{lem:pair-density}, local inversion gives an upper bound for the image density in $(x,v),(x',w)$ at $z$, namely
\begin{equation}\label{sharppin}
 (1+o(1))f_z(x,v)f_z(x',w)+o(1)\,.
\end{equation}
This bound is uniform in the exterior phases, whose product density integrates to one. In particular, the change of variables requires no integration over possible times $u$ in~\eqref{eligible}.

\emph{Computation of the coefficient.}
By~\eqref{central}, on the interval in~\eqref{eq:avg-passage}, we have
\begin{equation}
 \delta N^{-1+\eta}/2\le |x-x'|\le C_{\delta,M}bN^{-\theta+\eta}\,,\qquad
 |v-w|\ge\delta/2\,.
\end{equation}
We write $x-x'=rn$, $n\in S^2$. The factor $r^{-3}$ in~\eqref{eq:avg-passage} gives
\begin{equation}
 \frac1L\int_{\delta N^{-1+\eta}/2}^{C_{\delta,M}bN^{-\theta+\eta}}\frac{\dd r}r
 =\frac12-\theta+\frac1L\log(2C_{\delta,M}/\delta)\,.
\end{equation}
In particular, the uniform $o(1)$ in~\eqref{sharppin} and the error in replacing $f_z(x',w)$ by $f_z(x,w)$ contribute $o(1)$ after summation and normalization, since the phases lie in a fixed compact set. For $a=v-w\ne0$, by rotation invariance around $a$ and taking the trace,
\begin{equation}
 \int_{S^2}\frac{\Pi_a n\otimes\Pi_a n}{|\Pi_a n|^2}\,\dd n
 =2\pi\Pi_a\,.
\end{equation}
The two polar directions have zero area. Thus, writing $H=H(z,x,v)$ and summing~\eqref{eq:avg-passage} over the $N(N-1)$ possible ordered pairs, we obtain from~\eqref{sharppin}
\begin{align}
 &c_M\E\!\left[\frac1L\sum_{i\in\mathcal I_N}|B_i|^2\right]\notag\\
 &\quad\le\frac{2N(N-1)}{N^2L}
 \int_{\delta N^{-1+\eta}/2}^{C_{\delta,M}bN^{-\theta+\eta}}\frac{\dd r}r
 \int_{|v-w|\ge\delta/2}\frac{f_z(x,v)f_z(x,w)}{|v-w|}\notag\\
 &\hspace{39mm}\times\int_{S^2}\frac{|H\Pi_{v-w} n|^2}{|\Pi_{v-w} n|^2}\,\dd n
            \,\dd x\,\dd v\,\dd w\,\dd z+o(1)\,.
\end{align}
Taking the upper limit, dropping the speed restriction by positivity and using~\eqref{eq:band-integral}, we conclude that
\begin{align}
 c_M\limsup_{N\to\infty}\E\!\left[\frac1L\sum_{i\in\mathcal I_N}|B_i|^2\right]
 &\le 4\pi(1/2-\theta)\int f_z(x,v)f_z(x,w)
      \frac{\tr(H\Pi_{v-w}H^*)}{|v-w|}\,\dd x\,\dd v\,\dd w\,\dd z\notag\\
 &=(1-2\theta)\M=\M_\theta\,.
\end{align}

\emph{Convergence in probability.}
Combining the preceding bound with~\eqref{eq:tail-removed} gives
\begin{equation}
 \limsup_{N\to\infty}\E[\ind_{\Omega_N}T_N]
 \le \frac{\M_\theta}{c_M}
   +C_\theta\big(\eta+\delta+\delta^2(1+|\log\delta|)^2\big)\,,
\end{equation}
where $C_\theta$ is independent of $M,\eta,\delta$.
On the other hand, for every $\varepsilon>0$,
\begin{equation}
 \E[(\M_\theta-T_N)_+]
 \le\varepsilon+\M_\theta\Prob(T_N<\M_\theta-\varepsilon)\,.
\end{equation}
By~\eqref{eq:tail-lower}, taking the upper limit as $N\to\infty$ and then letting
$\varepsilon\downarrow0$ gives $\E[(\M_\theta-T_N)_+]\to0$.
Consequently, for each $u>0$,
\begin{align}
 u\Prob(T_N>\M_\theta+u)
 &\le u\Prob(\Omega_N^c)+\E[\ind_{\Omega_N}(T_N-\M_\theta)_+]\notag\\
 &\le u\Prob(\Omega_N^c)+\E[\ind_{\Omega_N}T_N]
       -\M_\theta\Prob(\Omega_N)+\E[(\M_\theta-T_N)_+]\,.
\end{align}
It follows that
\begin{equation}
 \limsup_{N\to\infty} u\Prob(T_N>\M_\theta+u)
 \le (c_M^{-1}-1)\M_\theta+
 C_\theta\big(\eta+\delta+\delta^2(1+|\log\delta|)^2\big)\,.
\end{equation}
Letting $M\to\infty$ and then $\eta,\delta\downarrow0$ proves
\eqref{fulltail}.
\end{proof}

\section{The full second moment and Wasserstein convergence}\label{s:core}

For fixed~$0\le s<t\le T$, we have proved that the sum of the squared increments above $a_N N^\theta$, divided by $\log N$, tends to $(1-2\theta)\M$. We must still show that the remaining increments contribute at most $\M$ in the limit as $\theta\downarrow0$. Weak convergence only controls the increments of size at most a \emph{fixed} multiple of $a_N$.

We return to the notation of Section~\ref{sub:norms}, with $b=b_0=N^{-1/2}$, $r=bm$, $c=10^{-3}$ and $L=\log N$. Thus,
\begin{equation}
 D_i=b^{-1}\sup_{[0,T]}(|X_i-Y_i|+|V_i-U_i|),\quad
 D_2^{\rm all}=\|D\|_2,\quad Z_i=b^{-1}(V_i-U_i),\quad
 P_i^N=\int_0^\cdot Z_i\,.
\end{equation}
For the upper bound, we compare with a different truncation of the independent impulse. In units of~$b$, put
\begin{align}
 M_i^{\ge b}(t)&=\sum_{m\ge1}\int_0^t F_{bm,i}(Y)\,\dd u
                 -\sqrt N\int_0^t E_u(Y_i)\,\dd u\,,\label{eq:proxy-b}\\
 \widehat Z_i(t)&=M_i^{\ge b}(t)+\int_0^t\nabla E_u(Y_i(u))
                    \int_0^u \widehat Z_i(y)\,\dd y\,\dd u\,.\label{eq:regular-flow}
\end{align}
In~\eqref{eq:trunc-path}, we retained shells down to~$m=N^{-c}$. Here, we stop at~$m=1$. The intervening shells occupy an interval of length~$c\log N+O(1)$ in the logarithm of the radius and can contribute to the leading term of the second moment.

To see which terms we have to estimate, recall~$\mathcal L_N$ from~\eqref{response}. On the event where~\eqref{eq:telescope} holds for all the separations under consideration, the two integrals of the Vlasov field cancel, giving
\begin{align}
 Z-M^{\ge b}-\mathcal L_N P^N
 &=\sum_{m<1}\int_0^\cdot F_{bm}(X)\,\dd u\notag\\
 &\quad+\sum_{1\le m\le N^c}\int_0^\cdot
             \big(F_{bm}(X)-F_{bm}(Y)\big)\,\dd u\notag\\
 &\quad+\left(\sum_{m>N^c}\int_0^\cdot
             \big(F_{bm}(X)-F_{bm}(Y)\big)\,\dd u-\mathcal L_N P^N\right)\,.
\end{align}
For the first sum, we group the shells visited by each partner before squaring (Section~\ref{sub:reg}). For the second, we estimate the two primitives separately up to~$L^{2/5}$, compare them by subdivision in time from~$L^{2/5}$ to~$N^{c_1}$, and discard exceptional rows above~$N^{c_1}$, where~$c_1\in(0,c)$ is chosen below. Lemma~\ref{le:linear} controls the last line.

To see what estimate suffices, we fix a small $\lambda>0$ and take $\theta=\lambda/4$ in Theorem~\ref{polytail}. We shall find a set~$G$ of labels on which
\begin{equation}
 \|\ind_G(Z-\widehat Z)\|_{2,\infty}
 \le C R_{N,\lambda}+o_{\Prob}(\sqrt L),\qquad
 \E[R_{N,\lambda}^2]\le C(1+\lambda L)\,,
\end{equation}
where $C$ is independent of~$\lambda$. Outside $G$, the increments below the threshold will have negligible second moment in our normalization. Since the second moment of the comparison increments tends to $\M$ after normalization, the two contributions will then be bounded in sum by
\begin{equation}
 (1-\lambda/2)\M+
 \left(\sqrt{\M}+C R_{N,\lambda}/\sqrt L\right)^2+o_{\Prob}(1)
\end{equation}
for fixed~$\lambda$. We may count some increments twice in this upper bound. We first let $N\to\infty$, then $\lambda\downarrow0$.

\subsection{The contribution of the remaining particles at small distances}\label{sub:reg}

Let $a_0=10^{-10}$, the exponent $(p-1)/100$ in \eqref{strongm}.
We choose $\tau=a_0/100$, an integer $K>100/\tau$ and an integer
$k>100 K$. These constants are for the dyadic estimates below.
The choices ensure that the three exponents
\begin{equation}
 K+(1-k/2)/4,\qquad 1+\tau(1-k/2)/2,\qquad -a_0/4+\tau
\end{equation}
are negative. In Section~\ref{sub:intermediate}, the first two occur when estimating high moments of the row sums. The third occurs when returning from a subdivision to the original characteristics.

We fix~$\Lambda=10^{-4}$ and choose~$\epsilon_*$ as in Section~\ref{sub:stars}, subject to~\eqref{extra} and~$\epsilon_*<10^{-5}$. We take
\begin{equation}
 \label{eq:graph-lambda}c_1=\frac{\epsilon_*}{200k}\,,\qquad
 0<\lambda\le10^{-23}c_1\,,\qquad \lambda_0=\lambda/200\,.
\end{equation}
We shall let~$N\to\infty$ at fixed~$\lambda$ and then~$\lambda\downarrow0$ with~$k,\epsilon_*,c_1$ fixed. Since~$\lambda_0<(\lambda/8)/10$, we can apply Lemma~\ref{input} with~$\lambda/8$ in place of~$\lambda$. This gives~\eqref{weak} at the threshold~$N^{\lambda/8}$ and~\eqref{graph} with the above~$\lambda_0$. In this section, $W_e$ always refers to this choice. We keep the preliminary position and speed bounds following~\eqref{barw} fixed throughout.

\subsubsection*{Regular particles}
We call particle~$i$ \emph{regular} if~$W_e\le N^\lambda$ for every edge~$e$ incident to~$i$.
Let $J_i=\{j\ne i:W_{ij}>N^{\lambda/8}\}$. By~\eqref{weak} and the bound following it, $|J_i|\le C_\lambda$. To restore the omitted forces, use~\eqref{imp} and the Lipschitz bound on $E$ to write
\begin{align}
 |Z_i(t)|
 &\le N^{\lambda/8}+\frac1b\sum_{j\in J_i}\int_0^t\frac{\dd u}{Nr_{ij}(u)^2}
       +C\int_0^t |P_i^N(u)|\,\dd u\notag\\
 &\le N^{\lambda/8}+C_\lambda\sqrt L\sum_{j\in J_i}\sqrt{W_{ij}}
       +C\int_0^t\int_0^u |Z_i(w)|\,\dd w\,\dd u\,.\label{eq:restore-impulses}
\end{align}
For a regular particle, every square root in the sum is at most $N^{\lambda/2}$. Hence, Gronwall's inequality gives
\begin{equation}\label{Dreg}
 \max_{\rm regular}D_i\le C_\lambda(N^{\lambda/8}+\sqrt L N^{\lambda/2})
 \le N^\lambda\,.
\end{equation}
Here, $C_\lambda$ may depend on the bound for the number of removed neighbors. For fixed~$\lambda$, dividing the middle expression by $N^\lambda$ gives $C_\lambda(N^{-7\lambda/8}+\sqrt L N^{-\lambda/2})=o(1)$. Likewise, $D_i\le N^\Lambda$ if all incident weights are at most
$N^\Lambda$. The number of irregular particles is at most
$2N^{1+\lambda_0-\lambda}$ by \eqref{graph}. For the irregular particles, we have
\begin{equation}\label{Dirreg}
 \|\ind_{\rm irregular}D\|_2=O_{\Prob}(\sqrt L)\,.
\end{equation}
Indeed, restoring the neighbors above $N^{\lambda/8}$ and using Cauchy--Schwarz over their bounded number gives
\begin{align}
 \|\ind_{\rm irregular}D\|_2^2
 &\le C_\lambda N^{\lambda_0-\lambda}N^{\lambda/4}
  +\frac{C_\lambda L}{N}\sum_{W_e>N^{\lambda/8}} W_e\notag\\
 &\le C_\lambda N^{\lambda_0-3\lambda/4}
   +\frac{C'_\lambda L}{N}\sum_{\overline W_e\ge N^{\lambda/16}}\overline W_e
 = O_{\Prob}(L)\,.
\end{align}
Here, $\overline W_e=A_0W_e$, where~$A_0$ may depend on~$\lambda$. In the last step, we used~\eqref{tightw} with~$\theta=\lambda/32$.

We shall retain a subset~$G$ of the regular particles. At each step, we exclude~$o_{\Prob}(N^{1-2\lambda})$ regular particles. By~\eqref{Dreg}, their contribution to the square of~$\|D\|_2$ satisfies
\begin{equation}
 \frac1N\sum_{\substack{i\ {\rm regular}\\i\ {\rm excluded\ at\ this\ step}}}D_i^2
 \le \frac{N^{2\lambda}}{N}\#\{i\text{ regular and excluded at this step}\}
 =o_{\Prob}(1)\,.
\end{equation}
The estimates for the fraction of particles excluded at each step apply on the event on which all the preceding bounds hold. On its complement, we set~$G=\varnothing$.

We first discard a regular particle if it comes within distance~$10bN^{c_1}$ of a particle incident to an edge~$f$ with~$W_f>N^\Lambda$.
The meeting edge has $W_e\ge N^{-3c_1}$ by \eqref{imp}, so
the fraction is at most $C N^{\lambda_0+3c_1-\Lambda}$ by
\eqref{graph}. We also discard the center of any star that is not retained and consists of
one to~$k$ such meeting edges. By~\eqref{badstar}, the fraction
is bounded by $C_kN^{3kc_1-\epsilon_*/2}=o(N^{-2\lambda})$, since $3kc_1+2\lambda<\epsilon_*/20$.
Finally, we discard particles having such a meeting with relative
speed below $10N^{-.01}$. The original independent paths at
the meeting have separation at most~$C bN^\Lambda$ and relative speed at most~$11N^{-.01}$. Using a time mesh of spacing~$bN^\Lambda$ and the bounds on the phase density and the accelerations, we bound the expected fraction of these particles by
\begin{equation}
 C N(bN^\Lambda)^2 N^{-.03}=C N^{2\Lambda-.03}\,.
\end{equation}
Markov's inequality suffices. We retain the corresponding
deterministic conditions on $G$ even in integrals where no
probability estimate for the exclusion is required.

\subsubsection*{Several encounters of the same particle}
To bound the square of a sum of absolute impulses, we need to count visits by distinct partners of a given particle. Later, we shall need up to $k$ such partners. The following estimate keeps track of the relative speed in each encounter.

\begin{lemma}[Joint probability of visits]\label{le:visits}
For $N^{-\lambda}\le m\le N^{c_1}$ and $r=bm$, consider a visit to
$|X_i-X_j|\le C r$ ($C\le 5$) at speed in $[Q,2Q]$,
$Q\ge N^{-.01}$ dyadic.
For distinct specified partners $j_1,\ldots,j_l$, $l\le k$,
and possibly different $(r_j,Q_j)$, we have
\begin{equation}\label{jointstar}
 \Prob(i\in G,\ \text{all the indicated visits occur})
      \le C_l\prod_{j}r_j^2 Q_j^4\,.
\end{equation}
For the actual trajectories, the estimate also holds with~$i\in G$ replaced by the following restrictions on the event of Lemma~\ref{input}. The star with center~$i$ and the specified partners is retained, $D_a\le N^\Lambda$ for every vertex~$a$ of the star, and~$W_e\le N^\lambda$ for each of its edges.

For a product sample restarted on a cell of length~$d$, the bound holds without restriction to~$G$, with an additional factor~$Cd$ per partner if~$d\ge C r_j/Q_j$ for all~$j$. In all cases, the constants are independent of~$\lambda$ for~$N$ sufficiently large depending on~$\lambda$.
\end{lemma}

\begin{proof}
For the actual paths, suppose first that~$i\in G$ and all the visits occur. Since~$r_j\le bN^{c_1}$, the first two exclusions in the definition of~$G$ and~\eqref{Dreg} with its extension to~$\Lambda$ give the stated restrictions on the star. We prove the estimate under these restrictions alone.

For each vertex~$a$ and any~$u,t\in[0,T]$, we have
\begin{align}
 \left|\int_u^t\big(\dot V_a(q)-E_q(X_a(q))\big)\,\dd q\right|
 &\le |\Delta v_a(t)|+|\Delta v_a(u)|
   +\left|\int_u^t\big(E_q(Y_a(q))-E_q(X_a(q))\big)\,\dd q\right|\notag\\
 &\le \big(2+T\sup_q\|\nabla E_q\|_\infty\big)bN^\Lambda\,.
\end{align}
For a fixed edge~$ij$, let~$u$ be a time of the indicated visit. We write~$P=X_i-X_j$, $a=P'(u)$, and~$z=|t-u|$, and denote by~$S_z$ the supremum of~$|P|$ between~$u$ and~$t$. Subtracting the two primitives and integrating once more, we find, since~$T^2\sup_q\|\nabla E_q\|_\infty\le1/64$,
\begin{align}
 |P(t)-P(u)-(t-u)a|&\le CbN^\Lambda z+S_z/128\,,\notag\\
 S_z&\le Cr+(|a|+CbN^\Lambda)z+S_z/128\,.
\end{align}
Since~$bN^\Lambda=o(Q)$ and~$Q\le |a|\le2Q$, it follows that
\begin{align}
 |P(t)|&\ge \left(|a|-CbN^\Lambda-\frac{|a|+CbN^\Lambda}{127}\right)z-C'r
 \ge \tfrac12 Qz-C'r\,,\notag\\
 |P'(t)-a|&\le CbN^\Lambda+z\sup_q\|\nabla E_q\|_\infty S_z\,.
\end{align}
Taking~$C'>5$, we have~$|P(t)|\ge Qz/4$ for~$z\ge 4C'r/Q$. For~$z\le 4C'r/Q$, we have~$S_z\le C''r$ and~$|P'(t)-a|\le CbN^\Lambda+C''r^2/Q=o(Q)$. In particular, the speeds at two visits are comparable. We choose a one-sided interval of length~$cr/Q$ with endpoint~$u$ in~$[0,T]$, where~$c>0$ is small and fixed. Throughout this interval, $|P|\le C''r$ and~$|P'|\le C''Q$.

Moreover, since~$W_{ij}\le N^\lambda$, \eqref{imp} gives, for every~$u\in[0,T]$,
\begin{equation}
 r_{ij}(u)\ge \frac{bN^{-\lambda/2}}{\sqrt{C_\lambda L}}
 =bN^{-\lambda}\frac{N^{\lambda/2}}{\sqrt{C_\lambda L}}
 \ge 4bN^{-\lambda}
\end{equation}
for all sufficiently large~$N$ at fixed~$\lambda$. In particular, for a regular particle, no shell with~$m<N^{-\lambda}$ contributes, by the support condition~$|x|\le2bm$. Let~$u_j$ belong to this interval. For~$|t-u|\ge 4C'r/Q$, we have~$|t-u_j|\le2|t-u|$ and~$|P(t)|\ge Q|t-u|/4$. Splitting the integral at~$|t-u|=4C'r/Q$ gives
\begin{align}
 \int_0^T\frac{|t-u_j|}{N|P(t)|^3}\,\dd t
 &\le \frac{Cr^2}{NQ^2(bN^{-\lambda})^3}+\frac{C}{NQ^2r}\notag\\
 &\le C\big(N^{-1/2+2c_1+3\lambda+.02}
           +N^{-1/2+\lambda+.02}\big)\le N^{-.4}\,.
\end{align}
Here, we used~$bN^{-\lambda}\le r\le bN^{c_1}$ and~$Q\ge N^{-.01}$. Thus, \eqref{firstmom} holds with~$d_*=1/4>20\epsilon_*$.

We denote by~$A$ the event of all the indicated visits with the restrictions on the star. For each leaf~$j$, let~$\mathcal D_j(u)$ be the event that
\begin{equation}
 |X_i(u)-X_j(u)|\le C''r_j\,,\qquad |V_i(u)-V_j(u)|\le C''Q_j
\end{equation}
and that~\eqref{firstmom} holds for this edge at~$u$. On~$A$, the preceding estimates give~$\mathcal D_j(u)$ throughout an interval of length~$cr_j/Q_j$ adjacent to the visit by~$j$. Hence,
\begin{align}
 \ind_A&\le\ind_A\prod_j\left(\frac{Q_j}{cr_j}\int_0^T\ind_{\mathcal D_j(u)}\,\dd u\right)\,,\notag\\
 \Prob(A)&\le\left(\prod_j\frac{Q_j}{cr_j}\right)
 \int_{[0,T]^l}\Prob\left(A\cap\bigcap_j\mathcal D_j(u_j)\right)\,\prod_j\dd u_j\,.
\end{align}
For each fixed choice of the times and of the exterior initial phases, apply Lemma~\ref{lem:star-measure} with~$u_0=0$ in~\eqref{starmap}. The inverse Jacobian is at most two for large~$N$ at fixed~$\lambda$. The center ranges in a fixed box. Integrating first in the relative phases, then in the center phase and the exterior variables, gives
\begin{align}
 \Prob\left(A\cap\bigcap_j\mathcal D_j(u_j)\right)
 &\le C_l\|f_0\|_\infty^{l+1}\prod_j r_j^3Q_j^3\,,\notag\\
 \Prob(A)&\le C'_l\prod_j\frac{TQ_j}{r_j}r_j^3Q_j^3
 \le C''_l\prod_j r_j^2Q_j^4\,.
\end{align}
The constants depend only on~$l,T,f_0$ and the fixed support and speed bounds.

For the independent sample, we condition on the path of particle~$i$ in the cell. On a mesh of spacing~$r_j/Q_j$ in the cell, the nearest mesh point to a visit satisfies the same enlarged position and speed bounds by the relative equation. By conditional independence, the probability of all the visits is at most
\begin{equation}
 \prod_j C\left(1+\frac{dQ_j}{r_j}\right)r_j^3Q_j^3
 \le\prod_j C'd r_j^2Q_j^4\,,\qquad d\ge C\max_j r_j/Q_j\,.
\end{equation}
\end{proof}

\subsubsection*{Summation over the partners}
A visit contributes at most $C b r^{-2}(r/Q)=C/(mQ)$ to the scaled absolute impulse of its shell. For a fixed shell and a dyadic interval~$[Q,2Q]$ of relative speeds, let~$n_i$ denote the number of partners of particle~$i$ making such a visit. Since $n_i^2=n_i+n_i(n_i-1)$, using~\eqref{jointstar} with one and two partners gives
\begin{align}
 \E\left[\ind_{\{i\in G\}}\left(\frac{n_i}{mQ}\right)^2\right]
 &\le C\frac{Nr^2 Q^4+N^2r^4 Q^8}{m^2Q^2}
 =C(Q^2+m^2Q^6)\,.
\end{align}
Thus, averaging over the labels and taking the square root, we obtain, for~$m\ge1$,
\begin{equation}
 \left(\E\!\left[\frac1N\sum_{i\in G}
          \left(\frac{n_i}{mQ}\right)^2\right]\right)^{1/2}
 \le C(Q+mQ^3)\,.
\end{equation}
We take the~$L^2$ norm with respect to the product of the initial law and the uniform measure on the labels. By the bound per visit, the norm of the scaled absolute impulse for this shell and speed range, multiplied by the indicator of~$G$, is at most
\begin{equation}\label{binest}
 C(Q+m Q^3)\,.
\end{equation}
In particular, summing over the relative speeds and over~$1\le m\le L^{2/5}$, we obtain the bound~$O_{\Prob}(1+L^{2/5})$ for the~$L^2$ norm over the labels of the maximal impulse. For~$m>L^{2/5}$, the contribution of the speeds~$Q\le C m^{-2/5}$ is at most~$C(m^{-2/5}+m^{-1/5})$ per shell in the norm of~\eqref{binest}. We always restrict this use
of \eqref{jointstar} to $m\le N^{c_1}$.

For~$m<1$, we must group the shells for a given partner before squaring. We classify the partners reaching distance~$2b$ according to
their minimum separation $d_{ij}\asymp b m$ and speed $Q$ there,
using dyadic $m$ up to a fixed constant. The preceding estimates
with $r=b m$ give
\begin{equation}
 \frac1{\sqrt N}\int_0^T\frac{\dd u}{|X_i-X_j|^2}\le C/(mQ)
\end{equation}
by integrating the bounds $c b m$ and $c Q|u-u_j|$ on the two
parts of the interval. We assign each partner to a single pair of dyadic intervals for the minimum distance and the relative speed, using the first time at which the minimum is attained. In expanding the square, we apply~\eqref{jointstar} with one leaf to the terms with the same partner and with two leaves to the terms with distinct partners. Since~$Nb^2=1$, we obtain
\begin{align}
 \E\left[\left\|\ind_G\sum_{m<1}\int_0^T |F_{r}(X)|\dd u\right\|_2^2\right]
 &\le C\sum_{m,Q}\frac{m^2 Q^4}{(mQ)^2}
      + C\left(\sum_{m,Q}\frac{m^2 Q^4}{mQ}\right)^2 \notag\\
 &\le C\sum_{m,Q}Q^2+C\left(\sum_{m,Q}mQ^3\right)^2
 \le C'(1+\lambda L)\,.\label{smallcore}
\end{align}
Here, the absolute value is componentwise in the labels. The dyadic speeds are bounded above by a fixed constant, so the sums in~$Q$ are geometric. The dyadic~$m$ range from $N^{-\lambda}$ up to a fixed constant. Thus, $\sum_m m\le C$, while the number of scales is at most $C(1+\lambda L)$. By the uniformity in~\eqref{jointstar} for $l=1,2$, the constant in~\eqref{smallcore} is independent of~$\lambda$.
We henceforth write
\begin{equation}\label{eq:R-small}
 R_{N,\lambda}=\left\|\ind_G\sum_{m<1}\int_0^T |F_{bm}(X)|\,\dd u\right\|_2\,.
\end{equation}
The bound~\eqref{smallcore} is preserved under the further restrictions on $G$ below.

\subsection{Comparison in mean square at intermediate distances}\label{sub:intermediate}

In Section~\ref{s:middle}, we estimated the change under subdivision in a norm with exponent close to one. Here, we need the mean square. We first compare the actual impulse with the impulse along characteristics restarted on cells of length~$d$. We then return from these cells to the original characteristics. Decreasing~$d$ improves the first estimate, whereas summing over the cells introduces a factor~$1/d$ in the second.

For $L^{2/5}<m\le N^{c_1}$, we take a dyadic subdivision of $[0,T]$ of mesh
\begin{equation}
 d\asymp
 \begin{cases}
 L^{-1/2},&m\le L^K,\\
 m^{-\tau},&m>L^K\,.
 \end{cases}
\end{equation}
Both meshes are above the finest one of Section~\ref{sub:norms}. We write $M_r^d$ for the primitive of $F_r$ along the comparison samples of Lemma~\ref{sub:samples}, concatenated over the cells. In particular,
\begin{equation}
 M_r^d(t)=\sum_{|J|=d}\int_{J\cap[0,t]} F_r(\bar Y^J)(u)\,\dd u,\qquad
 M_r^T(t)=\int_0^t F_r(Y)(u)\,\dd u\,.
\end{equation}
On the retained rows, the forces along the characteristics restarted from the actual phases agree with those along the corresponding comparison paths by Lemma~\ref{sub:trim}. Before restricting to the regular particles, we make the exclusions in the proof of Proposition~\ref{pr:compare}. With probability tending to one, the fraction of all~$N$ labels thus excluded is at most~$N^{-5\cdot10^{-6}}$. We construct the couplings before intersecting with the additional events of this section.

In fact, every pair contributing to either force in the comparison on a retained row is matched on the cell in question. For the comparison sample, this follows from the exclusion of changed sources in the proof of Lemma~\ref{sub:trim}. For the actual paths, suppose that a changed source~$j$ comes within~$5bN^{c_1}$ of a particle~$i\in G$ at~$u\in J$. By the first exclusion in Section~\ref{sub:reg}, $D_j\le N^\Lambda$. Since~$i$ is matched, we have
\begin{align}
 |\bar Y_i^J(u)-Y_j^J(u)|
 &\le |Y_i^J(u)-X_i(u)|+|X_i(u)-X_j(u)|+|X_j(u)-Y_j^J(u)|\notag\\
 &\le Cbd(D_i+D_j)+5bN^{c_1}\le C'bN^\Lambda=o(bN^c)\,.
\end{align}
Since~$c_1<\Lambda<c$, this contradicts the exclusion in the proof of Lemma~\ref{sub:trim} for the characteristics~$Y^J$.

\begin{lemma}[Comparison with the restarted characteristics]\label{le:direct}
After excluding a further~$o_{\Prob}(N^{1-2\lambda})$ labels from~$G$, we have
\begin{equation}\label{directrest}
 \sum_{L^{2/5}<m\le N^{c_1}}
 \left\|\ind_G\left(\int_0^\cdot F_r(X)\dd u-M^d_r\right)\right\|_{2,\infty}
 \le o(1)D_2^{\rm all}+o_{\Prob}(\sqrt L)\,.
\end{equation}
\end{lemma}

The coefficient of $D_2^{\rm all}$ has to tend to zero. Indeed, we do not yet have an estimate of order $\sqrt L$ for this norm.

\begin{proof}
We first estimate the contribution of small relative velocities. On each cell~$J$, we integrate the absolute forces along~$\bar Y^J$ at relative speeds below~$v=Cm^{-2/5}$ and then sum over the cells. We claim that the~$L^2$ norm of this sum with respect to the product of the sampling law and the uniform measure on the labels is at most
\begin{equation}\label{slowrestart}
 C(d^{-1/2}m^{-2/5}+m^{-1/5})\,.
\end{equation}
Indeed, on each cell, integration at each time bounds the conditional mean of the sum, given the path of particle~$i$ in the comparison sample, by~$Cdmv^3$. For the terms in the second moment with the same partner, we use the estimate for two visits. At a time when the relative speed is~$w>0$, the time spent in the ball is at most~$Cr/w$. Thus, the diagonal contribution is at most
\begin{equation}
 C r^{-4}\int_{\rm cell}\E\left[
 \ind_{\{|Y_i-Y_j|\le C r,\,|U_i-U_j|\le v\}}
             r/|U_i-U_j|\right]\dd u\le C d v^2\,.
\end{equation}
Given this path, the contributions of distinct partners are independent. Thus, the sum of the corresponding terms in the conditional second moment is at most the square of the conditional mean. Hence, by the triangle inequality over the $T/d$ cells, the norm is bounded by
\begin{equation}
 C\frac Td\big(\sqrt d\,v+dmv^3\big)
 \le C\big(d^{-1/2}m^{-2/5}+m^{-1/5}\big)\,.
\end{equation}
No lower bound on the speed is needed here.
The sum of \eqref{slowrestart} over $m\le L^K$ in this range is
$O(L^{1/4-4/25}+1)=o(\sqrt L)$, and over larger $m$ it is $o(1)$.
For the actual paths, we use~\eqref{binest} to estimate the contribution of small relative velocities.

\subsubsection*{The row and column sums}
For the larger relative velocities, we form a symmetric matrix~$R=(R_{ij})$ with nonnegative entries. On each cell~$J$, we integrate along the particle trajectories~$X$ and the comparison characteristics~$\bar Y^J$ and sum both contributions over the cells. In each case, the integrand is
\begin{equation}
 \frac{C}{Nr^3}\ind_{\{\text{separation}\le 4r,\ 
                        \text{relative speed}\ge m^{-2/5}/4\}}\,.
\end{equation}
The displacement of a source outside~$G$ may affect an observer in~$G$. We therefore need to estimate the corresponding columns of~$R$ as well as the rows indexed by~$G$. For the actual paths, we include a pair of distinct labels if at least one of them belongs to~$G$. For the independent samples, we include all pairs of distinct labels. In both cases, we set~$R_{ii}=0$.

We say that two particles meet if their separation is at most~$10bN^{c_1}$ at some time. Among the stars consisting of one to~$k$ such meeting edges, we consider those that are not retained. Let~$J$ be the set of their centers. We discard from~$G$ every particle that meets a particle in~$J$. Let~$n_j$ be the number of meeting partners of~$j$. Each meeting edge has weight at least~$N^{-3c_1}$. Thus, by~\eqref{badstar} and~\eqref{graph},
\begin{align}
 N^{-3kc_1}|J|
 &\le C_k\sum_{\substack{1\le|E(F)|\le k\\ F\ {\rm star,\ not\ retained}}}\prod_{e\in E(F)}W_e
 \le C_k N^{1-\epsilon_*/2}\,,\notag\\
 \sum_j n_j^2&=\sum_j n_j+\sum_j n_j(n_j-1)\notag\\
 &\le 2N^{3c_1}\sum_e W_e+2N^{6c_1}\sum_{e\sim f} W_eW_f
 \le C N^{1+\lambda_0+6c_1}\,.
\end{align}
By Cauchy--Schwarz, the additional fraction discarded is bounded by
\begin{align}
 \frac1N\sum_{j\in J}n_j
 &\le\left(\frac{|J|}N\right)^{1/2}
      \left(\frac1N\sum_j n_j^2\right)^{1/2}\notag\\
 &\le C_kN^{(3kc_1-\epsilon_*/2+\lambda_0+6c_1)/2}=o(N^{-2\lambda})\,.
\end{align}
Indeed, $3kc_1+6c_1\le9\epsilon_*/200$ and~$\lambda_0+4\lambda<\epsilon_*/200$. By~\eqref{Dreg}, these particles contribute~$o(1)$ to~$N^{-1}\sum_iD_i^2$. We use the smaller~$G$ throughout.

Consider a star with at most~$k$ edges corresponding to actual matrix entries. Each edge has a regular endpoint, so~$W_e\le N^\lambda$. By the first exclusion in Section~\ref{sub:reg}, every vertex satisfies~$D_a\le N^\Lambda$. The star is retained even if the center lies outside~$G$, since in that case every leaf lies in~$G$ and the additional exclusion rules out a center in~$J$. Thus, the event that all these entries occur is contained in the event estimated in Lemma~\ref{le:visits}. We apply~\eqref{jointstar} without conditioning the product law on the exclusions.

With~$R_i=\sum_j R_{ij}$, we now have
\begin{equation}\label{krow}
 \E\left[\frac1N\sum_i R_i^k\right]\le C_k\,.
\end{equation}
Indeed, we fix~$i$ and a dyadic interval~$[Q,2Q]$ of relative speeds, where~$cm^{-2/5}\le Q\le C$. For the actual trajectories on~$[0,T]$ or for the independent characteristics in a single cell, the estimate on the duration of a visit bounds the contribution to each entry by
\begin{equation}
 \frac{C}{Nr^3}\,\frac rQ=\frac{C}{m^2Q}\,.
\end{equation}
In the latter case, let~$n$ denote the number of distinct partners contributing to row~$i$ in this range of relative speeds. Since~$r/Q\le Cbm^{7/5}=o(d)$, grouping the terms in~$n^k$ by their number of distinct partners gives, by Lemma~\ref{le:visits},
\begin{align}
 \E[n^k]
 &\le C_k\sum_{l=1}^k\ \sum_{\substack{j_1,\ldots,j_l\ne i\\\text{distinct}}}
      \Prob(j_1,\ldots,j_l\text{ all contribute})\notag\\
 &\le C'_k\sum_{l=1}^k N^l(dr^2Q^4)^l
 \le C''_k\big(dm^2Q^4+(dm^2Q^4)^k\big)\,.
\end{align}
For the actual paths, the preceding argument for stars gives the same bound on~$[0,T]$ with~$d$ replaced by one.

Taking~$k$th roots and using the triangle inequality over the~$T/d$ cells, we bound the contribution of the independent comparisons to~$\E[R_i^k]^{1/k}$ by
\begin{align}
 \frac{C_k}d\sum_Q\frac{(dm^2Q^4)^{1/k}+dm^2Q^4}{m^2Q}
 &\le C'_k\left(\sum_Q Q^3+d^{-1}m^{-2+2/k}\sum_Q Q^{-1}\right)\notag\\
 &\le C''_k\big(1+d^{-1}m^{-8/5+2/k}\big)\,.
\end{align}
By the choice of mesh,
\begin{equation}
 d^{-1}m^{-8/5+2/k}\le C
 \begin{cases}
 L^{-7/50+4/(5k)}&\text{if }L^{2/5}<m\le L^K\,,\\
 m^{\tau-8/5+2/k}&\text{if }L^K<m\le N^{c_1}\,.
 \end{cases}
\end{equation}
Both exponents are negative. The actual contribution uses~$d=1$ in the sum over~$Q$. This proves~\eqref{krow}. For the comparisons, we used the product law on each cell separately, including the initial cell, after dropping the restriction to~$G$ from their nonnegative contribution.

\subsubsection*{Comparison of the forces}
We use the fast part $K_r(x)(1-\chi(w/v))$ of the kernel at relative position $x$ and velocity $w$, where $v=m^{-2/5}$. By~\eqref{restart}, the differences for matched labels are at most $CbdD_i$ in position and $CbD_i$ in velocity. On a retained row~$i$, the maximal difference between the time integrals of these forces along the particle trajectories and the comparison characteristics is bounded by
\begin{equation}\label{saturated}
 C\sum_j R_{ij}(z_i+z_j),\qquad z_i=\min(m,d D_i)\,.
\end{equation}
To see this, consider a pair for which at least one of the two forces is nonzero. The corresponding integrand defining $R_{ij}$ is then $C/(Nr^3)$. After dividing by $1/(Nr^3)$, the size estimate and the two derivative estimates for the difference of the scaled forces give, respectively,
\begin{align}
 Nr^3 b r^{-2}&=m\,,\notag\\
 Nr^3 b r^{-3}bd(D_i+D_j)&=d(D_i+D_j)\,,\notag\\
 Nr^3 b r^{-2}v^{-1}b(D_i+D_j)&=bm^{7/5}(D_i+D_j)\le d(D_i+D_j)\,.
\end{align}
In the last inequality, we used $m\le N^{c_1}$ and the choice of mesh. Thus, the difference is bounded by the integrand times $C\min\{m,d(D_i+D_j)\}\le C(z_i+z_j)$. Integration and summation prove~\eqref{saturated}.

Let $B\ge1$. On rows $R_i>B$, the squared bound in
\eqref{saturated} is at most~$C m^2 R_i^2$. On the rows with~$R_i\le B$, we have~$\sum_j R_{ij}z_i=R_i z_i\le Bz_i$. For the terms involving~$z_j$, we use the Cauchy--Schwarz inequality and the symmetry of~$R$ to obtain
\begin{align}
 \frac1N\sum_{R_i\le B}\left(\sum_j R_{ij}z_j\right)^2
 &\le \frac{B}N\sum_j R_j z_j^2\notag\\
 &\le \frac{B^2d^2}N\sum_{R_j\le B}D_j^2
       +\frac{Bm^2}N\sum_{R_j>B} R_j\notag\\
 &\le B^2d^2(D_2^{\rm all})^2+
       \frac{m^2 B^{2-k}}N\sum_j R_j^k\,.
\end{align}
The same bound holds for the rows with~$R_i>B$, up to a constant, since $R_i^2\le B^{2-k}R_i^k$ there.
Thus, by~\eqref{krow}, the norm of the difference is bounded by
$C B d D_2^{\rm all}$ plus a remainder of expected norm at most
$C_k m B^{1-k/2}$. For~$m\le L^K$, we choose $B=L^{1/4}$.
For larger~$m$, we use
$B=m^{\tau/2}$. We have
\begin{align}
 \sum_m Bd&\le C L^{-1/4}\log L+C\sum_{m>L^K}m^{-\tau/2}=o(1),\notag\\
 \sum_m m B^{1-k/2}
 &\le C L^{K+(1-k/2)/4}
             +C\sum_{m>L^K}m^{1+\tau(1-k/2)/2}=o(1)\,.
\end{align}
Together with~\eqref{slowrestart} and~\eqref{binest}, this proves~\eqref{directrest}.
\end{proof}

\subsubsection*{Returning to the original characteristics}
For~$L^{2/5}<m\le L^K$, we estimate~$M^d_r$ and~$M^T_r$ separately. Summing the norms over the cells and using the second moment estimate~\eqref{eq:cellsecond} for a single shell on each cell, we bound the expectation of each norm by~$Cd^{-1/2}$. Hence, summing over these shells gives~$O(L^{1/4}\log L)=o(\sqrt L)$.

For~$L^K<m\le N^{c_1}$, we telescope from the mesh~$T$ down to the mesh~$d\asymp m^{-\tau}$. We first estimate the average over the labels and then interpolate to obtain a bound in mean square. At any parent mesh~$d'$, the average over the cells and labels of the maximal change in the shell integral, with the indicator of~$G$, is at most
$C_{d'm}m^{-a_0} A^p$ by \eqref{strongm}, where
$\sup_{d',m}\E C_{d'm}\le C$, $p=1+10^{-8}$ and $A$ is the
oscillation norm of Section~\ref{sub:norms}. By~\eqref{apriori},
$A=O_{\Prob}(\sqrt L)$. For each mesh~$d'$, we sum over the~$T/d'$ cells to bound the maximal primitive on~$[0,T]$. Thus, for~$U_m=\ind_G(M^d_r-M^T_r)$,
\begin{align}
 \|U_m\|_{1,\infty}&\le C_m m^{-a_0}d^{-1}A^p\,,\qquad
 C_m=Cd\sum_{d'\ge d}\frac{C_{d'm}}{d'}\,,\notag\\
 \E[C_m]&\le C'd\sum_{d'\ge d}\frac1{d'}\le C''\,,
\end{align}
where the sums are over the dyadic meshes.
For a fixed row~$i$ and a cell~$J$ of either subdivision, we denote by~$S_J$ the primitive on~$J$ in the normalization of~$F_r$, centered conditionally on the path of particle~$i$ in the corresponding sample. For the absolute impulse~$A_j$ of a single source before scaling, \eqref{eq:occ} gives
\begin{equation}
 \E_i[A_j^n]\le Cr^{-2n}\E_i[\mathsf T_{2r}(J)^n]\le C|J|r^{2-n}\,,\qquad n=2,3\,.
\end{equation}
Applying~\eqref{eq:max} conditionally on this path, we obtain
\begin{align}
 \E_i[\|S_J\|_\infty^3]
 &\le C\left[\left(\frac1N\sum_{j\ne i}\E_i[A_j^2]\right)^{3/2}
       +\frac1{N^{3/2}}\sum_{j\ne i}\E_i[A_j^3]\right]\notag\\
 &\le C\left(|J|^{3/2}+\frac{|J|}{\sqrt N r}\right)
 = C\left(|J|^{3/2}+\frac{|J|}{m}\right)\,.
\end{align}
By oddness, the norm of the mean is at most~$C\sqrt N |J|r^2$. Let~$Y^J$ denote the independent sample on~$J$. Dropping the restriction to~$G$, applying Jensen's inequality, and summing over the cells of length~$d$ and the full interval, we obtain
\begin{align}
 \E[\|U_m\|_{3,\infty}]
 &\le\sum_J\left(\frac1N\sum_i\E\!\left[
 \sup_{t\in J}\left|\int_{\inf J}^t F_{r,i}(Y^J)(u)\,\dd u\right|^3\right]\right)^{1/3}\notag\\
 &\le C(1+T/d)(1+\sqrt N T r^2)\le C'/d\,,
\end{align}
since~$\sqrt N r^2\le N^{-1/2+2c_1}$. Let~$C'_m=d\|U_m\|_{3,\infty}$. Interpolating on each sample, with~$1/2=1/4+(3/4)/3$, gives
\begin{equation}
 \|U_m\|_{2,\infty}\le
 C_m^{1/4}(C'_m)^{3/4}m^{-a_0/4}d^{-1} A^{p/4}\,.
\end{equation}
By H\"older's inequality,
\begin{equation}
 \E\big[C_m^{1/4}(C'_m)^{3/4}\big]\le
 \E[C_m]^{1/4}\E[C'_m]^{3/4}\le C\,.
\end{equation}
Thus, the expected sum of the coefficients of~$A^{p/4}$ is at most~$C\sum_{m>L^K}m^{-a_0/4+\tau}=o(1)$, since~$\tau=a_0/100$. Applying~\eqref{apriori} separately, we obtain a total contribution of~$o_{\Prob}(\sqrt L)$.

\subsubsection*{The remaining radii}
For~$N^{c_1}<m\le N^c$, we compare the time integrals along the particle trajectories and along the Vlasov characteristics with the same initial data. For each retained row~$i$, we set
\begin{equation}
 e_i\coloneqq\sum_{N^{c_1}<m\le N^c}\sup_{0\le t\le T}
 \left|\int_0^t\big(F_{bm,i}(X)-F_{bm,i}(Y)\big)\,\dd u\right|\,,
\end{equation}
and we set~$e_i=0$ on the other rows. By~\eqref{eq:fine-row}, \eqref{eq:mesh-cost}, and~\eqref{eq:single-m},
\begin{align}
 \|e\|_1
 &\le C N^{-.002}
 +C\sum_{N^{c_1}<m\le N^c}\sum_{d'}\frac{\|E(m)\|_{p,d'}}{d'}\notag\\
 &\le C N^{-.002}+ C A^{\theta_*}
  \sum_{N^{c_1}<m\le N^c}m^{-10^{-19}}\sum_{d'} C_{d'm}(d')^{10^{-7}}\notag\\
 &= O_{\Prob}\big(N^{-10^{-19}c_1}\sqrt L\big)\,.
\end{align}
In the last line, we took expectations of the double sum alone, used the two geometric sums, and applied~\eqref{apriori} separately. We discard the rows with $e_i>1$. Their fraction is at most $\|e\|_1=o_{\Prob}(N^{-2\lambda})$ since $2\lambda<10^{-19}c_1$. On the remaining rows, we have~$\|\ind_G e\|_2\le1$. Finally, for $m>N^c$, Lemma~\ref{le:linear} applies on~$G$.

\subsection{The maximal deviation and the factor of two}\label{sub:twice}

We first prove that
\begin{equation}\label{proxyL3}
 \E\|M^{\ge b}\|_{3,\infty}^3\le C L^{3/2}\,.
\end{equation}
Indeed, the kernel in~\eqref{eq:proxy-b} is $K(x)(1-\chi(2x/b))$ on the relevant distances. For a single source, we condition on the Vlasov characteristic of particle~$i$ and let~$J$ denote the integral of the absolute value of this kernel along the relative trajectory. The magnitude of the smooth kernel is bounded by that of the sharp truncation at $b/2$. Using~\eqref{eq:abs2} for the second moment and~\eqref{eq:occ} for the third, we obtain
\begin{align}
 \E_i[J^2]&\le C(1+\log(1/b))\le CL\,,\notag\\
 \E_i[J^3]^{1/3}
 &\le C\sum_{m\ge1}r^{-2}\E_i[\mathsf T_{2r}([0,T])^3]^{1/3}
 \le C\sum_{m\ge1}r^{-1/3}\le Cb^{-1/3}\,.
\end{align}
By oddness and the omission of the term with~$j=i$, the error in the conditional mean is at most~$C(\sqrt N b^2+b)$. Hence, applying~\eqref{eq:max} conditionally gives
\begin{equation}
 \E_i\!\left[\sup_{u\le T}|M_i^{\ge b}(u)|^3\right]
 \le C\big(L^{3/2}+N^{-1/2}b^{-1}+(\sqrt N b^2+b)^3\big)\le C'L^{3/2}\,.
\end{equation}
The smooth and sharp truncations at $b$ differ only on $b/2\le |x|\le b$. The same argument with the second moment of a single shell bounds the expected square of the maximal difference by a constant. Thus, Proposition~\ref{pr:proxy} and Section~\ref{sub:whole} give the empirical weak limit of $M^{\ge b}/\sqrt L$ jointly with the initial phase. By continuity of~\eqref{eq:regular-flow} and Gronwall's inequality, the empirical law of $\widehat Z/\sqrt L$ converges weakly in probability to the law of $Q$, and
\begin{equation}\label{eq:regular-third}
 \E\left[\|\widehat Z/\sqrt L\|_{3,\infty}^3\right]\le C\,.
\end{equation}

We still have to estimate the terms of~$M^{\ge b}$ for $1\le m\le L^{2/5}$. Estimate~\eqref{binest} controls the corresponding terms for the actual trajectories. For $r=bm$, condition on the independent characteristic $(Y_i,U_i)$ and denote the conditional expectation by~$\E_i$. By~Lemma~\ref{le:occ}, \eqref{eq:occ}, for every $j\ne i$,
\begin{equation}
 \E_i\!\left[\left(\int_0^T|K_r(Y_i-Y_j)|\,\dd u\right)^2\right]
 \le Cr^{-4}\E_i\!\left[\left(\int_0^T
           \ind_{\{|Y_i-Y_j|\le2r\}}\,\dd u\right)^2\right]
 \le C\,.
\end{equation}
The source paths are conditionally independent. Applying~\eqref{eq:max-two} to their primitives gives
\begin{equation}
 \E_i\!\left[\sup_{0\le q\le T}
 \left|\int_0^q\big(F_{r,i}(Y)-\E_i[F_{r,i}(Y)]\big)\,\dd u\right|^2\right]
 \le C\frac{N-1}{N}\,.
\end{equation}
By oddness of~$K_r$ and the uniform bound on $\nabla\rho_u$,
\begin{align}
 \sup_{0\le q\le T}\left|\int_0^q \E_i[F_{r,i}(Y)]\,\dd u\right|
 &\le C\sqrt N\int_{\R^3}|K_r(z)|\,|z|\,\dd z\notag\\
 &\le C\sqrt N r^2\le C N^{-1/2} L^{4/5}=o(1)\,.
\end{align}
Averaging over labels and applying Minkowski's inequality to the dyadic sum, we obtain
\begin{equation}
 \left(\E\!\left[\left\|\sum_{1\le m\le L^{2/5}}
           \int_0^\cdot F_{bm}(Y)\,\dd u\right\|_{2,\infty}^2\right]\right)^{1/2}
 \le C(1+\log L)=o(\sqrt L)\,.
\end{equation}
Restriction to~$G$ can only decrease this norm. On the actual trajectories, the bound from~\eqref{binest} is $O_{\Prob}(1+L^{2/5})=o_{\Prob}(\sqrt L)$.

\subsubsection*{A maximal estimate on all labels}
We now combine the estimates for the three sums at the beginning of this section. Below~$m=1$, we use~\eqref{smallcore}. From~$1$ to~$L^{2/5}$, we have just estimated both primitives separately. From there to~$N^{c_1}$, we use~\eqref{directrest} and the return to the original characteristics in Section~\ref{sub:intermediate}. Above~$N^{c_1}$, the remaining errors are bounded on~$G$ after subtraction of~$\mathcal L_N P^N$. Thus, with~$R_{N,\lambda}$ as in~\eqref{eq:R-small},
\begin{align}
 \|\ind_G(Z-M^{\ge b}-\mathcal L_N P^N)\|_{2,\infty}
 &\le R_{N,\lambda}+o_{\Prob}(\sqrt L)+o(1)D_2^{\rm all},
 \qquad
 \E R_{N,\lambda}^2\le C(1+\lambda L)\,.
 \label{regerr}
\end{align}
We first use this inequality with $\lambda$ fixed. In particular, $R_{N,\lambda}=O_{\Prob}(\sqrt L)$. For $S(t)=\|\sup_{u\le t}|Z(u)|\|_2$, Lemma~\ref{le:volterra} with $q=2$ gives
\begin{equation}
 \|\sup_{w\le t}|\mathcal L_N P^N(w)|\|_2\le C\int_0^t S(u)\dd u\,.
\end{equation}
We use~\eqref{Dirreg} and \eqref{Dreg} for $G^c$,
\eqref{proxyL3} and \eqref{regerr} on $G$, and
$D_2^{\rm all}\le(1+T)S(T)$. We obtain
\begin{equation}
 S(t)\le O_{\Prob}(\sqrt L)+o(1)S(T)+C\int_0^t S(u)\dd u\,.
\end{equation}
By Gronwall's inequality, $S(T)\le C_T(O_{\Prob}(\sqrt L)+o(1)S(T))$. Absorbing the last term, we obtain
\begin{equation}\label{eq:global-max}
 D_2^{\rm all}=O_{\Prob}(\sqrt L)\,.
\end{equation}
The dependence on $\lambda$ of the estimate in~\eqref{Dirreg} is harmless here. In~\eqref{regerr}, the norm in~\eqref{eq:global-max} occurs with a coefficient tending to zero.

\subsubsection*{The second moment on the retained rows}
In the proof of Proposition~\ref{pr:compare}, we applied Lemma~\ref{le:center} to the comparison paths. We can now apply it to $g=P^N/\sqrt L$, with derivative $Z/\sqrt L$ and $q=2$. Indeed, \eqref{eq:global-max} gives the required norm bound, and Theorem~\ref{paths} gives the empirical convergence to the conditionally centered position fluctuation. Multiplying~\eqref{eq:center} by $\sqrt L$, we obtain
\begin{equation}\label{localreplace}
 \left\|\mathcal L_N P^N-
    \int_0^\cdot \nabla E_u(Y)P^N(u)\dd u\right\|_{2,\infty}
             =o_{\Prob}(\sqrt L)\,.
\end{equation}
At fixed~$\lambda$, the bound on $D_2^{\rm all}$ makes the last term of~\eqref{regerr} $o_{\Prob}(\sqrt L)$. Subtracting~\eqref{eq:regular-flow} and using~\eqref{localreplace}, we obtain, for $0\le q\le T$,
\begin{align}
 \left\|\ind_G\sup_{z\le q}|Z(z)-\widehat Z(z)|\right\|_2
 &\le R_{N,\lambda}+o_{\Prob}(\sqrt L)\notag\\
 &\quad+T\sup_u\|\nabla E_u\|_\infty
  \int_0^q\left\|\ind_G\sup_{z\le y}|Z(z)-\widehat Z(z)|\right\|_2\,\dd y\,.
\end{align}
Gronwall's inequality now gives
\begin{equation}\label{finalreg}
 \|\ind_G(Z-\widehat Z)\|_{2,\infty}
 \le C R_{N,\lambda}+o_{\Prob}(\sqrt L)\,.
\end{equation}
The constant multiplying $R_{N,\lambda}$ depends only on the
limiting field and $T$.

By~\eqref{eq:regular-third}, the expected empirical second moment of $\widehat Z/\sqrt L$ on paths of uniform norm larger than $A$ is bounded by $C/A$. Truncation and the weak limit therefore give
\begin{equation}
 \frac1{NL}\sum_i|\widehat Z_i(t)-\widehat Z_i(s)|^2
 \pconv \M\,.
\end{equation}
The same conclusion holds on $G$, since
\begin{equation}
 \frac1{NL}\sum_{i\notin G}|\widehat Z_i(t)-\widehat Z_i(s)|^2
 \le 4\left(\frac{|G^c|}N\right)^{1/3}\|\widehat Z/\sqrt L\|_{3,\infty}^2
 =o_{\Prob}(1)\,.
\end{equation}

\subsubsection*{Proof of the upper bound in~\eqref{twice}}
We take $\theta=\lambda/4$. For the irregular particles whose increments lie below the threshold in~\eqref{fulltail},
\begin{equation}
 \frac1L\sum_{\substack{i\ {\rm irregular}\\|B_i|<a_N N^\theta}}|B_i|^2
 \le \frac{2N^{1+\lambda_0-\lambda}}L\,a_N^2 N^{2\theta}
 =2N^{\lambda_0-\lambda+2\theta}=o(1)\,.
\end{equation}
The excluded regular particles contribute $o_{\Prob}(1)$ by~\eqref{Dreg}. On $G$, using $B_i=b(Z_i(t)-Z_i(s))$ and~\eqref{finalreg}, we obtain
\begin{align}
 \left(\frac1L\sum_{i\in G}|B_i|^2\right)^{1/2}
 &\le \frac{\|\ind_G(\widehat Z(t)-\widehat Z(s))\|_2}{\sqrt L}
   +\frac{2\|\ind_G(Z-\widehat Z)\|_{2,\infty}}{\sqrt L}\notag\\
 &\le \sqrt{\M}+\frac{C R_{N,\lambda}}{\sqrt L}+o_{\Prob}(1)\,.
\end{align}
Adding all increments above the threshold gives
\begin{equation}\label{joinestimate}
 \frac1L\sum_i|B_i|^2
 \le \frac1L\sum_{|B_i|\ge a_N N^\theta}|B_i|^2
     +\left(\sqrt{\M}+\frac{C R_{N,\lambda}}{\sqrt L}
                 +o_{\Prob}(1)\right)^2+o_{\Prob}(1)\,.
\end{equation}
Counting a large increment twice is harmless for this upper bound.
By Theorem~\ref{polytail}, the first term tends in probability to $(1-\lambda/2)\M$. For fixed $u>0$,~\eqref{joinestimate},~\eqref{regerr} and Chebyshev's inequality give
\begin{align}
 \limsup_{N\to\infty}\Prob\!\left(
   \frac1L\sum_i|B_i|^2>\M+(\sqrt{\M}+u)^2\right)
 &\le \limsup_{N\to\infty}\Prob\!\left(
             \frac{C R_{N,\lambda}}{\sqrt L}>\frac u2\right)
 \le \frac{C'\lambda}{u^2}\,.
\end{align}
By~\eqref{smallcore} and~\eqref{finalreg}, $C'$ is independent of~$\lambda$. Letting $\lambda\downarrow0$ and then $u\downarrow0$ and using the lower bound proved after~\eqref{eq:band-integral} in Section~\ref{s:conclusion}, we conclude
\begin{equation}\label{equiv}
 \boxed{\displaystyle
 \frac1N\sum_{i=1}^N |B_i|^2
    \sim_{\Prob} 2\M\,\frac{\log N}{N}\,.}
\end{equation}
We justify the assertion for deterministic~$s_N\to s$ and~$t_N\to t$ with~$s<t$. In~\eqref{band} and~\eqref{eligible}, we first exclude the strips of width~$\delta$ about the \emph{limiting} times~$0,s,t,T$. For large~$N$, the distance from the retained times to either moving endpoint is at least~$\delta/2$. On the retained set, the response matrices for~$s_N,t_N$ converge uniformly to~$H$ by smooth dependence of the flow. The estimates in Lemma~\ref{pass} and~\eqref{central} are uniform there. In~\eqref{intw}, the contribution of the excluded strips is~$O(\delta)$ since their total length is at most~$8\delta$. Thus, the lower bound and the proof of~\eqref{fulltail} apply with the same limiting constants upon letting~$\delta\downarrow0$.
For the remaining labels, \eqref{finalreg} is uniform in time. We set~$q_i=\widehat Z_i/\sqrt L$ and~$\omega_\delta(q)=\sup_{|u-v|\le\delta}|q(u)-q(v)|$. As soon as~$|s_N-s|\vee|t_N-t|\le\delta$, we have
\begin{align}
 \Big|\|q(t_N)-q(s_N)\|_2-\|q(t)-q(s)\|_2\Big|
 &\le 2\left(\frac1N\sum_i\omega_\delta(q_i)^2\right)^{1/2},\notag\\
 \frac1N\sum_i\omega_\delta(q_i)^2
 &\le\frac1N\sum_i\big(\omega_\delta(q_i)^2\wedge 4A^2\big)
       +\frac4A\|q\|_{3,\infty}^3\,.
\end{align}
For fixed~$A,\delta>0$, the first term on the right in the second line converges in probability to~$\E[\omega_\delta(Q)^2\wedge 4A^2]$ by the empirical weak limit. This expectation tends to zero as~$\delta\downarrow0$ by continuity of~$Q$. The expectation of the last term is at most~$C/A$ by~\eqref{eq:regular-third}. Letting~$A\to\infty$, we obtain the same limiting second moment~$\M$ for the moving endpoints. Applying~\eqref{joinestimate} as above proves~\eqref{equiv}.

The tagged lower bound in~\eqref{twice} was proved in Section~\ref{s:conclusion}. Since the weak limit has second moment $\M$, the normalized squares cannot be uniformly integrable.

\subsection{Covariances and the distribution of the excess on logarithmic scales}\label{s:corcov}

For the same fixed positive window, we set
\begin{equation}
 \Sigma=\int_0^T\int_{\R^6} f_u(x,v)
 H(u,x,v)\mathsf A_u(x,v)H(u,x,v)^*\,\dd x\dd v\dd u\,.
\end{equation}
Thus, $\tr\Sigma=\M$. We obtain also
\begin{align}
 &\frac1L\sum_i B_i\otimes B_i\pconv 2\Sigma,\notag\\
 &\frac1L\sum_{|B_i|\ge a_N N^\theta} B_i\otimes B_i
          \pconv(1-2\theta)\Sigma,\qquad 0<\theta<1/2\,.\label{covlimit}
\end{align}
Let~$\xi$ be a unit vector. With the weights~$w_i$ of Section~\ref{s:conclusion}, the estimate~\eqref{kick} gives, on the support of~$\psi_{kij}$ for an isolated pair,
\begin{equation}
 \left||\xi\cdot B_i|^2-
 \frac{4|\xi\cdot H(u,x,v)e|^2}{N^2|p|^2|v-w|^2}\right|
 \le\frac{o(1)}{N^2|p|^2}\,.
\end{equation}
Summing as in~\eqref{band}, we obtain
\begin{equation}
 \frac1L\sum_i w_i|\xi\cdot B_i|^2\pconv
 (\beta-\alpha)J\!\left(\frac{4\psi|\xi\cdot He|^2}{|v-w|^2}\right)\,.
\end{equation}
By the circle integral in Section~\ref{s:conclusion},
\begin{align}
 \int_{S^1\subset a^\perp}|\xi\cdot He|^2\,\dd e
 &=\pi\,\xi\cdot H\Pi_a H^*\xi\,,\notag\\
 \lim_{\psi\uparrow1} J\!\left(\frac{4\psi|\xi\cdot He|^2}{|v-w|^2}\right)
 &=4\pi\int f_u(x,v)f_u(x,w)
 \frac{\xi\cdot H\Pi_{v-w}H^*\xi}{|v-w|}
 \,\dd x\,\dd v\,\dd w\,\dd u\notag\\
 &=2\xi\cdot\Sigma\xi\,.
\end{align}

By~\eqref{eq:band-size}, for fixed~$M>0$,
\begin{align}
 \frac1L\sum_i|\xi\cdot B_i|^2
 &\ge\frac1L\sum_i w_i|\xi\cdot B_i|^2
 +\frac1N\sum_i\left(\frac{|\xi\cdot B_i|^2}{a_N^2}\wedge M\right)
 -\frac MN\#\{i:w_i>0\}\,.
\end{align}
The last term tends to zero. By Theorem~\ref{paths}, the middle term converges in probability to~$\E[|\xi\cdot(Q(t)-Q(s))|^2\wedge M]$, which increases to~$\xi\cdot\Sigma\xi$ as~$M\to\infty$. Removing the cutoffs and letting~$\alpha\downarrow0$ and~$\beta\uparrow1/2$ gives the lower bound~$2\xi\cdot\Sigma\xi$ in probability.

For the second assertion, take~$\theta<\alpha<\beta<1/2$ and~$\lambda_0<\alpha-\theta$. Keeping the threshold on the full norm, we have
\begin{align}
 \frac1L\sum_{|B_i|\ge a_NN^\theta}|\xi\cdot B_i|^2
 &\ge\frac1L\sum_i w_i|\xi\cdot B_i|^2-\frac{N^{2\theta}}N\#\{i:w_i>0\}\notag\\
 &\ge\frac1L\sum_i w_i|\xi\cdot B_i|^2-CLN^{\lambda_0-2(\alpha-\theta)}\,.
\end{align}
Thus, on removing the cutoffs after taking~$N\to\infty$, then letting~$\alpha\downarrow\theta$ and~$\beta\uparrow1/2$, we obtain the lower bound~$(1-2\theta)\xi\cdot\Sigma\xi$ in probability.

In either line of~\eqref{covlimit}, let~$D_N$ be the difference between the matrix on the left and its asserted limit. We complete~$\xi_1=\xi$ to an orthonormal basis. By~\eqref{equiv} and~\eqref{fulltail}, respectively, and the lower bounds just proved,
\begin{equation}
 (\xi\cdot D_N\xi)_+
 \le|\tr D_N|+\sum_{j=2}^3(-\xi_j\cdot D_N\xi_j)_+\pconv0\,.
\end{equation}
Taking the coordinate vectors and their normalized pairwise sums proves~\eqref{covlimit} by polarization. Finally, the increment is a Lipschitz function of the path. By Theorem~\ref{paths},
\begin{equation}
 \frac1N\sum_i\frac{B_i}{a_N}\pconv\E[Q(t)-Q(s)]=0\,,
\end{equation}
so the first limit also holds for the centered empirical covariance.

\subsubsection*{The distribution of the excess}
Taking $\theta=r/2$ in~\eqref{fulltail} gives~\eqref{eq:logtail}. We prove the following matrix form of~\eqref{eq:logexcess}. For every bounded continuous function $\varphi$ on $[0,\infty)$,
\begin{equation}\label{eq:logmatrix}
 \frac1L\sum_i B_i\otimes B_i\,
 \varphi\left(\frac{\log(1\vee Z_{N,i})}L\right)
 \pconv \Sigma\left(\varphi(0)+\int_0^1\varphi(r)\,\dd r\right)\,.
\end{equation}
Evaluating the quadratic form at a unit vector~$\xi$, we obtain a positive measure on the logarithmic scale, with weights $|\xi\cdot B_i|^2/L$. For $0<r<q<1$, by~\eqref{covlimit} with $2\theta=r,q$, its masses on
\begin{equation}
 [0,r),\qquad [r,q),\qquad [q,\infty)
\end{equation}
converge in probability, respectively, to
\begin{equation}
 (1+r)\xi\cdot\Sigma\xi,\qquad(q-r)\xi\cdot\Sigma\xi,\qquad
 (1-q)\xi\cdot\Sigma\xi\,.
\end{equation}
Approximate $\varphi$ uniformly on $[0,q)$ by step functions on a finite partition, taking the value $\varphi(0)$ on the first interval. The error is bounded by the modulus of continuity at the mesh size times the total mass, which is bounded in probability. The contribution of $[q,\infty)$ is bounded by $\|\varphi\|_\infty$ times its mass. Let the mesh tend to zero and then $q\uparrow1$. Polarization proves~\eqref{eq:logmatrix}. Its trace gives~\eqref{eq:logexcess}.

\subsubsection*{Growing truncations}
For $0<\theta<1/2$,
\begin{equation}\label{fixedcap}
 \frac1N\sum_i\left(\frac{|B_i|^2}{a_N^2}\wedge N^{2\theta}\right)
     \pconv (1+2\theta)\M\,.
\end{equation}
Subtracting~\eqref{fulltail} from~\eqref{equiv} gives the limit of the sum over the indices for which~$Z_{N,i}$ is strictly below the truncation level~$N^{2\theta}$. For $0<\epsilon<1/2-\theta$, the rest is bounded by
\begin{align}
 \frac{N^{2\theta}}{N}\#\{i:Z_{N,i}\ge N^{2\theta}\}
 &\le \frac1N\sum_{N^{2\theta}\le Z_{N,i}<N^{2(\theta+\epsilon)}} Z_{N,i}\notag\\
 &\quad+\frac{N^{-2\epsilon}}N\sum_{Z_{N,i}\ge N^{2(\theta+\epsilon)}}Z_{N,i}
 \pconv 2\epsilon\M\,.
\end{align}
Letting~$\epsilon\downarrow0$, we obtain~\eqref{fixedcap}. If the truncation level tends to infinity more slowly than every positive power of~$N$, we bound the truncated mean square from below by truncating at a fixed level and from above by truncating at~$N^{2\theta}$. By weak convergence, letting the fixed level tend to infinity gives the lower bound~$\M$. By~\eqref{fixedcap}, letting~$\theta\downarrow0$ gives the same upper bound. For truncation levels~$N^{1+o(1)}$, we use~\eqref{fixedcap} from below and~\eqref{equiv} from above. Letting~$\theta\uparrow1/2$, we obtain~$2\M$.

\begin{proof}[Proof of Corollary~\ref{cor:sample}]
We truncate the normalized squared errors at~$k/\log k$ and~$k\log k$. At the lower threshold, the sample average concentrates about the average over all~$N$ particles. With probability tending to one, none of the~$k$ observations exceeds the upper threshold. The point is that the two truncated averages over all~$N$ particles have the same limit.

We treat the fixed window and the shrinking window starting at zero together. In the latter case, we use the estimates proved independently in Section~\ref{s:extend}. We write~$B_i=B_i(1)$ and set
\begin{equation}
 (Z_{N,i},F(r))=
 \begin{cases}
 \big(|B_i|^2/a_N^2,\,(1+r)\M\big)&\text{on the fixed window}\,,\\
 \big(N|B_i|^2/(h\log N),\,(1+r-3\sigma)_+\,\mathcal A_0\big)&\text{on the shrinking window}\,.
 \end{cases}
\end{equation}
For~$0<u\le\infty$, put~$C_N(u)=N^{-1}\sum_i(Z_{N,i}\wedge u)$. By~\eqref{fixedcap} and~\eqref{eq:initial-caps} with exponent~$r/2$, and by~\eqref{twice} and~\eqref{emp} for the full averages,
\begin{equation}
 C_N(N^r)\pconv F(r)\quad(0<r<1)\,,\qquad C_N(\infty)\pconv F(1)\,.
\end{equation}
Consequently, if~$u_N\to\infty$ and~$\log u_N/\log N\to\alpha$, then~$C_N(u_N)\pconv F(\alpha)$. Indeed, for~$0<\alpha<1$, bound~$u_N$ between~$N^{\alpha-\varepsilon}$ and~$N^{\alpha+\varepsilon}$ and let~$\varepsilon\downarrow0$. At~$\alpha=1$, use~$C_N(\infty)$ for the upper bound. At~$\alpha=0$, for fixed~$R>0$ and~$0<\varepsilon<1$, eventually
\begin{equation}
 C_N(R)\le C_N(u_N)\le C_N(N^\varepsilon)\,.
\end{equation}
On the fixed window, Theorem~\ref{paths} gives~$C_N(R)\pconv\E[|Q(t)-Q(s)|^2\wedge R]$. For~$1/4<\sigma<1/3$, we deduce~\eqref{eq:window-fixed-cap} with~$\sqrt R$ in place of~$R$ directly from the impulses along the independent characteristics. Indeed, put~$c_N^2=h\log N/N$. Since~$z\mapsto |z|^2\wedge R$ is~$2\sqrt R$-Lipschitz, the Cauchy--Schwarz inequality and~\eqref{shortcompare} give
\begin{equation}
 \left|C_N(R)-\frac1N\sum_i\left(\frac{|\bar B_i(1)|^2}{c_N^2}\wedge R\right)\right|
 \le 2\sqrt R\left(\frac1{h\log N}\sum_i|B_i-\bar B_i(1)|^2\right)^{1/2}
 \pconv0\,.
\end{equation}
Since~$Nh^3\to\infty$ and~$h_*^2/c_N^2=\log(Nh^3)/\log N\to1-3\sigma$, Proposition~\ref{pr:proxy}(i) gives
\begin{equation}
 C_N(R)\pconv\E\!\left[\big((1-3\sigma)|\mathsf A_0(x,v)^{1/2}W(1)|^2\big)\wedge R\right]\,.
\end{equation}
In both cases, the limit increases to~$F(0)$ as~$R\to\infty$. For the second case, we have used~\eqref{eq:trace}. For~$\sigma\ge1/3$, the lower bound~$C_N(u_N)\ge0=F(0)$ suffices. Letting~$\varepsilon\downarrow0$ proves the assertion.

Independently of the dynamics, we choose a subset~$I$ of~$k$ labels uniformly at random. We denote by~$\Prob_I,\E_I$ the probability and expectation with respect to this choice alone. We set
\begin{equation}
 C_I(u)=\frac1k\sum_{i\in I}(Z_{N,i}\wedge u)\,,\qquad b_k=\frac{k}{\log k}\,,\qquad c_k=k\log k\,.
\end{equation}
For~$J_i=\ind_{\{i\in I\}}$, we have~$\E_I[J_i]=k/N$ and, for~$i\ne j$, $\E_I[J_iJ_j]=k(k-1)/(N(N-1))\le(k/N)^2$. Thus, $\E_I[C_I(u)]=C_N(u)$ and
\begin{align}
 \E_I[(C_I(b_k)-C_N(b_k))^2]
 &\le\frac1{kN}\sum_i(Z_{N,i}\wedge b_k)^2\le\frac{C_N(\infty)}{\log k}\,,\notag\\
 \E_I[C_I(c_k)-C_I(b_k)]&=C_N(c_k)-C_N(b_k)\pconv0\,,\notag\\
 \Prob_I\!\left(\max_{i\in I}Z_{N,i}>c_k\right)
 &\le\frac kN\#\{i:Z_{N,i}>c_k\}\le\frac{C_N(\infty)}{\log k}\,.
\end{align}
By Chebyshev's and Markov's inequalities, for each~$\eta>0$,
\begin{equation}
 \Prob_I\big(|C_I(\infty)-C_N(b_k)|>2\eta\big)
 \le\frac{(1+\eta^{-2})C_N(\infty)}{\log k}+\frac{C_N(c_k)-C_N(b_k)}{\eta}\pconv0\,.
\end{equation}
The left-hand side is bounded by one, so its expectation tends to zero. Hence, $C_I(\infty)\pconv F(\alpha)$. By~\eqref{eq:response-moment} and~\eqref{eq:trace}, $F(1)>0$. By exchangeability,
\begin{equation}
 \frac{S_{N,k}}{S_N}\ \stackrel{\mathrm{law}}{=}\ \frac{C_I(\infty)}{C_N(\infty)}
 \pconv \frac{F(\alpha)}{F(1)}\,.\qedhere
\end{equation}
\end{proof}

\subsection{The Wasserstein distance for a velocity increment}

The discrepancy of the second moments determines the limiting squared distance as soon as the target law is fixed. We include the argument since it also applies to a bounded subsequence of the tagged distances.

\begin{lemma}[Weak convergence and the quadratic Wasserstein distance]\label{le:weak-cost}
Suppose that probability measures on $\R^3$ satisfy $\mu_n\to\mu$ weakly and $\int |x|^2\,\dd\mu_n(x)\to m<\infty$. Then
\begin{equation}
 W_2^2(\mu_n,\mu)\longrightarrow m-\int |y|^2\dd\mu(y)\,.
\end{equation}
\end{lemma}

\begin{proof}
By lower semicontinuity, $\int |x|^2\,\dd\mu(x)\le m$. Let~$P_R$ denote the nearest point projection onto the closed ball of radius~$R$ centered at the origin. For every probability measure~$\nu$ with finite second moment,
\begin{equation}
 W_2^2(\nu,(P_R)_\#\nu)=\int (|x|-R)_+^2\,\dd\nu(x)\,.
\end{equation}
Indeed, $|x-y|\ge (|x|-R)_+$ for~$|y|\le R$, with equality for~$y=P_Rx$.

For fixed~$R$, the projected measures converge weakly on the ball. By the coupling in Section~\ref{sub:severaltags} and~$|x-y|^2\le2R|x-y|$ on the ball,
\begin{equation}
 W_2^2((P_R)_\#\mu_n,(P_R)_\#\mu)
 \le 2R W_1((P_R)_\#\mu_n,(P_R)_\#\mu)\longrightarrow0\,.
\end{equation}
Since~$0\le |x|^2-(|x|-R)_+^2\le 2R|x|$, the contribution of~$|x|>S$ to the integral of this difference against~$\mu_n$ is at most~$(2R/S)\sup_j\int|x|^2\,\dd\mu_j(x)$. Thus, by weak convergence,
\begin{align}
 W_2^2(\mu_n,(P_R)_\#\mu_n)
 &=\int |x|^2\,\dd\mu_n(x)-\int\big(|x|^2-(|x|-R)_+^2\big)\,\dd\mu_n(x)\notag\\
 &\longrightarrow m-\int|x|^2\,\dd\mu(x)+\int(|x|-R)_+^2\,\dd\mu(x)\,.
\end{align}
Finally, by the triangle inequality,
\begin{align}
 \limsup_{n\to\infty}\big|W_2(\mu_n,\mu)-W_2(\mu_n,(P_R)_\#\mu_n)\big|
 &\le W_2((P_R)_\#\mu,\mu)\notag\\
 &=\left(\int(|x|-R)_+^2\,\dd\mu(x)\right)^{1/2}\,.
\end{align}
Letting~$R\to\infty$ proves the assertion.
\end{proof}

\begin{proof}[Proof of~\eqref{wasser}]
By Theorem~\ref{paths} and~\eqref{equiv}, from any subsequence, we can extract a further subsequence along which, almost surely,
\begin{equation}
 \frac1N\sum_i\delta_{B_i/a_N}\longrightarrow\mu\quad\text{weakly}\,,\qquad
 \frac1N\sum_i\frac{|B_i|^2}{a_N^2}\longrightarrow2\M\,.
\end{equation}
Since~$\int|x|^2\,\dd\mu(x)=\M$, Lemma~\ref{le:weak-cost} gives the first assertion.

For~$\nu_N=\Law(B_1/a_N)$, weak convergence to~$\mu$ follows by exchangeability and bounded convergence applied to bounded continuous functions of the increment. If the lower limit of~$W_2(\nu_N,\mu)$ is finite, choose a subsequence realizing it. Along this subsequence,
\begin{equation}
 \left(\frac N L\E[|B_1|^2]\right)^{1/2}
 =W_2(\nu_N,\delta_0)\le W_2(\nu_N,\mu)+\sqrt{\M}\,.
\end{equation}
Passing to a further subsequence, we may suppose that the second moments converge to some~$m$. By~\eqref{twice}, $m\ge2\M$. Hence, Lemma~\ref{le:weak-cost} gives~$\liminf_N W_2^2(\nu_N,\mu)=m-\M\ge\M$.
\end{proof}

\subsection{The sharp Wasserstein range on path space}\label{s:pathmetric}

\begin{proof}[Proof of Corollary~\ref{cor:wp}]
Theorem~\ref{paths} gives convergence for~$p=1$. The maximal estimate~\eqref{eq:global-max} gives
\begin{align}
 \int\|\xi\|^2\dd\mu_N(\xi)
 &\le 2\sup_{z\in\operatorname{supp}f_0}|z|^2+
 \frac{2}{\log N}\sum_i\sup_{0\le u\le T}(|\Delta x_i(u)|+|\Delta v_i(u)|)^2\notag\\
 &=2\sup_{z\in\operatorname{supp}f_0}|z|^2+
 \frac{2(D_2^{\rm all})^2}{\log N}=O_{\Prob}(1)\,.
\end{align}
The limit has moments of every finite order. Indeed, the martingale term in the velocity equation, conditionally on the initial phase, has a centered Gaussian terminal value with uniformly bounded covariance by~\eqref{eq:matrix}. Doob's inequality bounds the moments of its supremum for~$p>1$. Gronwall's inequality gives the same conclusion for~$(P,Q)$ since~$\nabla E$ is bounded.

For any coupling~$\pi$ of the two measures and~$1<p<2$, H\"older's inequality gives
\begin{align}
 \int d^p\dd\pi
 &=\int d^{2-p}(d^2)^{p-1}\dd\pi\notag\\
 &\le\left(\int d\dd\pi\right)^{2-p}
 \left(2\int\|\xi\|^2\dd\mu_N(\xi)+2\int\|\xi\|^2\dd\mu(\xi)\right)^{p-1}\,.
\end{align}
Taking the infimum over couplings gives
\begin{equation}
 W_p^p(\mu_N,\mu)\le W_1^{2-p}(\mu_N,\mu)O_{\Prob}(1)=o_{\Prob}(1)\,.
\end{equation}
The second moment bounds give~$W_2(\mu_N,\mu)=O_{\Prob}(1)$ by the triangle inequality through the point mass at zero. Since~$e_T(z,x,v)=v(T)$ is $1$-Lipschitz, Theorem~\ref{main} on~$[0,T]$ gives
\begin{equation}
 W_2^2(\mu_N,\mu)\ge W_2^2((e_T)_\#\mu_N,(e_T)_\#\mu)
 \pconv \E[|Q(T)|^2]>0\,.
\end{equation}

Finally, we fix~$p>2$. We show that
\begin{equation}\label{eq:unscaled-p}
 \sum_i(bD_i)^p=O_{\Prob}(1)\,.
\end{equation}
For~$p=2$, the sum is of order~$L$ by~\eqref{twice} and~\eqref{eq:global-max}. To obtain~\eqref{eq:unscaled-p}, we use the bound on the absolute impulse of each pair before summing over pairs.

We choose~$\lambda$ as in~\eqref{eq:graph-lambda} with~$\lambda/8<1/2-1/p$ and take~$\Omega_N$ as in Lemma~\ref{lem:exclusions} for these parameters. For~$e=ij$, write~$r=|X_i-X_j|$, $w=V_i-V_j$, and~$q=1\wedge(r+|w|+(Nr)^{-1/2})$. Put
\begin{equation}
 \dd I_e(t)=\frac{\dd t}{Nr(t)^2}\,,\qquad I_e=\int_0^T\dd I_e(t)\,.
\end{equation}
By~\cite[(1.26)]{HL} and~\eqref{eq:bar-impulse}, on~$\Omega_N$, we have
\begin{equation}\label{eq:bounded-impulse}
 I_e\le C\,,\qquad Nr(t)\ge c>0\,,\qquad I_e^2\le CL\overline W_e/N\,.
\end{equation}
With~$J_i=\{j\ne i:W_{ij}>N^{\lambda/8}\}$, the first inequality of~\eqref{eq:restore-impulses} and Gronwall's inequality give
\begin{align}
 bD_i&\le C\left(bN^{\lambda/8}+\sum_{j\in J_i}I_{ij}\right)\,,\notag\\
 \sum_i(bD_i)^p&\le C_{\lambda,p}\left(N^{1-p/2+p\lambda/8}
       +\sum_{e:\,W_e>N^{\lambda/8}} I_e^p\right)\,,
\end{align}
since~$\#J_i\le C_\lambda$. The first term tends to zero by our choice of~$\lambda$. By~\eqref{badstar} with one edge,
\begin{equation}
 \sum_{e\ {\rm not\ retained}} I_e^p
 \le C_p\sum_{e\ {\rm not\ retained}}I_e^2
 \le C_p A_0 L N^{-\epsilon_*/2}=o(1)\,.
\end{equation}

Let~$A_e=\Omega_N\cap\{e\text{ retained},\ W_e>N^{\lambda/8}\}$. On~$A_e$, $\overline W_e=A_0 W_e\ge N^{\lambda/16}$ for large~$N$. We apply~\eqref{eq:central-weight} with~$\theta=\lambda/32$ and~$c_\theta=1$. Put~$\beta=p/2$ and~$F_e=(1+|\log q|)^2/(Nrq)$. Multiplying~\eqref{eq:central-weight} by~$L/N$ and applying H\"older's inequality with respect to~$\dd I_e$, we obtain
\begin{align}
 I_e^p&\le C_p\left(\frac{L\overline W_e}N\right)^\beta\notag\\
 &\le C_p\left(\frac1{(Nr(0)q(0))^2}
   +\int_{\mathcal S_e\cap(0,T]} F_e\,\dd I_e\right)^\beta\notag\\
 &\le C_p\left(\frac1{(Nr(0)q(0))^{2\beta}}
       +I_e^{\beta-1}\int_{\mathcal S_e\cap(0,T]} F_e^\beta\,\dd I_e\right)\,.
\end{align}
By~\eqref{eq:bounded-impulse} and~$q\ge1\wedge(Nr)^{-1/2}$, both~$I_e$ and~$(Nrq)^{-1}$ are bounded on~$A_e$. The initial phase difference has bounded density and bounded support. Using~$2\beta>2$ and~$q\ge 1\wedge |w|$, we obtain
\begin{align}
 \E\!\left[\sum_e\frac{\ind_{A_e}}{(Nr(0)q(0))^{2\beta}}\right]
 &\le C_p\E\!\left[\sum_e\frac{\ind_{A_e}}{(Nr(0)q(0))^2}\right]\notag\\
 &\le\frac{C_p}{N^2}\binom N2\int_{|z|\le C}\frac{\dd z}{|z|^2}
 \int_{|w|\le C}\frac{\dd w}{(1\wedge |w|)^2}\le C'_p\,.
\end{align}

To integrate the second term, we use the two lower bounds on~$q$ separately. Since~$(1+|\log q|)^2/q\le Cq^{-3/2}$,
\begin{align}
 F_e&\le\frac C{Nr}\max\{1,(Nr)^{3/4}\}\le C_c(Nr)^{-1/4}\,,\notag\\
 F_e^\beta\,\dd I_e&\le C_{p,c}(Nr)^{-(\beta-1)/4}
 \frac{\dd t}{N^2r^3(1\wedge|w|)^{3/2}}\,.
\end{align}
Fix~$t>0$ and the initial phases of the particles other than~$i,j$. By Lemma~\ref{lem:pair-density}, the image at time~$t$ of the initial law of the pair restricted to~$A_e\cap\{t\in\mathcal S_e\}$ has density at most~$4\|f_0\|_\infty^2$. Here, we do not normalize the restriction. We use~$(X_j,V_j)$, $X_i-X_j$, and~$V_i-V_j$ as variables of integration. Setting~$\xi=(\beta-1)/4=(p-2)/8>0$ and applying Tonelli's theorem, we obtain
\begin{align}
 \E\sum_e\ind_{A_e}\int_{\mathcal S_e\cap(0,T]}F_e^\beta\,\dd I_e
 &\le\frac{C_{p,c}}{N^2}\binom N2\int_0^T\dd t
 \int_{c/N}^C(Nr)^{-\xi}\frac{\dd r}r
 \int_{|w|\le C}\frac{\dd w}{(1\wedge|w|)^{3/2}}\notag\\
 &\le C'_{p,c}\int_c^\infty y^{-1-\xi}\,\dd y<\infty\,.
\end{align}
Thus, $\E[\ind_{\Omega_N}\sum_i(bD_i)^p]\le C_{p,\lambda}$. Since~$\Prob(\Omega_N^c)\to0$, Markov's inequality gives~\eqref{eq:unscaled-p}. Consequently,
\begin{equation}
 \left(\int\|\xi\|^p\dd\mu_N(\xi)\right)^{1/p}
 \le\sup_{z\in\operatorname{supp}f_0}|z|+\frac{N^{1/2-1/p}}{\sqrt L}
 \left(\sum_i(bD_i)^p\right)^{1/p}
 =O_{\Prob}\!\left(\frac{N^{1/2-1/p}}{\sqrt L}\right)\,.
\end{equation}
Conversely, for~$B_i=\Delta v_i(T)$ and~$0<\theta<1/2$, Theorem~\ref{polytail} gives
\begin{equation}
 N^{-\theta(p-2)}\int\|\xi\|^p\dd\mu_N(\xi)
 \ge\frac1L\sum_{|B_i|\ge a_NN^\theta}|B_i|^2
 \pconv(1-2\theta)\E[|Q(T)|^2]>0\,.
\end{equation}
By the reverse triangle inequality with the point mass at the origin,
\begin{equation}
 \left|W_p(\mu_N,\mu)-\left(\int\|\xi\|^p\dd\mu_N(\xi)\right)^{1/p}\right|
 \le\left(\int\|\xi\|^p\dd\mu(\xi)\right)^{1/p}\,.
\end{equation}
Hence, for every~$\varepsilon>0$, with probability tending to one,
\begin{equation}
 N^{\theta(1-2/p)-\varepsilon}\le W_p(\mu_N,\mu)\le N^{1/2-1/p+\varepsilon}\,.
\end{equation}
Letting~$\theta\uparrow1/2$ and~$\varepsilon\downarrow0$ proves the assertion.
\end{proof}

\section{The empirical second moment on windows starting at zero}\label{s:shrinking}

We prove the empirical assertions of Theorem~\ref{short}. Throughout this section, $s=0$, $h\to0$, and we write
\begin{equation}
 B_i(u)=V_i(hu)-U_i(hu)\,,\qquad \bar B_i(u)=M_i(hu)\,,\qquad 0\le u\le1\,.
\end{equation}
Recall from Lemma~\ref{le:independent-caps} that, as soon as $N^2h^3\to\infty$,
\begin{equation}
 \frac1{h\log(N^2h^3)}\sum_i|\bar B_i(1)|^2\pconv\mathcal A_0\,.
\end{equation}
It remains to compare the two impulses in mean square. Here, we must include every label, even the two particles making the closest approach in the whole sample.

\begin{proposition}[Comparison on initial windows]\label{pr:initial-comparison}
If $h\ge N^{-2/3}$ and $Nh^4(\log N)^6\to0$, then
\begin{equation}\label{shortcompare}
 \frac1h\sum_i\|B_i-\bar B_i\|_\infty^2\pconv0\,.
\end{equation}
\end{proposition}

A small absolute displacement need not be small compared with the distance of closest approach. To estimate the relative displacement, we integrate the force twice. At the time $u$ of closest approach, the factor $u-y$ in the double integral is small precisely when the mutual force is largest. For the force due to a third particle, we estimate the probability of two close approaches with a common label. We prove Proposition~\ref{pr:initial-comparison} in Section~\ref{s:extend}. In Section~\ref{sub:closest}, we treat $h=O(N^{-2/3})$, where individual pairs contribute to the limiting distribution.

\subsection{The geometry of a pair of trajectories}\label{sub:pairs}

We write $x_i=X_i(0)$, $v_i=V_i(0)$ and put
\begin{equation}
 n=Nh^3\,,\qquad m=1\vee n\,,\qquad A=\sqrt{Nn}\,,\qquad
 g=\frac1{Nh}\,,\qquad L=\log N\,.
\end{equation}
The expected number of particles within a fixed multiple of $h$ of a given particle is at most $Cn$, and the expected number of such pairs is at most $CA^2$. By homogeneity,
\begin{equation}
 \frac1N\int_0^{hu} K(Y_i(t)-Y_j(t))\,\dd t
 =g\int_0^u K\left(\frac{Y_i(hy)-Y_j(hy)}h\right)\dd y\,,
 \qquad gn=h^2\,,\quad gA=\sqrt h\,.
\end{equation}
We call $ij$ \emph{local} if $|x_i-x_j|\le R_{\rm loc}h$, where $R_{\rm loc}>4V+8$ and $V$ is a fixed bound on the velocity support of $f_t$ for $0\le t\le T$. On a nonlocal pair, $|Y_i(hu)-Y_j(hu)|\ge |x_i-x_j|/2$.

For $e=ij$, put $z_e=(x_i-x_j)/h$, $a_e=v_i-v_j$. We give the estimates below for both choices of the path
\begin{equation}
 p_e(u)=\frac{Y_i(hu)-Y_j(hu)}h\qquad\text{or}\qquad
 p_e(u)=z_e+u a_e\,.
\end{equation}
We use the first in this section and the second in Section~\ref{s:tag}. For either choice, let
\begin{equation}
 d_e=\min_{0\le u\le1}|p_e(u)|=|p_e(u_e)|\,,\qquad q_e=d_e+|a_e|\,,
\end{equation}
taking the first minimizing time in case of a tie. On local pairs, $q_e\le C$.

\begin{lemma}\label{le:initial-geometry}
For $h$ sufficiently small and $d_e>0$, we have
\begin{equation}\label{line}
 |p_e(u)|\asymp d_e+q_e|u-u_e|\,,\qquad
 \int_0^1 |p_e(y)|^{-k}\,\dd y\le\frac{C}{d_e^{k-1}q_e}\qquad(k=2,3)\,.
\end{equation}
Moreover, suppressing the index $e$ on $p,d,q$, we have
\begin{align}
 \int_0^u\frac{u-y}{|p(y)|^2}\,\dd y
 &\le C\left(\frac{|u-u_e|}{dq}+\frac{1+\log(1+q/d)}{q^2}\right)\notag\\
 &\le C\big(1+\log(1+q/d)\big)\frac{|p(u)|}{dq^2}\,.\label{mutual}
\end{align}
\end{lemma}

\begin{proof}
In both cases, $p'(0)=a_e$ and $|p''(u)|\le Ch^2|p(u)|$, by the Lipschitz bound on $E_t$ in the first case. Hence,
\begin{align}
 \|p\|_\infty&\le d+\|p'\|_\infty\le d+|a_e|+Ch^2\|p\|_\infty\,,\qquad \|p\|_\infty\le 2q\,,\notag\\
 \|p'-a_e\|_\infty&\le Ch^2q\,,\qquad
 |p(u)-p(u_e)-(u-u_e)p'(u_e)|\le Ch^2q|u-u_e|^2\,.
\end{align}
Here, we used $Ch^2\le1/2$ to absorb the last term in the estimate on $\|p\|_\infty$. These bounds hold also if $d=0$. At an interior minimum, $p(u_e)\cdot p'(u_e)=0$. At an endpoint, $(u-u_e)p(u_e)\cdot p'(u_e)\ge0$. Thus, with $t=|u-u_e|$,
\begin{align}
 |p(u)|
 &\ge (d^2+t^2|p'(u_e)|^2)^{1/2}-Ch^2qt\notag\\
 &\ge 2^{-1/2}(d+t|a_e|)-Ch^2qt\ge c(d+qt)\,,
\end{align}
since $qt\le d+t|a_e|$. The reverse bound follows from $\|p'\|_\infty\le Cq$. Integrating the lower bound gives
\begin{equation}
 \int_0^1 |p(y)|^{-k}\,\dd y\le C\int_0^\infty\frac{\dd t}{(d+qt)^k}
 =\frac{C}{(k-1)d^{k-1}q}\,.
\end{equation}
For~\eqref{mutual}, use $u-y\le |u-u_e|+|y-u_e|$ and
\begin{equation}
 \int_0^1\frac{|y-u_e|}{|p(y)|^2}\,\dd y
 \le C\int_0^1\frac{t\,\dd t}{(d+qt)^2}
 \le \frac C{q^2}\log(1+q/d)\,.
\end{equation}
Now $q|u-u_e|+d\le C|p(u)|$ gives the second inequality.
\end{proof}

\emph{One or two close approaches.}
In the next estimates, conditions on $d_e,q_e$ include locality. Conditional on either initial phase, for $0<D\le Q$,
\begin{equation}\label{tube0}
 \Prob_i(d_{ij}\le D,\ Q/2<q_{ij}\le Q)
 \le C(1+Q/D)(hD)^3Q^3\le Ch^3 Q^4D^2\,.
\end{equation}
Indeed, on the indicated event, $\|p_{ij}'\|_\infty\le CQ$. At one of at most $C(1+Q/D)$ deterministic mesh points of spacing at most $D/Q$, the distance in physical space is at most $ChD$ and the relative speed is at most $CQ$. For the characteristics, the source phase at time $hu$ has density $f_{hu}$. For the free paths, it has density $f_0(x-huv,v)$. Both densities are bounded uniformly, proving~\eqref{tube0}. For $D>Q$, one can replace $D$ by $Q$ since $d_{ij}\le q_{ij}$. As $q_{ij}=0$ requires $v_i=v_j$, a null event, summation over dyadic $Q$ and passage to the limit $D\downarrow0$ show that $d_{ij}>0$ almost surely.

For $0<z<1/2$, sum over dyadic $Q\le C$ with $D=\min(Q,2^k z/Q^k)$ to obtain
\begin{align}
 \Prob_i(d_{ij}q_{ij}^k\le z)
 &\le Ch^3\sum_Q\min\big(Q^6,z^2 Q^{4-2k}\big)\notag\\
 &\le Ch^3z^2
 \begin{cases}
  1\,,& k=0,1\,,\\
  1+|\log z|\,,& k=2\,.
 \end{cases}\label{small0}
\end{align}
For $k=2$, we used $Q^6$ on $Q\le z^{1/3}$ and $z^2$ on the remaining scales. Suppose that the distinct unordered pairs~$e$ and~$f$ have one label in common. Conditionally on the initial phase of the corresponding particle, the other two initial phases are independent. Splitting according to whether~$d_e\le z$ or~$2^jz<d_e\le 2^{j+1}z$ for some~$j\ge0$, we obtain
\begin{align}
 \Prob(d_e d_f q_f\le z)
 &\le Ch^6 z^2+Ch^6\sum_{j\ge0\,:\,2^jz\le C}(2^{j+1}z)^2\,2^{-2j}\notag\\
 &\le Ch^6z^2(1+|\log z|)\,.\label{cross0}
\end{align}
Here, for arguments at least $1/2$ in~\eqref{small0}, we used the bound $Ch^3$ on the conditional probability of locality.

With probability tending to one, every particle has at most $C(n+L)$ local partners. Indeed, conditionally on its initial phase, their number is binomial with mean at most $Cn$. Its exponential moment at one is at most $\exp(Cn)$, so the claim follows by a union bound.

We write~$e\sim f$ when the pairs are distinct and share a label. Let~$A'=1\vee A$. For $L\le P\le N$, we have, with probability tending to one,
\begin{equation}\label{pair}
 \max_e(d_e q_e^2)^{-1}\le P A'\,,\qquad
 \max_{e\sim f}(d_e d_f q_f)^{-1}\le P A'\sqrt m\,.
\end{equation}
Here, the maxima run over local pairs and are zero if the corresponding sets are empty. By~\eqref{small0} and~\eqref{cross0}, the probability of an exception is at most
\begin{equation}
 C\frac{N^2h^3L}{P^2(A')^2}+C\frac{N^3h^6L}{P^2(A')^2m}
 \le\frac{CL}{P^2}\longrightarrow0\,,
\end{equation}
since $N^2h^3=A^2$, $N^3h^6=A^2n$ and $A'\le N$.

For the proof of Proposition~\ref{pr:initial-comparison}, we take $P=L$ in~\eqref{pair} and use the Vlasov characteristics. Since $h\ge N^{-2/3}$, we have $A'=A$. As $q_e\le C$ for local pairs, both $1/d_e$ and $1/(d_eq_e)$ are at most $CLA$ on this event. We shall use
\begin{equation}\label{eq:local-absolute-square}
 \sum_{e\ {\rm local}}\frac{g^2}{d_e^2q_e^2}=O_{\Prob}(hL)\,.
\end{equation}
Indeed, by~\eqref{small0}, for any fixed pair,
\begin{align}
 \E\!\left[\ind_{\{e\ {\rm local}\}}
        \left(\frac1{d_eq_e}\wedge CLA\right)^2\right]
 &\le Ch^3\left(1+\int_1^{CLA}\frac{\dd t}t\right)\le Ch^3 L\,.
\end{align}
Since $N^2g^2h^3=h$, the expectation of the truncated sum in~\eqref{eq:local-absolute-square} is at most $ChL$. The assertion follows from Markov's inequality since the truncation changes no term on~\eqref{pair}.

\subsection{The force outside close encounters}\label{sub:lines}

In this subsection, $p_{ij}(u)=(Y_i(hu)-Y_j(hu))/h$, and we assume only $N^{-1}\le h\le T$ with $h\to0$. We call a pair \emph{close} if it is local and
\begin{equation}
 d_{ij}q_{ij}<m^{-1/2}\,.
\end{equation}
On the remaining local pairs,~\eqref{line} bounds the integrals with $k=2,3$ by $C\sqrt m$ and $Cm$, respectively. By~\eqref{small0} for $m>4$ and the bound on the probability of locality otherwise,
\begin{equation}
 \Prob_i(ij\text{ close})\le Ch^3/m\le C/N\,.
\end{equation}
Thus, by the same binomial estimate as above, with probability tending to one, every particle has at most $CL$ close partners.

For each $i$, let $\mathcal R_i$ consist of the $j\ne i$ for which $ij$ is not close. We denote by~$R_i$ the velocity discrepancy due to these sources, with the entire Vlasov field subtracted. Thus,
\begin{equation}
 R_i(u)=g\sum_{j\in\mathcal R_i}\int_0^u K(p_{ij}(y))\,\dd y
          -h\int_0^u E_{hy}(Y_i(hy))\,\dd y\,.
\end{equation}
To estimate the change of force when we move the particles, we use the symmetric matrix
\begin{equation}
 G_{ij}=g\ind_{\{j\in\mathcal R_i\}}\int_0^1|p_{ij}(y)|^{-3}\,\dd y\quad(i\ne j)\,,\qquad G_{ii}=0\,.
\end{equation}

\begin{lemma}\label{le:initial-force}
With probability tending to one,
\begin{align}
 \max_i\sum_j G_{ij}&\le CgmL\,,\label{gradientcurved}\\
 \max_i\|R_i\|_\infty&\le Cg\sqrt m\,L\,.\label{forcecurved}
\end{align}
In addition,
\begin{equation}\label{eq:regular-l2}
 \E\!\left[\sum_i\|R_i\|_\infty^2\right]\le ChL\,.
\end{equation}
\end{lemma}

\begin{proof}
For $j\in\mathcal R_i$, we have $|p_{ij}(u)|\ge c/\sqrt m$ throughout the interval for some $0<c\le1$. For local pairs, this follows from $d_{ij}q_{ij}\ge m^{-1/2}$ and boundedness of $q_{ij}$. For nonlocal pairs, $|p_{ij}(u)|\ge R_{\rm loc}/2$. By~\eqref{line},
\begin{equation}
 \frac{G_{ij}}g\le\frac{C}{d_{ij}^2 q_{ij}}=\frac{C q_{ij}}{(d_{ij}q_{ij})^2}\le Cm
\end{equation}
on local pairs in the sum. The same bound on nonlocal pairs follows directly from their separation. By integration in space,
\begin{equation}
 \frac1g\E_i[G_{ij}]
 \le Ch^3\int_{ch/\sqrt m\le |y|\le C}|y|^{-3}\,\dd y\le Ch^3 L\,.
\end{equation}
Conditionally on the initial phase of particle~$i$, the entries in row~$i$ are independent. For independent $0\le Z_j\le1$, convexity gives
\begin{equation}
 \Prob\!\left(\sum_j Z_j\ge t\right)
 \le \exp\left(-t+(e-1)\sum_j\E[Z_j]\right)\,.
\end{equation}
We apply this to $G_{ij}/(Cgm)$, whose conditional means sum to at most $CnL/m\le CL$. Taking $t$ a sufficiently large multiple of $L$ and summing the probabilities over $i$ proves~\eqref{gradientcurved}.

To prove the two bounds on $R_i$, set
\begin{equation}
 H_{ij}=\ind_{\{j\in\mathcal R_i\}}\int_0^1|K(p_{ij}(y))|\,\dd y\,.
\end{equation}
Then $H_{ij}\le C\sqrt m$ by~\eqref{line} and the nonlocal distance bound. Since $K(Y_i-Y_j)=h^{-2}K(p_{ij})$ at time $hy$,~\eqref{eq:abs2} gives
\begin{align}
 \E_i[H_{ij}^2]
 &\le h^2\E_i\!\left[\left(\int_0^h|K^{\ge ch/\sqrt m}(Y_i(t)-Y_j(t))|\,\dd t\right)^2\right]\notag\\
 &\le Ch^3\big(1+\log(\sqrt m/c)\big)\le Ch^3L\,.\label{eq:initial-variation}
\end{align}
The indicators in $H_{ij}$ depend only on the two initial phases, so the independence needed in~\eqref{eq:max-two} is preserved.

The conditional mean of $R_i$ comes from the omitted close pairs and the missing self term. By~\eqref{line} and~\eqref{small0},
\begin{align}
 \E_i\!\left[\ind_{\{ij\ {\rm close}\}}\int_0^1 |K(p_{ij}(y))|\,\dd y\right]
 &\le C\sqrt m\,\Prob_i(ij\text{ close})
     +C\int_{\sqrt m}^\infty\Prob_i(ij\text{ local},\,d_{ij}q_{ij}<1/t)\,\dd t\notag\\
 &\le Ch^3/\sqrt m\,.
\end{align}
Using $\E_i[K(p_{ij}(y))]=h^2 E_{hy}(Y_i(hy))$, we conclude that
\begin{equation}\label{eq:regular-mean}
 \|\E_i[R_i]\|_\infty\le C\left(\frac{gn}{\sqrt m}+\frac hN\right)
 \le Cg\sqrt n\,.
\end{equation}
Indeed, $n\le m$ and $h/N=gh^2\le g\sqrt n$. By~\eqref{eq:max-two} and~\eqref{eq:initial-variation},
\begin{equation}
 \E_i[\|R_i-\E_i[R_i]\|_\infty^2]
 \le Cg^2\sum_{j\ne i}\E_i[H_{ij}^2]\le Cg^2 nL\,.
\end{equation}
Together with~\eqref{eq:regular-mean} and $Ng^2n=h$, this proves~\eqref{eq:regular-l2}. If $Nh^3\to0$, a given particle has no local partner with probability tending to one. Replacing $n$ by $m$ in the variance estimate would lose a factor $1/(Nh^3)$ after summation.

For the maximum over $i$, we use the following elementary form of Bernstein's inequality. If $Z_j$ are independent, centered, $|Z_j|\le b_1$ and $\sum_j\E[Z_j^2]\le v$, then
\begin{equation}
 \Prob\!\left(\left|\sum_j Z_j\right|>t\right)
 \le 2\exp\left(-c\min\left\{\frac{t^2}v,\frac t{b_1}\right\}\right)\,.
\end{equation}
Indeed, for $|\lambda|b_1\le1$, expansion of the exponential gives
$\prod_j\E[e^{\lambda Z_j}]\le e^{C\lambda^2v}$. We use both signs of $\lambda$ with $|\lambda|=\min(t/(2Cv),1/b_1)$.
For fixed~$u$, we apply this estimate to each coordinate of $(R_i(u)-\E_i[R_i(u)])/g$ with $b_1=C\sqrt m$ and $v=CnL$. For $D\ge1$, we obtain
\begin{equation}
 \Prob_i\!\left(|R_i(u)-\E_i[R_i(u)]|>Dg\sqrt m\,L\right)
 \le 6\exp\left(-c\min\{D^2mL/n,DL\}\right)\le 6e^{-cDL}\,.
\end{equation}
The Lipschitz constant in $u$ of the centered path divided by $g$ is at most $CNm$, since $|p_{ij}|\ge c/\sqrt m$ on the pairs in the sum. Taking a mesh of spacing $N^{-3}$, using $m\le N$, and summing over $i$ and the mesh proves~\eqref{forcecurved} by~\eqref{eq:regular-mean}, for $D$ sufficiently large.
\end{proof}

\emph{The nonlocal force.}
We record also the pointwise estimates needed in Section~\ref{s:tag}. We write
\begin{equation}
 F_i(u)=\frac hN\sum_{j:\,ij\ {\rm nonlocal}}K(Y_i(hu)-Y_j(hu))-hE_{hu}(Y_i(hu))\,,
 \qquad F_i^{\rm c}=F_i-\E_i[F_i]\,.
\end{equation}
At time $hu$, the omitted local sources have distance at most $Ch$ from $Y_i(hu)$. Thus,
\begin{equation}\label{mean0}
 \|\E_i[F_i]\|_\infty
 \le Ch\left(\frac1N+\int_{|y|\le Ch}|y|^{-2}\,\dd y\right)\le C(h/N+h^2)\,.
\end{equation}
For $P\ge L$, with probability at least $1-CN^{-10}$,
\begin{equation}\label{far0}
 \max_i\|F_i^{\rm c}\|_\infty\le CPg\sqrt m\,,\qquad
 \max_i\frac{h^2}N\sum_{j:\,ij\ {\rm nonlocal}}|x_i-x_j|^{-3}\le CPgm\,.
\end{equation}
Indeed, each uncentered pair contribution is bounded by $Cg$. Its derivative in $u$ is bounded by $Ch^2/(N|x_i-x_j|^3)\le Cg$ by the speed bound and the nonlocal separation. By conditional independence, at every $u\in[0,1]$,
\begin{equation}\label{eq:nonlocal-variance}
 \E_i[|F_i^{\rm c}(u)|^2]\le
 \frac{Ch^2}N\int_{|y|>R_{\rm loc}h}|y|^{-4}\,\dd y
 \le \frac{Ch}N=Cg^2n\,.
\end{equation}
The same mesh argument with $b_1=C$, $v=Cn$ and $t=DP\sqrt m$ after division by $g$ bounds the exceptional probability by $CN^4e^{-cDP}$. Finally, on a nonlocal pair, $|p_{ij}(u)|\asymp|x_i-x_j|/h$, so the last bound follows from~\eqref{gradientcurved}, with its constant chosen for an exceptional probability at most $N^{-10}$.

\subsection{Comparison in mean square and the empirical second moment}\label{s:extend}

\begin{proof}[Proof of Proposition~\ref{pr:initial-comparison}]
We work on the event where~\eqref{pair} holds with $P=L$, the two uniform bounds of Lemma~\ref{le:initial-force} hold and every particle has at most $CL$ close partners. This event has probability tending to one. Recall that $A\ge1$. We shall use
\begin{equation}\label{eq:initial-gains}
 gmL^2=\max\left\{\frac1{Nh},h^2\right\}L^2=o(1)\,,\qquad
 mhL^6=\max\{h,Nh^4\}L^6=o(1)\,.
\end{equation}
Indeed, $(Nh)^{-1}\le N^{-1/3}$ and $h=o(N^{-1/4})$ by assumption.

\emph{Displacement of a pair.}
We write
\begin{equation}
 P_{ij}(u)=\frac{X_i(hu)-X_j(hu)}h\,,\qquad
 D_i(u)=\sup_{0\le y\le u}|B_i(y)|\,,\qquad D_*(u)=\max_i D_i(u)\,.
\end{equation}
Since each particle and its Vlasov characteristic have the same initial position, we have
\begin{equation}\label{eq:initial-displacement}
 P_{ij}(u)-p_{ij}(u)=\int_0^u(B_i(y)-B_j(y))\,\dd y\,.
\end{equation}
We continue up to the first $u\in[0,1]$ at which $D_*(u)=1$ or
$|P_e(u)-p_e(u)|=|p_e(u)|/2$ for a local pair $e$. The same relative bound holds on nonlocal pairs up to this time since $|p_e|\ge R_{\rm loc}/2>4$.

Let $\mathcal C_i$ be the set of close partners of $i$. Using the notation of Section~\ref{sub:lines}, we have the identity
\begin{align}
 B_i(y)
 &=R_i(y)+g\sum_{j\in\mathcal C_i}\int_0^y K(P_{ij}(v))\,\dd v+T_i(y)\,,\notag\\
 T_i(y)&=g\sum_{j\in\mathcal R_i}\int_0^y
 \big(K(P_{ij}(v))-K(p_{ij}(v))\big)\,\dd v\,.\label{eq:initial-split}
\end{align}
The derivative bound on $K$ and~\eqref{eq:initial-displacement} give
\begin{align}
 \sup_{y\le u}|T_i(y)|
 &\le C\sum_j G_{ij}\big(D_i(u)+D_j(u)\big)\le CgmL D_*(u)\,.\label{eq:initial-regular-error}
\end{align}
For every close pair $e$, we have by~\eqref{line} and~\eqref{pair}
\begin{equation}
 \int_0^u |K(P_e(y))|\,\dd y
 \le 4\int_0^1 |p_e(y)|^{-2}\,\dd y\le \frac C{d_eq_e}\le CLA\,.
\end{equation}
Taking maxima in~\eqref{eq:initial-split}, using~\eqref{forcecurved} and then absorbing the last term below, we obtain
\begin{align}
 D_*(u)&\le Cg\sqrt m\,L+CgAL^2+CgmLD_*(u)\,,\notag\\
 D_*(u)&\le C\sqrt h\,L^2=o(1)\,,\label{eq:initial-max}
\end{align}
since $\sqrt m\le A$ and $gA=\sqrt h$.

It remains to rule out the second stopping condition. For a local pair~$e=ij$, we substitute~\eqref{eq:initial-split} into~\eqref{eq:initial-displacement}. Since $1/d_e\le CLA$, the contribution of $R_i-R_j$ and $T_i-T_j$, divided by $|p_e(u)|$, is at most
\begin{align}
 \frac{C}{d_e}\big(g\sqrt m\,L+gmL D_*(u)\big)
 &\le C LA\big(g\sqrt m\,L+gmL^3\sqrt h\big)\notag\\
 &\le C\big(L^2\sqrt{mh}+L^4mh\big)\,.
\end{align}
For a close pair $f\sim e$, we may bound the factor $u-y$ from the second integration by one. By~\eqref{line} and~\eqref{pair}, the sum of these contributions is bounded by
\begin{equation}
 \frac g{|p_e(u)|}\sum_{\substack{f\sim e\\ f\ {\rm close}}}
       \int_0^u(u-y)|K(P_f(y))|\,\dd y
 \le Cg\sum_{\substack{f\sim e\\ f\ {\rm close}}}\frac1{d_e d_f q_f}
 \le CgL^2 A\sqrt m=CL^2\sqrt{mh}\,.
\end{equation}
If $e$ itself is close, its force enters the relative equation twice. Here, replacing $u-y$ by one would give a bound proportional to $g/(d_e^2q_e)$. Keeping this factor, we obtain from~\eqref{mutual} of Lemma~\ref{le:initial-geometry}
\begin{align}
 \frac{2g}{|p_e(u)|}\int_0^u (u-y)|K(P_e(y))|\,\dd y
 &\le Cg\frac{1+\log(1+q_e/d_e)}{d_e q_e^2}
 \le CgL^2 A=CL^2\sqrt h\,.
\end{align}
We used $q_e\le C$, $d_e^{-1}\le CLA$ and~\eqref{pair}. Consequently,
\begin{equation}\label{eq:initial-relative}
 \max_{e\ {\rm local}}\frac{|P_e(u)-p_e(u)|}{|p_e(u)|}
 \le C\big(L^2\sqrt{mh}+L^4mh\big)\eqqcolon\varepsilon_N\,,
 \qquad L\varepsilon_N\to0
\end{equation}
by~\eqref{eq:initial-gains}. In view of~\eqref{eq:initial-max}, neither stopping condition can occur. The estimates hold on $[0,1]$.

\emph{Summation over the particles.}
Let $D_i=D_i(1)$. The symmetry of $G$ allows us to estimate the sum of squares before taking a maximum over the labels. Indeed, by~\eqref{eq:initial-regular-error}, Cauchy--Schwarz and~\eqref{gradientcurved},
\begin{align}
 \sum_i\|T_i\|_\infty^2
 &\le C\left(\max_i\sum_jG_{ij}\right)
             \sum_{i,j}G_{ij}(D_i^2+D_j^2)\notag\\
 &\le C(gmL)^2\sum_iD_i^2\,.\label{eq:initial-symmetric}
\end{align}
For the close pairs, Cauchy--Schwarz over at most $CL$ neighbors and~\eqref{eq:local-absolute-square} yield
\begin{align}
 \sum_i\left(g\sum_{j\in\mathcal C_i}\int_0^1|K(P_{ij}(y))|\,\dd y\right)^2
 &\le CL\sum_{e\ {\rm local}}\frac{g^2}{d_e^2q_e^2}=O_{\Prob}(hL^2)\,.\label{eq:initial-close-square}
\end{align}
Using~\eqref{eq:regular-l2} and Markov's inequality for the first term of~\eqref{eq:initial-split}, we obtain
\begin{equation}
 \sum_i D_i^2\le O_{\Prob}(hL)+O_{\Prob}(hL^2)+C(gmL)^2\sum_iD_i^2\,.
\end{equation}
Absorbing the last term gives $\sum_iD_i^2=O_{\Prob}(hL^2)$.

For $\bar B_i$, the analogue of~\eqref{eq:initial-split} has $p_{ij}$ in place of $P_{ij}$ and no $T_i$ term. Hence, $R_i$ cancels in $B_i-\bar B_i$. For close pairs,~\eqref{eq:initial-relative} and the derivative bound give
\begin{equation}
 |K(P_{ij}(y))-K(p_{ij}(y))|\le C\varepsilon_N |K(p_{ij}(y))|\,.
\end{equation}
Thus, by~\eqref{eq:initial-symmetric} and the calculation in~\eqref{eq:initial-close-square},
\begin{align}
 \sum_i\|B_i-\bar B_i\|_\infty^2
 &\le C(gmL)^2\sum_iD_i^2+C\varepsilon_N^2L
                   \sum_{e\ {\rm local}}\frac{g^2}{d_e^2q_e^2}\notag\\
 &=O_{\Prob}\!\left(h\big((gmL^2)^2+(L\varepsilon_N)^2\big)\right)=o_{\Prob}(h)\,.
\end{align}
Here, we used~\eqref{eq:regular-l2} and~\eqref{eq:local-absolute-square} under the original product law. In the latter estimate, the truncation at~$CLA$ changes no term on~\eqref{pair} with~$P=L$.
\end{proof}

\begin{proof}[Proof of the empirical assertions of Theorem~\ref{short}]
Assume $Nh^4(\log N)^6\to0$ and $N^2h^3\to\infty$. Let $\Lambda=\log(N^2h^3)$. Proposition~\ref{pr:initial-comparison} and the reverse triangle inequality give
\begin{align}
 \left|\left(\frac1{h\Lambda}\sum_i|B_i(1)|^2\right)^{1/2}
       -\left(\frac1{h\Lambda}\sum_i|\bar B_i(1)|^2\right)^{1/2}\right|
 &\le\left(\frac1{h\Lambda}\sum_i\|B_i-\bar B_i\|_\infty^2\right)^{1/2}\pconv0\,.
\end{align}
Consequently, by~\eqref{eq:window-independent-full},
\begin{equation}\label{eq:initial-full}
 \frac1{h\log(N^2h^3)}\sum_i|B_i(1)|^2\pconv\mathcal A_0\,.
\end{equation}
For $1/4<\sigma<2/3$, both hypotheses hold and $\Lambda/L\to 2-3\sigma$, which proves~\eqref{emp}. Taking $\sigma=1/3$ and multiplying by $L/\log(Nh^3)$ when $Nh^3\to\infty$ gives the empirical assertion in~\eqref{special}. If $\sigma=2/3$ and $N^{2/3}h\to\infty$, then $\Lambda=3\log(N^{2/3}h)\to\infty$, giving~\eqref{endpointemp}. The lower bound~\eqref{annealed} on the expectation is proved in Section~\ref{sub:insert}.
\end{proof}

\begin{corollary}[Growing truncations on initial windows]\label{cor:initial-caps}
Suppose $s=0$, $1/4<\sigma<2/3$ and $h=N^{-\sigma+o(1)}$. For every fixed $0<\delta\le1/2$,
\begin{equation}\label{eq:initial-caps}
 \frac1N\sum_i\left(\frac{N|B_i(1)|^2}{h\log N}\wedge N^{2\delta}\right)
 \pconv (1-3\sigma+2\delta)_+\,\mathcal A_0\,.
\end{equation}
\end{corollary}

\begin{proof}
For $R=N^\delta$ and $L=\log N$, we have
\begin{equation}
 \frac{\log(Nh^3 R^2)}{L}\longrightarrow 1-3\sigma+2\delta\,.
\end{equation}
If the limit is positive, put $d_N=\sqrt{hL/N}$. By the second inequality of~\eqref{twolip} and~\eqref{shortcompare},
\begin{align}
 \left|\sqrt{\mathcal T_R((B_i(1)/d_N)_i)}
       -\sqrt{\mathcal T_R((\bar B_i(1)/d_N)_i)}\right|
 &\le \left(\frac1{hL}\sum_i\|B_i-\bar B_i\|_\infty^2\right)^{1/2}\pconv0\,.
\end{align}
Hence,~\eqref{eq:initial-caps} follows from~\eqref{eq:window-independent-cap}. If the limit is nonpositive, $0<\delta\le(3\sigma-1)/2<1/2$. We increase the truncation exponent to $\delta'>(3\sigma-1)/2$ with $\delta'\le1/2$. By monotonicity, the expression on the left of~\eqref{eq:initial-caps} is bounded above by a quantity converging in probability to $(1-3\sigma+2\delta')\mathcal A_0$. Letting $\delta'\downarrow(3\sigma-1)/2$ proves the claim.
\end{proof}

\subsection{The random limit due to the closest pairs}\label{sub:closest}

On the scale~$h=O(N^{-2/3})$, the number of pairs at initial distance~$O(N^{-2/3})$ is bounded in probability. Their individual contributions to the empirical second moment remain visible in the limit.

\begin{proposition}[Contribution of the closest initial pairs]\label{poisson}
Suppose $N^{2/3}h\to a\in[0,\infty)$ and $s=0$.
Let $\Pi$ be a Poisson random measure of intensity
$\tfrac12 f_0(x,v)f_0(x,w)\dd x\dd v\dd w\dd z$ on $(\R^3)^4$. Then
\begin{equation}\label{random}
 \frac{\sum_i|B_i(1)|^2}{h^2 N^{2/3}}
 \ \longrightarrow
 2\int\left|\int_0^1 K(z+a u(v-w))\dd u\right|^2
       \Pi(\dd x\dd v\dd w\dd z)
 \quad\text{in law}\,.
\end{equation}
The limit is almost surely finite and positive, and its law is nondegenerate.
At $a=0$, it has a positive stable law of index $3/4$.
\end{proposition}

\begin{proof}
Let~$r=N^{-2/3}$. Thus, $h/r\to a$ and $N^2r^3=1$. We first work along independent characteristics. For $i\ne j$, let
\begin{equation}
 Z_{ij}(u)=\frac{Y_i(hu)-Y_j(hu)}r\,,\qquad
 J_{ij}(u)=\int_0^u K(Z_{ij}(y))\,\dd y\,.
\end{equation}
As $1/(Nr^2)=N^{1/3}$ and $\E_i[K(Z_{ij}(y))]=r^2E_{hy}(Y_i(hy))$, we have
\begin{equation}\label{eq:closest-impulse}
 \frac{\bar B_i(u)}{hN^{1/3}}
 =\sum_{j\ne i}(J_{ij}(u)-\E_i[J_{ij}(u)])-r^2\int_0^u E_{hy}(Y_i(hy))\,\dd y\,.
\end{equation}

\emph{Restriction to a bounded set of initial separations.}
Let~$M$ be greater than twice the uniform bound on $|Z_{ij}(u)-Z_{ij}(0)|$. We write $J_{ij}^{\le M}=J_{ij}\ind_{\{|Z_{ij}(0)|\le M\}}$ and $J_{ij}^{>M}=J_{ij}-J_{ij}^{\le M}$. By Cauchy--Schwarz in time and conditional independence,
\begin{align}
 \sum_i\E\!\left[\left\|\sum_{j\ne i}(J_{ij}^{>M}-\E_i[J_{ij}^{>M}])\right\|_\infty^2\right]
 &\le\int_0^1\sum_{i\ne j}\E\!\left[\ind_{\{|Z_{ij}(0)|>M\}}|K(Z_{ij}(u))|^2\right]\dd u\notag\\
 &\le CN^2r^3\int_{|z|>M}|z|^{-4}\,\dd z\le C/M\,.\label{eq:closest-tail}
\end{align}
For the remaining terms, $|Z_{ij}(u)|\le 2M$ on $|Z_{ij}(0)|\le M$. Integration at time $hu$ gives
\begin{equation}
 \E_i[\|J_{ij}^{\le M}\|_\infty]\le Cr^3\int_{|z|\le 2M}|z|^{-2}\,\dd z\le CMr^3\,.
\end{equation}
Consequently, by~\eqref{eq:closest-impulse} and~\eqref{eq:closest-tail},
\begin{align}
 \E\!\left[\sum_i\left\|\frac{\bar B_i}{hN^{1/3}}-\sum_{j\ne i}J_{ij}^{\le M}\right\|_\infty^2\right]
 &\le \frac CM+CN(NMr^3+r^2)^2\le\frac CM+\frac{CM^2}N\,.\label{eq:closest-restrict}
\end{align}

For~$0<\eta<1$, let~$\mathcal G_\eta$ be the event that all the~$|Z_{ij}(u)|$ stay above~$\eta$ on~$[0,1]$. We repeat the mesh argument for~\eqref{eq:window-mesh} on~$[0,h]$. A visit within distance~$\eta r$ implies separation at most~$C\eta r$ at a point of a mesh of spacing~$\eta r$, by the uniform speed bound. Since~$h=O(r)$ and~$r=N^{-2/3}$, independence and the uniform bound on the spatial density at each fixed time give
\begin{equation}\label{eq:closest-exception}
 \Prob(\mathcal G_\eta^c)\le CN^2\left(1+\frac{h}{\eta r}\right)(\eta r)^3
 \le C\eta^2\,.
\end{equation}
The number of unordered pairs with $|Z_{ij}(0)|\le M$ has expectation at most $CN^2(Mr)^3=CM^3$. On $\mathcal G_\eta$, each corresponding path $J_{ij}$ has norm at most $\eta^{-2}$. In particular, for fixed $M$,
\begin{equation}
 \left(\sum_i\left\|\sum_{j\ne i}J_{ij}^{\le M}\right\|_\infty^2\right)^{1/2}
 \le 2\eta^{-2}\#\{i<j:|Z_{ij}(0)|\le M\}
 \quad\text{on }\mathcal G_\eta\,.
\end{equation}
Thus, by~\eqref{eq:closest-restrict} and~\eqref{eq:closest-exception},
\begin{equation}\label{eq:closest-tight}
 \left(\sum_i\|\bar B_i\|_\infty^2\right)^{1/2}=O_{\Prob}(hN^{1/3})\,.
\end{equation}

\emph{Comparison with the particles.}
For fixed $\eta$, the sum of the truncated bounds on the derivatives of the forces satisfies
\begin{align}
 \E\!\left[\frac{h^2}N\sum_{i\ne j}\int_0^1
 \frac{\dd u}{(|Y_i(hu)-Y_j(hu)|\vee\eta r)^3}\right]
 &\le CNh^2\left(1+\log\frac1{\eta r}\right)=o(1)
\end{align}
by spatial integration and $h=O(r)$. We denote the random variable inside the expectation by $\gamma_N$. On $\mathcal G_\eta$, we continue until the first $u$ such that $\max_i|\Delta x_i(hu)|=\eta r/4$. As long as this bound holds, the derivative estimate used in~\eqref{eq:initial-regular-error} applies to every pair. Each row and column sum of the corresponding matrix is at most $\gamma_N$. Thus, as in~\eqref{eq:initial-symmetric}, for $D_i(u)=\sup_{y\le u}|B_i(y)|$,
\begin{align}
 \left(\sum_i\sup_{y\le u}|B_i(y)-\bar B_i(y)|^2\right)^{1/2}
 &\le C\gamma_N\left(\sum_iD_i(u)^2\right)^{1/2}\,.
\end{align}
On $C\gamma_N\le1/2$, the triangle inequality now gives
\begin{align}
 \left(\sum_iD_i(u)^2\right)^{1/2}
 &\le 2\left(\sum_i\|\bar B_i\|_\infty^2\right)^{1/2}\,,\notag\\
 \max_i|\Delta x_i(hu)|&\le 2h\left(\sum_i\|\bar B_i\|_\infty^2\right)^{1/2}\,.
\end{align}
By~\eqref{eq:closest-tight}, the last bound is $O_{\Prob}(h^2N^{1/3})=o_{\Prob}(r)$. Thus, outside a set of probability at most $C\eta^2+o(1)$, the estimates hold up to $u=1$. Since $\gamma_N\pconv0$ for fixed $\eta$, letting first $N\to\infty$ and then $\eta\downarrow0$ yields
\begin{equation}\label{eq:closest-compare}
 \frac1{h^2N^{2/3}}\sum_i\|B_i-\bar B_i\|_\infty^2\pconv0\,.
\end{equation}

\emph{The point process of pairs.}
For $i<j$, put $\zeta_{ij}=(x_j,v_i,v_j,Z_{ij}(0))$. We claim that, on $|z|\le M$,
\begin{equation}
 \sum_{i<j}\delta_{\zeta_{ij}}\longrightarrow\Pi\quad\text{in law}\,.
\end{equation}
We denote the intensity of $\Pi$ by $\nu$. For a continuity set $H$ in this region,
\begin{align}
 \binom N2\Prob(\zeta_{12}\in H)
 &=\frac{N(N-1)r^3}2\int_H f_0(x+rz,v)f_0(x,w)\,\dd x\,\dd v\,\dd w\,\dd z
 \longrightarrow\nu(H)\,.
\end{align}
For pairwise disjoint such sets~$H_1,\ldots,H_l$, we consider the joint factorial moment of orders~$k_1,\ldots,k_l$ of the corresponding counts. Let~$k=\sum_j k_j$ and~$(N)_b=N(N-1)\cdots(N-b+1)$. The contribution of the tuples of pairs with all~$2k$ labels distinct is
\begin{equation}
 \frac{(N)_{2k}}{2^k}\prod_{j=1}^l\Prob(\zeta_{12}\in H_j)^{k_j}
 \longrightarrow\prod_{j=1}^l\nu(H_j)^{k_j}\,.
\end{equation}
Since the sets are disjoint and we take factorial moments, the pairs in each tuple are distinct. If their graph has~$b$ vertices and~$c$ connected components, we retain a spanning tree in each component. For a leaf with parent at~$y$, integrating in the phase of the leaf gives a factor of at most
\begin{equation}
 \int_{|x-y|\le Mr}f_0(x,v)\,\dd x\,\dd v
 \le\tfrac{4\pi}3\|\rho_0\|_\infty M^3r^3\,.
\end{equation}
Successively removing the leaves and integrating the~$c$ remaining phases against their probability densities, we obtain, including the choices of labels,
\begin{equation}
 (N)_b\left(\tfrac{4\pi}3\|\rho_0\|_\infty M^3r^3\right)^{b-c}
 \le C_{k,M}N^b r^{3(b-c)}=C_{k,M}N^{2c-b}\,.
\end{equation}
Each component has at least two vertices. If a label occurs twice or more, one component has at least three vertices, so~$2c-b\le-1$. Summing over the finitely many graphs for fixed~$k$ proves convergence of the joint factorial moments.

Let~$C_N$ be the total count on~$|z|\le M$. Applying the same bounds up to order~$k+1$ and expanding ordinary powers in falling factorials gives, for every~$R>0$,
\begin{equation}
 \sup_N\E[C_N^{k+1}]<\infty\,,\qquad
 \sup_N\E[C_N^k\ind_{\{C_N>R\}}]\le\frac1R\sup_N\E[C_N^{k+1}]\,.
\end{equation}
Thus, the count vectors are tight, and every subsequential limit has the joint factorial moments of the independent Poisson counts. These moments determine their law by finiteness of the exponential moments. Approximation by step functions on continuity sets now proves the claim, since the marks range over a fixed compact set and~$C_N$ is tight.

In particular, the bound with $b=3$ and $c=1$ shows that, with probability $1-O_M(N^{-1})$, no two pairs with $|Z_{ij}(0)|\le M$ share a label. On this event, since $J_{ji}=-J_{ij}$,
\begin{equation}\label{eq:closest-double}
 \sum_i\left|\sum_{j\ne i}J_{ij}^{\le M}(1)\right|^2
 =2\sum_{i<j}|J_{ij}^{\le M}(1)|^2\,.
\end{equation}

\emph{Passage to the limit.}
The bounded acceleration along the characteristics gives, uniformly in $i,j,u$,
\begin{equation}
 Z_{ij}(u)=Z_{ij}(0)+\frac hr u(v_i-v_j)+O(h^2/r)\,,\qquad h^2/r\to0\,.
\end{equation}
We first replace $K(y)$ by $y/(|y|\vee\eta)^3$. For fixed $\eta$, the corresponding squared integrals converge uniformly on the compact set of marks under consideration. Thus, the point process convergence applies to their sum, since $\nu$ gives no mass to $|z|=M$. By~\eqref{eq:closest-exception}, the replacement changes the sum with probability at most $C\eta^2$. For the limiting process, the expected number of marks for which $z+au(v-w)$ enters the ball of radius $\eta$ is at most
\begin{equation}
 C\int f_0(x,v)f_0(x,w)\big(\eta^3+a|v-w|\eta^2\big)\,\dd x\,\dd v\,\dd w\le C\eta^2
\end{equation}
by the volume of the $\eta$-neighborhood of a segment. Sending $\eta\downarrow0$, we obtain convergence in law in~\eqref{eq:closest-double} to the right-hand side of~\eqref{random} restricted to $|z|\le M$.

By the reverse triangle inequality, the difference of the square roots of the left-hand sides of~\eqref{random} and~\eqref{eq:closest-double} is bounded in absolute value by
\begin{equation}
 \left(\frac{\sum_i\|B_i-\bar B_i\|_\infty^2}{h^2N^{2/3}}\right)^{1/2}
 +\left(\sum_i\left\|\frac{\bar B_i}{hN^{1/3}}-\sum_{j\ne i}J_{ij}^{\le M}\right\|_\infty^2\right)^{1/2}\,.
\end{equation}
This bound tends to zero in probability as first $N\to\infty$ and then $M\to\infty$, by~\eqref{eq:closest-compare} and~\eqref{eq:closest-restrict}. For sufficiently large $|z|$, projection onto $z/|z|$ gives the lower bound in
\begin{equation}
 c|z|^{-2}\le\left|\int_0^1K(z+au(v-w))\,\dd u\right|\le C|z|^{-2}
\end{equation}
on the support of the intensity. Hence, the expected tail of the limiting integral is at most $C\int_{|z|>M}|z|^{-4}\,\dd z\le C/M$. This proves~\eqref{random}.

Local finiteness and the preceding estimate on the number of near passages exclude any singularity almost surely. The limit is positive since the region of large $|z|$ has infinite intensity. A bounded annulus in this region contributes a random variable of positive finite variance independent of the remainder. Thus, the limit is nonconstant. For $a=0$, the negative logarithm of its Laplace transform at $t>0$ is
\begin{align}
 \frac12\int\rho_0(x)^2\,\dd x\int_{\R^3}(1-e^{-2t/|z|^4})\,\dd z
 &=\frac{\pi}2(2t)^{3/4}\int\rho_0(x)^2\,\dd x
             \int_0^\infty(1-e^{-y})y^{-7/4}\,\dd y\notag\\
 &=\frac{2\pi}3(2t)^{3/4}\Gamma(1/4)\int\rho_0(x)^2\,\dd x\,,
\end{align}
where we set $y=2t/|z|^4$ and integrated by parts. This proves the last assertion.
\end{proof}

\section{The second moment of a tagged particle}\label{s:tag}

For a window starting at zero, exchangeability gives
\begin{equation}
 N\E[|B_1(1)|^2]=\E\!\left[\sum_i|B_i(1)|^2\right]\,.
\end{equation}
In Section~\ref{s:shrinking}, we could discard encounters whose probability of occurring anywhere in the sample tends to zero. We must now estimate the expectation on precisely such events. For instance, at relative speeds of order one, a freely moving pair passing at distance~$r\ll h$ has a free impulse of order~$1/(Nr)$ if the passage occurs away from the endpoints. For distances in~$[r,2r]$, the expected number of such pairs is of order~$N^2hr^2$. Thus, even when~$N^2hr^2\ll1$, the expected sum of their individual squared free impulses is of order
\begin{equation}
 N^2hr^2\left(\frac1{Nr}\right)^2=h\,.
\end{equation}
This suggests counting down to~$r$ of order~$1/N$, where the impulse itself becomes of order one.

In Sections~\ref{sub:insert}--\ref{sub:twobody}, we take~$s=0$ and write~$B_i=B_i(1)=V_i(h)-U_i(h)$. Recall from Section~\ref{sub:pairs} that
\begin{equation}
 n=Nh^3\,,\qquad m=1\vee n\,,\qquad A=\sqrt{Nn}\,,\qquad
 g=\frac1{Nh}\,,\qquad L=\log N\,.
\end{equation}
For~$e=ij$, we use the free path from that section and write
\begin{align}
 p_e(u)&=z_e+ua_e\,,\qquad z_e=\frac{x_i-x_j}h\,,\qquad a_e=v_i-v_j\,,\notag\\
 d_e&=|p_e(u_e)|=\min_{0\le u\le1}|p_e(u)|\,,\qquad q_e=d_e+|a_e|\,,\qquad
 P_e(u)=\frac{X_i(hu)-X_j(hu)}h\,.
\end{align}
As before, the pair is local if~$|z_e|\le R_{\rm loc}$, with~$R_{\rm loc}>4V+8$ fixed, and conditions on~$d_e,q_e$ include locality.

When~$Nh\to\infty$, the logarithm suggested by the preceding calculation is
\begin{equation}
 L_g\coloneqq\log(1/g)=\int_{1/N}^h\frac{\dd r}r=\log(Nh)\,.
\end{equation}
We obtain the lower bound by prescribing a single encounter. For the upper bound, we show that the encounters for which the free approximation fails contribute~$o(hL_g)$ in expectation for~$1/3<\sigma\le1$ and~$Nh\to\infty$, where~$\sigma=\lim_{N\to\infty}\log(1/h)/L$. If~$Nh$ stays bounded, we shall instead have to compute the impulse along a solution of the two-particle system.

\subsection{A lower bound by prescribing the initial phases of a pair}\label{sub:insert}

The coefficient of the logarithm comes from the component of the impulse perpendicular to the relative velocity. To compute it, put
\begin{equation}
 J_{ij}=\ind_{\{ij\ {\rm local}\}}\int_0^1 K(p_{ij}(u))\,\dd u\,,\qquad
 J_{ij}^+=\ind_{\{ij\ {\rm local}\}}\int_0^1 |K(p_{ij}(u))|\,\dd u\,.
\end{equation}
The free impulse on particle~$i$ due to a local partner~$j$ is~$gJ_{ij}$.

\begin{lemma}\label{le:free-single}
For any $h\to0$ and $\lambda_N\to0$ with $\lambda_N>0$, we have
\begin{equation}\label{oned}
 \E\!\left[|J_{12}|^2\ind_{\{d_{12}q_{12}>\lambda_N\}}\right]
 \sim 2h^3\mathcal A_0\log(1/\lambda_N)\,.
\end{equation}
\end{lemma}

\begin{proof}
We write~$x=x_2$, $v=v_1$, $w=v_2$, $z=z_{12}$, $a=v-w$, and~$d=d_{12}$. The density in these coordinates is~$h^3 f_0(x+hz,v)f_0(x,w)$. If the minimum is at an endpoint or~$d\ge1$, then, by~\eqref{line},
\begin{equation}
 |J_{12}|^2\le\frac C{d^2(d+|a|)^2}
 \le C\left(1+\frac{|z|^{-2}+|z+a|^{-2}}{|a|^2}\right)\,.
\end{equation}
On local pairs, the variables range over a fixed bounded set. Integrating first in~$z$ and then in~$a$ bounds this contribution by~$Ch^3$.

For an interior minimum and~$0<d<1$, the pair is local, since~$|z|\le1+2V$. Let~$u_0=u_{12}$. For~$a\ne0$, we use cylindrical coordinates
\begin{equation}
 \label{eq:cylinder}z=d\,e-u_0a\,,\qquad e\in S^1\subset a^\perp\,,\qquad
 \mathrm d z=|a|d\,\mathrm d d\,\mathrm d e\,\mathrm d u_0\,.
\end{equation}
Setting~$y=(u-u_0)/d$, we find
\begin{align}
 d\,J_{12}
 &=\int_{-u_0/d}^{(1-u_0)/d}\frac{e+ya}{(1+y^2|a|^2)^{3/2}}\,\dd y\notag\\
 &\xrightarrow[d\downarrow0]{}\frac e{|a|}\int_{\R}\frac{\dd t}{(1+t^2)^{3/2}}
 =\frac{2e}{|a|}\,.\label{eq:free-interior}
\end{align}
Indeed, the component parallel to~$a$ is odd on the whole line. The integral of the norm on the line is~$\pi/|a|$. On~$|a|\ge\delta$ and~$\delta\le u_0\le1-\delta$, the omitted tails are bounded by~$C_\delta d$, so the convergence is uniform there.

To pass to the limit also at small relative velocities, change variables once more, setting~$d=\lambda_N^r$. The radial part of the integral, after division by~$\log(1/\lambda_N)$, becomes
\begin{align}
 &\frac1{\log(1/\lambda_N)}\int_0^1
   \ind_{\{d(d+|a|)>\lambda_N\}}|d\,J_{12}|^2 f_0(x+hz,v)\,\frac{\mathrm d d}d\notag\\
 &\qquad=\int_0^2
   \ind_{\{\lambda_N^r(\lambda_N^r+|a|)>\lambda_N\}}
   |d\,J_{12}|^2 f_0(x+hz,v)\big|_{d=\lambda_N^r}\,\dd r\,.
\end{align}
For large~$N$, the indicator vanishes for~$r\ge2$. For each~$a\ne0$, it tends to~$\ind_{\{r<1\}}$ almost everywhere. Including the factor~$|a|$ from the Jacobian, the integrand is bounded by~$C/|a|$, which is locally integrable in three dimensions. Since
\begin{equation}
 |a|\int_{S^1\subset a^\perp}\left|\frac{2e}{|a|}\right|^2\,\dd e=\frac{8\pi}{|a|}\,,
\end{equation}
dominated convergence, \eqref{eq:free-interior} and~\eqref{eq:trace} give
\begin{equation}
 \lim_{N\to\infty}
 \frac{\E[|J_{12}|^2\ind_{\{d_{12}q_{12}>\lambda_N\}}]}{h^3\log(1/\lambda_N)}
 =8\pi\int_{\R^9}\frac{f_0(x,v)f_0(x,w)}{|v-w|}\,\dd x\,\dd v\,\dd w
 =2\mathcal A_0\,.\qedhere
\end{equation}
\end{proof}

\emph{The nonlocal force.}
Assume~$Nh\to\infty$ and~$hL\to0$. When~$Nh$ grows slowly, the factor~$L$ in~\eqref{far0} with~$P=L$ can make the bound larger than one. We apply the estimate on~$[0,hL]$ and then restrict to~$[0,h]$. We write~$F_i$ for the nonlocal force discrepancy of Section~\ref{sub:lines} at length~$h$, and put
\begin{equation}
 \tilde h=hL\,,\qquad \tilde m=1\vee(N\tilde h^3)\,,\qquad
 \kappa_i=\#\{j\ne i:|x_i-x_j|\le R_{\rm loc}\tilde h\}\,.
\end{equation}
With probability at least~$1-CN^{-10}$, simultaneously for all~$i$,
\begin{align}
 \frac{h^2}N\sum_{j:\,|x_i-x_j|>R_{\rm loc}\tilde h}|x_i-x_j|^{-3}
 &\le Cg\tilde m/L^2\,,\label{eq:tag-far-gradient}\\
 \|F_i\|_\infty+\frac{h^2}N\sum_{j:\,ij\ {\rm nonlocal}}|x_i-x_j|^{-3}
 &\le Cg(\kappa_i+\tilde m)\,.\label{eq:tag-far}
\end{align}
Both estimates hold with the same probability bound after prescribing any two initial phases in the support of~$f_0$, uniformly in those phases.

Indeed, since~$N^{-1}\le\tilde h\le T$ for large~$N$, we can apply~\eqref{mean0} and~\eqref{far0} with window~$\tilde h$, $P=L$ and~$\tilde g=g/L$. Let~$\tilde F_i$ denote the discrepancy at this length. The part of~$F_i(u)$ from distances greater than~$R_{\rm loc}\tilde h$, including the subtraction of the entire field, is~$\tilde F_i(u/L)/L$. Thus,
\begin{align}
 \frac1L\|\tilde F_i\|_\infty
 &\le C\left(\frac hN+h^2 L+\frac gL\sqrt{\tilde m}\right)
 \le Cg\tilde m\,,\notag\\
 \frac1{L^2}\frac{\tilde h^2}N\sum_{j:\,|x_i-x_j|>R_{\rm loc}\tilde h}|x_i-x_j|^{-3}
 &\le \frac C{L^2}L\tilde g\tilde m=Cg\tilde m/L^2\,.
\end{align}
Here, $h/N=gh^2$, $h^2=gn$ and~$n L^3\le\tilde m$. At initial distances between~$R_{\rm loc}h$ and~$R_{\rm loc}\tilde h$, the Vlasov separations stay at least half the initial distance up to~$h$, so each term in either sum in~\eqref{eq:tag-far} is bounded by~$Cg$.

For the conditional assertion, we also fix the initial phase of particle~$i$ if it has not already been prescribed. In applying the exponential bounds in the proof of~\eqref{far0}, we omit the prescribed sources. The remaining sources are independent with the original law, and the sums of the variance bounds and of the means of the nonnegative entries have only decreased. Each prescribed source and the mean of its contribution under the original law are bounded by~$C\tilde g$ in the estimates at length~$\tilde h$. Restoring these terms proves the assertion.

In particular, when~$\tilde m=1$ and the~$\kappa_i$ are bounded,~\eqref{eq:tag-far} gives~$Cg$ in place of~$CgL$. This distinction matters when~$Nh$ tends to infinity arbitrarily slowly.

\begin{proof}[Proof of the lower bound in~\eqref{annealed}]
We prove, for~$1/3\le\sigma\le1$ and~$Nh\to\infty$,
\begin{equation}\label{eq:tag-lower}
 \liminf_{N\to\infty}\frac N{hL_g}\E[|B_1|^2]\ge 2\mathcal A_0\,.
\end{equation}
The case~$\sigma=1$ will be used in Proposition~\ref{tiny}.

For fixed~$0<\eta<1/2$ and~$0<\delta<1/4$, we prescribe the initial phases of particles~$1,2$ in the support of~$f_0$ so that
\begin{equation}\label{prescribed}
 |a_{12}|\ge\delta\,,\qquad \delta<u_{12}<1-\delta\,,\qquad
 g^{1-\eta}<d_{12}<g^\eta\,.
\end{equation}
Since~$|z_{12}|\le d_{12}+|a_{12}|\le1+2V<R_{\rm loc}$, locality imposes no further restriction. We claim that, with conditional probability~$1-o(1)$ uniformly over the prescribed phases,
\begin{equation}\label{insert}
 B_1=\frac{2g}{d_{12}|a_{12}|}e+o(g/d_{12})\,,\qquad
 e=\frac{p_{12}(u_{12})}{d_{12}}\,.
\end{equation}
The difficulty is that the displacement due to a pair can exceed its distance of closest approach. We use the time factor in~\eqref{mutual} for this pair and estimate separately the impulses from pairs sharing one of its labels.

\emph{The remaining initial phases.}
Let~$A'=1\vee A$ and~$P=mL_g^4$. We have
\begin{equation}
 \tilde m\le P\,,\qquad P\to\infty\,,\qquad \log P=o(L_g)\,.
\end{equation}
Indeed, for~$\sigma<1$, $L_g\sim(1-\sigma)L$ and~$m=N^{o(1)}$, while for~$\sigma=1$, $\tilde m=m=1$ for large~$N$.

For the labels other than~$1,2$, we require~\eqref{pair} with this choice of~$P$. We also require~$\max_i \kappa_i\le CP$. Suppose first that~$\sigma<1$. Then~$L\le P\le N$ for large~$N$, so~\eqref{pair} applies. Applying the binomial estimate preceding~\eqref{pair} at radius~$R_{\rm loc}\tilde h$, we obtain, with conditional probability tending to one,
\begin{equation}
 \max_i \kappa_i\le 2+C(N\tilde h^3+L)=2+C(nL^3+L)\le C'P\,.
\end{equation}
Here, the two prescribed phases add at most two to each count. For~$\sigma=1$, a union bound under the conditional law gives
\begin{align}
 &\Prob\!\left(\min_{\substack{i<j\\ij\ne12}}|x_i-x_j|\le R_{\rm loc}\tilde h
       \,\Big|\,x_1,v_1,x_2,v_2\right)\notag\\
 &\qquad\le\binom N2\sup_y\int_{B(y,R_{\rm loc}\tilde h)}\rho_0(x)\,\dd x
 \le CN^2\tilde h^3=N^{-1+o(1)}\,.
\end{align}
Excluding these pairs gives both requirements even if~$P<L$.

For every local pair~$f$ meeting exactly one of the prescribed labels, we require~$(d_f q_f^2)^{-1}\le P$. By~\eqref{small0}, the conditional probability of an exception is at most
\begin{equation}
 C n P^{-2}(1+\log P)=o(1)\,.
\end{equation}
Finally, we impose~\eqref{eq:tag-far}. All these events hold together with conditional probability~$1-o(1)$ uniformly in~\eqref{prescribed}. On their intersection, every label has at most~$CP$ local partners and the right-hand side of~\eqref{eq:tag-far} is at most~$C gP$.

\emph{Comparison up to the first large displacement.}
Recall that~$B_i(y)=\Delta v_i(hy)$. We write~$d=d_{12}$ and~$D_*(u)=\max_i\sup_{y\le u}|B_i(y)|$. We continue until~$D_*(u)=1$ or~$|P_f(u)-p_f(u)|=|p_f(u)|/2$ for some local pair~$f$. Up to this time, the particles have speeds at most~$V+1$. Thus, for every nonlocal pair, the segment between the actual and Vlasov relative positions stays at distance at least~$|x_i-x_j|/2$ from zero. We define
\begin{equation}
 \label{eq:actual-nonlocal}F_i^X(u)=\frac hN\sum_{j:\,ij\ {\rm nonlocal}}K(X_i(hu)-X_j(hu))-h E_{hu}(Y_i(hu))\,.
\end{equation}
By the mean value theorem, $|\Delta x_i(hu)|\le hD_*(u)$ and~\eqref{eq:tag-far} give
\begin{align}
 |F_i^X(u)-F_i(u)|
 &\le C\frac{h^2}N\sum_{j:\,ij\ {\rm nonlocal}}
       \frac{D_*(u)}{|x_i-x_j|^3}\le CgPD_*(u)\,.\label{eq:tag-shift}
\end{align}
In particular, $|F_i^X(u)|\le CgP$. For a local pair~$f$, by~\eqref{line},
\begin{equation}
 g\int_0^u|K(P_f(y))|\,\dd y
 \le\frac{Cg}{d_fq_f}
 \le\begin{cases}
 C_\delta g/d&\text{if }f=12\,,\\
 CgP&\text{if }f\text{ meets exactly one prescribed label}\,,\\
 CgPA'&\text{otherwise}\,.
 \end{cases}
\end{equation}
In the last two cases, we used~$q_f\le C$. Integrating the velocity equation and using~$gA'\le g+\sqrt h$ yields
\begin{equation}
 D_*(u)\le C_\delta(gP^2A'+g/d)
 \le C_\delta\big(P^2(g+\sqrt h)+g^\eta\big)=o(1)\,.
\end{equation}
Indeed, for each fixed~$k>0$, $P^k=g^{-o(1)}$ and hence~$P^k=N^{o(1)}$.

We next estimate the relative displacement. For~$f=ij$ local,
\begin{align}
 P_f(u)-p_f(u)
 &=\int_0^u(B_i(y)-B_j(y))\,\dd y\notag\\
 &\quad+h\int_0^u(u-y)\big(E_{hy}(Y_i(hy))-E_{hy}(Y_j(hy))\big)\,\dd y\,.\label{eq:tag-relative}
\end{align}
The second term is~$O(h^2)$ by locality. In the first term, integrate the velocity equations once more. The mutual force gives~$2g\int_0^u(u-y)K(P_f(y))\,\dd y$. Using~\eqref{mutual} for this term and~\eqref{line} for all other local pairs, we obtain
\begin{equation}\label{eq:tag-continue}
 \frac{|P_f(u)-p_f(u)|}{|p_f(u)|}
 \le C\left(\frac{h^2+gP}{d_f}
       +\frac{g(1+\log(1+q_f/d_f))}{d_f q_f^2}
       +g\sum_{\substack{k\sim f\\k\ {\rm local}}}\frac1{d_fd_kq_k}\right)\,.
\end{equation}
The three cases differ in the last sum.
\begin{enumerate}
 \item For~$f=12$, every neighbor meets exactly one prescribed label. Since~$q_{12}\ge\delta$, $h^2=gn\le gP$ and~$g/d\le g^\eta$, the right-hand side is at most
 \begin{equation}
 C_\delta\frac gd(P^2+L_g)\le C_\delta g^\eta(P^2+L_g)=o(1)\,.
 \end{equation}
 \item If~$f$ meets exactly one prescribed label, the pair~$12$ occurs in the sum. We use~$d_f\ge c/P$ directly in~\eqref{eq:tag-relative}. This gives
 \begin{equation}
 \frac{|P_f(u)-p_f(u)|}{|p_f(u)|}\le CP(D_*(u)+h^2)=o(1)\,.
 \end{equation}
 \item If~$f$ contains neither prescribed label, we have~$d_f^{-1}\le CPA'$ and~$\log(1+q_f/d_f)\le CL$. For neighbors~$k$ containing neither label, use~\eqref{pair}. At most four others occur, each with~$(d_kq_k)^{-1}\le CP$. Hence,~\eqref{eq:tag-continue} is bounded by
 \begin{align}
 C\big(gP^2A'+gLPA'+gP^2A'\sqrt m+gP^2A'\big)
 \le C(g+\sqrt h)(P^2\sqrt m+LP)=o(1)\,.
 \end{align}
 Indeed, this case is absent on the event chosen above for~$\sigma=1$, and, for~$\sigma<1$, both~$g$ and~$\sqrt h$ decay polynomially.
\end{enumerate}
Thus, neither stopping condition occurs by time one.

\emph{The impulse and its expectation.}
For particle~$1$, all terms other than the mutual force contribute at most~$CgP^2=o(g/d)$, since~$d\le g^\eta$. By the first case above and~\eqref{line},
\begin{equation}
 |B_1-gJ_{12}|
 \le CgP^2+o(1)g\int_0^1|p_{12}(u)|^{-2}\,\dd u=o(g/d)\,.
\end{equation}
This proves~\eqref{insert} by the uniform convergence in~\eqref{eq:free-interior}.

The events constructed for different choices of the partner of particle~$1$ are disjoint. Indeed, on each such event, any other local partner has~$d_{1j}\ge c/P>g^\eta$. We sum over the~$N-1$ choices and integrate the prescribed phases as in Lemma~\ref{le:free-single}. Since~$f_0(x+hz,v)=f_0(x,v)+O(h)$ on local pairs, we get
\begin{align}
 &\frac N{hL_g}\E[|B_1|^2]\notag\\
 &\quad\ge\frac{N(N-1)g^2h^3}{hL_g}\int_{g^{1-\eta}}^{g^\eta}\frac{\mathrm d d}d
 \left(8\pi(1-2\delta)\int_{|v-w|\ge\delta}
   \frac{f_0(x,v)f_0(x,w)}{|v-w|}\,\dd x\,\dd v\,\dd w+o(1)\right)\,.
\end{align}
The prefactor times the radial integral equals~$(1-1/N)(1-2\eta)$. Letting first~$N\to\infty$ and then~$\eta,\delta\downarrow0$ proves~\eqref{eq:tag-lower}. For~$\sigma<1$, multiplying by~$L_g/L\to1-\sigma$ gives~\eqref{annealed}, hence also the second assertion of~\eqref{special}.
\end{proof}

\subsection{The matching upper bound below the mean spacing}\label{s:sparse}

Suppose that~$1/3<\sigma\le1$ and~$Nh\to\infty$. In view of~\eqref{eq:tag-lower}, to prove Theorem~\ref{sparse} and its extension to~$\sigma=1$ in Proposition~\ref{tiny}, it suffices to show that
\begin{equation}\label{eq:tag-upper}
 \limsup_{N\to\infty}\frac1{hL_g}\E\!\left[\sum_i|B_i|^2\right]\le 2\mathcal A_0\,.
\end{equation}
We first estimate the contribution of samples on which the initial potential energy of a single pair exceeds one. After also excluding samples that violate the spatial counts below, we shall have a uniform bound on the speeds. Since~$n=Nh^3$ tends to zero polynomially, we can then estimate the contribution of close encounters involving at least three particles by counting triples. For an isolated pair, we use the repulsiveness of the force to estimate the impulse even when the free approximation fails.

\subsubsection*{Control of the speeds}

We give the estimate also for the shorter windows of Section~\ref{sub:twobody}. For now, assume only~$1/3<\sigma<\infty$. We set
\begin{equation}
 b=N^{-1/2}\,,\qquad U=h\vee b\,,\qquad
 Z=\sum_{i<j}Z_{ij}\,,\qquad Z_{ij}=\frac{\ind_{\{|x_i-x_j|<1/N\}}}{N|x_i-x_j|}\,.
\end{equation}
For~$1\le p<3$, we have
\begin{equation}\label{Zp}
 \E[Z^p]\le C_p/N\,.
\end{equation}
To see this, let~$M_Z$ be the number of nonzero summands in~$Z$. We fix the initial phases of particles~$i,j$ and first omit the pair~$ij$. For each remaining pair, the conditional probability that its initial separation is less than~$1/N$ is at most~$C N^{-3}$. For two disjoint pairs, the corresponding bound is~$C N^{-6}$. For two pairs~$ab,bc$, we obtain the same bound if, say, $a\notin\{i,j\}$, by first integrating in~$x_a$. If~$\{a,c\}=\{i,j\}$, we use the bound~$C N^{-3}$ for just one pair. There are at most~$N$ choices of~$b$. Restoring the pair~$ij$, we obtain
\begin{equation}
 \E[M_Z^2\mid x_i,v_i,x_j,v_j]\le C\big(1+N^2N^{-3}+N^4N^{-6}+N\cdot N^{-3}\big)\le C\,.
\end{equation}
Consequently, by conditioning each summand on its endpoints,
\begin{align}
 \E[Z^p]&\le\sum_{i<j}\E[M_Z^{p-1}Z_{ij}^p]\notag\\
 &\le\sum_{i<j}\E\!\left[Z_{ij}^p\E[M_Z^2\mid x_i,v_i,x_j,v_j]^{(p-1)/2}\right]
 \le C\sum_{i<j}\E[Z_{ij}^p]\notag\\
 &
 \le CN^2\int_0^{1/N}\frac{r^2}{(Nr)^p}\,\dd r\le\frac{C_p}N\,.
\end{align}

We shall need an exceptional set of negligible contribution both on the scale~$h$ of this section and on the scale~$N(h^2/N)^{2/3}$ of Section~\ref{sub:twobody}. We set
\begin{equation}
 \gamma=\max\left\{\sigma,\frac{4\sigma-1}3\right\}
 \qquad\text{so that}\qquad h\wedge\big(N(h^2/N)^{2/3}\big)=N^{-\gamma+o(1)}\,.
\end{equation}
We choose~$0<\zeta<\sigma/3$ and~$1<p<3$ sufficiently close to their upper endpoints that
\begin{equation}
 \label{eq:choice-zeta}\zeta>\frac{\sigma-1}3\,,\qquad 2p\zeta>\gamma\,,\qquad 1+2(p-1)\zeta>\gamma\,.
\end{equation}
This is possible since~$2\sigma$ and~$1+4\sigma/3$ both exceed~$\gamma$.

We fix~$0<\tau<\min(\sigma,1/2)-1/3$ and~$D_0>2(1+\gamma)$. Except on an event of probability~$O(N^{-D_0})$, every ball of radius~$UN^\tau$ contains at most a fixed number~$K_1$ of initial positions and every ball of radius~$r\ge U$ contains at most~$C(L+Nr^3)$. These bounds hold with the same exceptional probability conditionally on any two initial phases, provided we increase the constants to include the two prescribed labels.

Indeed, after omitting these labels, we may center a ball at any one of the points it contains and double its radius. For a fixed such center and the first radius, the probability of at least~$k$ other points is at most
\begin{equation}
 \binom Nk\big(C(UN^\tau)^3\big)^k\le\big(CN(UN^\tau)^3\big)^k\,.
\end{equation}
Since~$N(UN^\tau)^3=N^{1-3\min(\sigma,1/2)+3\tau+o(1)}$, a fixed~$k$ suffices even after summation over centers. For the second bound, we again omit the prescribed labels. Conditionally on the center~$x_i$, the number~$X$ of other points in the ball of radius~$2r$ has a binomial distribution with at most~$N-1$ trials. Thus, writing~$p_r=\int_{B(x_i,2r)}\rho_0(x)\,\dd x$,
\begin{equation}
 \E_i[\exp(X)]\le\big(1+(\exp(1)-1)p_r\big)^{N-1}\le\exp(CNr^3)\,.
\end{equation}
Markov's inequality and summation over centers and dyadic radii from~$U$ up to the diameter of the support give the second assertion.

Let~$\mathcal G_N$ be the event that both counts hold and~$Z\le N^{2\zeta}$. We claim that, for some~$\epsilon>0$,
\begin{equation}\label{eq:tag-energy-loss}
 \E\!\left[\ind_{\mathcal G_N^c}\sum_i|B_i|^2\right]=O(N^{-\gamma-\epsilon})\,.
\end{equation}
We write~$\mathcal E_N$ for the conserved energy
\begin{equation}
 \mathcal E_N=\frac12\sum_i|v_i|^2+\frac1N\sum_{i<j}|x_i-x_j|^{-1}\,.
\end{equation}
Since~$|x|^{-2}$ is locally integrable, the triangle inequality gives~$\|\mathcal E_N\|_{L^2}\le CN$. Moreover,
\begin{equation}
 \sum_i|B_i|^2\le 2\sum_i|V_i(h)|^2+2\sum_i|U_i(h)|^2\le 4\mathcal E_N+CN\,.
\end{equation}
By the Cauchy--Schwarz inequality, the contribution from the event that either count fails is at most~$CN^{1-D_0/2}$. When both hold, the potential energy per label outside~$Z$ is bounded by
\begin{equation}
 K_1+\sum_{\substack{r=2^jU\le D\\ j\ge0}}\frac{C(L+Nr^3)}{Nr}
 \le C\left(1+\frac L{NU}\right)\le C\,,
\end{equation}
where~$D$ exceeds the initial diameter by two. By~\eqref{Zp},
\begin{align}
 \E[(N+Z)\ind_{\{Z>N^{2\zeta}\}}]
 &\le \big(N^{1-2p\zeta}+N^{-2(p-1)\zeta}\big)\E[Z^p]\notag\\
 &\le C_p\big(N^{-2p\zeta}+N^{-1-2(p-1)\zeta}\big)\,,
\end{align}
which proves~\eqref{eq:tag-energy-loss}.

We now show that, on~$\mathcal G_N$,
\begin{equation}\label{eq:tag-speeds}
 \max_i\sup_{0\le t\le h}|V_i(t)|\le C(1+\sqrt Z)\,.
\end{equation}
We use the cancellation in the energy of a group and the construction of a tree of contacts in~\cite[(4.38), Lemma~4.5 and Section~4.3]{R}. Here, we join the actual paths up to a stopping time and use the spatial count at radius~$UN^\tau$.

For a sufficiently large constant~$B$, we stop at time~$h$ or at the first time a particle attains speed~$BN^\zeta$, whichever occurs first. We join two labels if the corresponding particles come within distance~$U$ of one another at or before the stopping time. Let~$\mathcal C$ be a connected component with~$m_0$ labels. For each~$i\in\mathcal C$ and~$j\notin\mathcal C$, we have~$|X_i(t)-X_j(t)|>U$ up to and including the stopping time. If this distance lies in~$[r,2r]$ at any such time, the initial distance was at most~$2r+2BhN^\zeta$. Thus,
\begin{align}
 \frac hN\sum_{j\notin\mathcal C}\frac1{|X_i(t)-X_j(t)|^2}
 &\le C\sum_{\substack{r=2^jU\le D\\ j\ge0}}\frac h{Nr^2}\big(L+N(r+BhN^\zeta)^3\big)\notag\\
 &\le C\left(h+\frac{hL}{NU^2}+\frac{B^3h^4N^{3\zeta}}{U^2}\right)
 \le ChL\,.\label{outside}
\end{align}
Here, $BhN^\zeta=o(1)$, $NU^2\ge1$ and~$U\ge h$. Since~$hN^{3\zeta}=o(1)$, the final constant is independent of fixed~$B$ for large~$N$.

We keep the component~$\mathcal C$ fixed on~$[0,t_{\rm stop}]$ and put
\begin{equation}
 \mathcal E_{\mathcal C}(t)=\frac12\sum_{i\in\mathcal C}|V_i(t)|^2
 +\frac1N\sum_{\substack{i<j\\i,j\in\mathcal C}}\frac1{|X_i(t)-X_j(t)|}\,.
\end{equation}
We denote by~$Z_{\mathcal C}$ the part of~$Z$ due to its pairs. By oddness of~$K$,
\begin{align}
 \frac1N\sum_{i\in\mathcal C}\sum_{j\in\mathcal C\setminus\{i\}}
 V_i\cdot K(X_i-X_j)
 &=\frac1N\sum_{\substack{i<j\\i,j\in\mathcal C}}(V_i-V_j)\cdot K(X_i-X_j)\notag\\
 &=-\frac{\dd}{\dd t}\left(\frac1N\sum_{\substack{i<j\\i,j\in\mathcal C}}
 \frac1{|X_i-X_j|}\right)\,.
\end{align}
Thus, by~\eqref{outside} and Cauchy--Schwarz,
\begin{align}
 \frac{\dd}{\dd t}\mathcal E_{\mathcal C}(t)
 &=\frac1N\sum_{i\in\mathcal C}\sum_{j\notin\mathcal C}V_i(t)\cdot K(X_i(t)-X_j(t))\notag\\
 &\le CL\sqrt{2m_0\mathcal E_{\mathcal C}(t)}\,.
\end{align}
The initial bound per label and integration up to the stopping time give
\begin{align}
 \sup_t\sqrt{\mathcal E_{\mathcal C}(t)}
 &\le \sqrt{Cm_0+Z_{\mathcal C}}+ChL\sqrt{m_0}
 \le C\sqrt{m_0+Z_{\mathcal C}}\,.
\end{align}

To bound~$m_0$, we take the union of the paths of the labels in~$\mathcal C$. For each edge of a spanning tree, we adjoin a segment joining the two paths at a time when the distance is at most~$U$. The resulting set is connected and has total length at most
\begin{align}
 (m_0-1)U+\int_0^{t_{\rm stop}}\sum_{i\in\mathcal C}|V_i(t)|\,\dd t
 &\le m_0 U+h\sqrt{2m_0\sup_t\mathcal E_{\mathcal C}(t)}
 \le CU(m_0+Z_{\mathcal C})\,.
\end{align}
We subdivide the paths at the points of attachment. Traversing each piece and each joining segment in both directions gives a closed walk covering the union. We denote it by~$\Gamma:[0,\ell_\Gamma]\to\R^3$, parametrized by arclength. Then
\begin{align}
 \ell_\Gamma&\le2\left((m_0-1)U+\int_0^{t_{\rm stop}}\sum_{i\in\mathcal C}|V_i(t)|\,\dd t\right)
 \le CU(m_0+Z_{\mathcal C})\,,\notag\\
 \{x_i:i\in\mathcal C\}
 &\subset\Gamma([0,\ell_\Gamma])
 \subset\bigcup_{j=0}^{\lfloor\ell_\Gamma/(UN^\tau)\rfloor}
 \overline B\big(\Gamma(jUN^\tau),UN^\tau\big)\,.
\end{align}
Applying the first spatial count to each ball gives
\begin{equation}
 m_0\le CK_1\big(1+N^{-\tau}(m_0+Z_{\mathcal C})\big)\,.
\end{equation}
Absorbing the term in~$m_0$, we obtain
\begin{equation}\label{eq:tag-component}
 m_0\le C(1+N^{-\tau}Z_{\mathcal C})\,,\qquad
 \sup_t\mathcal E_{\mathcal C}(t)\le C(1+Z_{\mathcal C})\,.
\end{equation}
Since~$Z_{\mathcal C}\le Z\le N^{2\zeta}$, every speed is at most~$C(1+\sqrt Z)\le 2CN^\zeta$. Choosing~$B>2C$, we reach time~$h$, proving~\eqref{eq:tag-speeds}.

The estimates~\eqref{eq:tag-far-gradient}--\eqref{eq:tag-far} hold for every fixed~$R_{\rm loc}>4V+8$, with constants that may depend on this radius. By~\eqref{eq:tag-speeds}, the speeds on~$\mathcal G_N\cap\{Z=0\}$ are bounded by a deterministic constant~$V_*$ independent of~$R_{\rm loc}$. We now fix~$R_{\rm loc}>\max(4V+8,4V_*)$ and use~\eqref{eq:tag-far-gradient}--\eqref{eq:tag-far} with this choice.

\subsubsection*{Pairs of large initial energy}

We return to~$1/3<\sigma\le1$ and~$Nh\to\infty$. We claim that
\begin{equation}\label{high}
 \E\!\left[\ind_{\{Z>0\}}\sum_i|B_i|^2\right]=o(h)\,.
\end{equation}
By~\eqref{eq:tag-energy-loss}, we may restrict to~$\mathcal G_N$. For the components just constructed with~$Z_{\mathcal C}>0$, we have~$Z_{\mathcal C}\ge1$. Hence, by~\eqref{eq:tag-component},
\begin{equation}
 \sum_{\mathcal C:\,Z_{\mathcal C}>0}\sum_{i\in\mathcal C}|B_i|^2
 \le C\sum_{\mathcal C:\,Z_{\mathcal C}>0}\big(\mathcal E_{\mathcal C}(h)+\#\mathcal C\big)\le CZ\,.
\end{equation}
The expectation is~$O(1/N)=o(h)$ by~\eqref{Zp}.

It remains to consider the components with~$Z_{\mathcal C}=0$ when~$Z>0$ elsewhere. Both the number of particles in each such component and their speeds are bounded. We set
\begin{equation}
 p_*=\frac1L\min\big\{b,(h/N)^{1/3}\big\}\,.
\end{equation}
Suppose first that some pair~$ij$ in such a component satisfies
\begin{equation}
 \min_{0\le t\le h}|x_i-x_j+t(v_i-v_j)|\le p_*\,.
\end{equation}
The probability for a specified pair is at most~$C(p_*^3+hp_*^2)$ by the volume of the~$p_*$-neighborhood of a segment of length~$O(h)$. A pair contributing to~$Z$ must be disjoint from~$ij$, since it belongs to another component. Summing over disjoint pairs and using independence under the initial product law, we bound the expected sum of squared errors on all these components by
\begin{equation}
 CN^2(p_*^3+hp_*^2)N^2N^{-3}
 \le Ch(L^{-3}+L^{-2})=o(h)\,.
\end{equation}

In each remaining component, up to the first internal distance~$p_*/2$, we have by~\eqref{outside}
\begin{align}
 \sup_t|V_i(t)-v_i|&\le C\left(hL+\frac h{Np_*^2}\right)\,,\notag\\
 \sup_t\frac{|X_i(t)-x_i-tv_i|}{p_*}
 &\le C\left(\frac{h^2L}{p_*}+\frac{h^2}{Np_*^3}\right)\notag\\
 &\le CL^3\big(N^{1/2}h^2+N^{1/3}h^{5/3}+h\big)=o(1)\,.
\end{align}
Thus, no such distance is reached. Since~$|U_i(h)-v_i|\le Ch$ and~$N\Prob(Z>0)\le N\E[Z]\le C$, the expected contribution is at most
\begin{align}
 CN\Prob(Z>0)\left(hL+\frac h{Np_*^2}\right)^2
 &\le ChL^4\big(h+N^{-2/3}h^{-1/3}\big)=o(h)\,.
\end{align}

\subsubsection*{Encounters involving a third particle}

We denote by~$\mathcal H$ the intersection of~$\mathcal G_N\cap\{Z=0\}$ with the events in~\eqref{eq:tag-far-gradient} and~\eqref{eq:tag-far}. By~\eqref{eq:tag-energy-loss},~\eqref{high} and the~$L^2$ bound on~$\mathcal E_N$,
\begin{equation}\label{eq:tag-outside}
 \E\!\left[\ind_{\mathcal H^c}\sum_i|B_i|^2\right]\le o(h)+CN^{1-10/2}=o(h)\,.
\end{equation}
On~$\mathcal H$, $\tilde m=1$ for large~$N$ and~$\kappa_i\le K_1$ since~$R_{\rm loc}hL\le UN^\tau$. Thus, by~\eqref{eq:tag-far} and the first inequality of~\eqref{eq:tag-shift} with the uniform speed bound,
\begin{equation}\label{eq:tag-uniform-force}
 \max_i\|F_i^X\|_\infty\le Cg\,.
\end{equation}
Having proved~\eqref{eq:tag-speeds}, we change the graph. For the rest of this subsection, we join two labels if their \emph{initial} distance is at most~$R_{\rm loc}h$. These are exactly the local pairs. On~$\mathcal H$, each component has at most~$K_1$ labels, since any connected set of~$K_1+1$ labels lies in a ball of radius~$R_{\rm loc}K_1h\le UN^\tau$.

For a local edge~$e=ij$, write
\begin{equation}
 I_{ij}=g\int_0^1 K(P_e(u))\,\dd u\,,\qquad
 I_{ij}^+=g\int_0^1 |K(P_e(u))|\,\dd u\,.
\end{equation}
In sums of these impulses, $j$ ranges over the local partners of~$i$. Call~$e$ exceptional if
\begin{equation}
 d_e q_e^2\le \lambda\,,\qquad \lambda=gL_g^2\,.
\end{equation}
The choice of~$\lambda$ leaves room for the logarithm in~\eqref{mutual}, while~$\log(\lambda/g)=o(L_g)$. We discard a component in either of the following two cases.
\begin{enumerate}
 \item It contains an exceptional edge~$ij$ and there is a third label~$k$, possibly outside the component, with~$\min(|x_i-x_k|,|x_j-x_k|)\le R_{\rm loc}hL$.
 \item It contains an ordered pair of adjacent edges~$e,f$ with~$d_e d_f q_f\le\lambda$.
\end{enumerate}
Given the two initial phases at~$i,j$, the probability of the third label in the first case is at most~$2N\|\rho_0\|_\infty |B(0,R_{\rm loc}hL)|\le CnL^3$. We use~\eqref{small0} in this case and~\eqref{cross0} in the second. Since each occurrence discards at most~$K_1$ labels on~$\mathcal H$, we obtain
\begin{align}
 \E\!\left[\ind_{\mathcal H}\#\{i:i\text{ is discarded}\}\right]
 &\le C(N^2h^3nL^3+N^3h^6)\lambda^2(1+|\log\lambda|)\notag\\
 &\le Chn(1+L^3)L_g^4(1+L_g)=o(h)\,.\label{eq:tag-discard}
\end{align}
Here, $N^2h^3g^2=h$, $L_g\le L$ and~$n$ decays polynomially. The probabilities were estimated under the full product law.

Each retained component either contains no exceptional edge or consists of just one exceptional edge. In fact, in the latter case, every other particle starts at distance greater than~$R_{\rm loc}hL$ from both endpoints. We show that
\begin{align}
 \E\!\left[\ind_{\mathcal H}\sum_i^{\rm retained}\left|\sum_j I_{ij}\right|^2\right]
 &\le (2\mathcal A_0+o(1))hL_g\,,\label{vectors}\\
 \E\!\left[\ind_{\mathcal H}\sum_i^{\rm retained}\left(\sum_j I_{ij}^+\right)^2\right]
 &\le ChL_g\,.\label{absolute}
\end{align}
The first estimate will give the coefficient in~\eqref{eq:tag-upper}. We need the second to bound the displacements of the particles throughout the window.

\subsubsection*{Components without an exceptional edge}

Let~$\mathcal R$ be the set of labels in the retained components of this type. On~$\mathcal H$, we claim that for every edge~$e$ in such a component,
\begin{equation}
 \sup_{0\le u\le1}\frac{|P_e(u)-p_e(u)|}{|p_e(u)|}\le\frac C{L_g}\,.
\end{equation}
Indeed, up to the first time that a ratio reaches~$1/2$, we can repeat the proof of~\eqref{eq:tag-continue} using~\eqref{eq:tag-uniform-force}. Since~$d_e q_e^2>\lambda$ and~$q_e\le C$, we have~$d_e\ge c\lambda$ and~$\log(1+q_e/d_e)\le CL_g$. For each adjacent edge~$f$, we have~$d_e d_f q_f>\lambda$. Hence,
\begin{align}
 \frac{|P_e(u)-p_e(u)|}{|p_e(u)|}
 &\le C\left(\frac{h^2+g}{d_e}+\frac{gL_g}{d_e q_e^2}
        +g\sum_{f\sim e}\frac1{d_e d_f q_f}\right)
 \le C\frac{gL_g}{\lambda}=\frac C{L_g}\,,
\end{align}
where~$h^2=gn=o(g)$ and there are at most~$2K_1$ neighbors. This proves the claim by continuity. The mean value theorem now gives
\begin{equation}\label{eq:tag-free-error}
 |I_{ij}-gJ_{ij}|\le\frac{Cg}{L_g}J_{ij}^+\,,\qquad
 I_{ij}^+\le CgJ_{ij}^+\,,\qquad d_{ij}q_{ij}>cg
\end{equation}
for~$i\in\mathcal R$ and~$ij$ local, the last inequality following from~$d_{ij}q_{ij}^2>\lambda$.

Under the product law conditional on the initial phase of particle~$i$, locality, \eqref{line} and~\eqref{small0} give
\begin{equation}
 \Prob_i(J_{ij}^+>y)\le \Prob_i(d_{ij}q_{ij}<C/y)\le Ch^3\min(1,y^{-2})\qquad(y>0)\,.
\end{equation}
Since~$J_{ij}^+\le C/g$ on~$d_{ij}q_{ij}>cg$, integration yields
\begin{align}
 \E_i[J_{ij}^+]&\le Ch^3\,,\notag\\
 \E_i\!\left[(J_{ij}^+)^2\ind_{\{d_{ij}q_{ij}>cg\}}\right]
 &\le Ch^3\left(1+\int_1^{C/g}\frac{\dd y}y\right)\le Ch^3L_g\,.
\end{align}
For the terms with distinct partners, we use~\eqref{eq:tag-free-error} and drop the restrictions~$\mathcal H$ and~$i\in\mathcal R$ by nonnegativity before applying conditional independence. Thus,
\begin{align}
 \E\!\left[\ind_{\mathcal H}\sum_{i\in\mathcal R}\sum_{j\ne k} I_{ij}^+ I_{ik}^+\right]
 &\le Cg^2\sum_{i,j,k\ {\rm distinct}}\E\!\left[\E_i[J_{ij}^+]\E_i[J_{ik}^+]\right]\notag\\
 &\le CN^3g^2h^6=Cnh=o(h)\,.
\end{align}
For the diagonal terms, we keep the restriction~$d_{ij}q_{ij}>cg$. We obtain
\begin{align}
 \E\!\left[\ind_{\mathcal H}\sum_{i\in\mathcal R}\sum_j(I_{ij}^+)^2\right]
 &\le CN^2g^2h^3 L_g=ChL_g\,.
\end{align}
This gives~\eqref{absolute} on~$\mathcal R$. Moreover, by~\eqref{eq:tag-free-error},
\begin{equation}
 \big||I_{ij}|^2-g^2|J_{ij}|^2\big|
 \le |I_{ij}-gJ_{ij}|(I_{ij}^++gJ_{ij}^+)
 \le \frac{Cg^2}{L_g}(J_{ij}^+)^2\,.
\end{equation}
The sum of these errors has expectation at most~$Ch$ on the indicated set. Therefore, by~\eqref{oned} with~$\lambda_N=cg$ and~$\log(1/(cg))=L_g+O(1)$,
\begin{align}
 \E\!\left[\ind_{\mathcal H}\sum_{i\in\mathcal R}\left|\sum_j I_{ij}\right|^2\right]
 &\le N(N-1)g^2\E\!\left[|J_{12}|^2\ind_{\{d_{12}q_{12}>cg\}}\right]+O(h)\notag\\
 &=(2\mathcal A_0+o(1))hL_g\,,
\end{align}
as required for~\eqref{vectors}.

\subsubsection*{Isolated exceptional pairs}

On~$\mathcal H$, let~$e=ij$ be a retained exceptional edge. We write~$z,a,d,q$ for~$z_e,a_e,d_e,q_e$ and~$r(u)=|P_e(u)|$. Since~$|x_i-x_j|\le R_{\rm loc}h$ and the speeds are bounded, $r\le C$. For~$k\ne i,j$, the distance from~$X_k(hu)$ to the segment joining~$X_i(hu)$ and~$X_j(hu)$ is at least~$|x_i-x_k|-Ch\ge |x_i-x_k|/2$ for large~$N$, since~$|x_i-x_k|>R_{\rm loc}hL$. By the mean value theorem and~\eqref{eq:tag-far-gradient},
\begin{align}
 P_e''(u)&=2gK(P_e(u))+F(u)\,,\notag\\
 |F(u)|&\le\frac{Ch^2}N\sum_{k:\,|x_i-x_k|>R_{\rm loc}hL}|x_i-x_k|^{-3}
 \le Cg/L^2=o(g)\,.\label{smallF}
\end{align}
We shall prove that the sum of the squares of the absolute impulses of these pairs has expectation~$O(h(1+\log L_g))$. We shall choose the constant~$C_*$ sufficiently large below.

\emph{The case $dq^2\le C_*g$.}
Differentiating the relative energy and the distance, we get
\begin{align}
 \left(\frac12|P_e'|^2+\frac{2g}r\right)'&=P_e'\cdot F\,,\notag\\
 r''&=\frac{|P_e'|^2-(r')^2}r+\frac{2g}{r^2}+\frac{P_e}r\cdot F\,.
\end{align}

By the first identity, the derivative of~$(|P_e'|^2+4g/r)^{1/2}$ is at most~$|F|$. Since~$|r'|\le|P_e'|$, integration of the second identity gives
\begin{align}
 2I_{ij}^+=2g\int_0^1\frac{\dd u}{r(u)^2}
 &\le r'(1)-r'(0)+\|F\|_\infty\notag\\
 &\le 2\big(|a|^2+4g/|z|\big)^{1/2}+2\|F\|_\infty\,.
\end{align}
Consequently,
\begin{equation}
 (I_{ij}^+)^2\le C\big(q^2+g/|z|+g^2\big)\,.
\end{equation}

On~$Q/2<q\le Q$ in this range, $d\le D_Q\coloneqq\min(Q,4C_*g/Q^2)$. Since~$|z|\ge d$, by~\eqref{tube0},
\begin{align}
 \E\!\left[q^2\ind_{\{Q/2<q\le Q,\,d\le D_Q\}}\right]
 &\le Ch^3 Q^6D_Q^2\le Ch^3g^2Q^2\,,\notag\\
 \E\!\left[\frac g{|z|}\ind_{\{Q/2<q\le Q,\,d\le D_Q\}}\right]
 &\le \sum_{D=2^{-j}D_Q,\,j\ge0}\frac{2g}D\,\Prob(Q/2<q\le Q,\,d\le D)\notag\\
 &\le Ch^3g Q^4D_Q\le Ch^3g^2 Q^2\,.
\end{align}
The constants here may depend on~$C_*$. Summing over dyadic~$Q\le C$ and using~$\Prob(ij\text{ local})\le Ch^3$ for the~$g^2$ term, we obtain a bound of~$Ch^3g^2$ per ordered pair, hence~$Ch$ in all.

\emph{The case $C_*g<dq^2\le\lambda$.}
We claim that~$I_{ij}^+\le Cg/(dq)$. Let~$e_0=p_e(u_e)/d$. By the minimizing property of~$u_e$, we have~$e_0\cdot p_e(u)\ge d$ on~$[0,1]$. As long as~$e_0\cdot P_e\ge0$, repulsiveness gives
\begin{align}
 e_0\cdot P_e(u)
 &\ge d+2g\int_0^u(u-y)\frac{e_0\cdot P_e(y)}{r(y)^3}\,\dd y-\frac12\|F\|_\infty
 \ge d/2\,.
\end{align}
Here, $d\ge cC_*g$ and~$\|F\|_\infty=o(g)$ by~\eqref{smallF}. By continuity, $r\ge d/2$ throughout. If~$|a|\le d$, this gives~$I_{ij}^+\le4g/d^2\le8g/(dq)$.

If~$|a|>d$, continue while~$|P_e'-a|\le|a|/2$. The coordinate~$y=P_e\cdot a/|a|$ increases at speed at least~$|a|/2$ and~$2r^2\ge(d/2)^2+y^2$. Thus, up to the stopping time,
\begin{align}
 g\int_0^u\frac{\dd t}{r(t)^2}
 &\le\frac{4g}{|a|}\int_\R\frac{\dd y}{(d/2)^2+y^2}
 \le\frac{Cg}{dq}\le\frac{Cq}{C_*}\,,\notag\\
 |P_e'(u)-a|&\le\frac{2Cq}{C_*}+\|F\|_\infty<\frac{|a|}2
\end{align}
for~$C_*$ large and then~$N$ large, since~$q<2|a|$ and~$g\le Cd$. This proves the claim.

On~$Q/2<q\le Q$ and~$D/2<d\le D$, the expected contribution per ordered pair in this case is at most
\begin{equation}
 \frac{Cg^2}{D^2Q^2}\Prob(Q/2<q\le Q,\,d\le D)\le Ch^3g^2Q^2
\end{equation}
by~\eqref{tube0}. For fixed~$Q$, there are at most~$C(1+\log L_g)$ dyadic~$D$, since
\begin{equation}
 \frac{C_*g}{Q^2}<D\le\frac{8\lambda}{Q^2}=\frac{8gL_g^2}{Q^2}\,.
\end{equation}
Summing first in~$D$ and then in~$Q$, we bound the total contribution of both cases by
\begin{equation}
 CN^2h^3g^2(1+\log L_g)=Ch(1+\log L_g)=o(hL_g)\,.
\end{equation}
As each endpoint has just one partner, this completes the proof of~\eqref{vectors} and~\eqref{absolute}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{sparse}]
It remains to pass from the local impulses to the full velocity errors. For every label, put~$D_i=\sup_{0\le u\le1}|B_i(u)|$. On~$\mathcal H$, the mean value theorem as in~\eqref{eq:tag-shift} gives
\begin{align}
 \|F_i^X-F_i\|_\infty
 &\le C\sum_j G_{ij}(D_i+D_j)\,,\qquad
 G_{ij}=\frac{h^2\ind_{\{ij\ {\rm nonlocal}\}}}{N|x_i-x_j|^3}\quad(i\ne j)\,,\qquad G_{ii}=0\,.
\end{align}
By~\eqref{eq:tag-far}, the row and column sums of~$G$ are bounded by~$Cg$. As in~\eqref{eq:initial-symmetric},
\begin{equation}
 \sum_i\|F_i^X-F_i\|_\infty^2
 \le Cg\sum_{i,j}G_{ij}(D_i^2+D_j^2)\le Cg^2\sum_i D_i^2\,.
\end{equation}
For~$F_i$ itself, we use the variance on the original interval of length~$h$. By~\eqref{eq:nonlocal-variance} and~\eqref{mean0},
\begin{align}
 \sum_i\E\!\left[\sup_{u\le1}\left|\int_0^u F_i(y)\,\dd y\right|^2\right]
 &\le\sum_i\int_0^1\E[|F_i(y)|^2]\,\dd y\notag\\
 &\le CNg^2n+CN(h^2+h/N)^2
 \le Ch(1+n+h/N)\,.
\end{align}

For a retained label,
\begin{equation}
 B_i(u)=g\sum_j\int_0^u K(P_{ij}(y))\,\dd y+\int_0^u F_i^X(y)\,\dd y\,,
\end{equation}
where the sum is over local partners. For a discarded label, $D_i\le C$ on~$\mathcal H$. Hence, by~\eqref{absolute} and~\eqref{eq:tag-discard},
\begin{align}
 \E\!\left[\ind_{\mathcal H}\sum_iD_i^2\right]
 &\le ChL_g+Ch+Cg^2\E\!\left[\ind_{\mathcal H}\sum_i D_i^2\right]+o(h)\,.
\end{align}
Since~$g\to0$, we have~$Cg^2\le1/2$ for all sufficiently large~$N$. Moving the term with coefficient~$Cg^2$ to the left, we obtain
\begin{equation}
 \E\!\left[\ind_{\mathcal H}\sum_iD_i^2\right]\le 2\big(ChL_g+Ch+o(h)\big)\le C'hL_g\,.
\end{equation}
In particular,
\begin{equation}
 \E\!\left[\ind_{\mathcal H}\sum_i\left|\int_0^1 F_i^X(y)\,\dd y\right|^2\right]
 \le Ch+Cg^2hL_g=o(hL_g)\,.
\end{equation}
Finally, using~\eqref{eq:tag-outside}, \eqref{eq:tag-discard}, and the triangle inequality in~$L^2$ for the product of the initial law and counting measure on the labels, we conclude from~\eqref{vectors} that
\begin{align}
 \left(\E\!\left[\sum_i|B_i|^2\right]\right)^{1/2}
 &\le\left(\E\!\left[\ind_{\mathcal H}\sum_i^{\rm retained}\left|\sum_j I_{ij}\right|^2\right]\right)^{1/2}
 +o(\sqrt{hL_g})\notag\\
 &\le\big(\sqrt{2\mathcal A_0}+o(1)\big)\sqrt{hL_g}\,.
\end{align}
This proves~\eqref{eq:tag-upper}. Together with~\eqref{eq:tag-lower}, it gives~\eqref{tagresult} for~$1/3<\sigma\le1$ and~$Nh\to\infty$.
\end{proof}

\subsection{The contribution of a single pair}\label{sub:single}

We return to the distinction between the empirical mean square and its expectation in Section~\ref{s:initial-means}. Suppose that
\begin{equation}\label{hyp}
 s=0\,,\qquad h=N^{-\sigma+o(1)}\,,\qquad \frac13<\sigma<1\,,\qquad
 1\le k\le N\,,\qquad \frac{\log k}{L}\longrightarrow\alpha\in[0,1]\,.
\end{equation}
We observe the first~$k$ labels, allowing~$k$ to remain bounded. Put
\begin{equation}\label{eq:sp-norm}
 S=\frac{S_{N,k}}{c_N^2}=\frac N{khL}\sum_{i=1}^k|B_i(1)|^2\,,\qquad
 c_N^2=\frac{hL}N\,,\qquad x_N=\frac{\log(1\vee S)}L\,.
\end{equation}
We compute the contribution to~$\E[S]$ from the event that~$x_N$ belongs to a given interval. For~$1+\alpha>3\sigma$, Theorems~\ref{short} and~\ref{sparse} and Corollary~\ref{cor:sample} give
\begin{equation}
 S\pconv(1+\alpha-3\sigma)\mathcal A_0\,,\qquad
 \E[S]\longrightarrow 2(1-\sigma)\mathcal A_0\,.
\end{equation}
To account for the difference, we consider all pairs containing at least one observed label.

For each unordered pair~$e=ij$, let~$m_e=\ind_{\{i\le k\}}+\ind_{\{j\le k\}}$. We call the pair relevant if~$m_e>0$. Recall the free and actual relative positions~$p_e,P_e$ in units of~$h$, and let
\begin{align}
 d_e&=\min_{0\le u\le1}|p_e(u)|\,,\qquad d_e^X=\min_{0\le u\le1}|P_e(u)|\,,\qquad H=kNh^3\,,\notag\\
 D&=1\wedge\frac1{L\sqrt H}\,,\qquad
 \nu=1+\alpha-3\sigma\,,\qquad r_-=(-\nu)_+\,,\quad r_+=1+\sigma-\alpha\,.
\end{align}
In particular,
\begin{equation}\label{masses}
 H=N^{\nu+o(1)}\,,\qquad HD^2\le L^{-2}\,,\qquad
 r_+-r_-=2(1-\sigma)-\nu_+>0\,.
\end{equation}
The expected number of relevant pairs whose free trajectories come within distance~$hD$ of one another is of order~$HD^2$. We choose the factor~$1/L$ in~$D$ so that this number tends to zero without changing the limiting exponent of~$D$.

Let~$E$ be the event that the two sets
\begin{equation}
 \{e:m_e>0,\ d_e\le D\}\,,\qquad
 \{e:m_e>0,\ d_e^X\le D\}
\end{equation}
are the same singleton. On~$E$, write~$ij$ for this pair and put
\begin{align}
 Y&=\frac{Nm_{ij}}{khL}\min\{|B_i(1)|^2,|B_j(1)|^2\}\,,\notag\\
 R&=\frac1L\log\frac1{Hd_{ij}^2}\,,\qquad
 R^X=\frac1L\log\frac1{H(d_{ij}^X)^2}\,.\label{defR}
\end{align}
Set~$Y=R=R^X=0$ off~$E$. By~\eqref{small0}, $d_{ij}>0$ almost surely, and by conservation of energy, $d_{ij}^X>0$. Taking the minimum gives~$0\le Y\le S\ind_E$ even if we observe only one of the two labels.

\begin{theorem}[Distribution of the excess expectation]\label{th:one}
Under~\eqref{hyp}, we have~$\Prob(E)=O(L^{-2})$ and
\begin{align}
 S\ind_{E^c}&\longrightarrow\nu_+\mathcal A_0\quad\text{in }L^1\,,\notag\\
 \E[S\ind_E-Y]&\longrightarrow0\,,\qquad
 \E[Y]\longrightarrow(r_+-r_-)\mathcal A_0\,.\label{main1}
\end{align}
For every bounded continuous function~$\Phi$ on~$[0,\infty)^3$,
\begin{equation}\label{main2}
 \lim_{N\to\infty}\E[S\Phi(x_N,R,R^X)]
 =\mathcal A_0\left(\nu_+\Phi(0,0,0)+\int_{r_-}^{r_+}\Phi(r,r,r)\,\dd r\right)\,.
\end{equation}
\end{theorem}

Taking~$k=N$ and~$\Phi$ depending only on its first argument gives~\eqref{eq:realization} for~$1/3<\sigma<2/3$. When~$1+\alpha\le3\sigma$, $S$ tends to zero in probability and the entire limiting expectation comes from~$E$.

\subsubsection*{Comparison of all the local pairs}
In the proof of~\eqref{insert}, we prescribed the initial phases of two particles. We now need to compare~$d_e$ and~$d_e^X$ simultaneously for all local pairs, including those sharing a label with the prescribed pair. We keep track of the probability of the exceptional set for use in Section~\ref{sub:threshold}. As in Section~\ref{s:sparse}, we set~$\lambda=gL_g^2$. We denote by~$\Prob_{ij}$ the product law of the remaining phases when the initial phases of~$i,j$ are fixed in~$\supp f_0$.

\begin{lemma}\label{le:global}
There is a permutation-invariant event~$\mathcal D_N$ of probability~$1-O(hL_g^5+N^{-10})$ on which
\begin{equation}\label{uniform}
 \max_i\|B_i\|_\infty\le C/L_g^2\,,\qquad
 \max_{e\ {\rm local}}\sup_{0\le u\le1}\frac{|P_e(u)-p_e(u)|}{|p_e(u)|}\le C/L_g\,.
\end{equation}
Here, the maximum over an empty family is taken to be zero. Uniformly in the phases of any prescribed local pair~$ij$ with~$d_{ij}q_{ij}^2>\lambda$,
\begin{equation}\label{cond}
 \Prob_{ij}(\mathcal D_N^c)\le C(nL^3+hL_g^5+N^{-10})=o(1)\,.
\end{equation}
\end{lemma}

\begin{proof}
Since~$n=N^{1-3\sigma+o(1)}$, we may take an integer~$l$ so large that~$N(CnL^3)^l=O(N^{-10})$. Applying the binomial bound at radius~$R_{\rm loc}hL$ and using~\eqref{eq:tag-far}, we obtain, except on a set of probability~$O(N^{-10})$,
\begin{equation}\label{nonloc}
 \max_i\kappa_i\le l+2\,,\qquad
 \max_i\left(\|F_i\|_\infty+
 \frac{h^2}N\sum_{j:\,ij\ {\rm nonlocal}}|x_i-x_j|^{-3}\right)\le Cg\,.
\end{equation}
These bounds hold with the same exceptional probability after prescribing two phases. We also require that
\begin{equation}\label{nodanger}
 d_e q_e^2>\lambda\quad(e\ {\rm local})\,,\qquad
 d_e d_f q_f>\lambda\quad(e\sim f,\ \text{both orders})\,,
\end{equation}
where the two adjacent pairs are local. By~\eqref{small0} and~\eqref{cross0}, the probability of a violation is at most
\begin{equation}
 C(N^2 h^3+N^3 h^6)\lambda^2(1+|\log\lambda|)
 \le Ch(1+n)L_g^5\,.
\end{equation}
Under~$\Prob_{ij}$, we apply this estimate to the pairs involving neither~$i$ nor~$j$. The probability of any third initial position within~$R_{\rm loc} hL$ of either prescribed position is bounded by
\begin{equation}\label{iso}
 2N\|\rho_0\|_\infty |B(0,R_{\rm loc} hL)|\le CnL^3=o(1)\,.
\end{equation}
If there is no such particle, then neither~$i$ nor~$j$ belongs to any other local pair. The intersection~$\mathcal D_N$ of~\eqref{nonloc} and~\eqref{nodanger} therefore satisfies~\eqref{cond}.

As in the proof of~\eqref{insert}, we stop when a velocity error reaches one or a local relative position error reaches half the free distance at that time. Until then, all speeds are bounded by~$V+1$, and~\eqref{eq:tag-shift} with~\eqref{nonloc} gives~$|F_i^X|\le Cg$. By~\eqref{line} and~\eqref{nodanger},
\begin{equation}
 g\int_0^u |K(P_e(y))|\,\dd y\le\frac{Cg}{d_eq_e}
 \le\frac{Cgq_e}{\lambda}\le C/L_g^2\,.
\end{equation}
Since each particle has at most~$l+2$ local partners, we obtain the first estimate in~\eqref{uniform}. By~\eqref{eq:tag-relative}, using~\eqref{mutual} for the mutual force as in~\eqref{eq:tag-continue},
\begin{align}
 \frac{|P_e(u)-p_e(u)|}{|p_e(u)|}
 &\le C\left(\frac{h^2+g}{d_e}
 +\frac{g(1+\log(1+q_e/d_e))}{d_e q_e^2}
 +g\sum_{f\sim e}\frac1{d_ed_fq_f}\right)\notag\\
 &\le C\frac{g(1+n+L_g+l)}{\lambda}\le C'/L_g\,,
\end{align}
since~$d_e\ge c\lambda$ and~$h^2=gn$. For~$N$ sufficiently large, these two bounds are strictly less than~$1$ and~$1/2$, respectively. Hence, neither stopping condition is met. In particular, $d_e^X\ge R_{\rm loc}-2(V+1)>1$ for nonlocal pairs.
\end{proof}

\subsubsection*{The mass of an interval of logarithmic distances}

\begin{proof}[Proof of Theorem~\ref{th:one}]
For fixed velocities and a fixed position of one endpoint, the set of positions of the other endpoint for which $d_e\le z$ is a tube of radius $hz$ around a segment of length $h|a_e|$, including two half balls. Its volume is
\begin{equation}\label{eq:sp-tube}
 h^3\left(\pi z^2|a_e|+\frac{4\pi}3z^3\right)\,.
\end{equation}
Integrating against the density~$f_0$ of the second phase, we obtain, uniformly in~$(x_i,v_i)\in\supp f_0$ and~$0<z\le4$,
\begin{equation}
 \Prob(d_{ij}\le z\mid x_i,v_i)\le Ch^3 z^2\,.
\end{equation}
There are at most $kN$ relevant pairs, so $\Prob(E)\le CHD^2\le C/L^2$.

We now prescribe the two initial phases of a relevant pair~$e=ij$. For each~$f\ne e$, at least one of the two initial phases is still random. If both are random, we first condition on one of them. Summing the preceding bound with~$z=4D$ gives
\begin{align}
 \Prob_{ij}\big(\exists f\ne e:\ m_f>0,\ d_f\le4D\big)
 &\le CkNh^3D^2\le C/L^2\,.\label{compete}
\end{align}
We will use~\eqref{iso} and~\eqref{compete} under the conditional product law, before excluding any configurations.

\emph{A fixed interior interval.}
Fix~$r_-<u<v<r_+$ and~$0<\delta<1/4$. For~$r\in[u,v]$, let
\begin{equation}
 d_N(r)=H^{-1/2}N^{-r/2}\,.
\end{equation}
For a relevant pair $e=ij$, we prescribe the two phases so that
\begin{equation}\label{interior}
 |a_e|\ge\delta\,,\qquad \delta<u_e<1-\delta\,,\qquad
 d_N(v)<d_e<d_N(u)\,.
\end{equation}
The conditions in~\eqref{prescribed} follow from the strict inequalities
\begin{equation}\label{powers}
 0<\frac{\nu+u}2<\frac{\nu+v}2<1-\sigma\,.
\end{equation}
Indeed, $\nu+r_+=2(1-\sigma)$, $\nu+r_-\ge0$, and
$-\log d_N(r)/L=(\nu+r)/2+o(1)$ uniformly on~$[u,v]$. Hence, for some fixed~$0<\eta<1/2$ and all large $N$,
\begin{equation}
 g^{1-\eta}<d_e<g^\eta\,,\qquad
 \frac{d_N(u)}D=\max\{H^{-1/2}N^{-u/2},\,L N^{-u/2}\}=o(1)\,.
\end{equation}
In particular, $d_e q_e^2\ge\delta^2 g^{1-\eta}>\lambda$. The pair is local since~$|x_i-x_j|/h\le 2V+1$.

Let~$G_e$ be the event that~\eqref{interior} and~$\mathcal D_N$ hold, that no third particle is initially within~$R_{\rm loc} hL$ of either endpoint, and that no other relevant pair has~$d_f\le4D$. By~\eqref{iso},~\eqref{compete}, and~\eqref{cond}, for all phases satisfying~\eqref{interior},
\begin{equation}\label{condG}
 \Prob_{ij}(G_e^c)\le C\left(HD^2+nL^3+hL_g^5+N^{-10}\right)=o(1)\,.
\end{equation}
On $G_e$, the prescribed pair satisfies $d_e^X\le(1+C/L_g)d_e<D$, whereas each other relevant local pair satisfies $d_f^X\ge(1-C/L_g)d_f>2D$. Every nonlocal pair stays outside the cutoff by Lemma~\ref{le:global}. Thus,
\begin{equation}\label{eventunique}
 G_e\subset E\,,\qquad G_e\cap G_f=\varnothing\ \ (e\ne f)\,,\qquad
 u<R<v\,,\qquad |R^X-R|\le\frac{C}{LL_g}\quad\text{on }G_e\,.
\end{equation}

\emph{The impulses on the two particles.}
We write~$d=d_e$, $a=a_e$, $y=u_e$, and~$\omega=p_e(y)/d$. Then $a\cdot\omega=0$. By~\eqref{eq:free-interior},
\begin{align}
 d\int_0^1 K(p_e(t))\,\dd t
 &=\int_{-y/d}^{(1-y)/d}\frac{\omega+sa}{(1+s^2|a|^2)^{3/2}}\,\dd s
 =\frac{2\omega}{|a|}+O_\delta(d)\,.\label{intJ}
\end{align}
The error is uniform by the tail bound following~\eqref{eq:free-interior}. Using~\eqref{uniform} on the segment joining $P_e$ and~$p_e$, we obtain
\begin{align}
 g\int_0^1 |K(P_e(t))-K(p_e(t))|\,\dd t
 &\le\frac{Cg}{L_g}\int_0^1|p_e(t)|^{-2}\,\dd t
 \le\frac{C_\delta g}{dL_g}\,.
\end{align}
There are no other local forces at either endpoint. The integrals of~$F_i^X,F_j^X$ have norms at most $Cg$. Consequently, by oddness of~$K$,
\begin{align}
 \left|B_i(1)-\frac{2g\omega}{d|a|}\right|
 +\left|B_j(1)+\frac{2g\omega}{d|a|}\right|
 &\le \frac{C_\delta g}{d}\left(d+L_g^{-1}\right)\,.\label{both}
\end{align}
The estimate holds uniformly on~$G_e$. Since $|a|\le 2V$ and~$Ng^2/(kh)=1/H$, it implies
\begin{equation}\label{Yas}
 Y=(1+o_\delta(1))\frac{4m_e}{L|a|^2 H d^2}
   =(1+o_\delta(1))\frac{4m_e}{L|a|^2} N^R\,.
\end{equation}
Here, $o_\delta(1)$ tends to zero as~$N\to\infty$ with~$\delta,u,v$ fixed.

\emph{The coefficient.}
Let~$G=\bigcup_{e:\,m_e>0}G_e$ and
\begin{equation}
 \mathcal A_{0,\delta}
 =4\pi\int_{|v_1-v_2|\ge\delta}
       \frac{f_0(x,v_1)f_0(x,v_2)}{|v_1-v_2|}\,\dd x\,\dd v_1\,\dd v_2\,.
\end{equation}
For~$\psi\in C([u,v])$, extended by zero outside~$[u,v]$, we claim that
\begin{equation}\label{intresult}
 \lim_{N\to\infty}\E[Y\ind_G\psi(R)]
   =(1-2\delta)\mathcal A_{0,\delta}\int_u^v\psi(r)\,\dd r\,.
\end{equation}
For the pair $ij$, write $x=x_j$, $v_1=v_i$, $v_2=v_j$, $a=v_1-v_2$, and~$z=(x_i-x_j)/h$. The density in these coordinates is $h^3 f_0(x+hz,v_1)f_0(x,v_2)$. For phases satisfying~\eqref{interior}, the change of variables in~\eqref{eq:cylinder} gives
\begin{equation}
 z=d\omega-ya\,,\qquad \dd z=|a|d\,\dd d\,\dd\omega\,\dd y\,,\qquad
 \omega\in S^1\subset a^\perp\,,\qquad \frac{\dd d}{d}=-\frac L2\,\dd r
 \quad(d=d_N(r))\,.
\end{equation}
In the integral of the unnormalized square $4g^2/(d^2|a|^2)$, the angular and radial factors give
\begin{align}
 \int_{S^1}\int_{d_N(v)}^{d_N(u)}
 \frac{4g^2}{d^2|a|^2}\psi\left(\frac1L\log\frac1{H d^2}\right)
          |a|d\,\dd d\,\dd\omega
 &=\frac{8\pi g^2}{|a|}\frac L2\int_u^v\psi(r)\,\dd r\,.\label{radial}
\end{align}
Since~$|z|\le1+2V$ and the variables of integration have bounded support, replacing~$f_0(x+hz,v_1)$ by~$f_0(x,v_1)$ introduces an error of order~$h$ in the coefficient. By~\eqref{condG} and~\eqref{Yas}, uniformly in the phases satisfying~\eqref{interior},
\begin{equation}
 \E[Y\ind_{G_e}\mid x_i,v_i,x_j,v_j]
 =\frac{4m_e}{L|a|^2Hd^2}\big(1+o_\delta(1)\big)\,.
\end{equation}
Integrating in~$y$ over~$(\delta,1-\delta)$ and using~\eqref{radial} with~$\psi$ for the main term and~$|\psi|$ for the error, we obtain
\begin{align}
 \E[Y\ind_{G_e}\psi(R)]
 =\frac{Nm_e g^2h^3}{kh}
 \left((1-2\delta)\mathcal A_{0,\delta}\int_u^v\psi(r)\,\dd r
       +o_\delta(1)\|\psi\|_\infty\right)\,.\label{oneedge}
\end{align}
Every observed label occurs $N-1$ times, and hence
\begin{align}
 \sum_{i<j}m_{ij}
 &=2\binom{k}{2}+k(N-k)=k(N-1)\,,\notag\\
 \frac{Ng^2 h^3}{kh}\sum_{i<j}m_{ij}
 &=N(N-1)g^2h^2=1-\frac1N\,.\label{eq:sp-count}
\end{align}
Since the events~$G_e$ are disjoint, summing~\eqref{oneedge} gives~\eqref{intresult}.

\emph{The contributions of~$E$ and~$E^c$.}
Taking~$\psi=1$ in~\eqref{intresult} and then letting~$\delta\downarrow0$, $u\downarrow r_-$, and~$v\uparrow r_+$, we obtain
\begin{equation}
 \liminf_N \E[Y]\ge (r_+-r_-)\mathcal A_0\,.
\end{equation}
The limit $\mathcal A_{0,\delta}\to\mathcal A_0$ uses local integrability of~$|v_1-v_2|^{-1}$. If $\nu>0$, then~$\alpha>0$ and~$\sigma<2/3$. In particular, $k\to\infty$ and both~\eqref{emp} and~\eqref{eq:sample-limits} apply. Hence,
\begin{equation}
 S=\frac{S_{N,k}}{S_N}\frac{S_N}{c_N^2}
 \pconv \frac{\nu}{2-3\sigma}(2-3\sigma)\mathcal A_0=\nu\mathcal A_0\,.
\end{equation}
By the convention in Corollary~\ref{cor:sample}, the identity holds also on~$\{S_N=0\}$. Since~$\Prob(E)\to0$, we have, for~$\nu>0$ and any fixed~$M>\nu\mathcal A_0$,
\begin{equation}
 \liminf_N\E[S\ind_{E^c}]
 \ge\lim_N\big(\E[S\wedge M]-M\Prob(E)\big)=\nu\mathcal A_0\,.
\end{equation}
For~$\nu\le0$, we use only~$S\ge0$. Thus, in either case,
\begin{equation}
 \liminf_N\E[S\ind_{E^c}]\ge\nu_+\mathcal A_0\,.
\end{equation}
By exchangeability,~\eqref{eq:tag-upper}, and~$L_g/L\to1-\sigma$,
\begin{align}
 \limsup_N\E[S]
 &=\limsup_N\frac1{hL}\E\left[\sum_{i=1}^N |B_i(1)|^2\right]
 \le 2(1-\sigma)\mathcal A_0=\big(\nu_++r_+-r_-\big)\mathcal A_0\,,\notag\\
 \E[S]&=\E[S\ind_{E^c}]+\E[Y]+\E[S\ind_E-Y]\,.\label{saturate}
\end{align}
The sum of the two lower bounds is precisely the upper bound for~$\limsup_N\E[S]$. Since all three terms in~\eqref{saturate} are nonnegative, the first two converge to their respective lower bounds and the third tends to zero. Put~$U=S\ind_{E^c}$ and~$c=\nu_+\mathcal A_0$. For~$\nu>0$, since~$U\pconv c$, we have
\begin{equation}
 \E[|U-c|]=\E[U]+c-2\E[U\wedge c]\longrightarrow0\,.
\end{equation}
For $\nu\le0$, this is just $\E[U]\to0$. This proves~\eqref{main1}.

\emph{The joint limit.}
By Markov's inequality, $\Prob(x_N>\epsilon)\le N^{-\epsilon}\E[S]$ for~$\epsilon>0$. On~$E^c$, we have~$R=R^X=0$. Since~$x_N\pconv0$ and~$\Phi$ is bounded and continuous, it follows from~\eqref{main1} that
\begin{equation}
 \lim_N\E[S\ind_{E^c}\Phi(x_N,R,R^X)]=c\Phi(0,0,0)\,.
\end{equation}
In~$\E[S\ind_E\Phi(x_N,R,R^X)]$, we replace~$S\ind_E$ by~$Y$. The absolute error is at most $\|\Phi\|_\infty\E[S\ind_E-Y]=o(1)$. Moreover,
\begin{equation}
 \E[Y\ind_{E\cap\{S>2Y\}}]\le\E[S\ind_E-Y]=o(1)\,.
\end{equation}
On $G\cap\{S\le 2Y\}$, by~\eqref{eventunique} and~\eqref{Yas},
\begin{align}
 c_\delta N^R/L&\le Y\le S\le2Y\le C_\delta N^R/L\,,\notag\\
 |x_N-R|+|R^X-R|&\le \frac{\log L+C'_\delta}{L}+\frac C{LL_g}=o(1)\,.
\end{align}
Since~$R>u>0$, the lower bound for~$Y$ exceeds one for all sufficiently large~$N$. Let~$\omega_\Phi$ denote the modulus of continuity of~$\Phi$ on~$[0,r_++1]^3$. By the preceding estimates,
\begin{align}
 &\left|\E\!\left[Y\ind_G\big(\Phi(x_N,R,R^X)-\Phi(R,R,R)\big)\right]\right|\notag\\
 &\qquad\le \omega_\Phi\left(\frac{\log L+C_\delta}{L}\right)\E[Y]
 +2\|\Phi\|_\infty\E[S\ind_E-Y]\longrightarrow0\,.
\end{align}
Applying~\eqref{intresult} with~$\psi(r)=\Phi(r,r,r)$, we obtain
\begin{equation}
 \lim_N \E[Y\ind_G\Phi(x_N,R,R^X)]
 =(1-2\delta)\mathcal A_{0,\delta}\int_u^v\Phi(r,r,r)\,\dd r\,.
\end{equation}
Finally, by~\eqref{main1} and~\eqref{intresult} with~$\psi=1$,
\begin{align}
 &\limsup_N\left|\E[Y\ind_{E\setminus G}\Phi(x_N,R,R^X)]\right|
 \le\|\Phi\|_\infty\lim_N\big(\E[Y]-\E[Y\ind_G]\big)\notag\\
 &\qquad=\|\Phi\|_\infty\big((r_+-r_-)\mathcal A_0-(v-u)(1-2\delta)\mathcal A_{0,\delta}\big)\,.
\end{align}
Letting~$\delta\downarrow0$, $u\downarrow r_-$, and~$v\uparrow r_+$ proves~\eqref{main2}.
\end{proof}

\subsubsection*{The probability of a close approach}
In~\eqref{eq:sp-count}, we counted a pair twice if both particles were observed. To compute the probability of a close approach, we count each relevant pair only once. Put
\begin{align}
 J&=\binom{k}{2}+k(N-k)=kN-\frac{k(k+1)}2\,,\notag\\
 C_1&=\pi\int_{\R^9}|v-w| f_0(x,v)f_0(x,w)\,\dd x\,\dd v\,\dd w\,,\qquad
 C_2=\frac{4\pi}3\int_{\R^3}\rho_0(x)^2\,\dd x\,.\label{C1}
\end{align}
Both constants are strictly positive. The second comes from the two half balls in~\eqref{eq:sp-tube}.

\begin{proposition}\label{prob}
Under~\eqref{hyp},
\begin{equation}\label{PE}
 \Prob(E)=J h^3D^2\big(C_1+C_2D+o(1)\big)\,.
\end{equation}
If $E^X$ is the event that exactly one relevant pair has $d_e^X\le D$, then
\begin{equation}\label{act}
 \Prob(E^X\setminus E)=o(HD^2)\,,\qquad \E[S\ind_{E^X\setminus E}]\longrightarrow0\,.
\end{equation}
\end{proposition}

\begin{proof}
On~$\{d_{ij}\le z\}$, we have~$|x_i-x_j|\le(2V+z)h$. Replacing~$f_0(x_i,v_i)$ by~$f_0(x_j,v_i)$ and using~\eqref{eq:sp-tube}, we obtain, uniformly for~$0<z\le2$,
\begin{align}
 \Prob(d_{ij}\le z)
 &=h^3\int_{\R^9}f_0(x,v)f_0(x,w)
 \left(\pi z^2|v-w|+\frac{4\pi}3z^3\right)\,\dd x\,\dd v\,\dd w
    +O(h^4 z^2)\notag\\
 &=h^3z^2(C_1+C_2z+O(h))\,.\label{freeprob}
\end{align}
The union bound gives the upper estimate in~\eqref{PE}. For the lower bound, we fix $0<\epsilon<1/4$ and restrict the prescribed phases by
\begin{equation}
 \epsilon D\le d_{ij}\le(1-\epsilon)D\,,\qquad |v_i-v_j|\ge\epsilon\,.
\end{equation}
By~\eqref{eq:sp-tube}, the two intervals of distances we have excluded have total probability at most~$C\epsilon h^3D^2$. For the restriction on the relative velocity, we use
\begin{equation}
 \Prob(d_{ij}\le D,\ |v_i-v_j|<\epsilon)
 \le Ch^3D^2\int_0^\epsilon (b+D)b^2\,\dd b
 \le Ch^3D^2(\epsilon^4+D\epsilon^3)\,.
\end{equation}
We impose no restriction on the minimizing time, which may be either endpoint of the window.

For the prescribed phases, we can apply~\eqref{cond} of Lemma~\ref{le:global}, since
\begin{equation}
 \frac1L\log\frac{D}{gL_g^2}
 \longrightarrow 1-\sigma-\frac{\nu_+}{2}
 =\frac{r_+-r_-}{2}>0\,,\qquad d_{ij}q_{ij}^2\ge\epsilon^3 D\,.
\end{equation}
For~$N$ sufficiently large, on~$\mathcal D_N$, we have~$d_{ij}^X\le(1+C/L_g)(1-\epsilon)D<D$. If~$d_f>4D$ for every other relevant pair, then~$d_f^X>D$ for all such pairs by~\eqref{uniform} and the separation of the nonlocal pairs. Hence, by~\eqref{cond} and~\eqref{compete}, the conditional probability that~$ij$ is the unique pair in the definition of~$E$ is at least~$1-o_\epsilon(1)$. Summing over the disjoint events corresponding to the~$J$ choices of~$ij$, we obtain
\begin{equation}
 \Prob(E)\ge J h^3D^2\big(C_1+C_2D-C\epsilon-o_\epsilon(1)\big)\,.
\end{equation}
Letting $\epsilon\downarrow0$ proves~\eqref{PE}, even when $HD^2=o(L^{-2})$. In this case, an error of order~$o(L^{-2})$ in the unconditional probability could be larger than the main term.

On~$\mathcal D_N$, by~\eqref{uniform}, the conditions~$d_e\le D$ and~$d_e^X\le D$ are equivalent for a local pair unless~$d_e$ belongs to the interval
\begin{equation}
 \left[\frac{D}{1+C/L_g},\frac{D}{1-C/L_g}\right]\,.
\end{equation}
For nonlocal pairs, both distances exceed~$D$. By the difference of tube volumes and Lemma~\ref{le:global},
\begin{equation}
 \Prob(E^X\setminus E)\le C(hL_g^5+N^{-10})+\frac{CJh^3D^2}{L_g}=o(L^{-2})\,.
\end{equation}
This proves~$\Prob(E^X\setminus E)=o(HD^2)$ when~$D<1$. For~$D=1$, $H$ can be much smaller than~$L^{-2}$. We use the components defined by contacts at distance~$U=h\vee N^{-1/2}$ on~$\mathcal G_N$ in the proof of~\eqref{eq:tag-speeds}. By~\eqref{Zp},~\eqref{eq:choice-zeta} and the spatial counts,
\begin{equation}
 \Prob(\mathcal G_N^c)\le C N^{-D_0}+N^{-2p\zeta}\E[Z^p]\le C N^{-D_0}+C_p N^{-1-2p\zeta}=o(H)\,.
\end{equation}
Indeed, $H\ge Nh^3=N^{1-3\sigma+o(1)}$, $D_0>2(1+\sigma)$, and~$1+2p\zeta>1+\sigma>3\sigma-1$. By~\eqref{eq:tag-component} and~$Z_{\mathcal C}\ge1$ whenever it is positive,
\begin{equation}
 \ind_{\mathcal G_N}\sum_{\mathcal C:\,Z_{\mathcal C}>0}\#\mathcal C
 \le C\sum_{\mathcal C:\,Z_{\mathcal C}>0}Z_{\mathcal C}\le CZ\,.
\end{equation}
By exchangeability, the probability that~$\mathcal G_N$ occurs and some observed label belongs to one of these components is at most
\begin{equation}
 \frac{Ck}N\E[Z]\le\frac{Ck}{N^2}=\frac{CH}{(Nh)^3}=o(H)\,.
\end{equation}
If a relevant pair~$ij$ reaches distance~$h$, then both particles belong to the same component, since~$h\le U$. It remains to consider components with~$Z_{\mathcal C}=0$. By~\eqref{eq:tag-component}, both the number of particles in such a component and their speeds are bounded by a constant~$C_*$. Hence, $|x_i-x_j|\le(1+2C_*)h$. By independence,
\begin{align}
 &\sum_{i\le k}\sum_{j\ne i}\sum_{\ell\ne i,j}
 \Prob\big(|x_i-x_j|\le(1+2C_*)h,\\,,
 \min\{|x_i-x_\ell|,|x_j-x_\ell|\}\le(2+2C_*)h\big)\notag\\
 &\qquad\le CkN^2h^6=CHn=o(H)\,.
\end{align}
Outside the union of these events, every other particle in the component stays at distance at least~$2h$ from both~$i$ and~$j$. Let~$t_*$ be the first time at which~$|X_i-X_j|\le h$. Up to time~$t_*$, the contribution of the particles in the component to each velocity increment is bounded by~$C_*h/(Nh^2)$. For the particles outside the component, we use~\eqref{outside}. Thus,
\begin{align}
 \max_{\ell=i,j}\sup_{t\le t_*}|V_\ell(t)-v_\ell|&\le \frac{C_*h}{Nh^2}+ChL\le C(g+hL)\,,\notag\\
 d_{ij}&\le \frac{|X_i(t_*)-X_j(t_*)|}h
 +\frac1h\sum_{\ell=i,j}\int_0^{t_*}|V_\ell(t)-v_\ell|\,\dd t\le 1+C(g+hL)\,.
\end{align}
This includes~$t_*=0$. By~\eqref{freeprob} and~\eqref{PE} at~$D=1$,
\begin{equation}
 \Prob(E^X)\le J h^3(C_1+C_2+O(g+hL))+o(H)=\Prob(E)+o(H)\,.
\end{equation}
Since~$E\subset E^X$,~\eqref{main1} gives
\begin{equation}
 \E[S\ind_{E^X\setminus E}]
 \le \E[|S\ind_{E^c}-\nu_+\mathcal A_0|]+\nu_+\mathcal A_0\Prob(E^X\setminus E)\longrightarrow0\,.
\end{equation}
This proves~\eqref{act}. Since~$E\subset E^X$ and~$J\asymp kN$, we can replace~$E$ by~$E^X$ in~\eqref{PE} and in the limit of~$\E[S\ind_E]$ given by~\eqref{main1}.
\end{proof}

For~$k=N$ and~$h=N^{-1/2}$, $H=N^{1/2}$ and~$hD=N^{-3/4}/L$. Thus,
\begin{equation}
 \Prob(E^X)\sim\frac{C_1}{2L^2}\,,\qquad
 \frac{\E[S_N\ind_{E^X}]}{\E[S_N]}\longrightarrow\frac12\,.
\end{equation}
We will see that~$\Prob(E_N)\sim2/L$. Thus, although~$E^X$ and~$E_N$ each account for half the expectation to leading order, we have~$\Prob(E^X)=o(\Prob(E_N))$.

\subsection{The probability of exceeding the mean}\label{sub:threshold}

We now estimate the probability that the normalized sample mean square exceeds its limit in probability by a fixed positive amount. To do so, we distinguish pairs according to the impulse that the two particles exert on one another.

For each pair, let
\begin{equation}\label{eq:actual-term}
 T_e^X=\frac{Nm_e}{khL}\left|\frac1N\int_0^h K(X_i(t)-X_j(t))\,\dd t\right|^2
 =\frac{m_e}{HL}\left|\int_0^1 K(P_e(u))\,\dd u\right|^2\,.
\end{equation}
Here, we used~$Ng^2/(kh)=1/H$. For~$a>0$, write~$F_{N,k}(a)$ for the event that exactly one relevant pair satisfies~$T_e^X>a$.

\begin{proposition}\label{prop:threshold}
Under~\eqref{hyp}, suppose in addition that~$HL\to\infty$. Let~$t_N\to a>0$ be deterministic and set~$E_{N,k}^*=\{S>\nu\mathcal A_0+t_N\}$. Then
\begin{align}
 L\Prob(E_{N,k}^*)&\longrightarrow\frac{\mathcal A_0}a\,,\label{eq:threshold-p}\\
 L\Prob(E_{N,k}^*\triangle F_{N,k}(a))&\longrightarrow0\,,\qquad
 \E[S\ind_{E_{N,k}^*\triangle F_{N,k}(a)}]\longrightarrow0\,.\label{eq:threshold-w}
\end{align}
On~$F_{N,k}(a)$, define~$Y_F$ as in~\eqref{defR} using the pair selected by~$F_{N,k}(a)$, and set~$Y_F=0$ elsewhere. Then
\begin{equation}\label{eq:threshold-y}
 \E[S\ind_{F_{N,k}(a)}-Y_F]\longrightarrow0\,,\qquad
 \E[Y_F]\longrightarrow r_+\mathcal A_0\,.
\end{equation}
\end{proposition}

Since~$H=N^{\nu+o(1)}$, we necessarily have~$\nu\ge0$ and~$\alpha\ge3\sigma-1>0$. In particular, $r_-=0$ and
\begin{equation}
 \E[S]-\nu\mathcal A_0\longrightarrow (2(1-\sigma)-\nu)\mathcal A_0=r_+\mathcal A_0>0\,.
\end{equation}
Taking~$t_N=\E[S]-\nu\mathcal A_0$, we obtain
\begin{equation}\label{eq:above-mean}
 \Prob(S_{N,k}>\E[S_{N,k}])\sim\frac1{(1+\sigma-\alpha)L}\,.
\end{equation}
For~$k=N$ and~$h=N^{-1/2}$, this gives~$2/L$. In this case, $T_e^X>\mathcal A_0/2$ amounts to
\begin{equation}\label{eq:actual-criterion}
 \left|\frac1N\int_0^h K(X_i(t)-X_j(t))\,\dd t\right|>\frac12\sqrt{\mathcal A_0 hL}\,.
\end{equation}
In view of~\eqref{eq:threshold-y}, each endpoint contributes one quarter of the total expectation to leading order.

\begin{proof}
\emph{The tail of one free impulse.}
In this proof, we take~$R_{\rm loc}=\Lambda$, where~$\Lambda$ is arbitrarily large but fixed. Since~$d_e\le D$ implies~$|z_e|\le 2V+1$ and the condition~$d_e^X\le D$ applies to all relevant pairs, the event~$E$ and the variables~$Y,R,R^X$ in Theorem~\ref{th:one} do not depend on~$\Lambda$. We first let~$N\to\infty$ at fixed~$\Lambda$. Recall that~$J_e,J_e^+$ are the integrals of~$K(p_e)$ and~$|K(p_e)|$ over~$[0,1]$, respectively, set equal to zero for~$|x_i-x_j|>\Lambda h$. With~$\Prob_i$ denoting probability conditionally on the initial phase of~$i$, we claim that
\begin{equation}\label{eq:free-tail}
 \Prob_i((J_e^+)^2>y)\le\frac{C_\Lambda h^3}{1+y}\quad(y\ge0)\,,\qquad
 \lim_{\substack{h\downarrow0\\y\to\infty}}\frac y{h^3}\Prob(|J_e|^2>y)=\mathcal A_0\,.
\end{equation}
For~$y\ge1$ and~$b=|a_e|>0$, we obtain from~\eqref{line}
\begin{equation}
 J_e^+\le C\min\{d_e^{-2},(bd_e)^{-1}\}\,,\qquad
 J_e^+>\sqrt y\ \Longrightarrow\ d_e\le C\min\{y^{-1/4},y^{-1/2}/b\}=: D_y(b)\,.
\end{equation}
Since~$\Prob_i(b=0)=0$, it remains to integrate over~$0<b\le2V$. For the cylinder and the two half balls in~\eqref{eq:sp-tube}, respectively, we use
\begin{align}
 \int_0^u b^3 D_y(b)^2\,\dd b&\le Cu^2/y\qquad(0<u\le2V)\,,\notag\\
 \int_0^{2V} b^2 D_y(b)^3\,\dd b
 &\le C y^{-3/4}\int_0^{y^{-1/4}} b^2\,\dd b+
 C y^{-3/2}\int_{y^{-1/4}}^{2V+1}\frac{\dd b}b
 \le C y^{-3/2}(1+\log y)\,.
\end{align}
Taking~$u=2V$ and multiplying by~$Ch^3$, we obtain the first bound in~\eqref{eq:free-tail} for~$y\ge1$. For~$0\le y<1$, we use~$\Prob_i(|x_i-x_j|\le\Lambda h)\le C_\Lambda h^3$.

For the second assertion, fix~$0<\delta<1/4$. After multiplication by~$y/h^3$, the half balls contribute~$o(1)$, the cylinder with~$b<\delta$ contributes~$O(\delta^2)$, and the two parts of the cylinder with~$u_e\notin(\delta,1-\delta)$ contribute~$O(\delta)$. For~$b\ge\delta$ and~$\delta<u_e<1-\delta$, we have~$bd_e|J_e|=2+O_\delta(d_e)$ for local pairs by~\eqref{intJ}. On~$\{|J_e|^2>y\}$, we also have~$d_e\le C_\delta/\sqrt y$. Hence, for~$y$ sufficiently large,
\begin{equation}
 \left\{d_e<\frac{2-C_\delta/\sqrt y}{b\sqrt y}\right\}
 \subset\{|J_e|^2>y\}
 \subset\left\{d_e<\frac{2+C_\delta/\sqrt y}{b\sqrt y}\right\}\,.
\end{equation}
Both disks in the plane perpendicular to~$a_e$ lie within the locality cutoff. Replacing~$f_0(x+hz,v)$ by~$f_0(x,v)$ introduces an error of~$O_\delta(h)$ in the coefficient. Integration over the cylinder yields
\begin{align}
 \frac y{h^3}\Prob(|J_e|^2>y)
 &=(1-2\delta)\int_{|v-w|\ge\delta}
 b\frac{4\pi}{b^2}f_0(x,v)f_0(x,w)\,\dd x\,\dd v\,\dd w
 +O(\delta)+o_\delta(1)\,,
\end{align}
where~$b=|v-w|$. Letting~$\delta\downarrow0$ gives~\eqref{eq:free-tail}.

\emph{The sum of the squares of the free impulses.}
Write
\begin{equation}
 T_e=\frac{m_e|J_e|^2}{HL}\,,\qquad T_\Lambda=\sum_e T_e\,.
\end{equation}
In this proof, we sum over the relevant unordered pairs. For fixed~$t>0$, by~\eqref{eq:free-tail} and~$\sum_e m_e=k(N-1)$,
\begin{equation}\label{eq:maxrate}
 L\sum_e\Prob(T_e>t)=\frac{h^3}{tH}\sum_e m_e(\mathcal A_0+o(1))\longrightarrow\frac{\mathcal A_0}t\,.
\end{equation}
If~$e$ and~$f$ are disjoint, then~$T_e$ and~$T_f$ are independent. If the pairs share a label, then the two variables are independent conditionally on the initial phase of the common particle. In either case, by~\eqref{eq:free-tail},
\begin{equation}\label{eq:two-large}
 \sum_{e\ne f}\Prob(T_e>t,T_f>t)
 \le C_\Lambda(kN)^2\left(\frac{h^3}{tHL}\right)^2
 \le \frac{C_\Lambda}{t^2L^2}\,.
\end{equation}
Consequently, by the first two Bonferroni inequalities, $L\Prob(\max_e T_e>t)\to\mathcal A_0/t$.

For~$0<\epsilon<1$, let~$T_e^\epsilon=T_e\ind_{\{T_e\le\epsilon\}}$. With~$U=|J_e|^2$, integration of~\eqref{eq:free-tail} gives, jointly as~$M\to\infty$ and~$h\downarrow0$,
\begin{align}
 \E[U\ind_{\{U\le M\}}]
 &=\int_0^M\Prob(U>y)\,\dd y-M\Prob(U>M)
 =h^3(\mathcal A_0+o(1))\log M\,,\notag\\
 \E_i[U\ind_{\{U\le M\}}]&\le C_\Lambda h^3(1+\log M)\,,\qquad
 \E_i[U^2\ind_{\{U\le M\}}]\le C_\Lambda h^3 M\,.
\end{align}
To obtain the equivalent in the first line, we split the integral at a large fixed number and apply the second assertion of~\eqref{eq:free-tail} above it. For~$M=\epsilon HL/m_e$, we have~$\log M/L\to\nu$ for either value of~$m_e$. To estimate the variance, we sum the second moments over the individual pairs and the covariances over distinct pairs sharing a label. There are at most~$CkN^2$ ordered choices of the latter, since there are at most~$kN$ choices of the first pair and~$2N$ of the second. Conditioning on the common initial phase as in~\eqref{eq:two-large}, we obtain
\begin{align}
 \E\!\left[\sum_e T_e^\epsilon\right]
 &=\frac{h^3}{HL}\sum_e m_e(\mathcal A_0+o(1))\log\frac{\epsilon HL}{m_e}
 \longrightarrow\nu\mathcal A_0\,,\notag\\
 \operatorname{Var}\left(\sum_e T_e^\epsilon\right)
 &\le\sum_e\E[(T_e^\epsilon)^2]
 +\sum_{\substack{e\ne f\\ e\cap f\ne\varnothing}}\E[T_e^\epsilon T_f^\epsilon]\notag\\
 &\le C_\Lambda\frac{kNh^3\epsilon}{HL}
 + C_\Lambda kN^2\left(\frac{h^3(1+\log(HL))}{HL}\right)^2
 \le C_\Lambda\left(\frac\epsilon L+\frac1k\right)\,.
\end{align}

Fix~$0<\eta<t/2$ and~$\epsilon<t-\eta$. Outside the event that two terms exceed~$\epsilon$ or that the truncated sum differs from~$\nu\mathcal A_0$ by more than~$\eta$, we have
\begin{equation}
 \{\max_e T_e>t+\eta\}\subset\{T_\Lambda>\nu\mathcal A_0+t\}
 \subset\{\max_e T_e>t-\eta\}\,.
\end{equation}
By~\eqref{eq:two-large} and Chebyshev's inequality, the probability of the exceptional set is at most
\begin{equation}
 \frac{C_\Lambda}{\epsilon^2 L^2}
 +\frac{C_\Lambda}{\eta^2}\left(\frac\epsilon L+\frac1k\right)
\end{equation}
for all sufficiently large~$N$, since the mean of the truncated sum differs from~$\nu\mathcal A_0$ by at most~$\eta/2$. As~$L/k\to0$, we obtain
\begin{align}
 &\limsup_N L\Prob\big(\{T_\Lambda>\nu\mathcal A_0+t\}\triangle\{\max_e T_e>t\}\big)\notag\\
 &\qquad\le C_\Lambda\epsilon/\eta^2+
 \mathcal A_0\big((t-\eta)^{-1}-(t+\eta)^{-1}\big)\,.
\end{align}
Letting~$\epsilon\downarrow0$ and then~$\eta\downarrow0$ gives zero for every fixed~$t>0$.

\emph{Comparison of the two sums of squares.}
We claim that, for every~$\eta>0$,
\begin{equation}\label{eq:root-compare}
 \limsup_N L\Prob\left(\left|\sqrt S-\sqrt{T_\Lambda}\right|>\eta\right)
 \le\frac{C}{\Lambda\eta^2}
\end{equation}
with~$C$ independent of~$\Lambda$. We use the permutation-invariant event~$\mathcal D_N$ of Lemma~\ref{le:global}. Its complement has probability~$o_\Lambda(1/L)$. On~$\mathcal D_N$, $J_e^+\le C_\Lambda/g$ by~\eqref{nodanger}, and the number of local neighbors is bounded. By~\eqref{eq:free-tail},
\begin{align}
 \E\left[\ind_{\mathcal D_N}\sum_i\left(g\sum_{j\ne i}J_{ij}^+\right)^2\right]
 &\le C_\Lambda N^2g^2h^3\int_0^{C_\Lambda/g^2}\frac{\dd y}{1+y}
 \le C_\Lambda hL\,.\label{eq:sum-free}
\end{align}

We next estimate the contribution of the nonlocal pairs along the Vlasov characteristics. At each~$u$, conditionally on the initial phase of particle~$i$, the terms in the sum defining~$F_i(u)$ are independent. Hence,
\begin{align}
 |\E_i F_i(u)|&\le Ch/N+Ch\int_{|z|\le(\Lambda+2V)h}|z|^{-2}\,\dd z
 \le C(h/N+\Lambda h^2)\,,\notag\\
 \E_i|F_i(u)-\E_i F_i(u)|^2
 &\le \frac{Ch^2}N\int_{|z|\ge \Lambda h/2}|z|^{-4}\,\dd z\le\frac{Ch}{N\Lambda}\,.
\end{align}
Indeed, the first integral bounds the omitted sources and the second uses the separation of the remaining ones. In both integrals, we used the bound on~$\rho_{hu}$. By Jensen's inequality, with~$f_i^*=\int_0^1|F_i(u)|\,\dd u$,
\begin{equation}\label{eq:far-lambda}
 \E\sum_i(f_i^*)^2\le C h/\Lambda+CN(h/N+\Lambda h^2)^2
 \le C h/\Lambda+o_\Lambda(h)\,,
\end{equation}
since~$Nh^3\to0$. Here and below, $o_\Lambda$ refers to a limit at fixed~$\Lambda$.

For~$b_i=\sup_{0\le u\le1}|B_i(u)|$, on~$\mathcal D_N$, we obtain from the mean value theorem for the nonlocal pairs
\begin{align}
 \|F_i^X-F_i\|_\infty&\le C\sum_{j\ne i}M_{ij}(b_i+b_j)\,,\qquad
 M_{ij}=\frac{h^2\ind_{\{|x_i-x_j|>\Lambda h\}}}{N|x_i-x_j|^3}\,,\notag\\
 \sum_i\|F_i^X-F_i\|_\infty^2
 &\le C_\Lambda g\sum_{i\ne j}M_{ij}(b_i^2+b_j^2)
 \le C_\Lambda g^2\sum_i b_i^2\,.
\end{align}
We used~$|\Delta x_i(hu)|\le hb_i$, symmetry, and the row sum bound~\eqref{nonloc}. On~$\mathcal D_N$, we have
\begin{equation}
 b_i\le Cg\sum_{j\ne i}J_{ij}^++f_i^*+\|F_i^X-F_i\|_\infty\,,
\end{equation}
so that, by~\eqref{eq:sum-free} and~\eqref{eq:far-lambda},
\begin{equation}
 \E\left[\ind_{\mathcal D_N}\sum_i b_i^2\right]
 \le C_\Lambda hL+C_\Lambda g^2\E\left[\ind_{\mathcal D_N}\sum_i b_i^2\right]\,.
\end{equation}
Since~$g\to0$ at fixed~$\Lambda$, we have~$C_\Lambda g^2\le 1/2$ for~$N$ sufficiently large. Moving the last term to the left, we obtain~$\E[\ind_{\mathcal D_N}\sum_i b_i^2]\le C_\Lambda hL$. Thus, by~\eqref{uniform},
\begin{align}
 \left|B_i(1)-g\sum_{j\ne i}J_{ij}\right|
 &\le\frac{C_\Lambda g}{L}\sum_{j\ne i}J_{ij}^++f_i^*+\|F_i^X-F_i\|_\infty
 \qquad\text{on }\mathcal D_N\,,\notag\\
 \E\left[\ind_{\mathcal D_N}\sum_i\left|B_i(1)-g\sum_{j\ne i}J_{ij}\right|^2\right]
 &\le C_\Lambda h/L+C h/\Lambda+o_\Lambda(h)+C_\Lambda g^2hL\notag\\
 &\le C h/\Lambda+o_\Lambda(h)\,.
\end{align}
By exchangeability, restricting the sum to~$i\le k$ multiplies the last expectation by~$k/N$. Put~$S_\Lambda=(HL)^{-1}\sum_{i\le k}|\sum_{j\ne i}J_{ij}|^2$. Expanding the square, we obtain
\begin{equation}
 S_\Lambda-T_\Lambda
 =\frac1{HL}\sum_{i\le k}\sum_{\substack{j,\ell\ne i\\j\ne\ell}}J_{ij}\cdot J_{i\ell}\,.
\end{equation}
For the difference of the two norms, we use the reverse triangle inequality. For the cross terms, we condition on the initial phase of particle~$i$. This gives
\begin{align}
 \E\left[\ind_{\mathcal D_N}|\sqrt S-\sqrt{S_\Lambda}|^2\right]
 &\le\frac{N}{khL}\frac kN\left(Ch/\Lambda+o_\Lambda(h)\right)\,,\notag\\
 \E|S_\Lambda-T_\Lambda|
 &\le\frac1{HL}\sum_{i\le k}\sum_{\substack{j,\ell\ne i\\j\ne\ell}}
 \E[J_{ij}^+J_{i\ell}^+]\le C_\Lambda\frac{kN^2 h^6}{HL}
 =o_\Lambda(1/L)\,.
\end{align}
Indeed, $\E_i J_{ij}^+\le C_\Lambda h^3$ by~\eqref{eq:free-tail}. Since~$|\sqrt{S_\Lambda}-\sqrt{T_\Lambda}|^2\le|S_\Lambda-T_\Lambda|$, Markov's inequality proves~\eqref{eq:root-compare}.

\emph{Identification of the pair.}
Let~$0<\delta<a/2$. For~$N$ sufficiently large, $|t_N-a|<\delta/2$. Independently of~$\Lambda$, we choose~$\eta>0$ so that
\begin{equation}
 2\eta\sqrt{\nu\mathcal A_0+a+\delta}+\eta^2<\delta/2\,.
\end{equation}
Then, on~$\{|\sqrt S-\sqrt{T_\Lambda}|\le\eta\}$, we have
\begin{equation}
 \{T_\Lambda>\nu\mathcal A_0+a+\delta\}\subset E_{N,k}^*
 \subset\{T_\Lambda>\nu\mathcal A_0+a-\delta\}\,.
\end{equation}
For fixed~$t>0$ and~$N$ sufficiently large, the event~$\{\max_e T_e>t\}$ does not depend on the choice of~$\Lambda>4V+8$. Indeed, for~$|x_i-x_j|>\Lambda h$, we have~$\min_{0\le u\le1}|p_e(u)|\ge\Lambda-2V$. Even if we omit the cutoff in~$J_e$, we thus have~$T_e\le 2(\Lambda-2V)^{-4}/(HL)<t$. The comparison with the maximum, applied at~$a\pm\delta$, yields
\begin{align}
 \limsup_N L\Prob(E_{N,k}^*\triangle\{\max_e T_e>a\})
 &\le \frac{C}{\Lambda\eta^2}
  +\mathcal A_0\left(\frac1{a-\delta}-\frac1{a+\delta}\right)\,.
\end{align}
Letting~$\Lambda\to\infty$ and then~$\delta\downarrow0$ gives zero. This proves~\eqref{eq:threshold-p} by~\eqref{eq:maxrate}--\eqref{eq:two-large}.

We again fix~$\Lambda$. On~$\mathcal D_N$, nonlocal pairs have~$T_e^X\le C_\Lambda/(HL)$, while for local pairs, by~\eqref{uniform},
\begin{equation}
 |\sqrt{T_e^X}-\sqrt{T_e}|
 \le\frac{C_\Lambda J_e^+}{L\sqrt{HL}}\,.
\end{equation}
For fixed~$\delta>0$, a union bound and~\eqref{eq:free-tail} give
\begin{equation}
 \Prob\left(\max_{e:\,m_e>0}\frac{C_\Lambda J_e^+}{L\sqrt{HL}}>\delta\right)
 \le\frac{C'_\Lambda kNh^3}{\delta^2HL^3}=\frac{C'_\Lambda}{\delta^2 L^3}\,.
\end{equation}
For~$0<\delta<\sqrt a/2$, the probability of two free terms exceeding~$(\sqrt a-\delta)^2$ is~$O_{\Lambda,\delta}(L^{-2})$ by~\eqref{eq:two-large}. Consequently,
\begin{align}
 \limsup_N L\Prob\big(F_{N,k}(a)\triangle\{\max_e T_e>a\}\big)
 &\le\mathcal A_0\left((\sqrt a-\delta)^{-2}-(\sqrt a+\delta)^{-2}\right)\,.
\end{align}
Letting~$\delta\downarrow0$ proves the probability assertion of~\eqref{eq:threshold-w}.

\emph{Comparison in expectation.}
Fix~$0<u<v<r_+$ and~$0<\delta<1/4$. We denote by~$G'_e$ the subset of~$G_e$ on which
\begin{equation}
 J_f^+\le \tfrac14\sqrt{aHL}\qquad\text{for every other relevant pair }f\,.
\end{equation}
For phases satisfying~\eqref{interior}, each pair~$f\ne e$ has at least one particle whose phase has not been prescribed. Hence, by~\eqref{eq:free-tail},
\begin{equation}
 \Prob_{ij}(G_e\setminus G'_e)
 \le\sum_{\substack{f\ne e\\m_f>0}}\Prob_{ij}\big((J_f^+)^2>aHL/16\big)
 \le\frac{C_\Lambda kNh^3}{aHL}=O_{\Lambda,a}(1/L)\,.
\end{equation}
On~$G'_e$, we have~$T_e^X\ge c_\delta N^u/L\to\infty$ by~\eqref{intJ} and~\eqref{uniform}. For every other relevant local pair, we have
\begin{equation}
 T_f^X\le\frac{2(1+o(1))}{HL}(J_f^+)^2\le (1+o(1))a/8<a\,.
\end{equation}
For nonlocal pairs, $T_f^X\le C_\Lambda/(HL)<a$ for~$N$ sufficiently large. Thus, on~$G'_e$, the unique pair in the definition of~$F_{N,k}(a)$ is~$e$ and~$Y_F=Y$. Moreover, $S\ge Y\ge c_\delta N^u/L$ by~\eqref{Yas}, so~$G'_e\subset E_{N,k}^*$.

Since the additional error in~\eqref{condG} is~$O_{\Lambda,a}(1/L)$ uniformly in the prescribed phases,~\eqref{oneedge} holds with~$G'_e$ in place of~$G_e$. Taking~$\psi=1$ and using~\eqref{eq:sp-count}, we obtain
\begin{align}
 \liminf_N\E[\min\{Y,Y_F\}\ind_{E_{N,k}^*}]
 &\ge\lim_N\sum_e\E[Y\ind_{G'_e}]\notag\\
 &=(1-2\delta)\mathcal A_{0,\delta}(v-u)\,.
\end{align}
Letting~$\delta\downarrow0$, $u\downarrow0$, and~$v\uparrow r_+$ gives the lower bound~$r_+\mathcal A_0$.
By~\eqref{main1}, $\E[S\ind_E]\to r_+\mathcal A_0$. Since~$S\ind_{E^c}\to\nu\mathcal A_0$ in~$L^1$ and~$\Prob(E_{N,k}^*\cup F_{N,k}(a))\to0$, we have
\begin{align}
 \E[S\ind_{E^c\cap(E_{N,k}^*\cup F_{N,k}(a))}]
 &\le\E[|S\ind_{E^c}-\nu\mathcal A_0|]+\nu\mathcal A_0\Prob(E_{N,k}^*\cup F_{N,k}(a))\longrightarrow0\,.
\end{align}
Writing~$F=F_{N,k}(a)$, we have
\begin{align}
 0&\le \max\{S\ind_{E_{N,k}^*\triangle F},\,S\ind_F-Y_F\}\notag\\
 &\le S\ind_{E_{N,k}^*\cup F}-\min\{Y,Y_F\}\ind_{E_{N,k}^*}\notag\\
 &\le S\ind_E+S\ind_{E^c\cap(E_{N,k}^*\cup F)}-\min\{Y,Y_F\}\ind_{E_{N,k}^*}\,.
\end{align}
The expectation of the last expression tends to zero. Since~$Y_F\le S\ind_F$ and~$\E[S\ind_{E^c\cap F}]\to0$, we also have
\begin{equation}
 r_+\mathcal A_0\le\liminf_N\E[Y_F]\le\limsup_N\E[Y_F]\le\lim_N\E[S\ind_E]=r_+\mathcal A_0\,.
\end{equation}
This proves~\eqref{eq:threshold-w} and~\eqref{eq:threshold-y}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:single}]
Take~$k=N$ and~$h=N^{-1/2}$. Then~$\nu=r_+=1/2$, $HL=N^{1/2}L\to\infty$, and~$\E[S]\to\mathcal A_0$. With~$t_N=\E[S]-\mathcal A_0/2$, Proposition~\ref{prop:threshold} gives~\eqref{eq:impulse-prob} and the assertion about the expectation on~$E_N\triangle F_N$, since~$F_N=F_{N,N}(\mathcal A_0/2)$. For the selected pair~$i<j$,
\begin{equation}
 S\ind_{F_N}-Y_F
 =\frac{\ind_{F_N}}{hL}\left(\sum_{\ell\ne i,j}|B_\ell|^2+
 \big||B_i|^2-|B_j|^2\big|\right)\,.
\end{equation}
By~\eqref{eq:threshold-y}, the expectation of the right-hand side tends to zero and~$\E[Y_F]\to\mathcal A_0/2$. For~$\ell=i,j$, we have
\begin{equation}
 0\le\frac{|B_\ell|^2\ind_{F_N}}{hL}-\frac{Y_F}2
 \le S\ind_{F_N}-Y_F\,.
\end{equation}
Taking expectations and using~$N\E[S_N]=hL\E[S]\sim hL\mathcal A_0$, we obtain~\eqref{eq:two-shares}.
\end{proof}

\subsubsection*{Arbitrary sample sizes}

In the proof of Proposition~\ref{prop:threshold}, we used~\eqref{eq:free-tail} to estimate~$\Prob(T_e>a)=\Prob(|J_e|^2>aHL/m_e)$. When~$HL$ stays bounded, the threshold for~$|J_e|^2$ no longer tends to infinity. In particular, we can no longer neglect the contribution of the two half balls in~\eqref{eq:sp-tube}.

For~$y>0$, put
\begin{align}
 \mathcal J(z,v-w)&=\int_0^1 K(z+u(v-w))\,\dd u\,,\qquad
 \dd\gamma=f_0(x,v)f_0(x,w)\,\dd x\,\dd v\,\dd w\,,\notag\\
 \Psi(y)&=y\int_{\R^9}\int_{\R^3}
 \ind_{\{|\mathcal J(z,v-w)|^2>y\}}\,\dd z\,\dd\gamma\,.\label{eq:sample-profile}
\end{align}
We omit the null set of segments through the origin. The same integral occurs in Proposition~\ref{poisson}. Indeed, for~$a=1$ in~\eqref{random}, a point of the Poisson random measure contributes~$2|\mathcal J(z,v-w)|^2$, and the intensity is~$\dd z\,\dd\gamma/2$. Thus, the expected number of contributions greater than~$2y$ is~$\Psi(y)/(2y)$.

By Theorem~\ref{th:one} and~\eqref{masses},
\begin{equation}\label{eq:sample-excess-mean}
 S\pconv\nu_+\mathcal A_0\,,\qquad
 \E[S]-\nu_+\mathcal A_0\longrightarrow a_*=(r_+-r_-)\mathcal A_0>0\,.
\end{equation}
We use~$F_{N,k}(a)$ and~$Y_F$ as in Proposition~\ref{prop:threshold}. In defining~$E_{N,k}^*$, we now subtract~$\nu_+\mathcal A_0$ from~$S$, since~$\nu$ may be negative.
\filbreak
\begin{proposition}\label{prop:all-samples}
Assume~\eqref{hyp}. Then~$\Psi$ is continuous and strictly increasing on~$(0,\infty)$, with
\begin{equation}\label{eq:sample-profile-limits}
 \Psi(y)\sim C_2 y^{1/4}\quad(y\downarrow0)\,,\qquad
 \Psi(y)\longrightarrow\mathcal A_0\quad(y\to\infty)\,,
\end{equation}
where~$C_2$ is given by~\eqref{C1}. Let~$t_N\to a>0$ be deterministic and set
\begin{align}
 E_{N,k}^*&=\{S>\nu_+\mathcal A_0+t_N\}\,,\qquad F=F_{N,k}(a)\,,\notag\\
 p_N(a)&=\frac1{aL}\left[\left(1-\frac kN\right)\Psi(aHL)
                  +\frac{k-1}N\Psi(aHL/2)\right]\,.\label{eq:sample-probability}
\end{align}
Then
\begin{align}
 \Prob(E_{N,k}^*)&\sim\Prob(F)\sim p_N(a)\,,\qquad
 \Prob(E_{N,k}^*\triangle F)=o(p_N(a))\,,\label{eq:sample-events}\\
 \E[S\ind_{E_{N,k}^*\triangle F}]&\longrightarrow0\,,\qquad
 \E[S\ind_F-Y_F]\longrightarrow0\,,\qquad \E[Y_F]\longrightarrow a_*\,.\label{eq:sample-weighted}
\end{align}
\end{proposition}

Taking~$t_N=\E[S]-\nu_+\mathcal A_0$ in~\eqref{eq:sample-events}, we obtain
\begin{equation}\label{eq:sample-mean-probability}
 \Prob(S_{N,k}>\E[S_{N,k}])\sim p_N(a_*)\,.
\end{equation}
If~$HL\to\infty$, then~$\nu\ge0$ and~$a_*=(1+\sigma-\alpha)\mathcal A_0$, so we recover~\eqref{eq:above-mean}. Conversely, if~$HL$ does not tend to infinity, we pass to a subsequence along which~$HL\to c<\infty$. If~$c>0$, then~$\nu=0$ and strict monotonicity gives
\begin{equation}
 \limsup_N Lp_N(a_*)\le\frac{\Psi(a_*c)}{a_*}<\frac{\mathcal A_0}{a_*}=\frac1{1+\sigma-\alpha}\,.
\end{equation}
If~$c=0$, then, by~\eqref{eq:sample-profile-limits},
\begin{equation}\label{eq:sample-small}
 p_N(a_*)\sim C_2 a_*^{-3/4}\frac{(HL)^{1/4}}{L}
 \left(1-\frac kN+2^{-1/4}\frac{k-1}{N}\right)=o(1/L)\,.
\end{equation}
This proves the necessity of the condition in~\eqref{eq:sample-exceed-intro}. For~$k=N$, the transition occurs at~$h\asymp N^{-2/3}L^{-1/3}$, whereas the change in the limiting distribution in Proposition~\ref{poisson} occurs at the longer scale~$N^{-2/3}$.

\begin{proof}[Proof of Proposition~\ref{prop:all-samples}]
\emph{The impulse over a finite segment.}
Fix a unit vector~$e_1$. For~$b\ge0$, write
\begin{equation}
 \mathcal V_b(y)=\big|\{z\in\R^3:|\mathcal J(z,b e_1)|^2>y\}\big|\,.
\end{equation}
By rotation invariance, $\Psi(y)=y\int \mathcal V_{|v-w|}(y)\,\dd\gamma$. Homogeneity gives
\begin{equation}\label{eq:sample-volume-scaling}
 \mathcal V_b(y)=y^{-3/4}\mathcal V_{b y^{1/4}}(1)\,,\qquad \mathcal V_0(1)=4\pi/3\,.
\end{equation}
If~$|z|>b+y^{-1/4}$, then~$|\mathcal J(z,be_1)|\le(|z|-b)^{-2}<\sqrt y$. As~$b\downarrow0$, the indicator at level one tends almost everywhere to~$\ind_{\{|z|<1\}}$. Dominated convergence in~\eqref{eq:sample-volume-scaling} gives the first assertion of~\eqref{eq:sample-profile-limits}.

For~$b>0$, write~$z=\ell e_1+d\omega$ with~$d>0$, $\omega\perp e_1$, and~$|\omega|=1$. We set~$s=|z|$ and~$t=|z+be_1|$ and denote by~$\chi$ the angle between~$z$ and~$z+be_1$. Integrating the two components gives
\begin{align}
 \mathcal J(z,be_1)&=\frac{\omega}{bd}\left(\frac{\ell+b}{t}-\frac{\ell}{s}\right)
 +\frac{e_1}b\left(\frac1s-\frac1t\right)\,,\notag\\
 |\mathcal J(z,be_1)|^2&=\frac{2(1-\cos\chi)}{b^2d^2}
 =\frac{2}{s^2t^2(1+\cos\chi)}
 =\frac4{st((s+t)^2-b^2)}\,.\label{eq:sample-line-integral}
\end{align}
Here, we used~$st\sin\chi=bd$ and~$2st(1+\cos\chi)=(s+t)^2-b^2$. Set~$\mu=(s+t)/b>1$, $\xi=(s-t)/b\in(-1,1)$. Since~$|\partial(s,t)/\partial(\ell,d)|=bd/(st)$, integration in the angle gives
\begin{equation}
 2\pi d\,\dd d\,\dd\ell=\frac{2\pi st}b\,\dd s\,\dd t
 =\frac{\pi b^3}4(\mu^2-\xi^2)\,\dd\mu\,\dd\xi\,.
\end{equation}
With~$\tau=\mu^2-1$ and~$A=1-\xi^2$, the inequality in the definition of~$\mathcal V_b(y)$ becomes
\begin{equation}
 \tau(\tau+A)<\frac{16}{b^4 y}\,.
\end{equation}
In particular, for each~$\xi$, equality holds for just one~$\tau>0$. Hence, the level sets of~$|\mathcal J(\cdot,be_1)|^2$ at positive levels have measure zero. Substituting~$r=b^4y \tau(\tau+A)/16$ gives
\begin{align}
 \mathcal V_b(y)&=\frac{\pi b^3}8\int_{-1}^1\int_{\{\tau>0:\,\tau(\tau+A)<16/(b^4y)\}}
              \frac{A+\tau}{\sqrt{1+\tau}}\,\dd\tau\,\dd\xi\,,\notag\\
 \frac{by}{4\pi}\mathcal V_b(y)&=\frac12\int_{-1}^1\int_0^1
 \frac{A+\tau}{(A+2\tau)\sqrt{1+\tau}}\,\dd r\,\dd\xi\,,\qquad
 \tau=\frac{\sqrt{A^2+64r/(b^4y)}-A}2\,.\label{eq:sample-volume}
\end{align}
For~$|\xi|<1$ and~$r>0$, $\tau$ decreases strictly to zero as~$y\to\infty$. Both~$(A+\tau)/(A+2\tau)$ and~$(1+\tau)^{-1/2}$ therefore increase strictly to one. Their product is continuous in~$y>0$ and bounded by one. By~\eqref{eq:trace}, $4\pi/|v-w|$ is integrable with respect to~$\gamma$, with integral~$\mathcal A_0$. Dominated convergence therefore gives the asserted continuity and limit at infinity, and integration of the strict inequality gives strict monotonicity.

\emph{Reduction to bounded~$HL$.}
We consider an arbitrary subsequence along which~$HL$ has a limit in~$[0,\infty]$. If this limit is infinite, then~$p_N(a)\sim\mathcal A_0/(aL)$, $\nu\ge0$, and~$a_*=(1+\sigma-\alpha)\mathcal A_0$. Thus, all the assertions follow from Proposition~\ref{prop:threshold}. It remains to treat the case of bounded~$HL$. Here, $\nu\le0$ and~$\E[S]\to a_*$ by~\eqref{eq:sample-excess-mean}.

\emph{The distance corresponding to the threshold.}
We choose~$\varrho$ so that an impulse of magnitude~$h/(N\varrho^2)$, taken alone at one observed endpoint, gives~$S=1$. Thus,
\begin{equation}\label{eq:sample-distance}
 \varrho=\left(\frac{h}{kNL}\right)^{1/4}\,,\qquad
 \theta_N=\frac h\varrho=(HL)^{1/4}\longrightarrow\theta<\infty\,,\qquad
 kN\varrho^3=\frac{\theta_N}{L}\,.
\end{equation}
Write~$q_N=kN\varrho^3$. For~$t>0$ and~$\lambda\ge0$, put
\begin{equation}
 I_\lambda(t)=\int \mathcal V_{\lambda|v-w|}(t)\,\dd\gamma\,.
\end{equation}
On compact subsets of~$[0,\infty)\times(0,\infty)$, the integral in~$z$ is over a fixed bounded set, since~$|z|\le 2V\lambda+t^{-1/4}$. As the level sets at positive levels have measure zero, dominated convergence gives joint continuity in~$(\lambda,t)$. For~$\lambda>0$, we have~$\mathcal J(\lambda z,\lambda(v-w))=\lambda^{-2}\mathcal J(z,v-w)$. Changing variables gives
\begin{align}
 I_\lambda(t)&=\frac{\Psi(\lambda^4 t)}{\lambda t}\quad(\lambda>0)\,,\qquad
 I_0(t)=C_2 t^{-3/4}\,,\notag\\
 p_N(t)&=q_N\left[\left(1-\frac kN\right)I_{\theta_N}(t)
                  +\frac{k-1}{2N} I_{\theta_N}(t/2)\right]\,.\label{eq:sample-scaled}
\end{align}
In particular, $p_N(t)\asymp q_N$ locally uniformly in~$t>0$, since the two coefficients sum to at least~$1/4$ for~$N\ge2$.

Let~$\mathcal D_N$ be the event of Lemma~\ref{le:global} with~$R_{\rm loc}$ fixed as in Section~\ref{s:sparse}. With~$L_g=\log(Nh)\sim(1-\sigma)L$, we have
\begin{align}
 \frac{\Prob(\mathcal D_N^c)}{q_N}
 &\le C\frac{h L_g^5+N^{-10}}{q_N}
 \le C\varrho L L_g^5+C N^{-10}(Nh^3)^{-1/4} L^{3/4}=o(1)\,.\label{eq:sample-exception}
\end{align}
Indeed, $\varrho\le(h/(NL))^{1/4}$ and~$\sigma<1$.

\emph{The contribution of distant particles.}
Fix~$B\ge1$ with~$\theta_N\le B$, and let~$V$ bound the Vlasov speeds. On~$\mathcal D_N$, by~\eqref{uniform},
\begin{equation}\label{eq:sample-trajectories}
 \max_i\sup_{0\le t\le h}|V_i(t)|\le V+1\,,\qquad
 \max_i\sup_{0\le t\le h}|X_i(t)-Y_i(t)|\le Ch/L_g^2\,.
\end{equation}
For~$M>4(V+1)B+4$, let~$r_{ij}=|x_i-x_j|$ and set
\begin{align}
 J_{ij}^X&=\int_0^1 K\left(\frac{X_i(hu)-X_j(hu)}\varrho\right)\dd u\,,\notag\\
 W_i&=\sqrt{\frac N{khL}}B_i(1)-\sum_{j\ne i:\,r_{ij}\le M\varrho}J_{ij}^X\,.
\end{align}
Since~$h/(N\varrho^2)=\sqrt{khL/N}$, homogeneity of~$K$ gives~$T_e^X=m_e|J_{ij}^X|^2$. We claim that
\begin{equation}\label{eq:sample-far}
 \limsup_N\frac1{q_N}\E\left[\ind_{\mathcal D_N}\sum_{i\le k}|W_i|^2\right]\le\frac C M
\end{equation}
with~$C$ independent of~$M$. As in the proof of~\eqref{eq:far-lambda}, we first estimate the contribution of the distant particles along the independent characteristics. By the equations of motion, $W_i=\int_0^1 W_i^X(u)\,\dd u$, where
\begin{equation}
 W_i^X(u)=\varrho^2\left(\sum_{j\ne i:\,r_{ij}>M\varrho}K(X_i(hu)-X_j(hu))-N E_{hu}(Y_i(hu))\right)\,.
\end{equation}
We denote by~$W_i^Y(u)$ the expression obtained by replacing~$X$ by~$Y$ in the sum. At time~$hu$, the omitted sources are within~$(M+2VB)\varrho$ of~$Y_i(hu)$, and the remaining ones are at distance at least~$M\varrho/2$. Conditioning on the initial phase of particle~$i$ and using independence and the bound on~$\rho_{hu}$, we obtain
\begin{align}
 |\E_i W_i^Y(u)|&\le C\varrho^2\left(1+N\int_{|z|\le 2M\varrho}|z|^{-2}\,\dd z\right)
 \le C\varrho^2(1+NM\varrho)\,,\notag\\
 \E_i|W_i^Y(u)-\E_i W_i^Y(u)|^2
 &\le CN\varrho^4\int_{|z|\ge M\varrho/2}|z|^{-4}\,\dd z\le CN\varrho^3/M\,.
\end{align}
Since~$N\varrho^3=q_N/k=O(1/L)$, Jensen's inequality gives, for fixed~$M$,
\begin{equation}
 \frac1{q_N}\E\sum_{i\le k}\left|\int_0^1 W_i^Y(u)\,\dd u\right|^2
 \le \frac C M+C\left(\frac\varrho N+M^2 N\varrho^3\right)=\frac C M+o_M(1)\,.
\end{equation}
On~$\mathcal D_N$, both relative positions and the segment joining them lie outside the ball of radius~$r_{ij}/2$ about zero for~$r_{ij}>M\varrho$. Thus, by~\eqref{eq:sample-trajectories},
\begin{equation}
 \|W_i^X-W_i^Y\|_\infty
 \le \frac{Ch\varrho^2}{L_g^2}\sum_{j\ne i:\,r_{ij}>M\varrho}r_{ij}^{-3}\,.
\end{equation}
We estimate the square of the right side under the full product law. With~$C_0$ larger than the initial spatial diameter, the diagonal and off-diagonal terms give
\begin{align}
 \E_i\left[\left(\sum_{j\ne i:\,r_{ij}>M\varrho}r_{ij}^{-3}\right)^2\right]
 &\le CN\int_{M\varrho}^{C_0}\frac{\dd r}{r^4}
 +CN^2\left(\int_{M\varrho}^{C_0}\frac{\dd r}r\right)^2\notag\\
 &\le C\left(\frac{N}{M^3\varrho^3}+N^2L^2\right)\,.
\end{align}
Consequently,
\begin{equation}
 \frac1{q_N}\E\left[\ind_{\mathcal D_N}\sum_{i\le k}\|W_i^X-W_i^Y\|_\infty^2\right]
 \le \frac{C\theta_N^2}{L_g^4}\left(M^{-3}+N\varrho^3L^2\right)=o(1)\,,
\end{equation}
which proves~\eqref{eq:sample-far}.

\emph{The probability of a single large impulse.}
Let~$Z_M$ count the relevant unordered pairs with~$r_{ij}\le M\varrho$. By independence of the initial phases and boundedness of~$\rho_0$,
\begin{equation}\label{eq:sample-two}
 \E[Z_M]\le C_M kN\varrho^3\,,\qquad
 \E[Z_M(Z_M-1)]\le C_M(kN)^2\varrho^6=O_M(q_N^2)\,.
\end{equation}
For two distinct pairs sharing a label, we used independence conditionally on the initial position of the common particle. On~$\mathcal D_N$, every pair with~$r_{ij}>M\varrho$ satisfies
\begin{equation}
 T_e^X\le 2(M-2(V+1)B)^{-4}\,.\label{eq:sample-outside}
\end{equation}
We take~$M$ sufficiently large that the right-hand side is less than~$a/4$. For each fixed~$t\in(a/2,2a)$, we show
\begin{equation}\label{eq:sample-max}
 \Prob\left(\max_e T_e^X>t\right)=p_N(t)+o(q_N)\,.
\end{equation}

Put~$z=(x_i-x_j)/\varrho$ and~$P(u)=z+u\theta_N(v_i-v_j)$. By~\eqref{eq:sample-trajectories} and boundedness of the Vlasov field, on~$\mathcal D_N$,
\begin{equation}
 \sup_{0\le u\le1}\left|\frac{X_i(hu)-X_j(hu)}\varrho-P(u)\right|
 \le C\theta_N(L_g^{-2}+h)=:\epsilon_N\longrightarrow0\,.
\end{equation}
The tube formula~\eqref{eq:sp-tube} gives
\begin{equation}
 \Prob\left(\min_{0\le u\le1}|P(u)|\le\delta\right)
 \le C\varrho^3(B\delta^2+\delta^3)\,.
\end{equation}
On~$\mathcal D_N\cap\{\min_{0\le u\le1}|P(u)|>\delta\}$, for~$\epsilon_N<\delta/2$, the mean value theorem gives
\begin{equation}
 \left|J_{ij}^X-\mathcal J(z,\theta_N(v_i-v_j))\right|
 \le C\epsilon_N\int_0^1\frac{\dd u}{|P(u)|^3}
 \le\frac{C\epsilon_N}{\delta^3}\,.
\end{equation}

For~$m=m_e\in\{1,2\}$, the probability that the free term~$m|\mathcal J(z,\theta_N(v_i-v_j))|^2$ exceeds~$t$ is
\begin{align}
 &\varrho^3\int\ind_{\{m|\mathcal J(z,\theta_N(v-w))|^2>t\}}
 f_0(x+\varrho z,v)f_0(x,w)\,\dd x\,\dd v\,\dd w\,\dd z\notag\\
 &\qquad=\varrho^3\big(I_{\theta_N}(t/m)+O_M(\varrho)\big)\,.
\end{align}
Indeed, on the support of the integrand, $|z|\le 2VB+(m/t)^{1/4}<M$. We may therefore replace~$f_0(x+\varrho z,v)$ by~$f_0(x,v)$ up to an error of~$O_M(\varrho)$ in the integral. There are~$k(N-k)$ pairs with~$m=1$ and~$\binom k2$ with~$m=2$. Thus, the sum of the probabilities is
\begin{align}
 &\varrho^3\left(k(N-k)I_{\theta_N}(t)+\binom k2 I_{\theta_N}(t/2)\right)+O_M(q_N\varrho)\notag\\
 &\qquad=p_N(t)+O_M(q_N\varrho)
\end{align}
by~\eqref{eq:sample-scaled}. By~\eqref{eq:sample-two}, the sum differs from the probability of the union by at most~$\E[Z_M(Z_M-1)]/2=O_M(q_N^2)$. Fix~$\eta>0$ so small that~$(\sqrt t\pm\eta)^2\in(a/2,2a)$. For~$N$ sufficiently large that~$C\sqrt2\epsilon_N/\delta^3<\eta$, we obtain
\begin{align}
 p_N((\sqrt t+\eta)^2)-e_N
 &\le \Prob\left(\max_e T_e^X>t\right)
 \le p_N((\sqrt t-\eta)^2)+e_N\,,\notag\\
 e_N&=\Prob(\mathcal D_N^c)+C_M(q_N\varrho+q_N^2)+Cq_N(B\delta^2+\delta^3)\,.
\end{align}
Here, the last term comes from summing the bound for the probability of entering the tube over at most~$kN$ pairs. The event~$\mathcal D_N$ is the same for all pairs, so that~$\Prob(\mathcal D_N^c)$ occurs only once. Dividing by~$q_N$ and using~\eqref{eq:sample-exception}, we first let~$N\to\infty$ and then~$\delta,\eta\downarrow0$. By~\eqref{eq:sample-scaled} and uniform continuity of~$I_\lambda(t)$ on compact subsets of~$[0,\infty)\times(0,\infty)$, we obtain~\eqref{eq:sample-max}. Moreover, by~\eqref{eq:sample-two} and~\eqref{eq:sample-outside},
\begin{equation}
 0\le\Prob\left(\max_e T_e^X>a\right)-\Prob(F)
 \le \Prob(\mathcal D_N^c)+\frac12\E[Z_M(Z_M-1)]=o(q_N)\,.
\end{equation}
Hence, $\Prob(F)\sim p_N(a)$.

On~$\mathcal D_N\cap\{Z_M\le1\}$, the sum of squares of the nearby contributions is either zero or the single term~$T_e^X$. Indeed, if both endpoints are observed, their impulses are opposite and both squares enter the sum. By the reverse triangle inequality,
\begin{equation}
 \left|\sqrt S-\left(\sum_{i\le k}\left|\sum_{j\ne i:\,r_{ij}\le M\varrho}J_{ij}^X\right|^2\right)^{1/2}\right|
 \le\left(\sum_{i\le k}|W_i|^2\right)^{1/2}\,.
\end{equation}
Fix~$0<\eta<\sqrt a/20$ and take~$N$ large enough that~$|\sqrt{t_N}-\sqrt a|<\eta$. Since~$\nu_+=0$, the events~$E_{N,k}^*$ and~$F$ agree on this set unless the right side exceeds~$\eta$ or~$\sqrt{\max_e T_e^X}$ lies within~$2\eta$ of~$\sqrt a$. Hence, by~\eqref{eq:sample-far},~\eqref{eq:sample-two}, and~\eqref{eq:sample-max},
\begin{align}
 \limsup_N\frac{\Prob(E_{N,k}^*\triangle F)}{q_N}
 &\le \frac{C}{M\eta^2}
 +\limsup_N\frac{p_N((\sqrt a-3\eta)^2)-p_N((\sqrt a+3\eta)^2)}{q_N}\,.
\end{align}
Letting~$M\to\infty$ and then~$\eta\downarrow0$, we obtain~\eqref{eq:sample-events} by~\eqref{eq:sample-scaled}.

\emph{Comparison in expectation.}
Fix~$r_-<u<v<r_+$ and~$0<\delta<1/4$. For each relevant pair~$e$, restrict the event~$G_e$ in~\eqref{condG} by requiring also that every other relevant pair have initial separation greater than~$M\varrho$. Denote the smaller event by~$G'_e$. As in the proof of~\eqref{compete}, the probability under~$\Prob_{ij}$ that some other relevant pair has initial separation at most~$M\varrho$ is bounded by~$C_MkN\varrho^3=C_Mq_N$, uniformly in the prescribed phases. Thus, by~\eqref{condG}, for phases satisfying~\eqref{interior},
\begin{equation}
 \Prob_{ij}((G'_e)^c)\le C(HD^2+nL^3+hL_g^5+N^{-10})+C_M q_N=o(1)\,.
\end{equation}
On~$G'_e$, the prescribed pair satisfies~$r_{ij}\le(2V+1)h<M\varrho$. By~\eqref{uniform},~\eqref{intJ}, and~\eqref{Yas},
\begin{align}
 T_e^X&\ge\frac{c_\delta}{HLd_e^2}\ge c_\delta N^u/L\longrightarrow\infty\,,\notag\\
 S&\ge Y=(1+o_\delta(1))\frac{4m_e}{L|a_e|^2 H d_e^2}\ge c_\delta N^u/L\,.
\end{align}
Every other relevant pair has~$T_f^X<a$ by~\eqref{eq:sample-outside}. Thus, $G'_e\subset E_{N,k}^*\cap F$ and~$Y_F=Y$ on~$G'_e$.

The only change in the calculation of~\eqref{oneedge} is the additional uniform error~$O_M(q_N)$ in the conditional probability. Taking~$\psi=1$ there and using~\eqref{eq:sp-count}, we obtain
\begin{align}
 \E[Y_F\ind_{G'_e}]
 &=\frac{Nm_e g^2h^3}{kh}
 \left((1-2\delta)\mathcal A_{0,\delta}(v-u)+o_\delta(1)\right)\,,\notag\\
 \liminf_N\E[Y_F\ind_{E_{N,k}^*}]
 &\ge\lim_N\sum_e\E[Y_F\ind_{G'_e}]
 =(1-2\delta)\mathcal A_{0,\delta}(v-u)\,,
\end{align}
since the events~$G'_e$ are disjoint. Letting~$\delta\downarrow0$, $u\downarrow r_-$, and~$v\uparrow r_+$ gives the lower bound~$(r_+-r_-)\mathcal A_0=a_*$. Since~$\E[S]\to a_*$ and~$0\le Y_F\le S\ind_F$, we obtain~\eqref{eq:sample-weighted} by taking expectations in
\begin{equation}
 0\le\max\{S\ind_{E_{N,k}^*\triangle F},\,S\ind_F-Y_F\}
 \le S-Y_F\ind_{E_{N,k}^*}\,.\qedhere
\end{equation}
\end{proof}

\subsubsection*{The conditional distribution of the excess}

With~$t_N$ as in Proposition~\ref{prop:all-samples}, put~$Z_N=(S-\nu_+\mathcal A_0)/t_N$ for all sufficiently large~$N$. For each fixed~$x\ge1$, applying~\eqref{eq:sample-events} at~$xt_N$ and~$t_N$ gives
\begin{equation}
 \Prob(Z_N>x\mid Z_N>1)
 =\frac{\Prob(S>\nu_+\mathcal A_0+xt_N)}{\Prob(S>\nu_+\mathcal A_0+t_N)}
 \sim\frac{p_N(ax)}{p_N(a)}\,.
\end{equation}
Hence, by~\eqref{eq:sample-profile-limits} and~\eqref{eq:sample-probability},
\begin{equation}\label{eq:sample-excess-law}
 \lim_{N\to\infty}\Prob(Z_N>x\mid Z_N>1)=
 \begin{cases}
 x^{-3/4}&\text{if }HL\to0\,,\\[4pt]
 \displaystyle\frac{(1-\kappa)\Psi(acx)+\kappa\Psi(acx/2)}
 {x\big((1-\kappa)\Psi(ac)+\kappa\Psi(ac/2)\big)}
 &\begin{aligned}&\text{if }HL\to c\in(0,\infty)\\[-2pt]&\text{and }k/N\to\kappa\,,\end{aligned}\\[6pt]
 x^{-1}&\text{if }HL\to\infty\,.
 \end{cases}
\end{equation}
The exponent~$3/4$ in the first case is the index of the stable law in Proposition~\ref{poisson}. Each of the three limiting laws has infinite mean. Indeed, in the intermediate case, the numerator tends to~$\mathcal A_0$ as~$x\to\infty$, so that the conditional tail is asymptotic to a positive multiple of~$1/x$. By~\eqref{eq:sample-weighted},
\begin{align}
 \left|\E[S\ind_{E_{N,k}^*}]-\E[Y_F]\right|
 &\le\E[S\ind_{E_{N,k}^*\triangle F}]+\E[S\ind_F-Y_F]\longrightarrow0\,,\notag\\
 \E[Z_N\mid Z_N>1]
 &=\frac{\E[S\ind_{E_{N,k}^*}]}{t_N\Prob(E_{N,k}^*)}-\frac{\nu_+\mathcal A_0}{t_N}
 \sim\frac{a_*}{a\,p_N(a)}\,.
\end{align}

For example, take~$h=N^{-1/2}$ and~$t_N=\E[S]-\nu_+\mathcal A_0$. Then~$HL=kL/\sqrt N$. For~$k=1$, $\lfloor\sqrt N/L\rfloor$, and~$\lfloor\sqrt N\rfloor$, we have~$\nu_+=0$ and~$a_*=\mathcal A_0$. For~$k=N$, we have~$\nu_+=1/2$ and~$a_*=\mathcal A_0/2$. Consequently, by~\eqref{eq:sample-mean-probability} and~\eqref{eq:sample-small},
\begin{equation}\label{eq:sample-examples}
 \Prob(S_{N,k}>\E[S_{N,k}])\sim
 \begin{cases}
 C_2\mathcal A_0^{-3/4}N^{-1/8}L^{-3/4}&\text{if }k=1\,,\\[3pt]
 \Psi(\mathcal A_0)/(\mathcal A_0 L)&\text{if }k=\lfloor\sqrt N/L\rfloor\,,\\[3pt]
 1/L&\text{if }k=\lfloor\sqrt N\rfloor\,,\\[3pt]
 2/L&\text{if }k=N\,.
 \end{cases}
\end{equation}
Since~$0<\Psi(\mathcal A_0)<\mathcal A_0$, the two middle cases give different asymptotic equivalents despite having the same~$\alpha$, as asserted after~\eqref{eq:sample-exceed-intro}.

\subsection{Two-particle dynamics on the shortest windows}\label{sub:twobody}

When~$Nh$ is of order one, a pair initially at distance of order~$h$ can change its relative velocity by order one during the observation. To identify the relevant distance also for~$Nh\to0$, consider the equation for the relative position of an isolated pair. Upon dividing space by~$r_0$ and time by~$h$, the coefficient of the force becomes~$2h^2/(Nr_0^3)$. We therefore take
\begin{equation}
 r_0=(h^2/N)^{1/3}\,,\qquad a_0=\frac{r_0}h=(Nh)^{-1/3}\,.
\end{equation}
For~$z\ne0$ and~$a\in\R^3$, define~$\mathcal I(z,a)$ by
\begin{equation}
 R''=2K(R)\,,\qquad R(0)=z\,,\qquad R'(0)=a\,,
 \qquad \mathcal I(z,a)=\int_0^1 K(R(u))\,\dd u\,.
\end{equation}
Conservation of~$\tfrac12|R'|^2+2/|R|$ gives global existence.

\begin{proposition}[Two-particle limit of the tagged second moment]\label{tiny}
Suppose that~$\log(1/h)/\log N\to\sigma$ with~$1\le\sigma<\infty$. If~$Nh\to c\in[0,\infty)$, then
\begin{equation}\label{twoactual}
 \E[|B_1|^2]\sim r_0^2
 \int_{\R^{12}}f_0(x,v)f_0(x,w)
       |\mathcal I(z,c^{1/3}(v-w))|^2\,\dd z\,\dd x\,\dd v\,\dd w\,.
\end{equation}
If~$Nh\to\infty$ and~$\sigma=1$, then~\eqref{tagresult} still holds.
\end{proposition}

\begin{proof}
The last assertion follows from~\eqref{eq:tag-lower} and~\eqref{eq:tag-upper}. Assume henceforth that~$Nh\to c<\infty$. The identities
\begin{equation}
 a_0^2=\frac1{Nr_0}\,,\qquad \frac h{Nr_0^2}=a_0\,,\qquad N^2r_0^3a_0^2=Nr_0^2
\end{equation}
explain the normalization in~\eqref{twoactual}. The expected number of pairs at initial distance comparable to~$r_0$ is of order~$N^2r_0^3$. The impulse due to such a pair has scale~$a_0$.

\emph{The exterior forces.}
We work on~$\mathcal G_N$ of Section~\ref{s:sparse}. By~\eqref{eq:tag-energy-loss}, since~$\gamma=(4\sigma-1)/3$,
\begin{equation}
 \E\!\left[\ind_{\mathcal G_N^c}\sum_i|B_i|^2\right]=o(Nr_0^2)\,.
\end{equation}
Here, $U=b=N^{-1/2}$. We again form a graph using the initial positions, now joining labels at distance at most~$b$. We denote by~$\mathcal C(i)$ the component of~$i$. Any connected set of~$K_1+1$ labels would lie in a ball of radius~$K_1b\le bN^\tau$, contrary to the spatial count. Thus, each component has at most~$K_1$ labels. By~\eqref{eq:tag-speeds},
\begin{equation}
 \max_i\sup_{0\le t\le h}|X_i(t)-x_i|
 \le Ch(1+\sqrt Z)\le Ch(1+N^\zeta)=o(b)\,,
\end{equation}
since~$\zeta<\sigma/3$ and~$\sigma\ge1$. Every exterior separation thus stays at least half its initial value. By the initial counts, for~$k=2,3$,
\begin{align}
 \max_i\frac1N\sum_{j:\,|x_i-x_j|> b}|x_i-x_j|^{-k}
 &\le\frac CN\sum_{\substack{r=2^j b\le D\\j\ge0}}\frac{L+Nr^3}{r^k}
 \le CL\begin{cases}
 1&k=2\,,\\
 \sqrt N&k=3\,.
 \end{cases}\label{eq:tag-b-count}
\end{align}
Thus, by~\eqref{eq:tag-b-count} with~$k=2$ and the lower bound on exterior separations, the exterior acceleration is at most~$CL$. Applying the work estimate following~\eqref{outside} to these initial components gives
\begin{equation}\label{eq:tag-static}
 \sup_{0\le t\le h}\mathcal E_{\mathcal C}(t)\le C(\#\mathcal C+Z_{\mathcal C})\le C(1+Z_{\mathcal C})\,.
\end{equation}

We need cancellation with the Vlasov field in the exterior force. We write
\begin{align}
 B_i&=I_i+\int_0^h A_i(t)\,\dd t\,,\notag\\
 I_i&=\frac1N\sum_{j\in\mathcal C(i)\setminus\{i\}}\int_0^h K(X_i(t)-X_j(t))\,\dd t\,,\notag\\
 A_i(t)&=\frac1N\sum_{j\notin\mathcal C(i)} K(X_i(t)-X_j(t))-E_t(Y_i(t))\,.
\end{align}
To estimate~$A_i(0)$, first include all the particles at distance greater than~$b$. Under the initial product law, for
\begin{equation}
 F_i^b=\frac1N\sum_{j:\,|x_i-x_j|>b}K(x_i-x_j)\,,
\end{equation}
conditional independence gives
\begin{align}
 \E_i[|F_i^b-\E_i[F_i^b]|^2]
 &\le\frac{\|\rho_0\|_\infty}N\int_{|z|>b}|z|^{-4}\,\dd z\le\frac C{Nb}\,,\notag\\
 |\E_i[F_i^b]-E_0(x_i)|
 &\le \|\rho_0\|_\infty\int_{|z|\le b}|z|^{-2}\,\dd z+\frac{\|E_0\|_\infty}N
 \le C(b+N^{-1})\,.
\end{align}
On~$\mathcal G_N$, we recover the initial exterior force by deleting at most~$K_1$ terms from~$F_i^b$, each bounded by~$1/(Nb^2)=1$. A deletion requires that~$i$ have a neighbor at distance at most~$b$. Therefore,
\begin{align}
 \E\!\left[\ind_{\mathcal G_N}\sum_i|A_i(0)|^2\right]
 &\le 2\sum_i\E[|F_i^b-E_0(x_i)|^2]+CN(N-1)\Prob(|x_1-x_2|\le b)\notag\\
 &\le C\big(b^{-1}+Nb^2+N^{-1}+N^2b^3\big)\le C\sqrt N\,.
\end{align}

By the mean value theorem, \eqref{eq:tag-b-count} and smoothness of the Vlasov field, on~$\mathcal G_N$,
\begin{align}
 \sup_{0\le t\le h}|A_i(t)-A_i(0)|
 &\le\frac{Ch(1+\sqrt Z)}N\sum_{j:\,|x_i-x_j|>b}|x_i-x_j|^{-3}+Ch\notag\\
 &\le Ch(1+\sqrt Z)\sqrt N L\,.
\end{align}
Together with~\eqref{Zp}, this gives
\begin{align}
 \E\!\left[\ind_{\mathcal G_N}\sum_i\left(\int_0^h |A_i(t)|\,\dd t\right)^2\right]
 &\le Ch^2\sqrt N+CN^2h^4L^2(1+\E[Z])\notag\\
 &\le Ch^2\sqrt N=o(Nr_0^2)\,,
\end{align}
since~$Nh$ is bounded and~$h^2\sqrt N/(Nr_0^2)=(Nh)^{2/3}/\sqrt N$. By the triangle inequality in~$L^2$, it suffices to compute
\begin{equation}\label{eq:tag-internal}
 \frac1{Nr_0^2}\E\!\left[\ind_{\mathcal G_N}\sum_i|I_i|^2\right]\,.
\end{equation}

\emph{Reduction to pairs at distances comparable to $r_0$.}
For a component~$\mathcal C$ with at least two labels, let~$d$ be the smallest initial distance between two of its particles. Since~$a_0$ is bounded below, $Z_{\mathcal C}\le C/(Nd)$ and the exterior acceleration is bounded by~$CL$, we have by~\eqref{eq:tag-static}
\begin{align}
 \frac1{a_0^2}\sum_{i\in\mathcal C}|I_i|^2
 &\le\frac C{a_0^2}\big(\mathcal E_{\mathcal C}(h)+\mathcal E_{\mathcal C}(0)+h^2L^2\big)
 \le C\left(1+\frac{r_0}d\right)\,.\label{eq:tag-small-d}
\end{align}
If~$d\ge r_0$, then~\eqref{eq:tag-static} gives a speed bound of~$Ca_0$, hence a displacement bound of~$Cr_0$. For a sufficiently large fixed~$M_0$, if~$d>M_0r_0$, all internal distances remain at least~$d/2$. Thus,
\begin{equation}
 \frac1{a_0^2}\sum_{i\in\mathcal C}|I_i|^2
 \le C\left(\frac h{Na_0d^2}\right)^2=C\left(\frac{r_0}d\right)^4\,.
\end{equation}
For~$0<\varepsilon<1$ and~$M>M_0$, we apply~\eqref{eq:tag-small-d} and the last bound, sum over the possible minimizing pairs, and drop all other restrictions on the sample. By boundedness of~$\rho_0$, the contribution to~\eqref{eq:tag-internal} from~$d<\varepsilon r_0$ or~$d>Mr_0$ is at most
\begin{align}
 &\frac{CN^2a_0^2}{Nr_0^2}
 \left(\int_0^{\varepsilon r_0}\left(1+\frac{r_0}r\right)r^2\,\dd r
 +\int_{Mr_0}^\infty\frac{r_0^4}{r^4}r^2\,\dd r\right)\notag\\
 &\qquad=C\left(\int_0^\varepsilon (1+y^{-1})y^2\,\dd y
                    +\int_M^\infty y^{-2}\,\dd y\right)
 \le C'\big(\varepsilon^2+M^{-1}\big)\,.
\end{align}
If~$\#\mathcal C\ge3$, then some third label is initially within~$b$ of one of the endpoints of a minimizing pair. Indeed, the pair is joined by an edge, and a path from it to any other vertex must leave the pair. We set
\begin{equation}
 r_{ij}=|x_i-x_j|\,,\qquad
 \Phi(y)=
 \begin{cases}
 1+y^{-1}&\text{if }0<y\le M_0\,,\\
 y^{-4}&\text{if }y>M_0\,.
 \end{cases}
\end{equation}
Bounding each component by its minimizing pair as above, then summing over all possible pairs, we obtain
\begin{equation}
 \ind_{\mathcal G_N}\sum_{\mathcal C:\,\#\mathcal C\ge3}\sum_{i\in\mathcal C}|I_i|^2
 \le Ca_0^2\sum_{i<j}\Phi(r_{ij}/r_0)
 \sum_{k\ne i,j}\ind_{\{\min(r_{ik},r_{jk})\le b\}}\,.
\end{equation}
On the right, we have dropped the condition that the pair minimize the distance. Thus, under the initial product law,
\begin{align}
 \E\!\left[\sum_{k\ne i,j}\ind_{\{\min(r_{ik},r_{jk})\le b\}}
       \,\Big|\,x_i,v_i,x_j,v_j\right]
 &\le(N-2)\int_{B(x_i,b)\cup B(x_j,b)}\rho_0(x)\,\dd x
 \le CNb^3\,,\notag\\
 \E[\Phi(r_{ij}/r_0)]&\le 4\pi\|\rho_0\|_\infty r_0^3\int_0^\infty\Phi(y)y^2\,\dd y\,.
\end{align}
Consequently, the contribution of these components to~\eqref{eq:tag-internal} is at most
\begin{equation}
 C\frac{N^2a_0^2r_0^3}{Nr_0^2}\,Nb^3
 \left(\int_0^{M_0}(1+y^{-1})y^2\,\dd y+\int_{M_0}^\infty y^{-2}\,\dd y\right)
 =O(N^{-1/2})\,.
\end{equation}

\emph{The limit for a prescribed pair.}
We prescribe~$x_i=x+r_0z$, $x_j=x$, $v_i=v$ and~$v_j=w$ in the support of~$f_0$, with~$\varepsilon\le |z|\le M$. Since~$Mr_0<b$ for large~$N$, the pair forms a component of size two except with conditional probability~$O(Nb^3)$. Also, the two spatial counts defining~$\mathcal G_N$ hold with conditional probability~$1-o(1)$. For the energy cutoff, we have
\begin{align}
 Z_{ij}&\le\frac1{\varepsilon Nr_0}=\frac{a_0^2}{\varepsilon}
       =N^{2(\sigma-1)/3+o(1)}=o(N^{2\zeta})\,,\notag\\
 \E[Z-Z_{ij}\mid x_i,v_i,x_j,v_j]
 &\le CN^2\int_0^{1/N}\frac{r^2}{Nr}\,\dd r\le C/N\,.
\end{align}
Hence, by Markov's inequality, the conditional probability that~$\mathcal G_N$ holds and~$\mathcal C(i)=\{i,j\}$ is~$1-o(1)$ uniformly over the prescribed phases.

On this event, put~$R_N(u)=(X_i(hu)-X_j(hu))/r_0$. By~\eqref{eq:tag-b-count},
\begin{align}
 R_N(0)&=z\,,\qquad R_N'(0)=(Nh)^{1/3}(v-w)\,,\notag\\
 \|R_N''-2K(R_N)\|_\infty
 &\le Ch^2L/r_0=ChL(Nh)^{1/3}=o(1)\,,\notag\\
 \frac{I_i}{a_0}&=\frac h{Na_0r_0^2}\int_0^1K(R_N(u))\,\dd u
 =\int_0^1K(R_N(u))\,\dd u\,.
\end{align}
For the solution~$R$ with initial data~$(z,c^{1/3}(v-w))$, conservation of energy gives
\begin{equation}
 \frac2{|R(u)|}\le\frac12 c^{2/3}|v-w|^2+\frac2{|z|}\le C_{\varepsilon,c}\,.
\end{equation}

Up to the first time~$|R_N-R|$ reaches~$1/C_{\varepsilon,c}$, the derivative of~$K$ is bounded along the segment between the two positions. Integrating the equations and applying Gronwall's inequality gives
\begin{align}
 |R_N(u)-R(u)|+|R_N'(u)-R'(u)|
 &\le C_{\varepsilon,c}\left(\big|(Nh)^{1/3}-c^{1/3}\big|+\frac{h^2L}{r_0}\right)=o(1)\,.
\end{align}
Thus, the estimate holds on~$[0,1]$ and~$I_i/a_0=\mathcal I(z,c^{1/3}(v-w))+o(1)$ uniformly.

We sum over ordered pairs, since the sum of squares includes both endpoints. By the change of variables~$x_i=x+r_0z$, $x_j=x$, the contribution to~\eqref{eq:tag-internal} from two-particle components in the annulus is
\begin{align}
 &\frac{N(N-1)r_0^3a_0^2}{Nr_0^2}
 \int_{\varepsilon\le|z|\le M} f_0(x+r_0z,v)f_0(x,w)
 \big(|\mathcal I(z,c^{1/3}(v-w))|^2+o(1)\big)\,\dd z\,\dd x\,\dd v\,\dd w\notag\\
 &\qquad\longrightarrow
 \int_{\varepsilon\le|z|\le M} f_0(x,v)f_0(x,w)
 |\mathcal I(z,c^{1/3}(v-w))|^2\,\dd z\,\dd x\,\dd v\,\dd w\,,
\end{align}
since the prefactor is~$1-1/N$. Here, we used dominated convergence on the fixed annulus.

For bounded~$a$, we have
\begin{align}
 |\mathcal I(z,a)|^2&=\tfrac14|R'(1)-a|^2\le C(1+|z|^{-1})\,,\notag\\
 \mathcal I(z,a)&=K(z)+O(|z|^{-3})\qquad\text{as }|z|\to\infty\,.
\end{align}
Indeed, the first estimate follows from conservation of energy. For~$|z|\ge1$, conservation of energy also gives~$\sup_{u\le1}|R(u)-z|\le C$. Hence, for~$|z|\ge2C+1$, we have
\begin{equation}
 \sup_{u\le1}|K(R(u))-K(z)|
 \le \sup_{|w-z|\le C}|\nabla K(w)|\,\sup_{u\le1}|R(u)-z|
 \le C'|z|^{-3}\,.
\end{equation}
Integrating in~$u$ gives the second estimate. Thus, the limiting integral in~\eqref{twoactual} is finite and positive, since the impulse is nonzero for all sufficiently large~$|z|$ and~$\int\rho_0^2>0$. Sending~$\varepsilon\downarrow0$ and~$M\to\infty$ and using the preceding bounds on the omitted components proves~\eqref{twoactual} by exchangeability.
\end{proof}

\subsection{The open problem on a fixed window}\label{s:open}

We return to a fixed interval~$[s,t]$ with~$s<t$. Recall that
\begin{equation}
 B_i=(V_i-U_i)(t)-(V_i-U_i)(s)\,,\qquad
 \M=\E[|Q(t)-Q(s)|^2]\,.
\end{equation}
Rescaling the empirical mean square~$S_N$ of Corollary~\ref{cor:sample}, we set
\begin{equation}
 \widehat S_N=\frac NL S_N=\frac1L\sum_i|B_i|^2\,.
\end{equation}
By~\eqref{twice}, $\widehat S_N\pconv 2\M$. For every fixed~$A>2\M$, exchangeability and bounded convergence in probability give
\begin{align}
 \frac NL\E[|B_1|^2]
 &=\E[\widehat S_N\wedge A]+\E[(\widehat S_N-A)_+]\notag\\
 &=2\M+\E[(\widehat S_N-A)_+]+o(1)\,.\label{eq:tag-fixed}
\end{align}
Thus, the conjectured equivalent~$\E[|B_1|^2]\sim 2\M L/N$ holds if and only if~$(\widehat S_N)_N$ is uniformly integrable. Indeed, uniform integrability gives convergence of the expectations. Conversely, if the equivalent holds, then~\eqref{eq:tag-fixed} gives~$\E[(\widehat S_N-A)_+]\to0$ for one fixed~$A>2\M$. For~$R\ge2A$,
\begin{equation}
 \E[\widehat S_N\ind_{\{\widehat S_N>R\}}]\le 2\E[(\widehat S_N-A)_+]\,.
\end{equation}
This controls the tail for all sufficiently large~$N$, and each of the remaining finitely many variables is integrable by energy conservation.

For the square of a single normalized increment, uniform integrability already fails. Indeed, by Theorem~\ref{paths} and exchangeability,
\begin{equation}
 \lim_{R\to\infty}\lim_{N\to\infty}\E\!\left[\left(\frac NL|B_1|^2\right)\wedge R\right]
 =\lim_{R\to\infty}\E[|Q(t)-Q(s)|^2\wedge R]=\M\,,
\end{equation}
whereas~\eqref{twice} gives a lower limit of at least~$2\M$ without truncation.

Two estimates in the fixed-window proof leave open whether~$\E[(\widehat S_N-A)_+]\to0$. In Section~\ref{s:tail}, we bound~$\E[\ind_{\Omega_N}T_N]$ for the contribution above a polynomial threshold. On the omitted event, the estimate from conservation of energy alone is
\begin{equation}
 \E[\ind_{\Omega_N^c} \widehat S_N]\le\frac C L\E[\ind_{\Omega_N^c}(\mathcal E_N+N)]
 \le\frac{CN}L\Prob(\Omega_N^c)^{1/2}\,.
\end{equation}
The fact that~$\Prob(\Omega_N^c)\to0$ does not suffice to make this bound tend to zero. In Section~\ref{s:core}, the coefficient of~$D_2^{\rm all}$ in~\eqref{regerr} is~$o(1)$, while one of the additive errors is estimated only as~$o_{\Prob}(\sqrt L)$. In the proof of~\eqref{eq:global-max}, we apply Gronwall's inequality and move the term with coefficient tending to zero to the left. We thus obtain~$D_2^{\rm all}=O_{\Prob}(\sqrt L)$. This estimate in probability gives no bound on the expectation of the excess in~\eqref{eq:tag-fixed}.

For comparison, take~$B_i=V_i(h)-U_i(h)$ with~$h=N^{-1/3+o(1)}$. By~\eqref{emp} and~\eqref{annealed},
\begin{equation}
 \frac1{hL}\sum_i|B_i|^2\pconv\mathcal A_0\,,\qquad
 \liminf_{N\to\infty}\E\!\left[\frac1{hL}\sum_i|B_i|^2\right]\ge\frac43\mathcal A_0\,.
\end{equation}
Thus, even the normalized empirical second moment fails to be uniformly integrable on these shrinking windows. Whether this happens on a fixed positive window remains open.

\filbreak

\end{document}